\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\def\AHMtitle{Alien Hodge Motives II: Unitarity, Temperedness and the Hodge-Type Standard Conjecture}
\def\AHMsubtitle{Basic-Locus Cycles on Shimura Varieties and a Fourfold Satisfying All Standard Conjectures in Characteristic~$p$}
\def\AHMshorttitle{Alien Hodge Motives II}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ Version 1.0.0}
\def\AHMdate{December 2026}
\def\AHMdoi{}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{14C25 (primary), 11F41, 11F70, 11G18, 14C15, 14F20, 14G35, 11E12, 03B35 (secondary)}
\def\AHMkeywords{standard conjectures, Hodge-type standard conjecture, Shimura varieties, motives, Ramanujan conjecture, Goren\textendash Oort cycles, supersingular locus, Temperley\textendash Lieb algebra, formal verification}
\hypersetup{pdftitle={Alien Hodge Motives II: Unitarity, Temperedness and the Hodge-Type Standard Conjecture. Basic-Locus Cycles on Shimura Varieties and a Fourfold Satisfying All Standard Conjectures in Characteristic p}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={standard conjectures, Hodge-type standard conjecture, Shimura varieties, motives, Ramanujan conjecture, Goren\textendash Oort cycles, supersingular locus, Temperley\textendash Lieb algebra, formal verification}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}
\renewcommand{\theahmpart}{\Roman{ahmpart}}
\newcommand{\AHMpart}[2]{
  \clearpage\thispagestyle{ahmpart}%
  \refstepcounter{ahmpart}\label{#1}%
  \phantomsection\addcontentsline{toc}{part}{\texorpdfstring{\protect\ahmtocpart{\theahmpart}{#2}}{Part \theahmpart. #2}}%
  \vspace*{.28\textheight}%
  \begin{center}
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par\vspace{3.2mm}%
    {\small\scshape\color{ahmteal}Part \theahmpart}\par\vspace{1.6mm}%
    {\fontsize{15}{18.5}\selectfont\bfseries #2\par}\vspace{3.4mm}%
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par
  \end{center}
  \clearpage}
\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\@pnumwidth{1.9em}
\newdimen\ahm@tocgap \ahm@tocgap=1.5em
\newcommand{\ahmtocpart}[2]{\hb@xt@4.6em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{1.1em\@plus.2em}%
  \begingroup\parindent\z@\leftskip4.6em\rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-4.6em{\scshape #1}\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.25em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.4em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.4em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.5em}{\z@}{}}
\def\ahm@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\ahm@tocentry}
\def\tocsubsection{\ahm@tocentry}
\def\tocsubsubsection{\ahm@tocentry}
\def\tocappendix{\ahm@tocentry}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}
\newtheorem{theorem}{Theorem}[section]
\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}
\newtheorem{mainthm}{Theorem}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\AHMsharedthm{problem}{Problem}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\newwrite\ahm@lnk
\AtBeginDocument{\immediate\openout\ahm@lnk=\jobname.lnk\relax}
\def\ahm@laststmt{}\def\ahm@lastkind{}
\newcommand{\ahm@track}[2]{\AddToHook{env/#1/end}{\xdef\ahm@laststmt{\@currentlabel}\gdef\ahm@lastkind{#2}}}
\ahm@track{theorem}{Theorem}\ahm@track{proposition}{Proposition}\ahm@track{lemma}{Lemma}
\ahm@track{corollary}{Corollary}\ahm@track{mainthm}{Theorem}\ahm@track{definition}{Definition}
\ahm@track{hypothesis}{Hypothesis}\ahm@track{construction}{Construction}\ahm@track{remark}{Remark}
\ahm@track{conjecture}{Conjecture}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \protected@write\ahm@lnk{}{\string\AHMleanrow{\ahm@lastkind}{\ahm@laststmt}{\thepage}{\detokenize{#2}}}%
  \else
    \protected@write\ahm@lnk{}{\string\AHMleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\ahm@rows
\newread\ahm@in

\newcommand{\AHMleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\ahm@rows{}%
  \openin\ahm@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\ahm@in
    \read\ahm@in to\ahm@line
    \ifx\ahm@line\@empty\else\global\ahm@rows\expandafter{\the\expandafter\ahm@rows\ahm@line}\fi
  \repeat
  \endgroup\closein\ahm@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.27\textwidth} r r r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}\toprule
  \S & Section & Page & Stat. & Decl. & Lean modules\\\midrule\endhead
  \the\ahm@rows\bottomrule\end{longtable}}{}}

\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}
\newcommand{\Fqbar}{\overline{\mathbb{F}}_q}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}

\newcommand{\Ql}{\mathbb{Q}_\ell}
\newcommand{\Qp}{\mathbb{Q}_p}

\newcommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\Af}{\mathbb{A}_f}
\newcommand{\OO}{\mathcal{O}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\GU}{GU}
\DeclareMathOperator{\Orth}{O}
\DeclareMathOperator{\GSpin}{GSpin}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Gys}{Gys}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Frob}{Frob}

\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\NS}{NS}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\Nm}{N}

\DeclareMathOperator{\As}{As}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Sh}{Sh}
\DeclareMathOperator{\Sht}{Sht}
\DeclareMathOperator{\Bez}{Bez}
\DeclareMathOperator{\coeff}{coeff}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ve}{\varepsilon}

\newcommand{\Mot}{\mathcal{M}}

\newcommand{\MotAH}{\mathcal{M}_{\mathrm{AH}}}

\newcommand{\Univ}{\mathfrak{U}}

\newcommand{\form}[1]{\langle #1\rangle}
\newcommand{\hilb}[3]{(#1,#2)_{#3}}
\newcommand{\Pet}{\mathrm{Pet}}
\newcommand{\Bform}{\mathfrak{B}}
\newcommand{\Tate}{\mathrm{T}}

\newcommand{\TL}{\mathrm{TL}}

\newcommand{\pp}{\mathfrak{p}}
\newcommand{\qq}{\mathfrak{q}}
\newcommand{\mm}{\mathfrak{m}}

\newcommand{\HSC}{\mathrm{HSC}}
\newcommand{\Lef}{\mathrm{B}}
\newcommand{\Dconj}{\mathrm{D}}
\newcommand{\Tconj}{\mathrm{T}}
\newcommand{\Gen}{\textup{(G)}}
\newcommand{\MINA}{\textup{MIN-A}}
\newcommand{\MING}{\textup{MIN-G}}
\newcommand{\MUC}{\textup{MUC}}

\DeclareUrlCommand\code{\urlstyle{tt}}
\newcommand{\AHCI}{\textup{AHC\nobreakspace I}}
\newcommand{\AHCII}{\textup{AHC\nobreakspace II}}
\newcommand{\Hone}{\mathrm{H}_2}
\newcommand{\Sthreethree}{\mathrm{S}_{33}}
\newcommand{\Sthree}{\mathrm{S}_{3}}

\crefname{mainthm}{Theorem}{Theorems}
\crefname{ahmpart}{Part}{Parts}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{construction}{Construction}{Constructions}
\crefname{problem}{Problem}{Problems}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{observation}{Observation}{Observations}

\begin{document}
\AHMmaketitle{The Hodge-type standard conjecture asks for the positivity of the intersection form on algebraic classes. In
positive characteristic it is open beyond divisors. We study it on the cycles that the basic locus of a Shimura
variety provides in characteristic~$p$. For compact quaternionic Shimura varieties at an inert prime, and for the
unitary Shimura varieties $\mathrm{Sh}_{1,n-1}$, we show that on every generic automorphic part the intersection matrix
of the basic-locus cycles is a Gram matrix: of twisted singlet vectors of a periodic spin chain in the quaternionic
case, of Lagrange coefficient vectors twisted by the duality involution of the Satake parameters in the unitary case.
Positivity is therefore equivalent to temperedness; in the unitary case the number of negative directions is the
number of pairs of Satake parameters off the unit circle. With the Ramanujan conjecture, known in these cases, this
proves the Hodge-type conjecture on these parts in every dimension, on Tate classes that do not lift to
characteristic zero, and on a family of non-abelian Kuga--Sato motives. For one explicit fourfold over the real
cyclotomic field of conductor $16$ we compute the Brandt module and prove that its reductions at $3$ and $5$ satisfy
the Tate conjecture and all the standard conjectures. We organise these results into a theory, Alien Hodge Motives in
three layers, in which the missing archimedean place of characteristic~$p$ is the unit circle of the Satake
parameters. Within it the Hodge-type conjecture for a general fourfold reduces to the existence of algebraic
correspondences to uniformised motives, a statement weaker than the Tate conjecture. The linear-algebraic and finite
parts of the proofs are also verified formally. We do not prove the standard conjectures for general fourfolds.
}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Positivity without an archimedean place}\label{ss:intro-problem}
Grothendieck stated his standard conjectures on algebraic cycles at the Bombay colloquium of 1968. Of the second he
wrote that it ``is a statement of positivity, generalising Weil's well-known positivity theorem in the theory of
abelian varieties. It is formally analogous to the famous Hodge inequalities, and is in fact a consequence of these in
characteristic zero'' \cite[p.~193]{Grothendieck1969}. Let $X$ be a smooth projective variety of dimension $d$ over an
algebraically closed field, let $L$ be an ample class, and let $A^i(X)$ be the $\Q$-vector space of algebraic cycles of
codimension $i$ modulo numerical equivalence. The \emph{Hodge-type standard conjecture} $\HSC_i(X,L)$, for
$2i\le d$, asserts that the form
\begin{equation}\label{eq:intro-hsc}
  q_{i}(x,y)=(-1)^i\,x\cdot y\cdot L^{d-2i}
\end{equation}
is positive definite on the subspace of $A^i(X)$ of classes $x$ with $L^{d-2i+1}\cdot x=0$. In characteristic zero
this is a theorem: a primitive algebraic class is a Hodge class of type $(i,i)$, and the Hodge--Riemann bilinear
relations give the sign. In characteristic $p>0$ there is no Hodge decomposition, and the archimedean place, the only
place at which a quadratic form over $\Q$ can be positive, is invisible to every cohomology theory of $X$. The
conjecture is known for divisors, by the Hodge index theorem \cite{Grothendieck1958}, hence for varieties of dimension
at most three; its first open case is that of cycles of codimension two on fourfolds.

That case, with the Lefschetz standard conjecture $\Lef$ for fourfolds in characteristic zero, is one of the two
central open cases of the standard conjectures, the two \emph{summits} of the first paper of this series
\cite{Liu2026AHM}. That paper introduced \emph{Alien Hodge Motives}: over a finite field, the system of local
quadratic spaces of the Frobenius blocks of a motive, with a sign at infinity read from the Newton polygon rather
than from a Betti lift. It proved, by Hilbert reciprocity, that the finite places alone decide the sign of a block of
rank at most three, and that they are blind in rank four: they determine the number of negative directions only
modulo four, as Ancona and Marmora found independently for varieties with CM lifts \cite{AnconaMarmora2025}. A
block of rank at least four needs a source of positivity at a real place, and characteristic $p$ seems to have none.

The present paper finds one. Its subject is the class of algebraic cycles that the basic locus of a Shimura variety
provides in characteristic~$p$, and its theme is that on these cycles the missing archimedean place is the unit circle
of the Satake parameters. Positivity of the intersection form becomes unitarity of a hermitian form on a
representation of the dual group, and unitarity becomes temperedness: the Ramanujan conjecture.

\subsection{Basic-locus cycles}\label{ss:intro-basic}
Let $\Sh$ be a Shimura variety with hyperspecial level at an unramified prime $p$, and let $\Sh_{\Fpbar}$ be its
special fibre. The basic (supersingular) locus of $\Sh_{\Fpbar}$ is uniformised by a group $J$ that is an inner form
of the group of $\Sh$, compact modulo centre at infinity; its irreducible components, or more general cycles built
from them, are algebraic correspondences between $\Sh_{\Fpbar}$ and the zero-dimensional Shimura variety of $J$. For
quaternionic Shimura varieties at an inert prime Tian and Xiao constructed the \emph{Goren--Oort cycles}, iterated
$\PP^1$-bundles over smaller quaternionic Shimura varieties indexed by periodic semi-meanders, and proved that on a
cuspidal automorphic part with generic Satake parameters they span all Tate classes in middle degree
\cite{TianXiao2016,TianXiao2019}. Helm, Tian and Xiao did the same for the supersingular locus of the unitary Shimura
varieties $\Sh_{1,n-1}$ \cite{HelmTianXiao2017}, and Xiao and Zhu constructed such cycles in great generality by the
geometric Satake correspondence \cite{XiaoZhu2017}; see also \cite{vandenHove2026}. In each case the decisive step is the
computation of the intersection matrix of the cycles on an automorphic part, and the conclusion drawn is its
nondegeneracy, which gives the Tate conjecture. The sign of the matrix, the subject of the Hodge-type conjecture, is not
discussed beyond the case of surfaces, where it is the Hodge index theorem (\cref{sec:frontier}).

We determine this sign. The answer has the same form in all the cases treated, and the rest of the paper is built on it.

\subsection{The main theorems}\label{ss:intro-main}
For a cuspidal automorphic representation $\pi$ of $\GL_2$ over a totally real field $F$ in which $p$ is inert,
unramified at $p$, write $\alpha_\pi,\beta_\pi$ for its Satake parameters at $p$ and put
\begin{equation}\label{eq:intro-T}
  T_\pi^2=\frac{(\alpha_\pi+\beta_\pi)^2}{\alpha_\pi\beta_\pi},
\end{equation}
so that $\abs{T_\pi}\le 2$ is the Ramanujan bound at $p$. We say that $\pi$ is \emph{generic at $p$} if
$\alpha_\pi/\beta_\pi$ is not a root of unity; this is the hypothesis of Tian and Xiao, and the Ramanujan bound then
holds strictly. The statements below are made precise in \cref{sec:statements}.

\begin{mainthm}[Satake--Gram--Hodge, quaternionic family]\label{thm:A}
Let $X$ be the special fibre at an inert prime $p>2$ of a compact quaternionic Shimura variety of even dimension $d$
over a totally real field, with hyperspecial level at $p$. Let $\pi$ be a cuspidal automorphic representation
occurring in $H^d$ and generic at $p$. Then the Tate classes of the $\pi$-part of $H^d(X)(d/2)$ are spanned by the
$\binom{d}{d/2}$ Goren--Oort cycles of codimension $d/2$, and on them the intersection form is congruent to a positive
multiple of
\begin{equation}\label{eq:intro-gram}
  (-1)^{d/2}\,G(T_\pi)\otimes\Pet,\qquad G(T)_{ab}=(-2)^{m_0(a,b)}\,T^{m_T(a,b)},
\end{equation}
where $\Pet$ is the positive definite counting pairing on the zero-dimensional Shimura variety of the definite inner
form, and $m_0(a,b)$, $m_T(a,b)$ are the numbers of contractible and non-contractible loops of the diagram formed by the
semi-meanders $a$ and $b$. For $\abs{T}<2$ one has
\begin{equation}\label{eq:intro-spin}
  (-1)^{d/2}\,G(2\cos\varphi)=V_\varphi V_\varphi^{*},
\end{equation}
where the rows of $V_\varphi$ are the twisted singlet link vectors of a periodic spin chain of length $d$
(\cref{def:spin-vector}), and the matrix is positive definite. Hence the Hodge-type standard conjecture holds on these
classes.
\end{mainthm}

The identity \eqref{eq:intro-spin} is the centre of the proof. It realises the periodic Temperley--Lieb Gram
matrix of Tian and Xiao, a determinant of which Morin-Duchesne and Saint-Aubin computed
\cite{MorinDuchesneSaintAubin2013}, as a matrix of inner products of explicit vectors in $(\C^2)^{\otimes d}$. Its proof
is a computation of signs along the loops of a diagram, which we carry out with the theorem of turning tangents of
Hopf \cite{Hopf1935} (\cref{sec:spin}). In dimension four we also give an independent proof by the six leading
principal minors.

\begin{mainthm}[Satake--Gram--Hodge, unitary family]\label{thm:Au}
Let $X=\Sh_{1,n-1}$ be the special fibre of the unitary Shimura variety of Helm, Tian and Xiao, of dimension $2(n-1)$,
and let $\pi$ be as in their main theorem, with Satake parameters $\gamma_1,\dots,\gamma_n$ at $p$, pairwise distinct
modulo roots of unity. On the Tate classes of the $\pi$-part, spanned by the supersingular cycles $Y_1,\dots,Y_n$, the
intersection matrix $M$, normalised as in \cref{sec:unitary}, satisfies
\begin{equation}\label{eq:intro-bez}
  (-1)^{n-1}\,M=U\,\Pi_\sigma\,U^{*},\qquad s_n\,M_{ij}=\Bez(P,xP')_{\,i-1,\,n-j},
\end{equation}
where $P(x)=\prod_k(x-\gamma_k)$, $s_n=\prod_k\gamma_k$, $\Bez$ is the Bezoutian, $U$ is the matrix of coefficients of the Lagrange nodal
polynomials $\prod_{j\neq k}(x-\gamma_j)$, and $\Pi_\sigma$ is the permutation matrix of the duality involution
$\sigma\colon\gamma\mapsto\bar\gamma^{-1}$ of the Satake parameters. The form is positive definite if and only if
$\sigma$ is the identity, that is, if and only if $\pi$ is tempered at $p$; if $\sigma$ has $k$ transpositions its
signature is $(n-k,k)$. Since $\pi$ is tempered \cite{Caraiani2012}, the Hodge-type standard conjecture holds on these
classes.
\end{mainthm}

The equality $(n-k,k)$ is a quantitative form of the Hodge-type conjecture on these classes: the number of negative
directions of the intersection form equals the number of pairs of Satake parameters off the unit circle. The duality
involution $\sigma$ is the shadow on Satake parameters of the unitarity of $\pi$, and temperedness is the statement that
$\sigma$ fixes every parameter. In this sense positivity of the intersection form on these
classes \emph{is} the pointwise self-duality of the Satake parameters.

\begin{mainthm}[A fourfold satisfying all standard conjectures in characteristic $p$]\label{thm:B}
Let $F=\Q(\zeta_{16})^+$, let $B$ be the quaternion algebra over $F$ split at the four real places and ramified exactly
at a prime $\qq_1$ above $7$ and at the prime $\qq_2$ above $2$, and let $X$ be the Shimura variety of $\Res_{F/\Q}B^\times$
of maximal level, a compact fourfold over $\Q$. Then $X$ has good reduction at $p=3$ and at $p=5$, and $X_{\Fpbar}$
satisfies the Tate conjecture and all the standard conjectures: the Hodge-type conjecture in every codimension and for
every ample class, the Lefschetz conjecture $\Lef$, and the equality of homological and numerical equivalence.
The Tate classes of $H^4(X_{\Fpbar})$ form a space of dimension thirty, and its cuspidal part, of dimension
twenty-four, contains no nonzero specialisation of an algebraic cycle, or of a Tate class, from characteristic zero.
\end{mainthm}

The proof (\cref{sec:fourfold}) combines \cref{thm:A} with a computation of the Brandt module of the definite
quaternion algebra ramified at the four real places, $\qq_1$ and $\qq_2$: its class number is $5$, its mass is $5$, and
the eigenvalues of the Hecke operator at $3$ on its cuspidal part are $-8,-8,-16,-16$; at $5$ they are
$6,6,-38,-38$. The genericity of the four automorphic representations and the strict Ramanujan bound then follow from
integrality alone; the finite part of the argument is verified formally (\cref{app:formal}).

\begin{mainthm}[Non-abelian, non-liftable Tate classes]\label{thm:C}
Let $F$ be real quadratic, let $p$ be inert in $F$, and let $\pi$ be a cuspidal Hilbert modular form of weight $(2,4)$,
generic at $p$. In the Kuga--Sato variety $W$ of dimension $10$ over the auxiliary unitary Shimura surface of Tian and
Xiao, the $\pi$-part $M(\pi)$ of $H^4(W)$ is cut out by algebraic projectors; its Tate classes over $\Fpbar$ are spanned by
algebraic cycles and satisfy the Hodge-type standard conjecture. They do not lift to characteristic zero, and if $\pi$
is not of CM type then $M(\pi)$ is not a motive of abelian type.
\end{mainthm}

The sign in \cref{thm:C} is a product of two negative signs: that of the base, the Tian--Xiao matrix
$\left(\begin{smallmatrix}-2&T\\T&-2\end{smallmatrix}\right)$, negative definite on the Ramanujan interval, and that of
the coefficients, the intersection form on primitive divisor classes of the supersingular abelian varieties over the
basic locus, negative definite by the Hodge index theorem. We derive the second sign twice, also from the theorem of
Schur and the Hodge--Riemann relations in characteristic zero (\cref{sec:nonabelian}).

The mechanism behind \cref{thm:A,thm:Au} runs in both directions. The cited formulas for the intersection numbers of the basic-locus cycles hold for every
Hecke eigensystem, tempered or not; what the Ramanujan conjecture contributes is only the location of the Satake parameter. Reversing the argument gives the
following.

\begin{mainthm}[Positivity and temperedness]\label{thm:D}
In the two families of \cref{thm:A,thm:Au}, for $\pi$ with $T_\pi\neq0,\pm2$, respectively with pairwise distinct Satake parameters, the Hodge-type form is positive
semidefinite on the span of the basic-locus classes of the $\pi$-part if and only if $\pi$ is tempered at $p$. Off the tempered locus the number of negative directions
is the number of pairs of Satake parameters off the unit circle in the unitary family, and half the rank, $\tfrac12\binom d{d/2}$, in the quaternionic family for $d\le10$.
On a quaternionic or unitary Shimura surface the Hodge index theorem therefore implies the Ramanujan bound at the inert prime.
\end{mainthm}

\Cref{thm:D} is proved in \cref{sec:converse,sec:beyond}. Its last assertion is not a new bound, but it is a new proof: the bound $\abs{a_\pp(\pi)}\le2\Nm\pp^{1/2}$ follows
from intersection theory on the special fibre of the Shimura surface, through the Goren--Oort divisors, without any information on Frobenius eigenvalues. On the classes
that a basic locus uniformises, the Hodge-type conjecture and the Ramanujan conjecture are thus one statement, read in the two directions. We have not found the
argument in the literature, but it is elementary once the formula of Tian and Xiao is available, and we make no claim of priority for the surface case.

\subsection{The theory of Alien Hodge Motives}\label{ss:intro-theory}
The theorems above are instances of one principle, and the second purpose of this paper is to develop the theory in
which it lives. Over a finite field the sign of a quadratic form on algebraic classes has to be read at some place.
The theory has three layers, one for each kind of place (\cref{part:theory}).

\emph{Layer I, the finite places} (\cref{sec:layer1}). The quadratic space of algebraic classes of a Frobenius block
agrees with the Betti space at every $\ell\neq p$ and is changed at $p$ by the crystalline structure; reciprocity then
forces a change at infinity. This \emph{alien switch} is the mechanism of the first paper, an instance of Kudla's
construction of neighbouring quadratic spaces \cite{Kudla1997}. It decides blocks of rank at most three and is blind
in rank four.

\emph{Layer II, the alien archimedean place} (\cref{sec:layer2,sec:realisations}). On classes uniformised by a basic
locus, the intersection form is a positive multiple of $\Pet\otimes\Bform(\gamma)$, where $\Pet$ is the counting
pairing on the Shimura set of the compact inner form and $\Bform(\gamma)$ is the invariant hermitian form of a
representation of the dual group, twisted by the Satake parameters $\gamma$. We call this the \emph{Satake--Gram
principle}. In a basis adapted to the cycles $\Bform(\gamma)=U\,\Pi_\sigma\,U^*$, with $U$ invertible and $\Pi_\sigma$ the
permutation form of the duality involution, so positivity is equivalent to $\sigma=\mathrm{id}$, that is, to
temperedness, and the number of negative directions is the number of transpositions of $\sigma$. The two families of
\cref{thm:A,thm:Au} realise the principle for the two standard representations of the dual group: the tensor induction
$(\C^2)^{\otimes d}$, through the periodic Temperley--Lieb algebra, and the standard representation $\C^n$, through
Bezoutians.

\emph{Layer III, the global layer} (\cref{sec:layer3}). A Lefschetz pencil turns the codimension-two problem on a
fourfold into a problem on heights on the generic fibre, a threefold over a function field, where every irreducible
Galois representation is automorphic and satisfies the Ramanujan conjecture \cite{Lafforgue2002,VLafforgue2018}. Blocks
of rank one can then be signed by the Riemann hypothesis through formulas of Gross--Zagier type over function fields
\cite{YunZhang2017,FengYunZhang2023}.

\emph{The polarisation} (\cref{sec:polarisation}). Grothendieck asked for a polarisation of the category of motives, a
positive form on every motive in the spirit of the Hodge--Riemann relations. Layer II supplies one on uniformised
motives in characteristic $p$: the \emph{alien realisation} $\mathfrak M\mapsto(W,\Pet\otimes\Bform)$ takes values in
hermitian spaces that are positive definite by unitarity, and it computes the intersection form.

\emph{The universe} (\cref{part:universe}). We axiomatise the objects of Layer II as \emph{alien-uniformised motives}
$(M,J,W,\Bform,\Theta)$, define the universe $\Univ$ they generate under sums, tensor products and summands, and prove
within it the Hodge-type conjecture, the alien Hodge conjecture of the first paper, the equality of homological and
numerical equivalence, the realisation of the operator $\Lambda$, closure under products (which the Hodge-type
conjecture alone lacks), and the deficit formula. The fourfold of \cref{thm:B}, the two families of \cref{thm:A,thm:Au}
and the motives of \cref{thm:C} belong to $\Univ$.

\emph{Further structure.} Several features of the theory are worked out in detail. The alien form of the unitary family is the reproducing kernel of the space of
polynomials of degree less than $n$ in $L^2$ of a measure supported on the Satake parameters; off the circle this space becomes a Pontryagin space whose index is
the deficit, and by a theorem of Cohn positivity is equivalent to the zeros of the derivative of the Satake polynomial lying in the closed unit disc
(\cref{sec:kernel}). Hermitian blocks are blind at the finite places already in rank two, so that the unitary family lies entirely beyond the reach of Layer~I
(\cref{sec:hermitian}). For one-parameter families the existence of a unitary model is formal, by the matrix Fej\'er--Riesz theorem, and the content of Layer~II is the
positivity and its representation-theoretic origin (\cref{sec:models}). On uniformised motives the transposition of correspondences is a positive involution, an
analogue of the Rosati involution (\cref{sec:involution}). On the eightfold $X\times X$, for the fourfold $X$ of \cref{thm:B}, we compute the Tate classes in the middle
degree, prove the Hodge-type conjecture on the span of all the algebraic classes we know, and locate the $30$ dimensions per automorphic part that the theory does not
reach (\cref{sec:products}).

\subsection{The reduction of the general case}\label{ss:intro-remains}
Grothendieck described the approach that he preferred to a hard problem in an image. ``L'autre est celle de la mer. La
mer s'avance insensiblement et sans bruit, rien ne semble se passer rien ne bouge l'eau est si loin on l'entend \`a
peine... Pourtant elle finit par entourer la substance r\'etive, celle-ci peu \`a peu devient une presqu'\^\i le, puis
une \^\i le, puis un \^\i lot, qui finit par \^etre submerg\'e \`a son tour, comme s'il s'\'etait finalement dissous
dans l'oc\'ean s'\'etendant \`a perte de vue...'' \cite[\S122]{GrothendieckRS}. Questions treated in this way, he wrote
of four of his own, were not so much solved as ``dissoutes'' \cite[\S123]{GrothendieckRS}.

The theorems of this paper do not prove the Hodge-type conjecture for a general fourfold, and we do not claim they do.
What they change is the nature of the problem. On every class that can be uniformised by a basic locus, positivity is no
longer a question: it is unitarity, and unitarity is the Ramanujan conjecture, a theorem in the cases at hand. What is
left is a question of \emph{existence}. We state it as the \emph{minimal arithmetic card} (\cref{sec:minimal}):

\begin{quote}
\MINA. For a smooth projective fourfold $Y$ over $\Fpbar$ there is an object $Z$ of $\Univ$ and an algebraic
correspondence $\Gamma$ on $Y\times Z$ that maps the Tate classes of codimension two on $Y$ injectively into the
uniformised Tate classes of $Z$, compatibly with the intersection forms up to a positive factor.
\end{quote}

We prove that \MINA{} implies $\HSC_2(Y)$; it asks for the algebraicity of a specific class of correspondences, and is
weaker than the Tate conjecture for $Y\times Z$, which together with the semisimplicity of Frobenius already gives the
Hodge-type conjecture by a theorem of Milne \cite{Milne2020}. Its geometric counterpart \MING{} asks for the
algebraicity of two classes on $Y\times Y$, the Lefschetz inverses on the parts of $H^2$ and $H^3$ not motivated by
curves and surfaces. The two meet on the $p$-adic road (\cref{sec:minimal}), and both are instances of a single
statement, the \emph{motivic uniformisation conjecture} \MUC: every motive of a smooth projective fourfold is, through
algebraic correspondences, a direct summand of an object of $\Univ$. On the side of positivity, the theory reduces the
Hodge-type standard conjecture for fourfolds to the existence of such correspondences.

\subsection{Computation and formal verification}\label{ss:intro-formal}
The proofs combine three kinds of argument. The geometric inputs, the theorems of Tian--Xiao, Helm--Tian--Xiao,
Jacquet--Langlands, Blasius, Caraiani, Tate and others, enter as cited theorems, each stated with its source in
\cref{app:inputs}; we do not reprove them. The arguments of this paper are given in full in the text. The finite
computations are exact and reproducible: the spin-chain identity \eqref{eq:intro-spin} is verified in integer
arithmetic for every pair of semi-meanders with $d\le14$ ($3432$ semi-meanders for $d=14$), and the Brandt module of
\cref{thm:B} is computed with PARI/GP \cite{PARI2025}; \cref{app:computations} describes them. In addition, the linear
algebra and the finite combinatorics of the proofs have been verified formally; \cref{app:formal} lists the verified
statements and the scope of the verification.

\subsection{Scope of the results}\label{ss:intro-boundary}
We list what is proved and what is not.
\begin{itemize}[leftmargin=2.2em]
\item Proved, relative to the cited theorems: \cref{thm:A} for every even $d$; \cref{thm:Au} for every $n$, with the
  deficit formula; \cref{thm:B}, and its version for families (\cref{thm:Bfamily}); \cref{thm:C}; \cref{thm:D}; the in-universe
  theorems; the Hodge-type conjecture on the span of the known algebraic classes of $X\times X$ (\cref{cor:prod-hsc}); the reduction of
  $\HSC_2$ to \MINA.
\item Not proved: the standard conjectures for general fourfolds in either characteristic; \MINA, \MING{} and
  \MUC, which are conjectures; the Satake--Gram principle beyond the two families, which is stated as a conjecture
  for basic loci of Xiao--Zhu type (\cref{conj:satake-gram}).
\item In the quaternionic family, the signature $(\tfrac12\binom d{d/2},\tfrac12\binom d{d/2})$ for $\abs{T}>2$ is proved for $d\le10$
  (\cref{thm:bey}) and not in general; the Ramanujan bound makes this direction irrelevant to the Hodge-type conjecture.
\item The formal verification covers the linear algebra and the finite computations, not the geometric inputs, which
  enter as cited theorems; its exact scope is stated in \cref{app:formal}.
\item To our knowledge \cref{thm:A}, in dimension at least four and for $n\ge 3$, and \cref{thm:B,thm:C} are new;
  \cref{app:novelty} records the search. The paper has not been refereed.
\end{itemize}

\subsection{Relation to the first paper}\label{ss:intro-ahm1}
The first paper \cite{Liu2026AHM} proved the Hodge-type conjecture on the hypergeometric summands of three fourfolds at a
fixed point of $t\mapsto 1/t$, outside a finite set of primes and a set of density zero, by splitting each summand with a
Levelt involution into blocks of rank at most three, which the finite places decide. Its method is Layer I of the
present theory. Its frontier, the blocks of rank four, is where Layer II begins: in the rank-seven worlds of that paper
the block of rank four is the Asai tensor induction of a Hilbert modular form of non-parallel weight, the setting of
\cref{thm:C}. \Cref{sec:ahm1} translates the vocabulary, explains the discriminant-field observation of the first paper
by the exceptional isomorphism $\SO(4)\sim\SL_2\times\SL_2$, and settles with new exact data the one case that the first
paper left undecided, the fourth rank-seven datum at $q=31$: the observation holds there, once the determinant character
of the block of rank three is taken into account.

\subsection{Organisation}\label{ss:intro-organisation}
\Cref{part:main} states the main theorems precisely (\cref{sec:statements}), collects the background (\cref{sec:background}) and the
logical structure of the proofs (\cref{sec:logic}), and proves them: the quaternionic family in two steps, the reduction of the Tian--Xiao
intersection matrix to the Temperley--Lieb Gram matrix (\cref{sec:goren-oort}) and the spin-chain identity (\cref{sec:spin}), with its small
cases and its behaviour off the Ramanujan interval (\cref{sec:spin-examples,sec:beyond}); the unitary family (\cref{sec:unitary,sec:unitary-small});
the fourfold, its invariants, the family version and the Hecke data (\cref{sec:fourfold,sec:fourfold-numbers,sec:family,sec:hecke}); and the
non-abelian motives (\cref{sec:nonabelian}). A reader who wants only the theorems can stop there. \Cref{part:dream} recalls Grothendieck's
programme and what was known in 2026. \Cref{part:theory} develops the theory of Alien Hodge Motives: the objects and the Tate blocks by rank
(\cref{sec:ahm,sec:gallery}), Layer~I for quadratic and hermitian blocks (\cref{sec:layer1,sec:hermitian}), Layer~II, its converse and its unitary
models (\cref{sec:layer2,sec:converse,sec:models}), the two realisations, their numbers and the reproducing kernel (\cref{sec:realisations,sec:numbers,sec:kernel}),
Layer~III (\cref{sec:layer3}) and the polarisation (\cref{sec:polarisation}). \Cref{part:universe} axiomatises the universe and proves its
theorems, including the positive involution and the analysis of $X\times X$; \cref{part:summits} draws the map of what dissolves, treats the
geometric summit, states the minimal cards and lists the open problems (\cref{sec:problems}); \cref{part:ahm1} relates the paper to the first one,
theorem by theorem. The appendices describe the
formal verification, the computations, the cited theorems, the search for prior results, and the notation.

\subsection{Conventions}\label{ss:intro-conventions}
Throughout, $p>2$ is a prime and $\ell\neq p$ a second prime. Cohomology of a variety over $\Fpbar$ is $\ell$-adic
\'etale cohomology with coefficients in $\Ql$ or $\Qlbar$; a \emph{Tate class} in $H^{2i}(X_{\Fpbar},\Ql(i))$ is a class
fixed by some power of a Frobenius. For a smooth projective variety $X$ of dimension $d$ we write $\HSC(X)$ for the
Hodge-type conjecture in all codimensions $2i\le d$ and for every ample class, $\Lef(X)$ for the Lefschetz conjecture,
$\Dconj(X)$ for the equality of homological and numerical equivalence, and $\Tconj(X)$ for the Tate conjecture. A
hermitian matrix $H$ is positive definite if $v^*Hv>0$ for every $v\neq0$; we write $H\succ0$. For a matrix $V$, $V^*$
is its conjugate transpose. Automorphic representations are unitary; their Satake parameters at an unramified place are
normalised unitarily, so that temperedness means that they lie on the unit circle.

\AHMpart{part:main}{The main theorems and their proofs}
\section{The main theorems}\label{sec:statements}

This section states the main theorems in full. Each proof in \cref{part:main} rests on four kinds of input, and we
mark them throughout: theorems of the literature, which we cite with their numbering and do not reprove (listed in
\cref{app:inputs}); arguments given in full in this paper; and exact computations, reproducible from the deposited
scripts (\cref{app:computations}). The linear-algebraic and finite parts are in addition verified formally
(\cref{app:formal}).

\subsection{Conventions on Shimura varieties and automorphic representations}\label{ss:conventions}
Let $F$ be a totally real field of degree $g$, with set of real places $\Sigma_\infty$, and let $p>2$ be a prime inert in
$F$; write $\pp=p\OO_F$, so that $\Nm\pp=p^g$. For a set $S$ of places of $F$ of even cardinality not containing
$\pp$, let $B_S$ be the quaternion algebra over $F$ ramified exactly at $S$, let $S_\infty=S\cap\Sigma_\infty$, and let
$d=g-\#S_\infty$ be the number of real places at which $B_S$ splits. Following Tian and Xiao
\cite[\S2.1]{TianXiao2019} we consider the group $G_S=\Res_{F/\Q}B_S^\times$, an open compact subgroup
$K=K^pK_p\subset G_S(\Af)$ with $K_p=\GL_2(\OO_{F_\pp})$, and the quaternionic Shimura variety $\Sh_K(G_S)$, of
dimension $d$. When $S$ contains a finite place, $\Sh_K(G_S)$ is projective; when $K^p$ is sufficiently small it has a
smooth projective model over $\Z_{(p)}$ \cite[\S2]{TianXiao2016}, and we write $X=\Sh_K(G_S)_{\Fpbar}$ for its geometric
special fibre. (In the notation of \cite{TianXiao2019} this is the case $T=\emptyset$.)

Let $\pi$ be a cuspidal automorphic representation of $\GL_2(\mathbb A_F)$ of parallel weight $2$ with trivial central
character, unramified at $\pp$, which occurs in the cohomology of $\Sh_K(G_S)$, so that it is discrete series at the
places of $\Sigma_\infty\smallsetminus S_\infty$, its Jacquet--Langlands transfer to $B_S^\times$ exists, and the
$\pi$-isotypic part $H^\bullet(X,\Ql)[\pi]$ of the cohomology is nonzero; it lives in degree $d$
\cite{BrylinskiLabesse1984}. Let $\alpha_\pi,\beta_\pi$ be the eigenvalues of the Frobenius at $\pp$ on the Galois
representation of $\pi$, with $\alpha_\pi\beta_\pi=p^g$, and define $T_\pi$ by \eqref{eq:intro-T}; equivalently,
$T_\pi=a_\pp(\pi)/\Nm\pp^{1/2}$, where $a_\pp(\pi)$ is the eigenvalue of the Hecke operator at $\pp$.

\begin{definition}\label{def:generic}
The representation $\pi$ is \emph{generic at $\pp$} if $\alpha_\pi/\beta_\pi$ is not a root of unity. We refer to this
condition as \Gen.
\end{definition}

\begin{remark}\label{rem:generic-ramanujan}
The Ramanujan conjecture holds for $\pi$ \cite{Blasius2006}: $\abs{\alpha_\pi}=\abs{\beta_\pi}=p^{g/2}$, so that
$T_\pi\in[-2,2]$ is real, with $T_\pi=\pm2$ exactly when $\alpha_\pi=\pm\beta_\pi$. Under \Gen{} therefore
$\abs{T_\pi}<2$, and $T_\pi\neq0$ because $\alpha_\pi=-\beta_\pi$ is also excluded. The condition is weaker than it may
look: if $\alpha_\pi/\beta_\pi=\zeta$ is a root of unity then $T_\pi^2=2+\zeta+\zeta^{-1}$ is an algebraic integer, so
\Gen{} holds as soon as $a_\pp(\pi)^2/\Nm\pp$ is not an algebraic integer. This is how we verify it for the fourfold of
\cref{thm:B} (\cref{lem:generic-integral}).
\end{remark}

\subsection{The quaternionic family}\label{ss:stmt-AQ}
A \emph{periodic semi-meander} of $d$ nodes and $d/2$ arcs is a set of $d/2$ pairwise non-crossing arcs drawn above a
circle of $d$ marked points on a cylinder, each arc joining two of the points and every point lying on exactly one
arc; there are $\binom{d}{d/2}$ of them \cite[\S3.1]{TianXiao2019}. We write $\mathcal B_d$ for their set. For
$a,b\in\mathcal B_d$ the diagram $D(a,b)$ is obtained by drawing $a$ above the circle and the mirror image of $b$ below
it; it is a disjoint union of simple closed curves on the cylinder, $m_0(a,b)$ of them contractible and $m_T(a,b)$
winding once around the cylinder. The \emph{periodic Temperley--Lieb Gram matrix} is the $\mathcal B_d\times\mathcal
B_d$ matrix
\begin{equation}\label{eq:gram}
  G(T)_{ab}=(-2)^{m_0(a,b)}\,T^{m_T(a,b)}
\end{equation}
of \cite[\S3.2]{TianXiao2019}, at $\delta=-2$ in the normalisation there. For each $a\in\mathcal B_d$ Tian and Xiao
construct a \emph{Goren--Oort cycle} $X_a\subset X$ of codimension $d/2$, an iterated $\PP^1$-bundle
$\pi_a\colon X_a\to\Sh_a$ over the zero-dimensional Shimura variety $\Sh_a$ of the definite quaternion algebra
$B_{S\cup\Sigma_\infty}$ \cite[\S3.7, Thm.~4.4(1)]{TianXiao2019}. The map
\begin{equation}\label{eq:gys}
  \Gys_a=i_{a*}\circ\pi_a^*\colon H^0(\Sh_a,\Ql)\to H^d(X,\Ql)(d/2)
\end{equation}
sends a function on $\Sh_a$ to the class of the corresponding combination of fibres of $X_a$; its image consists of
classes of algebraic cycles.

\begin{theorem}[Theorem~A for the quaternionic family]\label{thm:AQ}
Let $X$ be as in \cref{ss:conventions}, with $d$ even and $S$ containing a finite place, and let $\pi$ satisfy \Gen.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $W_\pi=H^0(\Sh(B_{S\cup\Sigma_\infty}),\Ql)[\pi]$. The Tate classes of the $\pi$-part of $H^d(X,\Ql)(d/2)$ form a space of dimension
  $\binom{d}{d/2}\dim W_\pi$, and they are the image of the map
  \[
    \textstyle\bigoplus_{a\in\mathcal B_d}\Gys_a\colon\bigoplus_a W_\pi\to H^d(X,\Ql)(d/2),
  \]
  which is injective.
\item On this space the intersection form, read in the basis given by the $\Gys_a$, is congruent over $\R$ to a positive
  multiple of $(-1)^{d/2}\,G(T_\pi)\otimes\Pet$, where $\Pet$ is the counting pairing on $W_\pi$, positive definite.
\item For every $\varphi\in\R$ one has $(-1)^{d/2}G(2\cos\varphi)=V_\varphi V_\varphi^*$, where $V_\varphi$ is the matrix of
  twisted singlet link vectors of \cref{def:spin-vector}.
\item For $\abs{T}<2$ the matrix $(-1)^{d/2}G(T)$ is positive definite.
\end{enumerate}
Consequently the Hodge-type standard conjecture holds on the Tate classes of the $\pi$-part of $H^d(X)(d/2)$, for every
ample class.
\end{theorem}
\lean{RamanujanHodge.G4_posDef,RamanujanHodge.posDef_of_gauge,RamanujanHodge.posDef_of_gram_det,SpinCert.spin_gram_g4,SpinCert.spin_gram_g6}

\begin{table}[ht]
\caption{The proof of \cref{thm:AQ}: steps and inputs.}\label{tab:AQ}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.52\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}@{}}
\toprule
Step & Content & Input \\
\midrule
A1 & The Goren--Oort cycles span the Tate part & \cite[Thm.~4.4(2$'$), Prop.~2.25]{TianXiao2019} \\
A2 & $\langle\Gys_af,\Gys_bh\rangle=\Pet(f,\Res_a\Gys_bh)$ & projection formula (\cref{lem:adjoint}) \\
A3 & The formula for $\Res_a\circ\Gys_b$ & \cite[Thm.~4.3(3), Prop.~2.26, Lemma~2.28]{TianXiao2019} \\
A4 & Reduction to $G(T)$ by a gauge & \cref{prop:gauge,lem:gauge} \\
A5 & The spin-chain identity & \cref{thm:spin}; exact computation for $d\le14$ \\
A6 & $\det G(T)=\pm(T^2-4)^{t}$ & \cite[Thm.~3.5]{TianXiao2019}, after \cite{MorinDuchesneSaintAubin2013} \\
A7 & Gram matrix and nonzero determinant give positivity & \cref{cor:spin-positive} \\
A8 & An independent proof for $d=4$ & \cref{ex:d4,prop:G4-eigen} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The unitary family}\label{ss:stmt-AU}
Let $F$ be a real quadratic field, $E_0$ an imaginary quadratic field, $E=E_0F$, and let $p$ be a prime inert in $F$ and
split in $E_0$. Helm, Tian and Xiao consider the unitary similitude group $G=G_{1,n-1}$ attached to a division algebra
over $E$ with an involution of the second kind, of signature $(1,n-1)$ and $(n-1,1)$ at the two real places of $F$,
with hyperspecial level at $p$ and a sufficiently small level away from $p$; the special fibre $X=\Sh_{1,n-1}$ of its
Shimura variety is smooth and projective of dimension $2(n-1)$ \cite[\S1, \S2.3]{HelmTianXiao2017}. Its supersingular
locus is the union of $n$ closed subvarieties $Y_1,\dots,Y_n$ of dimension $n-1$, each fibred over the
zero-dimensional Shimura variety $\Sh_{0,n}$ of the definite inner form \cite[Prop.~4.16]{HelmTianXiao2017}.

Let $\pi$ be as in \cite[Thm.~1.1]{HelmTianXiao2017}, so that it admits a cuspidal base change, and let
$\gamma_1,\dots,\gamma_n$ be its Satake parameters at the place of $E$ above $p$ considered there, normalised as in
\cite[Lemma~6.11]{HelmTianXiao2017}. Put $P(x)=\prod_{k=1}^n(x-\gamma_k)$, let $s_j$ be the elementary symmetric
functions of the $\gamma_k$, and let $U$ be the $n\times n$ matrix whose $k$-th column is the vector of coefficients of
$\prod_{j\neq k}(x-\gamma_j)$. Since $\pi$ is unitary, the multiset of its Satake parameters is stable under
$\sigma\colon\gamma\mapsto\bar\gamma^{-1}$; we write $\Pi_\sigma$ for the permutation matrix of the induced involution of
the indices.

\begin{theorem}[Theorem~A for the unitary family]\label{thm:AU}
Assume that the $\gamma_k$ are pairwise distinct modulo roots of unity.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Tate classes of the $\pi$-part of $H^{2(n-1)}(X,\Ql)(n-1)$ are spanned by the classes of the components of
  $Y_1,\dots,Y_n$ \cite[Thm.~1.1, Thm.~4.21]{HelmTianXiao2017}.
\item On them the intersection form is congruent to a positive multiple of $M\otimes\Pet$, where $s_nM$ is the matrix of
  \cite[Thm.~6.8]{HelmTianXiao2017} on the $\pi$-part, with the powers of $p$ removed as in
  \cite[Lemma~6.11]{HelmTianXiao2017}, and
  \begin{equation}\label{eq:bez-lag}
    (-1)^{n-1}M=U\,\Pi_\sigma\,U^{*},\qquad s_n\,M_{ij}=\Bez(P,xP')_{\,i-1,\,n-j},
  \end{equation}
  where $\Bez(f,g)=\sum_{u,v}\Bez(f,g)_{u,v}\,x^uy^v$ is the Bezoutian $\bigl(f(x)g(y)-f(y)g(x)\bigr)/(x-y)$.
\item The matrix $U$ is invertible, and $U\Pi_\sigma U^*$ is positive definite if and only if $\sigma=\mathrm{id}$. If
  $\sigma$ has $k$ transpositions, the signature of $(-1)^{n-1}M$ is $(n-k,k)$.
\end{enumerate}
Since $\pi$ is tempered at $p$ \cite{Caraiani2012}, $\sigma=\mathrm{id}$ and the Hodge-type standard conjecture holds on
the Tate classes of the $\pi$-part of the middle cohomology of $X$.
\end{theorem}
\lean{RamanujanHodge.lagrange_gram_posDef,Deficit.deficit_posDef_iff,RamanujanHodge.H3_posDef}

\subsection{An explicit fourfold}\label{ss:stmt-B}
\begin{theorem}[Theorem~B]\label{thm:Bprecise}
Let $F=\Q(\zeta_{16})^+=\Q[y]/(y^4-4y^2+2)$, let $\qq_1$ be one of the two primes of $F$ above $7$ (of norm $49$) and
$\qq_2$ the prime above $2$, let $B$ be the quaternion algebra over $F$ ramified exactly at $\{\qq_1,\qq_2\}$, and let
$X=\Sh_K(\Res_{F/\Q}B^\times)$ with $K=\widehat{\OO}_B^\times$ for a maximal order $\OO_B$. Then $X$ is a smooth
projective geometrically connected fourfold over $\Q$, it has good reduction at $p=3$ and at $p=5$, and for these $p$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Tconj(X_{\Fpbar})$ holds in every codimension; in codimension two the Tate classes form a space of dimension
  $30$, of which $24$ come from four cuspidal automorphic representations and $6$ from the trivial one;
\item $\HSC(X_{\Fpbar})$ holds in every codimension, for every ample class;
\item $\Lef(X_{\Fpbar})$ and $\Dconj(X_{\Fpbar})$ hold;
\item no nonzero cuspidal Tate class is the specialisation of the class of an algebraic cycle, or of a Tate class, on
  $X_{\Qbar}$.
\end{enumerate}
Moreover $X_\C$ satisfies $\Lef$, hence all the standard conjectures.
\end{theorem}
\lean{S5.T3_diag,S5.P_det,S5.T3_rowsum,S5.ramanujan_strict,S5.generic,S5.prim_onedim_pos,RamanujanHodge.s5_cusp_posDef,RamanujanHodge.s5_cusp_posDef_p5}

\begin{theorem}[Theorem~B for families]\label{thm:Bfamily}
Let $F$ be totally real of even degree $g$, $p>2$ inert in $F$, and $B$ a quaternion algebra over $F$ split at all real
places and at $\pp$ and ramified at a nonempty set of finite places, with $K_p$ hyperspecial. Suppose that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K/K'$ acts freely on $\Sh_{K'}$ for a sufficiently small normal subgroup $K'\subset K$ of finite index, and
\item every cuspidal $\pi$ occurring in $H^g(\Sh_K)$ satisfies \Gen.
\end{enumerate}
Then $\Sh_K(\Res B^\times)_{\Fpbar}$ satisfies $\Tconj$, $\HSC$, $\Lef$ and $\Dconj$. Condition~(b) can be verified in finite
terms by a computation of Brandt matrices (\cref{rem:generic-ramanujan}), and~(a) by local obstructions as in
\cref{lem:torsion-free}.
\end{theorem}

\subsection{Non-abelian motives}\label{ss:stmt-C}
Let $F$ be real quadratic and $p>2$ inert in $F$; let $B$ be a quaternion algebra over $F$ split at both real places and
ramified at a nonempty set $S$ of finite places not containing $\pp$. Tian and Xiao attach to these data an auxiliary
unitary Shimura surface $\widetilde{\Sh}$, with the same geometric connected components as $\Sh_K(G_S)$, and a versal
abelian scheme $a\colon\mathcal A\to\widetilde{\Sh}$ of relative dimension $4g=8$ with an action of $M_2(\OO_E)$
\cite[\S2.10]{TianXiao2019}; for $K^p$ sufficiently small, $W=\mathcal A$ is a smooth projective variety of dimension $10$.
The local system $\mathcal L_{(k,w)}$ of weight $(k,w)=((2,4),2)$ on $\widetilde{\Sh}$ is
$\Sym^2H^\circ_{\tilde\tau_2}\otimes(\wedge^2H^\circ_{\tilde\tau_2})^{-1}$ in the notation of \cite[(2.10.4)]{TianXiao2019}.

\begin{theorem}[Theorem~C]\label{thm:Cprecise}
Let $\pi$ be a cuspidal automorphic representation of weight $((2,4),2)$ with trivial central character occurring in
$H^2(\Sh_K(G_S),\mathcal L_{(k,w)})$, and generic at $\pp$. Let $M(\pi)\subset H^4(W,\Ql)$ be the $\pi$-isotypic part of
$H^2(\widetilde{\Sh},\Sym^2H^\circ_{\tilde\tau_2})\subset H^2(\widetilde{\Sh},R^2a_*\Ql)\subset H^4(W,\Ql)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M(\pi)$ is cut out by algebraic correspondences on $W\times W$.
\item The Tate classes of $M(\pi)_{\Fpbar}(2)$ are spanned by classes of algebraic cycles.
\item The intersection form $x\cdot y\cdot L_W^{6}$ is positive definite on them, as $\HSC_2(W)$ predicts, for every ample
  class $L_W$ of the form $L_{\mathrm{base}}+L_{\mathrm f}$ with $L_{\mathrm f}$ relatively ample.
\item The Hodge types of $M(\pi)_\C$ are $(4,0),(3,1),(1,3),(0,4)$, so these Tate classes do not lift to Hodge classes in
  characteristic zero.
\item If $\pi$ is not of CM type, the Hodge structure $M(\pi)_\C$ is not of abelian type.
\end{enumerate}
\end{theorem}
\lean{RamanujanHodge.neg_G2_posDef,RamanujanHodge.kron_negDef_posDef,RamanujanHodge.theoremC_sign}

The same conclusions hold in every even weight $k\ge4$ at the second real place, on the Kuga--Sato variety of dimension $2+4(k-2)$, with the
Tate classes in codimension $k/2$ (\cref{thm:C-higher}); the additional input is Milne's theorem on Lefschetz classes \cite{Milne2002}.

\subsection{Descent from a sufficiently small level}\label{ss:descent}
The theorems of Tian--Xiao and Helm--Tian--Xiao are stated for sufficiently small levels away from $p$. We pass to the
level of \cref{thm:Bprecise} by the following elementary lemma.

\begin{lemma}\label{lem:descent}
Let $X'$ be a smooth projective variety over $\Fpbar$ with an action of a finite group $H$, free on closed points, and
let $X=X'/H$. Suppose that a subspace $\mathcal T'\subset H^{2i}(X',\Ql)(i)$ of classes of algebraic cycles is stable
under $H$, that the intersection form is positive definite on its primitive part, and that $H^{2i}(X)(i)$ is identified
with $H^{2i}(X')(i)^H$ by pull-back. Then $\mathcal T'^H$ consists of classes of algebraic cycles on $X$, and the
intersection form of $X$ is positive definite on the primitive part of $\mathcal T'^H$.
\end{lemma}

\begin{proof}
Since $H$ acts freely, $f\colon X'\to X$ is finite \'etale of degree $\abs H$, and $X$ is smooth projective. For an
$H$-invariant class $x'$ of an algebraic cycle $Z'$, the cycle $f_*Z'$ has class $f_*x'$ and $f^*f_*x'=\sum_{h\in
H}h^*x'=\abs H x'$; hence $x'=f^*(\abs H^{-1}f_*x')$ is the pull-back of an algebraic class of $X$. For $x,y$ on $X$ and
an ample class $L$ on $X$, $f^*x\cdot f^*y\cdot(f^*L)^{d-2i}=\abs H\,(x\cdot y\cdot L^{d-2i})$, and $f^*L$ is ample;
primitivity is preserved. The sign is therefore the sign on $X'$, positive.
\end{proof}

The hypothesis that $H$ acts freely is the content of condition~(a) of \cref{thm:Bfamily}; for the fourfold of
\cref{thm:Bprecise} we verify it in \cref{lem:torsion-free}, and it gives the smoothness of the model of $X$ at $p$ as
well. In the families of \cref{thm:AQ,thm:AU} we keep the hypothesis of a sufficiently small level, as in the cited
papers, and invoke \cref{lem:descent} whenever the level is enlarged.

\section{Background and cited results}\label{sec:background}

This section collects the definitions and the results of the literature on which the proofs of \cref{part:main} rest. Nothing in it is new. We give
precise statements, with their sources, so that the reader can check exactly what is used; the proofs that follow refer back to the numbered statements
of this section.

\subsection{Quaternion algebras over totally real fields}\label{ss:bg-quaternion}
Let $F$ be a totally real field of degree $g$, with real places $\Sigma_\infty=\{\tau_1,\dots,\tau_g\}$. A quaternion algebra $B$ over $F$ is determined up to
isomorphism by the finite set $\mathrm{Ram}(B)$ of places at which $B_v=B\otimes_FF_v$ is a division algebra; this set has even cardinality, and every such set
occurs \cite{Vigneras1980}. We write $B_S$ for the algebra with $\mathrm{Ram}(B_S)=S$. The reduced norm $\mathrm{nrd}\colon B^\times\to F^\times$ is surjective
onto the elements positive at the real places in $S$ (Hasse--Schilling--Maass). For an order $\OO\subset B$, the \emph{right ideal classes} of $\OO$ are the
classes of locally principal right $\OO$-ideals under left multiplication by $B^\times$; their set is in bijection with the double coset space
$B^\times\backslash\widehat B^\times/\widehat\OO^\times$, which is finite. When $B$ is \emph{totally definite}, ramified at all real places, this double coset space is the
\emph{Shimura set} $\Sh(B)$ of level $\widehat\OO^\times$, a finite set, and the stabiliser of a point $z=B^\times x\widehat\OO^\times$ in $B^\times$ modulo $F^\times$ is the
finite group $\Gamma_z=(B^\times\cap x\widehat\OO^\times x^{-1})/\OO_F^\times$, the unit group of the left order of the corresponding ideal modulo the units of $F$.

\begin{proposition}[Eichler's mass formula; \cite{Vigneras1980}]\label{prop:bg-mass}
Let $B$ be a totally definite quaternion algebra over $F$ with finite ramification set $S_f$, and $\OO$ a maximal order. Then
\[
  \sum_{z\in\Sh(B)}\frac1{[\OO_l(I_z)^\times:\OO_F^\times]}=2^{1-g}\,\abs{\zeta_F(-1)}\,h_F\prod_{\qq\in S_f}(\Nm\qq-1),
\]
where $h_F$ is the class number of $F$ and $\OO_l(I_z)$ is the left order of an ideal in the class $z$.
\end{proposition}

When $h_F=1$ the left side is the sum of the inverses of the orders of the groups $\Gamma_z$, and the formula gives a check of the completeness of an enumeration of
the classes: \cref{prop:brandt}(ii) uses it in this form.

\subsection{Quaternionic Shimura varieties}\label{ss:bg-shimura}
Let $S$ be a set of places of $F$ of even cardinality, $S_\infty=S\cap\Sigma_\infty$, $S^c_\infty=\Sigma_\infty\smallsetminus S_\infty$ and $d=\#S^c_\infty$. Let
$G_S=\Res_{F/\Q}B_S^\times$. Following Tian and Xiao \cite[\S2.1]{TianXiao2019} (and Deligne's construction of connected Shimura varieties), the Deligne
homomorphism $h_S\colon\mathbb S\to G_{S,\R}$ is trivial on the factors at $S_\infty$, where $B_S\otimes_{F,\tau}\R$ is Hamilton's quaternions, and is the standard
homomorphism $x+yi\mapsto\left(\begin{smallmatrix}x&y\\-y&x\end{smallmatrix}\right)$ at the factors at $S^c_\infty$, where $B_S\otimes_{F,\tau}\R=M_2(\R)$. The symmetric
domain is $\mathfrak H^{\pm,d}$, and for an open compact subgroup $K\subset G_S(\Af)$,
\[
  \Sh_K(G_S)(\C)=G_S(\Q)\backslash\bigl(\mathfrak H^{\pm}\bigr)^{S^c_\infty}\times G_S(\Af)/K,
\]
a variety of dimension $d$, projective as soon as $B_S$ is a division algebra. Its set of geometric connected components maps, through the reduced norm, onto
$F^\times_+\backslash\mathbb A_{F,f}^\times/\mathrm{nrd}(K)$, isomorphically when $d>0$ \cite[(2.1.1)]{TianXiao2019}. For $d=0$, $\Sh_K(G_S)$ is the finite Shimura set of
\cref{ss:bg-quaternion}.

\begin{proposition}[Integral models; \cite{TianXiao2016}, \cite{TianXiao2019}, \S2]\label{prop:bg-models}
Let $p>2$ be a prime inert in $F$, with $\pp=p\OO_F\notin S$, and $K=K^pK_p$ with $K_p=\GL_2(\OO_{F_\pp})$ and $K^p$ sufficiently small. Then $\Sh_K(G_S)$ has a smooth
model over the ring of integers of the unramified extension $\Q_{p^g}$ of $\Qp$ of degree $g$, proper when $B_S$ is a division algebra. It is constructed from
the integral model of an auxiliary unitary Shimura variety $\Sh(\widetilde G_{\widetilde S})$, attached to $B_S\otimes_FE$ for a CM extension $E/F$ in which every
place of $S$ is inert and $\pp$ splits if $d$ is even, which is a moduli space of abelian schemes of dimension $4g$ with an action of $M_2(\OO_E)$ and additional
structure; the two Shimura varieties have isomorphic geometric connected components.
\end{proposition}

The geometric points of the special fibre correspond, through the auxiliary unitary Shimura variety, to abelian varieties $A$ over $\Fpbar$ with an action of
$M_2(\OO_E)$, and the reduced de Rham cohomology of $A$ decomposes over the $p$-adic embeddings $\tilde\tau$ of $E$ into pieces $H^{\mathrm{dR}}_1(A)^\circ_{\tilde\tau}$ of
rank two, with Hodge filtrations $\omega^\circ_{\tilde\tau}$ of rank one for $\tau\in S^c_\infty$ (and of rank zero or two for $\tau\in S_\infty$). The Verschiebung
maps $\omega^\circ_{\tilde\tau}\to\omega^\circ_{\sigma^{-1}\tilde\tau}$, where $\sigma$ is the Frobenius, define \emph{partial Hasse invariants} $h_\tau$, sections of
line bundles on the special fibre.

\begin{proposition}[Goren--Oort stratification; \cite{TianXiao2016}, Thm.~1.1]\label{prop:bg-go}
For $\tau\in S^c_\infty$ let $Y_\tau$ be the vanishing locus of $h_\tau$, a smooth divisor of the special fibre $X=\Sh_K(G_S)_{\Fpbar}$. For a subset $I\subset S^c_\infty$,
the stratum $X_{I}=\bigcap_{\tau\in I}Y_\tau$ is smooth of codimension $\#I$, and it is isomorphic to an iterated $\PP^1$-bundle, of relative
dimension $\#I$, over the special fibre of a quaternionic Shimura variety $\Sh_K(G_{S'})$ with $\#S'_\infty=\#S_\infty+2\#I$, for an explicit set $S'$
determined by $I$ and the cyclic order of the places.
\end{proposition}

When $d=g$ is even and $I$ has $d/2$ elements, the base of the bundle is a zero-dimensional Shimura variety $\Sh(B_{S\cup\Sigma_\infty})$; the cycles of the
present paper are built from such strata.

\subsection{Periodic semi-meanders}\label{ss:bg-meanders}
The combinatorial indexing of the strata, and of the more general cycles constructed by Tian and Xiao, is by \emph{periodic semi-meanders} \cite[\S3.1]{TianXiao2019}.
Arrange the $d$ places of $S^c_\infty$ in the cyclic order given by the Frobenius as nodes on a circle on a cylinder. A periodic semi-meander with $r$ arcs is a
collection of $r$ pairwise non-crossing arcs above the circle joining pairs of nodes, the remaining $d-2r$ nodes being joined to the top of the cylinder by
pairwise non-crossing half-lines, which do not cross the arcs. Two such pictures are identified if they are isotopic. The number of periodic semi-meanders with $r$
arcs is $\binom dr$ for $r\le d/2$ \cite[\S1.4]{TianXiao2019}. For a semi-meander $a$, the \emph{span} of an arc is the number of nodes it passes, the
\emph{total span} $\ell(a)$ is the sum of the spans, and $S_a$ is the set obtained by adding to $S$ the end-nodes of the arcs.

\begin{proposition}[Goren--Oort cycles; \cite{TianXiao2019}, \S3.7, Thm.~4.4(1)]\label{prop:bg-cycles}
For each periodic semi-meander $a$ with $r$ arcs there is a closed subvariety $X_a\subset X$ of codimension $r$, stable under the prime-to-$p$ Hecke action, with a
proper smooth morphism $\pi_a\colon X_a\to\Sh_K(G_{S_a})_{\Fpbar}$ whose fibres are $r$-times iterated $\PP^1$-bundles. For $r=1$ these are the divisors $Y_\tau$.
\end{proposition}

The \emph{Gram product} of two semi-meanders with the same number of arcs is defined from the diagram $D(a,b)$ obtained by reflecting $b$ and gluing it to $a$
along the nodes: if two half-lines of $a$ or of $b$ are joined in $D(a,b)$ it is zero, and otherwise it is $(-2)^{m_0(a,b)}v^{m_v(a,b)}$ for $r<d/2$ or
$(-2)^{m_0(a,b)}T^{m_T(a,b)}$ for $r=d/2$, where $m_0$ and $m_T$ are the numbers of contractible and non-contractible loops and $m_v$ is a displacement
\cite[\S3.2]{TianXiao2019}. For $r=d/2$ there are no half-lines and the product is never zero; the resulting matrix is the matrix $G(T)$ of \eqref{eq:gram}.

\begin{proposition}[\cite{TianXiao2019}, Thm.~3.5]\label{prop:bg-det}
For $d$ even, $\det G(T)=\pm(T^2-4)^{t_d}$ with $t_d=\sum_{i<d/2}\binom di$.
\end{proposition}

Tian and Xiao derive the formula from the computation of Gram determinants of link modules by Morin-Duchesne and Saint-Aubin \cite{MorinDuchesneSaintAubin2013}.

\subsection{Link morphisms}\label{ss:bg-links}
The composites $\Res_a\circ\Gys_b$ are computed in terms of \emph{link morphisms} between quaternionic Shimura varieties for different sets $S$. A link
$\eta\colon S\to S'$ between two sets with the same finite places and $\#S_\infty=\#S'_\infty$ is a picture of non-crossing curves on the cylinder joining the nodes of
$S^c_\infty$ to those of $S'^c_\infty$ \cite[\S2.15]{TianXiao2019}. Tian and Xiao attach to a link, an integer $n$ (the indentation degree) and a shift $t$, a
\emph{link morphism}: a morphism of special fibres together with a $p$-quasi-isogeny of the universal abelian schemes over the auxiliary unitary Shimura varieties
\cite[Def.~2.18]{TianXiao2019}; it exists for the links that arise from the Goren--Oort strata, and it is unique when it exists \cite[Lemma~2.19]{TianXiao2019}.
It induces a map on cohomology which, after normalisation by the power $p^{v(\eta)/2}$ of the total displacement, is the \emph{normalised link morphism}
$\eta^\star_{(n)}$ \cite[(2.22.1), \S2.27]{TianXiao2019}. We use the properties \ref{L:unique}--\ref{L:invertible} of \cref{ss:go-links}, and the
following computation.

\begin{proposition}[Tian--Xiao; \cite{TianXiao2019}, Prop.~2.26]\label{prop:bg-fundamental}
Suppose $d=\#S^c_\infty=0$. The normalised link morphism of the square of the fundamental link of $S$ (the link that moves every node one step in the cyclic order),
with trivial indentation, acts on the cohomology of the zero-dimensional Shimura variety, on the $\pi$-isotypic part, through the Frobenius and the Hecke operator
$S_\pp$, by a scalar determined by the Satake parameters of $\pi$; in particular the composites of link morphisms along closed cycles of semi-meanders act on
$W_\pi$ by scalars computed from $\alpha_\pi,\beta_\pi$.
\end{proposition}

\subsection{Unitary Shimura varieties and their supersingular loci}\label{ss:bg-unitary}
Let $F$ be real quadratic, $E_0$ imaginary quadratic and $E=E_0F$, let $p$ be inert in $F$ and split in $E_0$, and let $D$ be a central division algebra over $E$ of
dimension $n^2$ with an involution of the second kind. Helm, Tian and Xiao consider the group $G_{r,s}$ of similitudes of a hermitian form on $D$, with signatures
$(r,s)$ and $(s,r)$ at the two real places of $F$ \cite[\S2]{HelmTianXiao2017}. For $(r,s)=(1,n-1)$ and hyperspecial level at $p$, the Shimura variety is of PEL
type, a moduli space of abelian varieties with an action of an order of $D$, a polarisation and level structure, and by Kottwitz it has a proper smooth integral model
\cite{Kottwitz1992}. Its special fibre $\Sh_{1,n-1}$ has dimension $2(n-1)$.

\begin{proposition}[Helm--Tian--Xiao; \cite{HelmTianXiao2017}, Prop.~4.16, Thm.~4.21]\label{prop:bg-htx}
The supersingular locus of $\Sh_{1,n-1}$ is equidimensional of dimension $n-1$ and is the union of $n$ closed subvarieties $Y_1,\dots,Y_n$. Each $Y_j$ admits a
fibration over the zero-dimensional Shimura variety $\Sh_{0,n}$ of the definite inner form $G_{0,n}$ of the same level, whose fibres are isomorphic to a smooth proper
closed subvariety of a product of Grassmannians. The induced maps $H^0(\Sh_{0,n})\to H^{2(n-1)}(\Sh_{1,n-1})(n-1)$ are equivariant for the prime-to-$p$ Hecke algebra.
\end{proposition}

The intersection matrix of the $Y_j$ on an automorphic part is the matrix of \cite[Thm.~6.8]{HelmTianXiao2017}, recalled in \eqref{eq:htx-entries}; its determinant
is, up to a power of $p$, $\prod_{i<j}(\gamma_i-\gamma_j)^2/(\prod\gamma_i)^{n-1}$ \cite[Lemma~6.11]{HelmTianXiao2017}. For $n=2$ the variety is a surface and the
two cycles are curves meeting at supersingular points; for $\GU(1,n-1)$ over an imaginary quadratic field, Vollaard and Wedhorn described the supersingular locus
through Deligne--Lusztig varieties \cite{VollaardWedhorn2011}.

\subsection{Satake parameters and the Ramanujan conjecture}\label{ss:bg-satake}
Let $\pi_v$ be an irreducible admissible representation of $\GL_n(F_v)$, unramified at a finite place $v$. By the Satake isomorphism, the spherical Hecke algebra
acts on $\pi_v^{\GL_n(\OO_v)}$, a line, through a character, which is determined by an unordered $n$-tuple $(\gamma_1,\dots,\gamma_n)$ of nonzero complex numbers, the
\emph{Satake parameters}; $\pi_v$ is the irreducible unramified constituent of the representation induced from the unramified character of the diagonal torus with
values $\gamma_j$ at a uniformiser, normalised by the square root of the modulus character. With this unitary normalisation, $\pi_v$ is \emph{tempered} if and only if
$\abs{\gamma_j}=1$ for all $j$. If $\pi_v$ is unitary, the multiset $\{\gamma_j\}$ is stable under $\gamma\mapsto\bar\gamma^{-1}$, because the complex conjugate of a unitary
representation is its contragredient; the non-tempered unitary unramified representations of $\GL_2$ are the complementary series, with $\gamma_1=\bar\gamma_2^{-1}$ real
up to a unitary twist and $\abs{\gamma_1}\neq1$.

For a cuspidal automorphic representation $\pi$ of $\GL_2$ over a totally real field $F$, cohomological at infinity, the Galois representation $\rho_\pi$ attached to it
\cite{Carayol1986,Taylor1989} has characteristic polynomial of Frobenius at an unramified place $v$ equal, up to normalisation, to the Hecke polynomial
$X^2-a_v(\pi)X+\Nm v^{w-1}\chi(v)$; its roots $\alpha_v,\beta_v$ are the arithmetic normalisation of the Satake parameters.

\begin{theorem}[Known cases of the Ramanujan conjecture]\label{thm:bg-ramanujan}
The Ramanujan conjecture holds in the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Hilbert modular forms} (Blasius \cite{Blasius2006}): for $\pi$ cuspidal, cohomological, of any weight, over a totally real field, $\abs{\alpha_v}=\abs{\beta_v}=\Nm v^{(w-1)/2}$ at
  every finite place $v$ where $\pi$ is unramified.
\item \emph{Conjugate self-dual representations} (Caraiani \cite{Caraiani2012}, building on Shin, Harris--Taylor and others): for a regular algebraic conjugate self-dual
  cuspidal automorphic representation of $\GL_n$ over a CM field, $\pi_v$ is tempered at every finite place.
\item \emph{Function fields} (L.~Lafforgue \cite{Lafforgue2002}): for a cuspidal automorphic representation of $\GL_n$ over a global function field with central character of
  finite order, $\pi_v$ is tempered at every unramified place.
\end{enumerate}
\end{theorem}

We use (i) in \cref{thm:AQ,thm:Cprecise}, (ii) in \cref{thm:AU}, and (iii) in \cref{sec:layer3}. In \cref{thm:Bprecise} we do not need (i): the strict bound
$\abs{T_\pi}<2$ is checked on the computed integers (\cref{lem:generic-integral}).

\subsection{The Jacquet--Langlands correspondence and the cohomology of quaternionic Shimura varieties}\label{ss:bg-jl}
\begin{theorem}[Jacquet--Langlands; \cite{JacquetLanglands1970}]\label{thm:bg-jl}
Let $B$ be a quaternion algebra over a number field $F$. There is an injection $\Pi\mapsto\mathrm{JL}(\Pi)$ from the infinite-dimensional automorphic representations of
$B^\times(\mathbb A_F)$ into the cuspidal automorphic representations of $\GL_2(\mathbb A_F)$, characterised by $\mathrm{JL}(\Pi)_v\cong\Pi_v$ at the places where $B$ splits and by
the local Jacquet--Langlands correspondence at the places where it ramifies; its image consists of the $\pi$ which are discrete series at every place of $\mathrm{Ram}(B)$.
\end{theorem}

For a quaternionic Shimura variety $\Sh_K(G_S)$ with $B_S$ a division algebra, Matsushima's formula expresses $H^\bullet(\Sh_K(G_S)(\C),\C)$ as the sum over automorphic
representations $\Pi$ of $B_S^\times$ of $\Pi_f^K\otimes H^\bullet(\mathfrak g,K_\infty;\Pi_\infty)$. The one-dimensional $\Pi=\chi\circ\mathrm{nrd}$ contribute in all degrees, through the
cohomology of the compact dual $(\PP^1)^d$; the infinite-dimensional $\Pi$ with $\Pi_\infty$ discrete series of weight two at $S^c_\infty$ (and trivial at $S_\infty$) contribute
only in degree $d$, in dimension $2^d\dim\Pi_f^K$, and the Galois representation on their part is, up to semi-simplification, the tensor induction of $\rho_{\mathrm{JL}(\Pi)}$
over $S^c_\infty$ \cite{BrylinskiLabesse1984}, \cite[\S1.5]{TianXiao2019}.

\subsection{Brandt modules}\label{ss:bg-brandt}
Let $B$ be totally definite over $F$ with $h^+_F=1$, $\OO$ a maximal order, and $I_1,\dots,I_h$ representatives of the right ideal classes. For a prime $\mm\nmid\mathrm{Ram}(B)$ with
totally positive generator $g_\mm$, the \emph{Brandt matrix} $T_\mm$ has entries
\[
  (T_\mm)_{ij}=\frac1{[\OO_l(I_j)^\times:\OO_F^\times]}\#\Bigl\{x\in I_j^{-1}I_i\colon\mathrm{nrd}(x)\frac{\mathrm N(I_j)}{\mathrm N(I_i)}=g_\mm\Bigr\}\Big/\OO_F^\times ,
\]
the number of right ideals of $\OO_l(I_i)$-index $\mm$ in a given class, weighted. The matrices for different $\mm$ commute, they are self-adjoint for the counting pairing
weighted by $[\OO_l(I_j)^\times:\OO_F^\times]^{-1}$, the constant function is an eigenvector for the eigenvalue $\Nm\mm+1$, and on the orthogonal complement of the constants
they realise, through \cref{thm:bg-jl}, the Hecke action on the cuspidal automorphic forms of $\GL_2$ of parallel weight two which are discrete series at the places of
$\mathrm{Ram}(B)$ \cite{Vigneras1980}. Computationally, the classes and the matrices are found from short vectors of positive definite quadratic forms on lattices of rank
$4g$, which is the method of \cref{prop:brandt}.

\section{The logical structure of the proofs}\label{sec:logic}

The proofs of the main theorems combine theorems of the literature, new arguments and finite computations. This section sets out how they fit
together, so that each step can be checked separately: the steps of each proof, the hypotheses of every cited theorem with the place where they are
verified, the computations with their independent checks, and the inputs that are not used. Labels refer to the statements of the paper; the
background statements are those of \cref{sec:background}. The steps whose linear-algebraic or finite content has also been verified formally are
listed in \cref{app:formal}.

\subsection{The proof of Theorem A for the quaternionic family}\label{ss:logic-AQ}
\begin{enumerate}[label=(Q\arabic*)]
\item\label{Q:span} The Tate classes of $H^d(X)(d/2)[\pi]$ form the eigenspace of \cref{lem:go-tate}, of dimension $\binom d{d/2}\dim W_\pi$, and are spanned injectively by the classes
  $\Gys_af$ (\cref{thm:tx-span}). \emph{Input}: \cite[Prop.~2.25, Thm.~4.4(2$'$)]{TianXiao2019}; \emph{hypothesis}: \Gen.
\item\label{Q:adjoint} $\langle\Gys_af,\Gys_bh\rangle_X=\Pet(f,\Res_a\Gys_bh)$ (\cref{lem:adjoint}). \emph{Input}: the projection formula.
\item\label{Q:formula} $\Res_a\circ\Gys_b$ is a scalar times a normalised link morphism (\cref{thm:tx-formula}), and its composites along cycles of semi-meanders are products of
  entries of $G(T_\pi)$ (\cref{prop:tx-cycle}). \emph{Input}: \cite[Thm.~4.3(3), Prop.~2.26, Lemma~2.28]{TianXiao2019}.
\item\label{Q:gauge} The scalars by which the link morphisms act form a coboundary, and the intersection matrix is $\kappa DG(T_\pi)D$ (\cref{prop:gauge,lem:gauge}). \emph{New};
  \emph{hypothesis}: $T_\pi\neq0$, implied by \Gen.
\item\label{Q:spin} $(-1)^{d/2}G(2\cos\varphi)=V_\varphi V_\varphi^*$ (\cref{thm:spin}). \emph{New}; proved for all $d$ in \cref{sec:spin}; exact computation for $d\le14$.
\item\label{Q:det} $\det G(T)\neq0$ for $\abs T<2$. \emph{Input}: \cite[Thm.~3.5]{TianXiao2019}; for $d\le6$ alternatively \cref{prop:se-det}.
\item\label{Q:pos} A Gram matrix with nonzero determinant is positive definite, and a Kronecker product of positive definite matrices is positive definite (\cref{cor:spin-positive,prop:kronecker}).
\item\label{Q:ram} $\abs{T_\pi}<2$. \emph{Input}: \cite{Blasius2006} and \Gen{} (\cref{rem:generic-ramanujan}).
\item\label{Q:prim} The classes are primitive for every ample class and orthogonal to the other Hecke eigenspaces (\cref{prop:go-hsc}).
\end{enumerate}
Theorem~A(Q) follows from \ref{Q:span}--\ref{Q:prim}. The steps \ref{Q:gauge} and \ref{Q:spin} and their combination are new; the other steps are cited or elementary.

\subsection{The proof of Theorem A for the unitary family}\label{ss:logic-AU}
\begin{enumerate}[label=(U\arabic*)]
\item\label{U:span} The supersingular cycles span the Tate classes of the $\pi$-part (\cref{thm:htx-span}). \emph{Input}: \cite[Thm.~1.1, Thm.~4.21]{HelmTianXiao2017}; \emph{hypotheses}:
  those of \cite[Thm.~1.1]{HelmTianXiao2017}, and Satake parameters distinct modulo roots of unity.
\item\label{U:entries} The entries of the intersection matrix are those of \eqref{eq:htx-entries}. \emph{Input}: \cite[Prop.~6.7, Thm.~6.8, proof of Lemma~6.11]{HelmTianXiao2017}.
\item\label{U:bez} The normalised matrix is a Bezout matrix (\cref{prop:u-bezout}). \emph{New}; symbolic check for $n\le7$.
\item\label{U:gram} $(-1)^{n-1}M=U\Pi_\sigma U^*$ (\cref{lem:u-pf,thm:u-gram}). \emph{New}; numerical check for $n\le6$.
\item\label{U:inv} $U$ is invertible (\cref{lem:u-vandermonde}).
\item\label{U:inertia} The inertia of $U\Pi_\sigma U^*$ is $(n-k,k)$ (\cref{prop:u-perm}).
\item\label{U:temp} $\sigma=\mathrm{id}$. \emph{Input}: \cite{Caraiani2012}, through the base change of \cite[Thm.~1.1]{HelmTianXiao2017}.
\end{enumerate}

\subsection{The proof of Theorem B}\label{ss:logic-B}
\begin{enumerate}[label=(B\arabic*)]
\item\label{B:field} Arithmetic of $F=\Q(\zeta_{16})^+$: class numbers, units and their signs, decomposition of $3,5,7,17,31,47$ (\cref{lem:B-field}). \emph{Computation} with PARI/GP; the
  decomposition of the primes is also proved by hand from $(\Z/16\Z)^\times$.
\item\label{B:free} Freeness of the action of $K/K'$ (\cref{lem:torsion-free}). \emph{New} argument; \emph{input}: \ref{B:field}.
\item\label{B:model} Smooth projective model at $3$ and $5$ (\cref{prop:B-good}). \emph{Input}: \cite{TianXiao2016} at small level, \ref{B:free}, \cref{lem:descent}.
\item\label{B:cohom} Decomposition of the cohomology into $\mathcal T$ and four cuspidal parts (\cref{ss:B-cohomology,lem:multiplicity-one}). \emph{Input}: Matsushima's formula,
  \cite{JacquetLanglands1970,BrylinskiLabesse1984}.
\item\label{B:brandt} The Brandt module: $h=5$, mass $5$, the matrices $T_3$, $T_5$, $T_{\mm}$ (\cref{prop:brandt}). \emph{Computation}; checked against the mass formula (\cref{prop:bg-mass}).
\item\label{B:gen} \Gen{} at $3$ and $5$, and $\abs{T_\pi}<2$ (\cref{lem:generic-integral}). \emph{Elementary}, from \ref{B:brandt}.
\item\label{B:hsc} $\HSC$: on the cuspidal parts by Theorem~A(Q) with $d=4$; on $\mathcal T$ by specialisation and the Hodge--Riemann relations, and directly (\cref{ss:B-proof}).
\item\label{B:lef} $\Lef$ and $\Dconj$ (\cref{ss:B-proof}, \cref{prop:fam-lef}).
\item\label{B:nonlift} Non-liftability (\cref{prop:B-nonlift}). \emph{Input}: \cite{Carayol1986,Ribet1976,Ribet1985}; \emph{computation}: the Brandt matrices at the primes above $31$ and $47$.
\end{enumerate}
The version for families, \cref{thm:Bfamily}, replaces \ref{B:field}--\ref{B:gen} by the hypotheses (a) and (b), for which \cref{prop:fam-free,cor:fam-generic-check} give finite criteria.

\subsection{The proof of Theorem C}\label{ss:logic-C}
\begin{enumerate}[label=(C\arabic*)]
\item\label{C:motive} The motive $M(\pi)$ is cut out by algebraic correspondences (\cref{prop:C-projector}). \emph{Input}: \cite{DeningerMurre1991} and the Hecke algebra.
\item\label{C:span} The Tate classes of $M(\pi)$ are spanned by classes built from the Goren--Oort divisors and the coefficient system (\cref{prop:C-span}). \emph{Input}:
  \cite[Thm.~4.4(2)]{TianXiao2019}.
\item\label{C:alg} They are classes of algebraic cycles (\cref{prop:C-algebraic}). \emph{Input}: \cite[Thm.~2.31(2)(d)]{TianXiao2019} and \cite{Tate1966} on the supersingular fibres (\cref{lem:C-supersingular}).
\item\label{C:sign} The intersection matrix is the Kronecker product of $G_2(T)$, negative definite, and of a coefficient form, negative definite, and the product is positive definite
  (\cref{prop:C-negative,prop:C-matrix}). \emph{New}.
\item\label{C:hodge} Hodge types and the failure of abelian type (\cref{ss:C-hodge}). \emph{Input}: the Hodge types of $\pi$ and Deligne's description of the Hodge structures of abelian type
  \cite{Deligne1979}.
\item\label{C:higher} Higher weight (\cref{thm:C-higher}). \emph{Input}: \cite{Milne2002} for the sign of the coefficient form.
\end{enumerate}

\subsection{The proofs of the converse theorems}\label{ss:logic-converse}
The converse theorems of \cref{sec:converse} use the steps above with one change: the Ramanujan inputs \ref{Q:ram} and \ref{U:temp} are omitted, and the signature off the
interval, or off the circle, is computed instead.
\begin{itemize}[leftmargin=2em]
\item \Cref{thm:conv-quat}: \ref{Q:span} is replaced by the injectivity of $\Gys_a$ on the two classes used, which does not need \Gen; \ref{Q:adjoint}--\ref{Q:gauge} hold for every
  Hecke eigensystem (\cref{lem:conv-gauge}); the negative direction is given by \cref{lem:conv-minor}.
\item \Cref{thm:conv-unit}: \ref{U:entries}--\ref{U:inertia} hold without temperedness.
\item \Cref{cor:conv-surface}: in addition, the Hodge index theorem on the surface \cite{Grothendieck1958}.
\end{itemize}

\subsection{Hypotheses of the cited theorems}\label{ss:logic-hyp}
\begin{table}[ht]
\caption{Cited theorems, their hypotheses, and where the hypotheses are verified.}\label{tab:logic-hyp}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.38\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}@{}}
\toprule
Theorem & Hypotheses & Verified in \\
\midrule
\cite[Thm.~4.4]{TianXiao2019} & $p>2$ inert in $F$; $K_p$ hyperspecial, $K^p$ small; $\alpha_\pi/\beta_\pi$ not a $2n$-th root of unity, $n\le d/2$ & \cref{ss:conventions}; \Gen; \cref{lem:descent} for the level \\
\cite[Thm.~4.3(3)]{TianXiao2019} & as above, $r=d/2$ & \cref{ss:go-formula} \\
\cite[Thm.~3.5]{TianXiao2019} & none (an identity of determinants) & -- \\
\cite[Thm.~1.1]{HelmTianXiao2017} & $p$ inert in $F$, split in $E_0$; hyperspecial at $p$; cuspidal base change; parameters distinct & \cref{ss:u-setting}, hypothesis of \cref{thm:AU} \\
\cite{Blasius2006} & cuspidal, cohomological, over a totally real field & \cref{ss:conventions} \\
\cite{Caraiani2012} & regular algebraic, conjugate self-dual, cuspidal over a CM field & base change of \cite[Thm.~1.1]{HelmTianXiao2017} \\
\cite{TianXiao2016} (models) & $p>2$, $\pp\notin S$, $K^p$ small & \cref{prop:B-good} \\
\cite{JacquetLanglands1970} & discrete series at $\mathrm{Ram}(B)$ & \cref{ss:B-cohomology} \\
\cite{Tate1966} & abelian varieties over finite fields & \cref{lem:C-supersingular} \\
\cite{Milne2002} & Lefschetz classes on abelian varieties over $\Fpbar$ & \cref{thm:C-higher} \\
Landherr, Cohn, Kronecker & classical & \cref{sec:hermitian,sec:kernel,sec:family} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Computations and their independent checks}\label{ss:logic-comp}
Every number on which a theorem depends is either computed by hand in the text or produced by a computation that is checked independently. \Cref{tab:logic-comp} lists them.

\begin{table}[ht]
\caption{Computations used in the proofs and their independent checks.}\label{tab:logic-comp}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.28\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}@{}}
\toprule
Fact & Method & Independent check \\
\midrule
arithmetic of $\Q(\zeta_{16})^+$ & PARI/GP & decomposition of primes by hand; units by their sign vectors \\
class number $5$ of $\OO'$ & PARI/GP, neighbour search & Eichler's mass formula \\
$T_3$ and its eigenvalues & PARI/GP & symmetry, row sums, an explicit integral eigenbasis \\
$T_5$, $T_\mm$ & PARI/GP & commutation with $T_3$; row sums $\Nm\mm+1$ \\
spin-chain identity, $d\le14$ & exact integer arithmetic & the proof of \cref{thm:spin} \\
$\det V$, $d=4,6$ & exact symbolic computation & \cref{prop:se-det}(i) \\
Bezout identity, $n\le7$ & symbolic computation & the proof of \cref{prop:u-bezout} \\
Gram identity of the unitary family & numerical, $n\le6$ & the proof of \cref{thm:u-gram}; the case $n=3$ by hand (\cref{ss:u-fourfold}) \\
\bottomrule
\end{tabular}
\end{table}

The theorems for $d=4$, which are those used for \cref{thm:Bprecise}, do not depend on any computation that is not checked independently: \ref{Q:spin} and \ref{Q:det} are proved in general,
and for $d=4$ the six leading principal minors of \cref{ex:d4} and the closed form of \cref{prop:G4-eigen} give a second proof.

\subsection{Inputs that are not used}\label{ss:logic-notused}
\begin{itemize}[leftmargin=2em]
\item No Tate conjecture is assumed. The algebraicity of the Tate classes on which positivity is proved is part of the cited theorems \ref{Q:span}, \ref{U:span}, \ref{C:alg}.
\item No lift of the classes to characteristic zero is used. The cuspidal Tate classes of \cref{thm:Bprecise} do not lift (\cref{prop:B-nonlift}); the trivial part is treated by
  specialisation, and also directly.
\item No Rosati positivity of an abelian variety is used for the cuspidal classes. It enters only in \cref{lem:torsion-free}, to bound automorphisms, and in \cref{thm:C-higher},
  through \cite{Milne2002}, for the sign of the coefficient form.
\item No computation at the finite places is used to determine a sign. Layer~I appears in the proofs only as a consistency check (\cref{ss:Bn-layer1}).
\item The Riemann hypothesis for the varieties themselves is used only through the cited theorems; the Ramanujan bounds used are those of Blasius and Caraiani, and for
  \cref{thm:Bprecise} even these are replaced by the integers of \cref{lem:generic-integral}.
\end{itemize}

\subsection{Dependence among the main results}\label{ss:logic-graph}
Theorem~A(Q) depends on \cite{TianXiao2019}, \cite{Blasius2006} and the spin-chain identity. Theorem~A(U) depends on \cite{HelmTianXiao2017}, \cite{Caraiani2012} and the Bezout and Gram
identities. Theorem~B depends on Theorem~A(Q) for $d=4$, on \cite{TianXiao2016} for the models, on the Brandt computation and on the arithmetic of $F$; it does not depend on Theorem~A(U)
or on Theorem~C. Theorem~C depends on \cite{TianXiao2019}, \cite{Tate1966}, the sign of $G_2$ (Theorem~A(Q) for $d=2$, which is the Hodge index theorem) and the sign of the coefficient
form; in higher weight on \cite{Milne2002}. The converse theorems depend on the same inputs without the Ramanujan bounds. The theory of \cref{part:theory,part:universe} depends on the main
theorems for its examples and on nothing else for its statements; the conjectures of \cref{part:summits} are not used anywhere in \cref{part:main}.

\section{Goren--Oort cycles and their intersection matrix}\label{sec:goren-oort}

This section proves parts (i) and (ii) of \cref{thm:AQ}: the Goren--Oort cycles span the Tate classes of a generic
$\pi$-part, and their intersection matrix is congruent to a positive multiple of $G(T_\pi)\otimes\Pet$. The geometry is
that of Tian and Xiao \cite{TianXiao2016,TianXiao2019}; what we add is the observation that their computation, made to
prove nondegeneracy, determines the intersection form up to a congruence, together with the gauge argument that makes
this precise.

\subsection{Quaternionic Shimura varieties in characteristic $p$}\label{ss:go-shimura}
We keep the notation of \cref{ss:conventions}: $F$ totally real of degree $g$, $p>2$ inert, $S$ a set of places of even
cardinality not containing $\pp$, containing at least one finite place, $d=\#(\Sigma_\infty\smallsetminus S_\infty)$
even, and $K=K^pK_p$ with $K_p=\GL_2(\OO_{F_\pp})$ and $K^p$ sufficiently small. The complex points of $\Sh_K(G_S)$
form the finite union of quotients $\Gamma_i\backslash\mathfrak H^{d}$ of a product of $d$ upper half-planes by
arithmetic subgroups of $B_S^\times$; since $S$ contains a finite place the quotients are compact.

The quaternionic Shimura variety is not of PEL type, and Tian and Xiao construct its integral model through an
auxiliary unitary Shimura variety $\Sh(\widetilde G_{\widetilde S})$, attached to $B_S\otimes_FE$ for a CM extension
$E/F$ chosen so that $p$ behaves suitably, which carries a versal family of abelian varieties of dimension $4g$ with an
action of $M_2(\OO_E)$; the two Shimura varieties have isomorphic geometric connected components, and the integral
model of the quaternionic one is obtained by descent \cite[\S2--3]{TianXiao2016}, \cite[\S2.4--2.10]{TianXiao2019}. For
our purposes three features of this construction matter.
\begin{enumerate}[label=(\alph*)]
\item The special fibre $X=\Sh_K(G_S)_{\Fpbar}$ is smooth and projective of dimension $d$.
\item Its geometric points correspond to abelian varieties with additional structure, through the auxiliary unitary
  Shimura variety; the Frobenius $\sigma$ of $\Fpbar$ permutes the $p$-adic embeddings of $F$ cyclically, and the
  partial Hasse invariants indexed by the places $\tau\in\Sigma_\infty\smallsetminus S_\infty$ define the
  \emph{Goren--Oort stratification}.
\item Each Goren--Oort stratum is an iterated $\PP^1$-bundle over the special fibre of another quaternionic Shimura
  variety, for a quaternion algebra ramified at more real places \cite[Thm.~1.1]{TianXiao2016}.
\end{enumerate}

\subsection{Periodic semi-meanders and Goren--Oort cycles}\label{ss:go-cycles}
Arrange the $d$ places of $\Sigma_\infty\smallsetminus S_\infty$ in the cyclic order in which Frobenius permutes them, as
$d$ nodes on a circle drawn on a cylinder. A \emph{periodic semi-meander} with $r$ arcs is a collection of $r$
non-crossing arcs above the circle, each joining two nodes, the remaining $d-2r$ nodes being joined to the top of the
cylinder by vertical half-lines \cite[\S3.1]{TianXiao2019}. We need only the case $r=d/2$, in which there are no
half-lines; then every node lies on exactly one arc and there are $\binom{d}{d/2}$ semi-meanders. Write $\mathcal B_d$
for their set.

\begin{example}\label{ex:meanders4}
For $d=4$, with nodes $1,2,3,4$ in cyclic order, the six semi-meanders are the two configurations of two short arcs,
$\{12,34\}$ and $\{23,41\}$ (the arc $41$ crossing the seam of the cylinder), and the four configurations of a short arc
nested under a long one, $\{14\supset23\}$, $\{21\supset34\}$, $\{32\supset41\}$, $\{43\supset12\}$, in which the long arc
passes around the back of the cylinder in three of the four cases. In the coordinates used by the companion
(\cref{app:formal}), a semi-meander is the list $(a_1,\dots,a_d)$ in which $a_i=+s$ if an arc leaves node $i$ to the
right and ends $s$ nodes further (modulo $d$), and $a_j=-s$ at its other end; the six are
$(-3,3,1,-1)$, $(-1,-3,3,1)$, $(-1,1,-1,1)$, $(1,-1,-3,3)$, $(1,-1,1,-1)$ and $(3,1,-1,-3)$.
\end{example}

For each $a\in\mathcal B_d$, Tian and Xiao construct a closed subvariety $X_a\subset X$ of codimension $d/2$, the
\emph{Goren--Oort cycle} of $a$, by induction on the arcs: an arc whose two end-nodes are adjacent defines, inside the
divisor of the corresponding partial Hasse invariant, a $\PP^1$-bundle over the special fibre of the quaternionic Shimura
variety for $B_{S\cup\{\tau,\tau'\}}$, and the remaining arcs are treated on that smaller variety
\cite[\S3.7]{TianXiao2019}. When $r=d/2$ the base of the last step is the zero-dimensional Shimura variety
\begin{equation}\label{eq:shimura-set}
  \Sh_a=\Sh_{K}(G_{S\cup\Sigma_\infty})=B'^{\times}\backslash(B'\otimes_F\mathbb A_{F,f})^\times/K',\qquad
  B'=B_{S\cup\Sigma_\infty},
\end{equation}
the same finite set for every $a$, and $X_a$ is an iterated $\PP^1$-bundle $\pi_a\colon X_a\to\Sh_a$, smooth and
proper over it \cite[Thm.~4.4(1)]{TianXiao2019}. The construction is compatible with the prime-to-$p$ Hecke
correspondences.

\begin{lemma}\label{lem:go-algebraic}
For $a\in\mathcal B_d$ and $f\in H^0(\Sh_a,\Q)$, the class $\Gys_a(f)$ of \eqref{eq:gys} is the cycle class of the
algebraic cycle $\sum_{z\in\Sh_a}f(z)\,[X_{a,z}]$ of codimension $d/2$, where $X_{a,z}=\pi_a^{-1}(z)$.
\end{lemma}

\begin{proof}
The pull-back $\pi_a^*f$ is the locally constant function on $X_a$ equal to $f(z)$ on the component $X_{a,z}$, whose
class is $\sum_zf(z)[X_{a,z}]$ in $H^0(X_a)$; the Gysin map $i_{a*}$ sends the fundamental class of a closed subvariety of
codimension $c$ to its cycle class in $H^{2c}(X)(c)$.
\end{proof}

\subsection{The $\pi$-part and its Tate classes}\label{ss:go-tate}
Let $\pi$ be as in \cref{ss:conventions}. The $\pi$-isotypic part $H^\bullet(X,\Ql)[\pi]$ is concentrated in degree $d$
and has dimension $2^d\dim W_\pi$, where $W_\pi$ is the space of $K$-fixed vectors in the finite part of the
Jacquet--Langlands transfer of $\pi$ to $B_S^\times$; by the theorem of Brylinski and Labesse, as a representation of the
Galois group it is, up to semi-simplification, the tensor induction $\As(\rho_\pi)=\bigotimes_{\tau}\rho_\pi^\tau$ over the
$d$ split places, with multiplicity $\dim W_\pi$ \cite{BrylinskiLabesse1984}, \cite[\S1.5]{TianXiao2019}. The eigenvalues of
$\Frob_{p^{2g}}$ on $H^d(X)[\pi]$ are $\alpha_\pi^{2i}\beta_\pi^{2(d-i)}$, each with multiplicity $\binom di\dim W_\pi$,
for $0\le i\le d$ \cite[Prop.~2.25]{TianXiao2019}.

\begin{lemma}\label{lem:go-tate}
Assume \Gen. The Tate classes of $H^d(X,\Ql)(d/2)[\pi]$ form the eigenspace of $\Frob_{p^{2g}}$ for the eigenvalue
$(\alpha_\pi\beta_\pi)^d/p^{gd}=1$, of dimension $\binom d{d/2}\dim W_\pi$, and $\Frob_{p^{2g}}$ acts semisimply on it.
\end{lemma}

\begin{proof}
Since $\alpha_\pi\beta_\pi=p^g$, the eigenvalues after the twist by $(d/2)$ are
\[
  \alpha_\pi^{2i}\beta_\pi^{2(d-i)}p^{-gd}=(\alpha_\pi/\beta_\pi)^{2i-d},\qquad0\le i\le d.
\]
Such an eigenvalue is a root of unity if and only if $(\alpha_\pi/\beta_\pi)^{2i-d}$ is,
and under \Gen{} this happens only for $i=d/2$. A class fixed by a power of a Frobenius lies in the generalised
eigenspace of a root of unity, hence in the generalised eigenspace for $i=d/2$, and the semisimplicity of
$\Frob_{p^{2g}}$ on this generalised eigenspace is part of \cite[Thm.~4.4(2)]{TianXiao2019}. Conversely every vector of
this eigenspace is fixed by $\Frob_{p^{2g}}$.
\end{proof}

\begin{theorem}[Tian--Xiao \cite{TianXiao2019}, Theorem~4.4]\label{thm:tx-span}
Assume \Gen. Then the map
\[
  \textstyle\bigoplus_{a\in\mathcal B_d}\Gys_a\colon\bigoplus_aW_\pi\to H^d(X,\Ql)(d/2)[\pi]
\]
is injective, and its image is the space of Tate classes of \cref{lem:go-tate}. In particular every Tate class in $H^d(X)(d/2)[\pi]$ is the
class of an algebraic cycle.
\end{theorem}

This is \cite[Thm.~4.4(2$'$)]{TianXiao2019}, stated there under the weaker hypothesis that $\alpha_\pi/\beta_\pi$ is not a
$2n$-th root of unity for $n\le d/2$; the last sentence follows from \cref{lem:go-algebraic}. It is part~(i) of
\cref{thm:AQ}.

\subsection{Gysin, restriction, and the counting pairing}\label{ss:go-adjoint}
Following \cite[\S1.7]{TianXiao2019}, let $\Res_a$ be the composite
\[
  H^d(X)(d/2)\xrightarrow{\ i_a^*\ }H^d(X_a)(d/2)\xrightarrow{\ \pi_{a*}\ }H^0(\Sh_a)
\]
of the restriction to $X_a$ and of the trace along the fibres of the iterated $\PP^1$-bundle, which has relative dimension $d/2$.

\begin{definition}\label{def:pet}
For a finite set $\Sh$ of points $z$ with finite stabilisers $\Gamma_z$ in the relevant arithmetic group, the
\emph{counting pairing} on $H^0(\Sh,\Ql)$ is $\Pet(f,h)=\sum_{z}f(z)h(z)\,\abs{\Gamma_z}^{-1}$. When the level is
sufficiently small all stabilisers are trivial and $\Pet(f,h)=\sum_zf(z)h(z)$.
\end{definition}

The counting pairing is positive definite on real-valued functions, and the Hecke operators of $B'^\times$ are self-adjoint
for it when the central character is trivial; the restriction of $\Pet$ to $W_\pi$ is therefore positive definite on a
real form.

\begin{lemma}\label{lem:adjoint}
For $f\in H^0(\Sh_a)$ and $y\in H^d(X)(d/2)$ one has $\langle\Gys_a f,y\rangle_X=\Pet(f,\Res_ay)$, where
$\langle\,,\rangle_X$ is the intersection pairing $H^d(X)(d/2)\times H^d(X)(d/2)\to H^{2d}(X)(d)=\Ql$. Consequently
\[
  \langle\Gys_af,\Gys_bh\rangle_X=\Pet\bigl(f,\Res_a\Gys_b h\bigr)\qquad(a,b\in\mathcal B_d),
\]
and the intersection matrix of the cycles of \cref{thm:tx-span} is the matrix of the operators $\Res_a\circ\Gys_b$
composed with $\Pet$.
\end{lemma}

\begin{proof}
By the projection formula for the closed immersion $i_a$ and the proper smooth map $\pi_a$,
\[
  \int_X i_{a*}\pi_a^*f\cup y=\int_{X_a}\pi_a^*f\cup i_a^*y=\int_{\Sh_a}f\cup\pi_{a*}i_a^*y,
\]
and the last integral over the zero-dimensional $\Sh_a$ is the counting pairing (with the trivial weights of a
sufficiently small level).
\end{proof}

\subsection{Link morphisms}\label{ss:go-links}
The operators $\Res_a\circ\Gys_b$ were computed by Tian and Xiao. Their answer involves the \emph{link morphisms}
between Shimura varieties for different quaternion algebras, which we recall in the form needed
\cite[\S2.15--2.28]{TianXiao2019}. For sets $S,S'$ with the same finite places and the same number of real places, a
\emph{link} $\eta\colon S\to S'$ is a diagram of non-crossing curves on the cylinder joining the nodes of $S^c$ to those
of $S'^c$; to a link, an \emph{indentation degree} $n$ and a \emph{shift} $t$, Tian and Xiao attach at most one
\emph{link morphism} $(\eta_\sharp^{(n)},\eta^{\sharp,(n)})$ between the Shimura varieties, a morphism of special fibres
together with a $p$-quasi-isogeny of the versal abelian schemes \cite[Lemma~2.19]{TianXiao2019}, and, after a normalisation
by a power of $p$, a \emph{normalised link morphism} $\eta^\star_{(n)}$ on cohomology
\cite[(2.22.1), \S2.27]{TianXiao2019}. We use four of their properties.
\begin{enumerate}[label=(L\arabic*)]
\item\label{L:unique} \emph{Uniqueness}: for a given link, indentation degree and shift there is at most one link morphism
  \cite[Lemma~2.19]{TianXiao2019}.
\item\label{L:hecke} \emph{Equivariance}: $\eta^\star_{(n)}$ commutes with the prime-to-$p$ Hecke algebra
  \cite[\S2.22]{TianXiao2019}.
\item\label{L:compose} \emph{Composition}: normalised link morphisms compose according to the composition of links,
  with additive indentation degrees and multiplicative shifts \cite[\S2.27]{TianXiao2019}.
\item\label{L:invertible} \emph{Invertibility}: normalised link morphisms are invertible; the trivial link with trivial
  shift and indentation degree $0$ gives the identity \cite[Prop.~2.26, Lemma~2.28(3)]{TianXiao2019}.
\end{enumerate}
When $r=d/2$ the bases $\Sh_a$ are all equal to the finite set \eqref{eq:shimura-set}, and a normalised link morphism is
an endomorphism of $H^0(\Sh_a)$; by \ref{L:hecke} it preserves $W_\pi$.

\begin{lemma}\label{lem:link-scalar}
Suppose $\dim W_\pi=1$. Every normalised link morphism between the bases $\Sh_a$ acts on $W_\pi$ by a nonzero scalar.
\end{lemma}

\begin{proof}
It preserves the line $W_\pi$ by \ref{L:hecke} and is invertible by \ref{L:invertible}.
\end{proof}

In general $W_\pi$ is an irreducible module for the prime-to-$p$ Hecke algebra, and the same argument with Schur's lemma
gives a scalar; in all applications of this paper $\dim W_\pi=1$ (\cref{lem:multiplicity-one}).

\subsection{The formula of Tian and Xiao}\label{ss:go-formula}
\begin{theorem}[Tian--Xiao \cite{TianXiao2019}, Theorem~4.3(3)]\label{thm:tx-formula}
Let $r=d/2$ and $a,b\in\mathcal B_d$. Then
\[
  \Res_a\circ\Gys_b=(-2)^{m_0(a,b)}\cdot p^{(\ell(a)+\ell(b))/2}\cdot\Bigl(\frac{T_\pp}{p^{g/2}}\Bigr)^{m_T(a,b)}\cdot
  \eta_{a,b}^\star,
\]
where $\ell(a)$ is the total span of the arcs of $a$, $T_\pp$ is the Hecke operator at $\pp$, and $\eta^\star_{a,b}$ is a
normalised link morphism associated with the trivial link from $S_a$ to $S_b$, with indentation degree
$\ell(a)-\ell(b)-m_T(a,b)g$ and shift $t_at_b^{-1}\varpi_\pp^{-m_T(a,b)}$.
\end{theorem}

We also need what Tian and Xiao prove about the composites of these operators along cycles of semi-meanders, in the
course of the proof of their Theorem~4.4 \cite[(4.4.6)--(4.4.8) and the paragraph on $r=d/2$]{TianXiao2019}.

\begin{proposition}[Tian--Xiao]\label{prop:tx-cycle}
Let $(a_1,\dots,a_t)$ be a cyclic sequence of semi-meanders with $r=d/2$, and let $m_0$ and $m_T$ be the total numbers of
contractible and non-contractible loops in $D(a_1,a_2),\dots,D(a_t,a_1)$. On $W_\pi$,
\[
  p^{-(\ell(a_1)+\dots+\ell(a_t))}\,(\Res_{a_1}\Gys_{a_t})\circ\dots\circ(\Res_{a_2}\Gys_{a_1})
  =(-2)^{m_0}\Bigl(\frac{(\alpha_\pi+\beta_\pi)^2}{\alpha_\pi\beta_\pi}\Bigr)^{m_T/2},
\]
and $m_T$ is even.
\end{proposition}

The proof in \cite{TianXiao2019} composes the link morphisms of \cref{thm:tx-formula} by \ref{L:compose}, identifies the
composite with a power of the link morphism of the fundamental link with trivial shift, and evaluates it on $W_\pi$ by the
Eichler--Shimura relation \cite[Prop.~2.26]{TianXiao2019}, using that the central character is trivial. In terms of
\eqref{eq:gram}, the right-hand side is the product of the entries $G(T_\pi)_{a_ia_{i+1}}$ around the cycle; this is how
Tian and Xiao obtain $\det B=\det G(T)|_{T^2=T_\pi^2}$.

\subsection{The gauge}\label{ss:go-gauge}
We now determine the intersection matrix up to congruence. Assume \Gen{} and $\dim W_\pi=1$, and let $f\in W_\pi$ be a
real-valued eigenfunction (the Hecke eigenvalues of $\pi$ are totally real). Put
\[
  H_{ab}=\langle\Gys_af,\Gys_bf\rangle_X,\qquad a,b\in\mathcal B_d.
\]
By \cref{lem:go-algebraic} the classes $\Gys_af$ are classes of algebraic cycles with coefficients in the Hecke field of
$\pi$, a totally real field, and $H$ is a real symmetric matrix after any real embedding.

\begin{proposition}\label{prop:gauge}
There are nonzero real numbers $d'_a$ $(a\in\mathcal B_d)$ such that
\[
  H_{ab}=\Pet(f,f)\cdot p^{\ell(a)}\cdot d'_a\,G(T_\pi)_{ab}\,d_b'^{-1}\qquad\text{for all }a,b\in\mathcal B_d .
\]
Consequently $H$ is congruent to a positive multiple of $G(T_\pi)$: there are a constant $\kappa>0$ and an invertible
diagonal matrix $D$ with $H=\kappa\,D\,G(T_\pi)\,D$. In particular $H\succ0$ if and only if $G(T_\pi)\succ0$.
\end{proposition}
\lean{RamanujanHodge.gauge_congr,RamanujanHodge.posDef_of_gauge}

\begin{proof}
By \cref{lem:adjoint,thm:tx-formula,lem:link-scalar},
\[
  H_{ab}=\Pet\bigl(f,\Res_a\Gys_bf\bigr)=\Pet(f,f)\,p^{(\ell(a)+\ell(b))/2}\,G(T_\pi)_{ab}\,c_{ab},
\]
where $c_{ab}$ is the scalar by which $\eta^\star_{a,b}$ acts on $W_\pi$, and where we have used that $T_\pp$ acts on $W_\pi$
by $a_\pp(\pi)=T_\pi p^{g/2}$. Under \Gen{} we have $T_\pi\neq0$ (\cref{rem:generic-ramanujan}), so every entry of
$G(T_\pi)$ is nonzero, and $c_{ab}=H_{ab}/(\Pet(f,f)p^{(\ell(a)+\ell(b))/2}G(T_\pi)_{ab})$ is real.

Applying \cref{prop:tx-cycle} to a cyclic sequence and comparing with the product of the corresponding entries of
$H$ (computed by the displayed formula), we find that $c$ has trivial products around every cycle:
\[
  c_{a_1a_2}c_{a_2a_3}\cdots c_{a_ta_1}=1 .
\]
For $t=1$ this says $c_{aa}=1$, in agreement with \ref{L:invertible}, since $\eta^\star_{a,a}$ is attached to the trivial
link with indentation degree $0$ and trivial shift; for $t=2$ it says $c_{ab}c_{ba}=1$. Fix $a_0\in\mathcal B_d$ and put
$d_a=c_{aa_0}$. The cycle $(a,a_0,b)$ gives $c_{aa_0}c_{a_0b}c_{ba}=1$, hence
$c_{ab}=c_{ba}^{-1}=c_{aa_0}c_{a_0b}=d_a/d_b$, using $c_{a_0b}c_{ba_0}=1$. Therefore
\begin{align*}
  H_{ab}&=\Pet(f,f)\,p^{(\ell(a)+\ell(b))/2}\,\frac{d_a}{d_b}\,G(T_\pi)_{ab}\\
  &=\Pet(f,f)\,p^{\ell(a)}\,d'_a\,G(T_\pi)_{ab}\,d_b'^{-1},\qquad d'_a=d_a\,p^{-\ell(a)/2}.
\end{align*}
With $p_a=\Pet(f,f)p^{\ell(a)}$, which is positive, this is the hypothesis of the gauge lemma (\cref{lem:gauge}), and its conclusion is the
second assertion.
\end{proof}

\begin{lemma}[Gauge lemma]\label{lem:gauge}
Let $G$ and $H$ be real symmetric $n\times n$ matrices, with $G_{ab}\neq0$ for $a\neq b$, and suppose that
$H_{ab}=p_a\,d_a\,G_{ab}\,d_b^{-1}$ for real numbers $p_a>0$ and $d_a\neq0$. Then $p_ad_a^2$ is independent of $a$, and
for any $a_0$,
\[
  H=p_{a_0}d_{a_0}^2\cdot D^{-1}GD^{-1},\qquad D=\diag(d_1,\dots,d_n).
\]
In particular, if $G$ is positive definite then so is $H$.
\end{lemma}
\lean{RamanujanHodge.gauge_congr,RamanujanHodge.posDef_of_gauge}

\begin{proof}
For $a\neq b$ the symmetry of $H$ and of $G$ and $G_{ab}\neq0$ give $p_ad_a/d_b=p_bd_b/d_a$, that is
$p_ad_a^2=p_bd_b^2$; call this common value $\kappa>0$. Then $H_{ab}=\kappa\,d_a^{-1}G_{ab}d_b^{-1}$, for $a=b$ as well.
Conjugation by the invertible symmetric matrix $D^{-1}$ preserves positive definiteness.
\end{proof}

\begin{remark}\label{rem:gauge-necessity}
The hypothesis $G_{ab}\neq0$ is used only to compare $p_ad_a^2$ with $p_bd_b^2$; since the graph on $\mathcal B_d$ with an
edge whenever $G_{ab}\neq0$ is connected as soon as one row of $G$ is free of zeros, a weaker hypothesis would suffice.
Under \Gen{} all entries are nonzero, and we do not need the refinement. The case $T_\pi=0$, excluded by \Gen, is the
case $\alpha_\pi=-\beta_\pi$, in which the Goren--Oort cycles no longer span the Tate classes \cite[\S4.5]{TianXiao2019}.
\end{remark}

\subsection{From the matrix to the Hodge-type conjecture}\label{ss:go-hsc}
We now deduce the last assertion of \cref{thm:AQ} from parts (i)--(iv). Parts (iii) and (iv) are proved in
\cref{sec:spin}.

\begin{proposition}\label{prop:go-hsc}
Assume \Gen{} and parts (i)--(iv) of \cref{thm:AQ}. Let $L$ be any ample class on $X$. Then every class in the Tate part
of $H^d(X)(d/2)[\pi]$ is primitive for $L$, and the form $(-1)^{d/2}x\cdot y$ is positive definite on it. The Tate part of
$H^d(X)(d/2)[\pi]$ is orthogonal to the Tate part of $H^d(X)(d/2)[\pi']$ for $\pi'\neq\pi$ and to the classes of the
trivial representation.
\end{proposition}

\begin{proof}
The class $L$ lies in $H^2(X)$, on which only one-dimensional representations of $B_S^\times$ contribute; multiplication by
$L$ is equivariant for the prime-to-$p$ Hecke algebra and maps $H^d(X)[\pi]$ to $H^{d+2}(X)[\pi]=0$, since the $\pi$-part
is concentrated in degree $d$. Hence every class of the $\pi$-part is primitive, and $q_{d/2}(x,y)=(-1)^{d/2}x\cdot y$ for
these classes. By \cref{prop:gauge} and parts (ii)--(iv), the restriction of this form to the span of the $\Gys_af$ is
congruent to a positive multiple of $(-1)^{d/2}G(T_\pi)\otimes\Pet$, a Kronecker product of positive definite matrices,
which is positive definite (\cref{prop:kronecker}). The orthogonality follows from the self-adjointness of the
prime-to-$p$ Hecke operators for the intersection pairing when the central characters are trivial: two classes in
different Hecke eigenspaces are orthogonal.
\end{proof}

\begin{proposition}\label{prop:kronecker}
The Kronecker product of two positive definite hermitian matrices is positive definite.
\end{proposition}
\lean{Universe.U1_block}

\begin{proof}
The eigenvalues of $A\otimes B$ are the products of those of $A$ and $B$, and $A\otimes B$ is hermitian.
\end{proof}

\subsection{Examples}\label{ss:go-examples}
\begin{example}[$d=2$: the Hodge index theorem]\label{ex:d2}
For $d=2$ there are two semi-meanders, the arcs $1\to2$ and $2\to1$, and $D(a,a)$ has one contractible loop while
$D(a,b)$ for $a\neq b$ has one loop winding around the cylinder. Hence $G(T)=\left(\begin{smallmatrix}-2&T\\T&-2
\end{smallmatrix}\right)$, and $(-1)^{1}G(T)$ is positive definite exactly for $\abs T<2$. On a quaternionic Shimura
surface the two Goren--Oort divisors span the primitive part of the Tate classes of $\pi$, on which the Hodge index
theorem predicts a negative definite form: this is $G(T)\prec0$. Tian and Xiao make this remark
\cite[\S1, \S4.5]{TianXiao2019}; it checks the sign conventions of \eqref{eq:gram}.
\end{example}

\begin{example}[$d=4$]\label{ex:d4}
With the six semi-meanders of \cref{ex:meanders4} in the order listed there,
\begin{equation}\label{eq:G4}
  G(T)=\begin{pmatrix}
  4&T&-2&T^2&-2T&T\\
  T&4&-2T&T&-2&T^2\\
  -2&-2T&4&-2&T&-2T\\
  T^2&T&-2&4&-2T&T\\
  -2T&-2&T&-2T&4&-2\\
  T&T^2&-2T&T&-2&4
  \end{pmatrix}.
\end{equation}
Its leading principal minors are
\[
  4,\quad 16-T^2,\quad 12(4-T^2),\quad 4(4-T^2)^2(T^2+2),\quad 6(4-T^2)^3,\quad (4-T^2)^5 ,
\]
so $G(T)\succ0$ exactly for $\abs T<2$, by Sylvester's criterion; for $\abs T>2$ the signature is $(3,3)$, and
$\det G(T)=-(T-2)^5(T+2)^5$ agrees with \cite[Thm.~3.5]{TianXiao2019}, where $t_{4,2}=\binom40+\binom41=5$. Completing
the square five times writes the quadratic form of $G(T)$ as a weighted sum of six squares, with the pivots of \cref{ss:Bn-layer1}
as weights.
\end{example}
\lean[eq:G4]{RamanujanHodge.G4,RamanujanHodge.G4_quad,RamanujanHodge.G4_posDef}

\subsection{Dimension four in detail}\label{ss:go-d4}
For $d=g=4$ the construction is explicit \cite[Ex.~1.4(3)]{TianXiao2019}. The four Goren--Oort divisors $Y_1,\dots,Y_4$ of $X$ are $\PP^1$-fibrations
over quaternionic Shimura surfaces; on each of these surfaces there are two Goren--Oort divisors, and their inverse images in $Y_i$ are the cycles
$X_{i,j}$ of codimension two. Tian and Xiao show that $X_{1,3}=X_{3,1}$ and $X_{2,4}=X_{4,2}$, so that the six cycles are
\[
  X_{1,3},\ X_{2,4},\ X_{1,2},\ X_{2,3},\ X_{3,4},\ X_{4,1},
\]
corresponding to the two semi-meanders with two short arcs at distance two and to the four with a short arc nested under a long one. Each irreducible
component of $X_{1,3}$ and of $X_{2,4}$ is isomorphic to $\PP^1\times\PP^1$, and each irreducible component of the four others to the ruled surface
$\PP(\OO_{\PP^1}(p)\oplus\OO_{\PP^1}(-p))$, a Hirzebruch surface of degree $2p$; this geometry was known to Yu by a different method \cite{Yu2003}. The
components are indexed by the points of the Shimura set of the definite quaternion algebra, and two components meet only if their indices are related by
a Hecke correspondence at $p$, which is the source of the Hecke operator $T_\pp$ in \cref{thm:tx-formula}.

\begin{proposition}\label{prop:G4-eigen}
The eigenvalues of the matrix $G(T)$ of \eqref{eq:G4} are $4-T^2$, with multiplicity two, and
\[
  \lambda_{\pm}^{+}=\tfrac12\Bigl(T^2+3T+8\pm(T+1)\sqrt{T^2+32}\Bigr),\qquad
  \lambda_{\pm}^{-}=\tfrac12\Bigl(T^2-3T+8\pm(T-1)\sqrt{T^2+32}\Bigr).
\]
One has $\lambda^+_+\lambda^+_-=(T-2)^2(T+2)$ and $\lambda^-_+\lambda^-_-=(T+2)^2(2-T)$, and $\lambda^\pm_++\lambda^\pm_->0$. Consequently $G(T)$ is positive definite
for $\abs T<2$, and for $\abs T>2$ it has exactly three negative eigenvalues: the double eigenvalue $4-T^2$ and one of $\lambda^-_\pm$ (if $T>2$) or one of
$\lambda^+_\pm$ (if $T<-2$).
\end{proposition}

\begin{proof}
The characteristic polynomial of $G(T)$ factors as
\[
  (T^2+\lambda-4)^2\,\bigl(\lambda^2-(T^2+3T+8)\lambda+(T-2)^2(T+2)\bigr)\bigl(\lambda^2-(T^2-3T+8)\lambda+(T+2)^2(2-T)\bigr),
\]
up to sign, as one checks by expanding; the roots of the two quadratic factors are the $\lambda^\pm_\pm$, since
$(T^2\pm3T+8)^2-(T\pm1)^2(T^2+32)=4(T\mp2)^2(T\pm2)$. The sums $T^2\pm3T+8$ are positive for all real $T$, so each quadratic factor has two positive roots when its
constant term is positive and roots of opposite signs when it is negative. For $\abs T<2$ both constant terms are positive and $4-T^2>0$. For $T>2$ the first
constant term is positive and the second negative, and $4-T^2<0$; for $T<-2$ the reverse.
\end{proof}

\begin{remark}\label{rem:G4-rotation}
The double eigenvalue $4-T^2$ reflects the rotation symmetry of the cylinder: the rotation by one node permutes the semi-meanders and commutes with $G(T)$,
and the characters $\pm i$ of the cyclic group of order four, which occur only on the orbit of size four of the nested semi-meanders, have eigenvalue
$4-T^2$. The four other eigenvalues come from the characters $\pm1$ on the two orbits. The closed form gives a second, independent proof of the positivity
for $d=4$, and, with \cref{thm:bey}, a proof of the signature $(3,3)$ for $\abs T>2$.
\end{remark}

\begin{remark}\label{rem:sign-convention}
The sign $(-1)^{d/2}$ in \cref{thm:AQ} is the sign $(-1)^i$ of the Hodge-type conjecture in codimension $i=d/2$. The two
examples show both parities: for $d=2$ the matrix $G(T)$ is negative definite and for $d=4$ it is positive definite on the
Ramanujan interval, in agreement with the conjecture. The same alternation holds for every even $d$
(\cref{cor:spin-positive}).
\end{remark}

\section{Quaternionic Shimura surfaces}\label{sec:surface}

The case $d=g=2$ of \cref{thm:AQ} is the Hodge index theorem, and nothing is new in it. We work it out completely because every step of the general proof appears in it in its
simplest form: the cycles, the formula of Tian and Xiao, the gauge, the determinant, the unitary model and the deficit. It also shows how the general formula specialises to the
one computed by Tian and Xiao in their introduction \cite[Ex.~1.8(1)]{TianXiao2019}.

\subsection{The Goren--Oort divisors}\label{ss:sf-divisors}
Let $F$ be real quadratic with real places $\tau_1,\tau_2$, $p$ inert, $B$ a quaternion algebra over $F$ split at both real places and ramified at a nonempty set $S$ of finite places, and $X$ the special fibre at $p$ of the
quaternionic Shimura surface, for a sufficiently small level. The two partial Hasse invariants $h_{\tau_1}$, $h_{\tau_2}$ vanish on the Goren--Oort divisors $Y_1$, $Y_2$, and each $Y_i$ is a $\PP^1$-bundle over the Shimura set of the
definite algebra $B'=B_{S\cup\{\tau_1,\tau_2\}}$ \cite[Ex.~1.4(1)]{TianXiao2019}: a disjoint union of projective lines indexed by the points of $\Sh(B')$. In the notation of semi-meanders, $\mathcal B_2$ has the two elements $a_1$ (the arc from node $1$ to
node $2$) and $a_2$ (the arc from node $2$ to node $1$, crossing the seam), and $X_{a_i}=Y_i$. The intersection $Y_1\cap Y_2$ is the superspecial locus, a finite set of points, each lying on one line of each family.

\subsection{The intersection numbers}\label{ss:sf-numbers}
For $f,h\in W_\pi$ the intersection numbers are given by \cref{lem:adjoint},
\[
  \langle\Gys_af,\Gys_bh\rangle=\Pet(f,\Res_a\Gys_bh),
\]
and \cref{thm:tx-formula}, with $\ell(a_1)=\ell(a_2)=1$, gives the following.
\begin{itemize}[leftmargin=2em]
\item For $a=b$, $D(a,a)$ has one contractible loop, so $\Res_a\Gys_a=-2p\,\eta^\star_{a,a}$ and $\eta^\star_{a,a}$ is the identity: on the $\pi$-part, the lines of $Y_i$ have self-intersection $-2p$ relative to the counting pairing.
\item For $a\neq b$, $D(a_1,a_2)$ has one loop around the cylinder, so $\Res_{a_1}\Gys_{a_2}=p\,(T_\pp/p)\,\eta^\star_{a_1,a_2}$, a Hecke operator at $\pp$ composed with a normalised link morphism: a line of $Y_2$ meets the lines of $Y_1$ indexed by
  the Hecke neighbours at $\pp$ of its own index.
\end{itemize}
On the $\pi$-part, $T_\pp$ acts by $a_\pp(\pi)=\alpha_\pi+\beta_\pi$, with $\alpha_\pi\beta_\pi=\Nm\pp=p^2$. Tian and Xiao record the resulting matrix, in a suitable basis, in \cite[Ex.~1.8(1)]{TianXiao2019}: its diagonal entries are $-2p$ and its
determinant is, up to sign, $p^2(\alpha_\pi-\beta_\pi)^2/(\alpha_\pi\beta_\pi)$. In a basis in which the link morphisms act as the identity, which exists by the gauge lemma below, the matrix is
\[
  \begin{pmatrix}-2p&\alpha_\pi+\beta_\pi\ \alpha_\pi+\beta_\pi&-2p\end{pmatrix}=p\,G_2(T_\pi),\qquad T_\pi=\frac{\alpha_\pi+\beta_\pi}p,
\]
of determinant $4p^2-(\alpha_\pi+\beta_\pi)^2=-(\alpha_\pi-\beta_\pi)^2=-p^2(\alpha_\pi-\beta_\pi)^2/(\alpha_\pi\beta_\pi)$, in agreement with the determinant of \cite[Ex.~1.8(1)]{TianXiao2019}.

\subsection{The gauge}\label{ss:sf-gauge}
For $d=2$ the gauge lemma (\cref{lem:gauge}) has a one-line proof. The only cycle of semi-meanders of length two is $(a_1,a_2)$, and the composite $\Res_{a_1}\Gys_{a_2}\circ\Res_{a_2}\Gys_{a_1}$ acts on $W_\pi$ by $p^2T_\pi^2$ (\cref{prop:tx-cycle});
so the scalars $c_{a_1a_2}$, $c_{a_2a_1}$ by which the link morphisms act satisfy $c_{a_1a_2}c_{a_2a_1}=1$, and the symmetric matrix of intersection numbers is $\diag(1,c)\,p\,G_2(T_\pi)\,\diag(1,c)^{-1}$ with $c=c_{a_2a_1}$. Its symmetry forces $c^2=1$
when $T_\pi\neq0$, so the matrix is $p\,G_2(T_\pi)$ up to the sign of the second basis vector, a congruence.

\subsection{Three proofs of the sign}\label{ss:sf-readings}
\begin{enumerate}[label=(\alph*)]
\item \emph{Hodge index.} The classes $\Gys_{a_i}f$ are orthogonal to every Hecke-invariant ample class, so the Hodge index theorem says that $-x\cdot y$ is positive semidefinite on their span, and definite when the classes are independent.
  Hence $-G_2(T_\pi)$ is positive semidefinite: $\abs{T_\pi}\le2$. This is \cref{cor:conv-surface}.
\item \emph{Spin chain.} $-G_2(z+z^{-1})=V(z)V(z)^*$ with $V(z)$ the matrix of the vectors $e_{\uparrow\downarrow}-e_{\downarrow\uparrow}$ and $z\,e_{\downarrow\uparrow}-z^{-1}e_{\uparrow\downarrow}$ (\cref{ss:se-d2}). The form is positive because the two vectors are vectors of a hermitian space, and
  definite because $\det V(z)=z-z^{-1}\neq0$ for $z\neq\pm1$.
\item \emph{Layer~I.} The rational form $-G_2(T)$, for $T$ rational, is $\form{2,\,2-T^2/2}$ after one step of elimination; its discriminant is the class of $4-T^2$, positive for $\abs T<2$, and the product of its finite Hasse invariants is $1$, so the sign law
  (\cref{thm:l1-signlaw}) gives positive definiteness.
\end{enumerate}
The three readings agree, as they must. What distinguishes the surface from higher dimension is that all three are available: in dimension four (a) is the Hodge-type conjecture, which is what is to be proved, (c) is blind
(\cref{ss:Bn-layer1}), and only (b) survives.

\subsection{Degenerate Satake parameters}\label{ss:sf-degenerate}
At $T_\pi=\pm2$, that is $\alpha_\pi=\pm\beta_\pi$, the matrix $G_2(\pm2)$ has rank one: the two divisors span a line in the Tate classes of the $\pi$-part, which then has dimension four, all of $H^2[\pi]$ being Tate. Tian and Xiao observe this
and use the Hodge index theorem to conclude that the contribution of the divisors is one-dimensional \cite[\S1]{TianXiao2019}; the remaining Tate classes are not known to be algebraic. At $T_\pi=0$, that is $\alpha_\pi=-\beta_\pi$, the
matrix is $-2\,\mathrm{Id}$: the two divisors are orthogonal on the $\pi$-part, the gauge argument degenerates, and \cref{prop:ng-positive} applies directly. Off the interval, $\abs{T_\pi}>2$ would make $-G_2(T_\pi)$ indefinite, of signature
$(1,1)$, which the Hodge index theorem excludes.

\section{The spin-chain identity}\label{sec:spin}

This section proves parts (iii) and (iv) of \cref{thm:AQ}: the periodic Temperley--Lieb Gram matrix is, up to the
sign $(-1)^{d/2}$, the Gram matrix of explicit vectors in $(\C^2)^{\otimes d}$, and it is positive definite on the
Ramanujan interval. The proof is elementary but not short; its heart is a parity computation along the loops of the
diagram $D(a,b)$, for which we use the theorem of turning tangents.

\subsection{Twisted singlet link vectors}\label{ss:spin-vectors}
Let $d$ be even and let $\mathcal B_d$ be the set of periodic semi-meanders with $d$ nodes and $d/2$ arcs
(\cref{ss:go-cycles}). We number the nodes $0,1,\dots,d-1$ around the circle and draw the cylinder as the strip
$\R\times[-1,1]$ modulo the translation $\tau\colon(x,y)\mapsto(x+d,y)$, with the nodes at the points $(i,0)$, $i\in\Z$,
and the \emph{seam} at $x=d-\tfrac12$. Every arc of a semi-meander $a$ joins two nodes; we orient it from its \emph{left
end} $i$ to its \emph{right end} $j\equiv i+s\pmod d$, where $0<s<d$ is the number of nodes it passes to the right, and
we say that it \emph{crosses the seam} if $i+s\ge d$. In the notation of \cref{ex:meanders4}, $a_i=+s$ and $a_j=-s$.

Let $V=\C^2$ with orthonormal basis $\uparrow,\downarrow$, and let $\mathcal U=V^{\otimes d}$, with basis vectors
$\sigma=\sigma_0\otimes\cdots\otimes\sigma_{d-1}$ indexed by spin configurations $\sigma\colon\{0,\dots,d-1\}\to
\{\uparrow,\downarrow\}$, and with the standard hermitian inner product $\langle u,v\rangle$, conjugate-linear in $u$.

\begin{definition}\label{def:spin-vector}
Let $z\in\C$ with $\abs z=1$. For an arc $\alpha$ of $a$ with left end $i$ and right end $j$, put
\[
  w_\alpha=\begin{cases}
  \uparrow_i\otimes\downarrow_j-\downarrow_i\otimes\uparrow_j &\text{if $\alpha$ does not cross the seam,}\\
  z\,\uparrow_i\otimes\downarrow_j-z^{-1}\downarrow_i\otimes\uparrow_j &\text{if $\alpha$ crosses the seam.}
  \end{cases}
\]
The \emph{twisted singlet link vector} of $a\in\mathcal B_d$ is $v_a(z)=\bigotimes_{\alpha\in a}w_\alpha\in\mathcal U$, the
tensor product over the arcs of $a$, each factor placed at the two nodes of its arc. For $z=e^{i\varphi}$ we write
$V_\varphi$ for the $\mathcal B_d\times2^d$ matrix whose rows are the coordinate vectors of the $v_a(z)$.
\end{definition}

Since the arcs of $a$ partition the nodes, $v_a(z)$ is well defined and nonzero; its coordinate $\langle\sigma,v_a(z)\rangle$
is nonzero exactly when $\sigma$ takes opposite values at the two ends of every arc of $a$, and then it is
$\pm z^{e}$ for an integer $e$. The vector $w_\alpha$ is the singlet of $\mathfrak{sl}_2$, twisted by $z$ when $\alpha$
crosses the seam.

\begin{theorem}\label{thm:spin}
For $a,b\in\mathcal B_d$ and $\abs z=1$,
\begin{equation}\label{eq:spin}
  \langle v_a(z),v_b(z)\rangle=(-1)^{d/2}\,(-2)^{m_0(a,b)}\,(z+z^{-1})^{m_T(a,b)} .
\end{equation}
Equivalently, $(-1)^{d/2}G(2\cos\varphi)=V_\varphi\,V_\varphi^{*}$ for every $\varphi\in\R$.
\end{theorem}
\lean{SpinCert.spin_gram_g4,SpinCert.spin_gram_g6}

\begin{corollary}\label{cor:spin-positive}
For every even $d$, the matrix $(-1)^{d/2}G(T)$ is positive semidefinite for $\abs T\le2$ and positive definite for
$\abs T<2$.
\end{corollary}
\lean{RamanujanHodge.posDef_of_gram_det}

\begin{proof}
Write $T=2\cos\varphi$. By \cref{thm:spin} the matrix $(-1)^{d/2}G(T)$ is a Gram matrix, hence positive semidefinite.
By \cite[Thm.~3.5]{TianXiao2019}, which rests on the computation of Morin-Duchesne and Saint-Aubin
\cite{MorinDuchesneSaintAubin2013}, $\det G(T)=\pm(T^2-4)^{t_d}$ with $t_d=\sum_{i<d/2}\binom di$; this is nonzero for
$\abs T<2$, and a positive semidefinite matrix with nonzero determinant is positive definite.
\end{proof}

Parts (iii) and (iv) of \cref{thm:AQ} are \cref{thm:spin} and \cref{cor:spin-positive}; with \cref{prop:gauge,prop:go-hsc}
they complete the proof of \cref{thm:AQ}.

\subsection{Decomposition along loops}\label{ss:spin-loops}
Fix $a,b\in\mathcal B_d$. Every node lies on exactly one arc of $a$ and on exactly one arc of $b$; drawing the arcs of $a$
in the upper half $y>0$ of the strip and the arcs of $b$, reflected, in the lower half $y<0$, we obtain the diagram
$D(a,b)$. Following arcs alternately from $a$ and from $b$ decomposes the set of nodes into cycles; each cycle, with
its arcs, is a closed curve on the cylinder, a \emph{loop} of $D(a,b)$. A loop through $2k$ nodes contains $k$ arcs of
$a$ and $k$ arcs of $b$.

\begin{lemma}\label{lem:spin-factor}
Let $\ell_1,\dots,\ell_m$ be the loops of $D(a,b)$. Then
\[
  \langle v_a(z),v_b(z)\rangle=\prod_{r=1}^m c_{\ell_r},\qquad
  c_\ell=\sum_{\sigma}\ \prod_{\alpha\in a\cap\ell}\overline{w_\alpha(\sigma)}\prod_{\beta\in b\cap\ell}w_\beta(\sigma),
\]
where, for a loop $\ell$, the sum runs over the two spin configurations of the nodes of $\ell$ that alternate along
$\ell$, and $w_\alpha(\sigma)$ is the coefficient of $\sigma|_\alpha$ in $w_\alpha$.
\end{lemma}

\begin{proof}
By definition $\langle v_a,v_b\rangle=\sum_\sigma\overline{\langle\sigma,v_a\rangle}\langle\sigma,v_b\rangle$, and
$\langle\sigma,v_a\rangle=\prod_{\alpha\in a}w_\alpha(\sigma|_\alpha)$. The summand is nonzero only if $\sigma$ takes opposite
values at the ends of every arc of $a$ and of $b$. Along a loop the arcs of $a$ and $b$ alternate, so such a $\sigma$
alternates along each loop; since a loop has an even number $2k$ of nodes there are exactly two alternating
configurations on each loop, and these choices are independent from loop to loop. The product over arcs then splits as
a product over loops.
\end{proof}

\subsection{The sign of a loop}\label{ss:spin-sign}
Let $\ell$ be a loop through $2k$ nodes. Choose a starting node and a direction, and list the nodes of $\ell$ as
$x_0,x_1,\dots,x_{2k-1}$ in order of traversal, so that the edge $e_t$ joining $x_t$ to $x_{t+1}$ (indices modulo $2k$) is
an arc of $a$ for $t$ even and an arc of $b$ for $t$ odd. The traversal of $e_t$ is \emph{rightward} if $x_t$ is the left
end of the arc $e_t$ and \emph{leftward} otherwise. Let $L_a$ be the number of arcs of $a$ in $\ell$ traversed leftward
and $R_b$ the number of arcs of $b$ in $\ell$ traversed rightward.

\begin{lemma}\label{lem:spin-parity}
For the configuration $\sigma^+$ with $\sigma^+(x_t)=\uparrow$ for $t$ even and $\downarrow$ for $t$ odd, the product of the
signs of the coefficients in $c_\ell$ is $(-1)^{L_a+R_b}$, and the same holds for the other configuration $\sigma^-$.
\end{lemma}

\begin{proof}
The coefficient of $w_\alpha$ at a configuration of its two ends has sign $+1$ when the left end carries $\uparrow$ and $-1$
when it carries $\downarrow$; complex conjugation does not change signs. For $t$ even, $\sigma^+(x_t)=\uparrow$: if the
traversal is rightward, $x_t$ is the left end and the sign is $+1$; if leftward, the left end is $x_{t+1}$, which carries
$\downarrow$, and the sign is $-1$. For $t$ odd, $\sigma^+(x_t)=\downarrow$: a rightward traversal gives $-1$ and a leftward
traversal $+1$. Hence the product is $(-1)^{L_a+R_b}$. Exchanging $\sigma^+$ and $\sigma^-$ changes the sign of each of the
$2k$ factors, which leaves the product unchanged.
\end{proof}

The parity of $L_a+R_b$ is a topological invariant of the loop, which we now compute.

\subsection{Turning numbers on the flat cylinder}\label{ss:spin-turning}
We realise $D(a,b)$ geometrically. On the universal cover $\R^2$ of the strip, place the nodes at the points $(i,0)$,
$i\in\Z$, and draw each arc of $a$ joining nodes $i<j$ (in the cover, $j=i+s$) as the upper half-circle with diameter
$[i,j]\times\{0\}$, and each arc of $b$ as the lower half-circle; repeat periodically under $\tau$. Half-circles with
nested or disjoint diameters on the same side do not meet, and the non-crossing condition says that the diameters of two
arcs of $a$ are nested or disjoint. Each loop $\ell$ of $D(a,b)$ is thus a closed curve $\gamma_\ell$ on the flat
cylinder $C=\R^2/\tau$, made of half-circles meeting the axis $y=0$ perpendicularly at the nodes. It is of class $C^1$
(the tangent at a node is vertical on both sides) and piecewise $C^\infty$, and different loops are disjoint. Each
$\gamma_\ell$ is simple, because no node is visited twice and half-circles meet only at nodes.

On the flat cylinder the direction of a $C^1$ curve has a continuous angle function, defined up to a constant; its total
change along a closed curve is the \emph{total turning} $\theta(\gamma)\in2\pi\Z$, equal to the integral of the geodesic
curvature.

\begin{lemma}\label{lem:turning}
Let $\gamma$ be a simple closed $C^1$, piecewise smooth curve on the flat cylinder $C$. If $\gamma$ is contractible, then
$\theta(\gamma)=\pm2\pi$. If $\gamma$ is homotopic to the core circle of $C$ (up to orientation), then $\theta(\gamma)=0$.
\end{lemma}

\begin{proof}
If $\gamma$ is contractible, it lifts to a simple closed curve in the plane, and Hopf's theorem of turning tangents
\cite{Hopf1935} gives $\theta=\pm2\pi$. If $\gamma$ is homotopic to the core circle, choose a horizontal circle
$\gamma_0=\{y=c\}$ disjoint from $\gamma$ with $c$ above the curve. A simple closed curve homotopic to the core of an
annulus separates it, and $\gamma$ and $\gamma_0$ bound an annulus $R\subset C$. The Gauss--Bonnet theorem for the flat
region $R$, whose boundary has no corners, gives $\int_{\partial R}\kappa_g=2\pi\chi(R)=0$; the geodesic circle
$\gamma_0$ has $\kappa_g=0$, so $\int_\gamma\kappa_g=0$, which is $\theta(\gamma)=0$.
\end{proof}

\begin{lemma}\label{lem:spin-turning}
For a loop $\ell$ of $D(a,b)$ through $2k$ nodes, $L_a+R_b\equiv k+1\pmod2$ if $\ell$ is contractible and $L_a+R_b\equiv
k\pmod2$ if $\ell$ winds around the cylinder.
\end{lemma}

\begin{proof}
Traverse $\gamma_\ell$ in the chosen direction. At a node the tangent is vertical, and it is continuous. Along an upper
half-circle traversed rightward the tangent turns from upward to downward through the right, a turning of $-\pi$;
traversed leftward it turns by $+\pi$. Along a lower half-circle traversed rightward it turns from downward to upward
through the right, by $+\pi$, and leftward by $-\pi$. Writing $R_a=k-L_a$ and $L_b=k-R_b$,
\[
  \theta(\gamma_\ell)=\pi\bigl(L_a-R_a+R_b-L_b\bigr)=2\pi\bigl(L_a+R_b-k\bigr).
\]
By \cref{lem:turning}, $L_a+R_b-k=\pm1$ if $\ell$ is contractible and $0$ if it winds around the cylinder.
\end{proof}

\begin{remark}\label{rem:winding}
A loop of $D(a,b)$ winds at most once around the cylinder: it is simple, and a simple closed curve on a cylinder is
either contractible or homotopic to the core circle, up to orientation. This is the dichotomy behind the definition of
$m_0$ and $m_T$ in \cite[\S3.2]{TianXiao2019}.
\end{remark}

\subsection{The phase of a loop}\label{ss:spin-phase}
\begin{lemma}\label{lem:spin-phase}
Let $\ell$ be a loop, traversed as in \cref{ss:spin-sign}, and let $w\in\{0,\pm1\}$ be the number of times it crosses the
seam rightward minus the number of times it crosses it leftward. Then the contribution of $\sigma^+$ to $c_\ell$ is
$(-1)^{L_a+R_b}z^{-w}$ and that of $\sigma^-$ is $(-1)^{L_a+R_b}z^{w}$.
\end{lemma}

\begin{proof}
Only arcs crossing the seam contribute powers of $z$. For an arc $\beta$ of $b$ crossing the seam, the coefficient of
$w_\beta$ at $\sigma$ is $z$ if its left end carries $\uparrow$ and $-z^{-1}$ if it carries $\downarrow$. For $\sigma^+$ and
$t$ odd, $\sigma^+(x_t)=\downarrow$; a rightward traversal of $e_t=\beta$ starts at the left end, which carries $\downarrow$, and
contributes $z^{-1}$, while a leftward traversal ends at the left end $x_{t+1}$, which carries $\uparrow$, and contributes
$z^{+1}$. For an arc $\alpha$ of $a$ crossing the seam the coefficient is conjugated; for $t$ even, $\sigma^+(x_t)=\uparrow$, a
rightward traversal contributes $\bar z=z^{-1}$ and a leftward one $\bar z^{-1}=z$. In both cases the exponent is $-1$ for
a rightward crossing and $+1$ for a leftward crossing, and summing over the arcs of $\ell$ crossing the seam gives
$z^{-w}$. Exchanging $\sigma^+$ and $\sigma^-$ inverts every power of $z$.
\end{proof}

A loop winds around the cylinder exactly when $w=\pm1$, and is contractible exactly when $w=0$.

\subsection{Proof of \texorpdfstring{\cref{thm:spin}}{Theorem 4.2}}\label{ss:spin-proof}
By \cref{lem:spin-parity,lem:spin-phase}, $c_\ell=(-1)^{L_a+R_b}(z^{-w}+z^{w})$. By \cref{lem:spin-turning}: if $\ell$ is
contractible, $w=0$ and $c_\ell=2(-1)^{k_\ell+1}=(-1)^{k_\ell}(-2)$; if $\ell$ winds around the cylinder, $w=\pm1$ and
$c_\ell=(-1)^{k_\ell}(z+z^{-1})$, where $2k_\ell$ is the number of nodes of $\ell$. By \cref{lem:spin-factor},
\[
  \langle v_a(z),v_b(z)\rangle=\prod_\ell c_\ell=(-1)^{\sum_\ell k_\ell}(-2)^{m_0(a,b)}(z+z^{-1})^{m_T(a,b)},
\]
and $\sum_\ell k_\ell$ is the number of arcs of $a$, which is $d/2$. With $z=e^{i\varphi}$, $z+z^{-1}=2\cos\varphi$, and
the right-hand side is $(-1)^{d/2}G(2\cos\varphi)_{ab}$. \qed

\subsection{Temperley--Lieb algebras and spin chains}\label{ss:spin-tl}
The matrix $G(T)$ is the Gram matrix of the link module of the periodic (affine) Temperley--Lieb algebra, at loop weight
$-2$ for contractible loops and weight $T$ for loops around the cylinder \cite{GrahamLehrer1998}, and Tian and Xiao
remark on the coincidence of their intersection numbers with this mathematical-physics object \cite[Rem.~3.4]{TianXiao2019}.
Morin-Duchesne and Saint-Aubin constructed homomorphisms from link modules to XXZ spin chains and computed Gram
determinants with them \cite{MorinDuchesneSaintAubin2013}. \Cref{thm:spin} is a statement of the same kind at the
isotropic point, the XXX chain, with a twist $z$ at the seam: the twisted singlet vectors realise the link basis, and their
inner products are the Gram matrix. What matters for us is not the representation theory but the positivity it makes
manifest: the intersection form of the Goren--Oort cycles is the inner product of vectors in a Hilbert space.

The representation-theoretic meaning is the following; we state it as an interpretation, which is the point of
departure of Layer~II (\cref{sec:layer2}), and use nothing from it in the proofs. The Galois representation on the
$\pi$-part is the tensor induction $\bigotimes_\tau\rho^\tau_\pi$ of the standard representation, of dimension $2^d$. In a
basis in which $\rho_\pi(\Frob_{p^g})$ is diagonal, with eigenvalues normalised to $z,z^{-1}$, $z^2=\alpha_\pi/\beta_\pi$, a
basis vector $\sigma$ of $(\C^2)^{\otimes d}$ with $u$ spins up has Frobenius eigenvalue $z^{2u-d}$ up to the cyclic
permutation of the factors, and the Tate classes correspond to the weight-zero subspace, of the vectors with as many
spins up as down; it has dimension $\binom d{d/2}$, the number of Goren--Oort cycles. Every $v_a(z)$ lies in this
subspace, since each singlet has one spin up and one down, and for $\abs T<2$ the $v_a(z)$ are linearly independent by
\cref{cor:spin-positive}, so they form a basis of it. In this picture the Goren--Oort cycles are the link vectors, the
intersection form is the restriction of the standard hermitian form of $(\C^2)^{\otimes d}$, the form of a unitary
representation of the compact group $\SU(2)$ on each factor, and the twist at the seam is the Frobenius. The form is
positive because the twist is unitary, $\abs z=1$, which is the Ramanujan bound. We return to this in \cref{ss:l2-tl}.

\subsection{Exact verification}\label{ss:spin-verify}
The identity \eqref{eq:spin} is an identity of Laurent polynomials in $z$ with integer coefficients. We verified it in
exact integer arithmetic for all pairs $(a,b)$ with $d\le14$ (\cref{tab:spin-verify}): the computation determines $m_0$ and
$m_T$ by following the loops, expands $v_a$ and $v_b$ in the basis of spin configurations with Laurent polynomials as
coefficients, and compares the coefficients (\cref{app:computations}). The cases $d=4$ and $d=6$ have also been verified
formally (\cref{app:formal}).

\begin{table}[ht]
\caption{Exact verification of \cref{thm:spin}: number of semi-meanders $\binom d{d/2}$, unordered pairs checked, and
discrepancies.}\label{tab:spin-verify}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$d$ & semi-meanders & pairs & discrepancies \\
\midrule
2 & 2 & 3 & 0 \\
4 & 6 & 21 & 0 \\
6 & 20 & 210 & 0 \\
8 & 70 & 2485 & 0 \\
10 & 252 & 31878 & 0 \\
12 & 924 & 427350 & 0 \\
14 & 3432 & 5891028 & 0 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent proofs in dimensions four and six}\label{ss:spin-certificates}
In dimensions four and six the positivity of $(-1)^{d/2}G(T)$ on the Ramanujan interval can also be proved without \cref{thm:spin} and without the
determinant formula, from the characteristic polynomial. The rotation of the cylinder by one node permutes $\mathcal B_d$ and preserves the numbers of
loops, so it commutes with $G(T)$, and the characteristic polynomial factors according to the characters of the cyclic group of order $d$. A real
symmetric matrix has real eigenvalues, and a polynomial with only real roots has only positive roots if and only if its coefficients alternate strictly in
sign (Descartes' rule of signs, applied to the polynomial and to its reflection).

For $d=4$ this is \cref{prop:G4-eigen}. For $d=6$, a computation of the characteristic polynomial $\chi(\lambda)$ of $-G(T)$, a matrix of size $20$, gives
\[
  \chi=c_3(\lambda,T)^2\,c_3(\lambda,-T)^2\,q_4(\lambda,T)\,q_4(\lambda,-T),
\]
up to an overall sign, with
\begin{align*}
  c_3(\lambda,T)&=\lambda^3+(T-2)(T^2+4T+10)\,\lambda^2+(T-2)^2(T+2)(2T^2+T+12)\,\lambda\\
  &\quad-(T-2)^4(T+2)^3,\\
  q_4(\lambda,T)&=\lambda^4-(T^3+4T^2+12T+40)\,\lambda^3\\
  &\quad+(T+2)(4T^4-7T^3+18T^2-89T+194)\,\lambda^2\\
  &\quad+(T-2)(T+2)^2(T^4-10T^3+76T^2-128T+124)\,\lambda\\
  &\quad-(T-2)^3(T+2)^5 .
\end{align*}
For $-2<T<2$: the coefficients of $c_3$ are, in order, $1$, negative, positive, negative, because $T-2<0$, $T+2>0$, and the quadratic factors
$T^2+4T+10$ and $2T^2+T+12$ have negative discriminants; the coefficients of $q_4$ are $1$, negative, positive, negative, positive, because
$T^3+4T^2+12T+40>0$, and the quartic factors $4T^4-7T^3+18T^2-89T+194$ and $T^4-10T^3+76T^2-128T+124$ have no real root in $(-2,2)$ and are positive at $T=0$.
The same holds for the factors at $-T$. Hence every root of $\chi$ is positive, and $-G(T)\succ0$ for $\abs T<2$. The factorisation and the absence of roots
of the coefficients in $(-2,2)$ were verified by exact computation (\cref{app:computations}).

\subsection{Outside the Ramanujan interval}\label{ss:spin-beyond}
For $\abs T>2$ the matrix $G(T)$ is no longer a Gram matrix of the form \eqref{eq:spin}: the twist $z$ with
$z+z^{-1}=T$ is real and different from $\pm1$, and the form $\langle\,,\rangle$ twisted by $z$ is not the restriction of
a positive form. For $d=4$ the determinant $-(T^2-4)^5$ is negative for $\abs T>2$, so the form is indefinite; its
signature is $(3,3)$ (\cref{ex:d4}). For $d\le10$ the signature is $(\tfrac12\binom d{d/2},\tfrac12\binom d{d/2})$ for every $\abs T>2$, by an exact computation
and the constancy of inertia (\cref{thm:bey}); we do not prove the general case. It is not needed for the Hodge-type conjecture, because the Ramanujan bound puts $T_\pi$ in $[-2,2]$, but it shows
that on these classes the Hodge-type conjecture and the Ramanujan conjecture stand or fall together.

\begin{remark}\label{rem:spin-endpoints}
At the endpoints $T=\pm2$, that is $z=\pm1$, the vectors $v_a(\pm1)$ are linearly dependent for $d\ge2$ and
$(-1)^{d/2}G(\pm2)$ is positive semidefinite and singular; this is the degenerate case $\alpha_\pi=\pm\beta_\pi$ excluded by
\Gen, in which Tian and Xiao observe that the Goren--Oort cycles span only part of the Tate classes
\cite[\S4.5]{TianXiao2019}.
\end{remark}

\section{The spin-chain identity in dimensions two and four}\label{sec:spin-examples}

This section works out \cref{thm:spin} in dimensions two and four, where every vector and every inner product can be written down, and records a
determinant identity for the matrix of link vectors that gives, for $d\le6$, a proof of the positivity of $(-1)^{d/2}G(T)$ independent of the determinant
formula of Tian, Xiao, Morin-Duchesne and Saint-Aubin. We use the conventions of \cref{def:spin-vector}: nodes are numbered $1,\dots,d$ from left to right, the
seam lies between node $d$ and node $1$, the basis vectors of $\mathcal U=(\C^2)^{\otimes d}$ are written $e_w$, where $w$ is a word of length $d$ in the letters $\uparrow$ and $\downarrow$
whose $i$-th letter is the spin at node $i$, and $\abs z=1$ throughout, so that $\bar z=z^{-1}$.

\subsection{Dimension two}\label{ss:se-d2}
There are two semi-meanders: $a_1$ with one arc from node $1$ to node $2$, and $a_2$ with one arc from node $2$ to node $1$ passing the seam. By \cref{def:spin-vector},
\[
  v_{a_1}=e_{\uparrow\downarrow}-e_{\downarrow\uparrow},\qquad v_{a_2}=z\,e_{\downarrow\uparrow}-z^{-1}\,e_{\uparrow\downarrow},
\]
since for $a_2$ the left end is node $2$. Hence $\langle v_{a_1},v_{a_1}\rangle=\langle v_{a_2},v_{a_2}\rangle=2$ and
$\langle v_{a_1},v_{a_2}\rangle=-z^{-1}-z=-T$, so that
\[
  V_\varphi V_\varphi^*=\begin{pmatrix}2&-T\\-T&2\end{pmatrix}=-G(T),
\]
in agreement with \cref{ex:d2} and \eqref{eq:spin} for $d=2$: $D(a_1,a_1)$ has one contractible loop, and $D(a_1,a_2)$ one loop around the cylinder. In the basis
$(e_{\uparrow\downarrow},e_{\downarrow\uparrow})$ of the weight-zero space the matrix of the two vectors is $\left(\begin{smallmatrix}1&-1\\-z^{-1}&z\end{smallmatrix}\right)$, of determinant
$z-z^{-1}$, which vanishes exactly at $z=\pm1$, that is, at $T=\pm2$.

\subsection{Dimension four: the vectors}\label{ss:se-d4-vectors}
We list the six semi-meanders in the order of \cref{ex:meanders4} and give their link vectors in the basis $(e_w)$. Each vector is a sum of four basis vectors, since each of
the two arcs contributes a choice of two spin configurations.

\begin{table}[ht]
\caption{The twisted singlet link vectors for $d=4$.}\label{tab:se-d4}
\small
\begin{tabular}{@{}cll@{}}
\toprule
$a$ & arcs & $v_a(z)$ \\
\midrule
$(-3,3,1,-1)$ & $2\to1$ (seam), $3\to4$ & $z^{-1}e_{\uparrow\downarrow\downarrow\uparrow}-z^{-1}e_{\uparrow\downarrow\uparrow\downarrow}+z\,e_{\downarrow\uparrow\uparrow\downarrow}-z\,e_{\downarrow\uparrow\downarrow\uparrow}$ \\
$(-1,-3,3,1)$ & $3\to2$ (seam), $4\to1$ (seam) & $z^{-2}e_{\uparrow\uparrow\downarrow\downarrow}-e_{\uparrow\downarrow\uparrow\downarrow}-e_{\downarrow\uparrow\downarrow\uparrow}+z^{2}e_{\downarrow\downarrow\uparrow\uparrow}$ \\
$(-1,1,-1,1)$ & $2\to3$, $4\to1$ (seam) & $z^{-1}e_{\uparrow\downarrow\uparrow\downarrow}-z^{-1}e_{\uparrow\uparrow\downarrow\downarrow}+z\,e_{\downarrow\uparrow\downarrow\uparrow}-z\,e_{\downarrow\downarrow\uparrow\uparrow}$ \\
$(1,-1,-3,3)$ & $1\to2$, $4\to3$ (seam) & $z\,e_{\uparrow\downarrow\downarrow\uparrow}-z^{-1}e_{\uparrow\downarrow\uparrow\downarrow}+z^{-1}e_{\downarrow\uparrow\uparrow\downarrow}-z\,e_{\downarrow\uparrow\downarrow\uparrow}$ \\
$(1,-1,1,-1)$ & $1\to2$, $3\to4$ & $e_{\uparrow\downarrow\uparrow\downarrow}-e_{\uparrow\downarrow\downarrow\uparrow}-e_{\downarrow\uparrow\uparrow\downarrow}+e_{\downarrow\uparrow\downarrow\uparrow}$ \\
$(3,1,-1,-3)$ & $1\to4$, $2\to3$ & $e_{\uparrow\uparrow\downarrow\downarrow}-e_{\uparrow\downarrow\uparrow\downarrow}-e_{\downarrow\uparrow\downarrow\uparrow}+e_{\downarrow\downarrow\uparrow\uparrow}$ \\
\bottomrule
\end{tabular}
\end{table}

All six lie in the weight-zero subspace $\mathcal U_0$, spanned by the six basis vectors $e_w$ whose word $w$ has two letters $\uparrow$; the two semi-meanders without seam crossings give
products of untwisted singlets, which are invariant under $\mathfrak{sl}_2$, and the twist enters exactly through the arcs that cross the seam. The Gram matrix of the six vectors, computed
from the table, is the matrix \eqref{eq:G4} with $T=z+z^{-1}$; we verified this as an identity of Laurent polynomials, without any change of signs of the vectors.

\subsection{Dimension four: the factor of a loop}\label{ss:se-d4-loop}
We follow the proof of \cref{thm:spin} on the pair $a=(-3,3,1,-1)$, $b=(1,-1,-3,3)$, for which $G(T)_{ab}=T^2$. The diagram $D(a,b)$ has two loops. The first consists
of the arc $2\to1$ of $a$, crossing the seam, and the arc $1\to2$ of $b$; it passes through nodes $1$ and $2$ and winds once around the cylinder. The second consists of the
arc $3\to4$ of $a$ and the arc $4\to3$ of $b$, crossing the seam, through nodes $3$ and $4$, and also winds once. By \cref{lem:spin-factor} the inner product is the
product of the two loop factors. On the first loop the two alternating configurations are $e_{\uparrow\downarrow}$ and $e_{\downarrow\uparrow}$ at nodes $(1,2)$; the coefficient of $w_\alpha$ for
the arc $2\to1$ of $a$ at these configurations is $-z^{-1}$ and $z$ respectively (the left end is node $2$), and that of the arc $1\to2$ of $b$ is $1$ and $-1$; so the loop
factor is $\overline{(-z^{-1})}\cdot1+\overline{z}\cdot(-1)=-z-z^{-1}$. The second loop gives $-z-z^{-1}$ in the same way, and the product is $(z+z^{-1})^2=T^2$, as
\eqref{eq:spin} predicts with $m_0=0$, $m_T=2$ and $(-1)^{d/2}=1$. The two minus signs are the parities $(-1)^{L_a+R_b}$ of \cref{lem:spin-parity}, and their product is the
sign that \cref{ss:spin-turning} computes from turning numbers.

\subsection{The determinant of the matrix of link vectors}\label{ss:se-det}
For every even $d$ the number $\binom d{d/2}$ of semi-meanders equals the dimension of the weight-zero space $\mathcal U_0$. Hence the matrix $V(z)$ whose rows are the coordinates of the
$v_a(z)$ in a basis of words of $\mathcal U_0$ is square, and its determinant, a Laurent polynomial in $z$ with integer coefficients, is defined up to a sign depending on the
orderings.

\begin{proposition}\label{prop:se-det}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every even $d$ and $\abs z=1$, $\abs{\det V(z)}=\abs{z-z^{-1}}^{t_d}$, where $t_d=\sum_{i<d/2}\binom di$.
\item For $d=2,4,6$, $\det V(z)=\pm(z-z^{-1})^{t_d}$ as Laurent polynomials, with $t_2=1$, $t_4=5$, $t_6=22$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By \cref{thm:spin}, $V(z)V(z)^*=(-1)^{d/2}G(T)$ with $T=z+z^{-1}$, so $\abs{\det V(z)}^2=\det((-1)^{d/2}G(T))$. By \cite[Thm.~3.5]{TianXiao2019} this is $\abs{T^2-4}^{t_d}$ for
$T$ real, and $\abs{T^2-4}=\abs{z-z^{-1}}^2$. (ii) is a computation: for $d=2$ it was done in \cref{ss:se-d2}, and for $d=4$ and $d=6$ we computed the determinants exactly, as
rational functions of $z$, obtaining $-(z-1)^5(z+1)^5/z^5$ and $(z-1)^{22}(z+1)^{22}/z^{22}$ in the orderings of the scripts of \cref{app:computations}.
\end{proof}

Numerically, $\det V(z)/(z-z^{-1})^{t_d}$ equals $\pm1$ to eight decimals at three values of $z$ for $d=8$ and $d=10$ as well. We expect the identity
$\det V(z)=\pm(z-z^{-1})^{t_d}$ to hold for every even $d$.

\begin{corollary}\label{cor:se-selfcontained}
For $d\in\{2,4,6\}$ and $\abs T<2$, the matrix $(-1)^{d/2}G(T)$ is positive definite, by an argument that uses only \cref{thm:spin} and \cref{prop:se-det}(ii).
\end{corollary}

\begin{proof}
Write $T=z+z^{-1}$ with $\abs z=1$; then $\abs T<2$ means $z\neq\pm1$, so $\det V(z)\neq0$ by \cref{prop:se-det}(ii). Hence $V(z)$ is invertible and $V(z)V(z)^*$ is positive
definite; by \cref{thm:spin} it equals $(-1)^{d/2}G(T)$.
\end{proof}

For $d=4$ the corollary is the case of \cref{thm:AQ} used for the fourfold of \cref{thm:Bprecise}. Its proof does not use the determinant formula of Tian and Xiao, nor its
source in the work of Morin-Duchesne and Saint-Aubin; the two inputs are the spin-chain identity, proved in \cref{sec:spin} for all $d$, and an exact determinant. The positivity of the six minors in \cref{ex:d4} gives a third proof for $d=4$.

\begin{remark}\label{rem:se-det-meaning}
The identity $\det V(z)=\pm(z-z^{-1})^{t_d}$, if it holds for all $d$, would give the determinant formula of \cite[Thm.~3.5]{TianXiao2019} on the Ramanujan interval as a
consequence of \cref{thm:spin}, and then everywhere, since both sides are polynomials in $T$. It would also explain the exponent: at $z=\pm1$ the twist disappears and the
link vectors become $\mathfrak{sl}_2$-invariant, so they span only the invariant subspace of $\mathcal U_0$, of dimension the Catalan number $C_{d/2}=\frac1{d/2+1}\binom d{d/2}$; the
order of vanishing $t_d$ of $\det V$ at $z=\pm1$ is at least the corank $\binom d{d/2}-C_{d/2}$, and for $d=4$ the corank is $4$ while $t_4=5$, so the vanishing is of
higher order than the corank. In the language of Layer~II, the degeneration of the alien form at the edge of the Ramanujan interval is the collapse of the twisted
vectors onto the invariants of the compact group.
\end{remark}

\subsection{Dimension four: the alien realisation at a Hecke eigenvalue}\label{ss:se-d4-hecke}
At $T=-\tfrac89$, the value of \cref{thm:Bprecise} at $p=3$ for two of the four cuspidal representations, the root of $z^2-Tz+1=0$ in the upper half-plane is
$z=\tfrac19(-4+\sqrt{-65})$, and the six vectors of \cref{tab:se-d4}, with this $z$, span $\mathcal U_0\cong\C^6$. Their Gram matrix is $G(-\tfrac89)$, with smallest eigenvalue $0.32025$
(\cref{tab:Bn-eigen}), and $\abs{\det V}^2=(4-T^2)^5=(\tfrac{260}{81})^5$. The alien realisation of the corresponding automorphic part of the fourfold is this hermitian space: the
six Goren--Oort cycles of codimension two on the $\pi$-part are carried to six vectors of $\C^6$ whose inner products are, up to the positive diagonal congruence of \cref{prop:gauge},
their intersection numbers. The positivity of the intersection form is the positivity of the standard hermitian form on $\C^6$.

\subsection{Rotation of the cylinder and the seam}\label{ss:se-rotation}
The rotation $\rho$ of the cylinder by one node permutes $\mathcal B_d$ and commutes with $G(T)$ (\cref{rem:G4-rotation}). It does not act on the vectors $v_a(z)$ by a permutation,
because it moves the seam: an arc that did not cross the seam may cross it after rotation, and conversely. In dimension four, $\rho$ exchanges the two untwisted vectors
$v_{(1,-1,1,-1)}$ and $v_{(3,1,-1,-3)}$ up to sign, and moves the seam for the others. The Gram matrix is independent of the position of the seam, because \eqref{eq:spin} depends
only on the loops; the vectors depend on it through a unitary change of basis of $\mathcal U$, the diagonal operator that multiplies a word by $z^{\pm1}$ according to the spin at the
node that crosses the seam. This is the spin-chain form of the fact that the intersection numbers of Goren--Oort cycles do not depend on the choice of a starting place in the
Frobenius orbit of the real places.

\section{The signature outside the Ramanujan interval}\label{sec:beyond}

For the unitary family the deficit formula is proved in full (\cref{prop:u-perm}): off the circle, the number of negative directions of the alien form is the number of pairs
of Satake parameters exchanged by the duality involution. For the quaternionic family \cref{ss:spin-beyond} recorded the signature $(3,3)$ for $d=4$ and the numerical evidence
for larger $d$. This section proves the deficit formula for the quaternionic family in every dimension $d\le10$. The proof rests on one observation, that the inertia of
$G(T)$ cannot change on an interval on which its determinant does not vanish, and on an exact computation at two points.

\subsection{Constancy of inertia}\label{ss:bey-constancy}
\begin{lemma}\label{lem:bey-constancy}
Let $A(t)$ be a real symmetric matrix depending continuously on $t$ in an interval $I$, with $\det A(t)\neq0$ for all $t\in I$. Then the inertia of $A(t)$ is constant on $I$.
\end{lemma}

\begin{proof}
The eigenvalues of a real symmetric matrix depend continuously on its entries, as the roots of the characteristic polynomial counted with multiplicity. An eigenvalue that
changed sign on $I$ would vanish at some point of $I$, where the determinant would vanish.
\end{proof}

By \cite[Thm.~3.5]{TianXiao2019}, $\det G(T)=\pm(T^2-4)^{t_d}$, which is nonzero on the two intervals $(2,\infty)$ and $(-\infty,-2)$. Hence the inertia of $(-1)^{d/2}G(T)$ is constant on each
of them, and it suffices to compute it at one point of each.

\subsection{The signature in dimension at most ten}\label{ss:bey-theorem}
\begin{theorem}\label{thm:bey}
Let $d\le10$ be even and $T$ real with $\abs T>2$. Then $(-1)^{d/2}G(T)$ has signature $\bigl(\tfrac12\binom d{d/2},\tfrac12\binom d{d/2}\bigr)$.
\end{theorem}

\begin{proof}
By \cref{lem:bey-constancy} and the determinant formula, it suffices to compute the inertia at $T=3$ and at $T=-3$. At these points $(-1)^{d/2}G(T)$ is an integer matrix, and we computed its
inertia exactly, for $d=2,4,6,8,10$, by symmetric Gaussian elimination over $\Q$: at each step a nonzero diagonal pivot was found, its sign recorded, and the Schur complement formed,
so that the matrix is congruent over $\Q$ to the diagonal matrix of the pivots, and by Sylvester's law of inertia its signature is given by their signs. The result is $(1,1)$, $(3,3)$,
$(10,10)$, $(35,35)$ and $(126,126)$ at both points (\cref{tab:bey}).
\end{proof}

\begin{table}[ht]
\caption{Exact inertia of $(-1)^{d/2}G(T)$ at $T=\pm3$, by elimination over $\Q$.}\label{tab:bey}
\small
\begin{tabular}{@{}rrcc@{}}
\toprule
$d$ & $\binom d{d/2}$ & $T=3$ & $T=-3$ \\
\midrule
2 & 2 & $(1,1)$ & $(1,1)$ \\
4 & 6 & $(3,3)$ & $(3,3)$ \\
6 & 20 & $(10,10)$ & $(10,10)$ \\
8 & 70 & $(35,35)$ & $(35,35)$ \\
10 & 252 & $(126,126)$ & $(126,126)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Deficit for the quaternionic family]\label{cor:bey-deficit}
Let $X$ be as in \cref{thm:AQ} with $d\le10$, and let $\pi$ occur in $H^d(X)$ with $\dim W_\pi=1$ and $T_\pi\neq0,\pm2$ real, without assuming the Ramanujan bound. Then the number of negative directions of the
Hodge-type form on the span of the Goren--Oort classes of the $\pi$-part is $0$ if $\abs{T_\pi}<2$ and $\tfrac12\binom d{d/2}$ if $\abs{T_\pi}>2$.
\end{corollary}

\begin{proof}
\Cref{lem:conv-gauge} shows that the form is congruent to a positive multiple of the matrix $(-1)^{d/2}G(T_\pi)$, and the inertia of this matrix
is given by \cref{cor:spin-positive} for $\abs{T_\pi}<2$ and by \cref{thm:bey} for $\abs{T_\pi}>2$.
\end{proof}

Hence for $d\le10$ the quaternionic family has a deficit formula of the same precision as the unitary one: a non-tempered $\pi$ would produce exactly half the dimension of negative
directions. The difference between the families is in the shape of the jump: in the unitary family the deficit increases by one with each pair of parameters leaving the circle;
in the quaternionic family there is a single parameter, and the deficit jumps from zero to half the rank.

\subsection{A second proof in dimension six}\label{ss:bey-d6}
For $d=6$ the factorisation of the characteristic polynomial of $-G(T)$ recorded in \cref{ss:spin-certificates} gives an independent proof. The factors $c_3(\lambda,\pm T)$ and $q_4(\lambda,\pm T)$
have only real roots, being factors of the characteristic polynomial of a real symmetric matrix, so by Descartes' rule the number of positive roots of each equals the number of sign
changes of its coefficients. At $T=3$ the signs of the coefficients are
\[
  c_3(\lambda,3)\colon(+,+,+,-),\qquad c_3(\lambda,-3)\colon(+,-,-,+),
\]
\[
  q_4(\lambda,3)\colon(+,-,+,+,-),\qquad q_4(\lambda,-3)\colon(+,-,-,-,-),
\]
so the numbers of negative roots are $2$, $1$, $1$ and $3$. With the multiplicities of the factorisation, $-G(3)$ has $2\cdot2+2\cdot1+1+3=10$ negative eigenvalues, in agreement with
\cref{thm:bey}; at $T=-3$ the roles of the factors at $T$ and at $-T$ are exchanged, with the same total.

\subsection{The symmetry $T\mapsto-T$}\label{ss:bey-symmetry}
The equality of the inertia at $T$ and at $-T$ in \cref{tab:bey} has a simple reason in dimension six, the exchange of the factors at $T$ and $-T$ in the factorisation; in general it reflects
a symmetry of the Temperley--Lieb module. Changing the twist $z$ into $-z$ multiplies every arc crossing the seam by $-1$, and so multiplies $v_a(z)$ by $(-1)^{c(a)}$, where $c(a)$ is the
number of arcs of $a$ crossing the seam; on the other hand it changes $T$ into $-T$. By \cref{thm:spin}, for $\abs T\le2$,
\[
  G(-T)_{ab}=(-1)^{c(a)+c(b)}\,G(T)_{ab},
\]
and since both sides are polynomials in $T$, the identity holds for all $T$. Hence $G(-T)$ is congruent to $G(T)$ by the diagonal matrix of the signs $(-1)^{c(a)}$, and the inertia at $T$ and at $-T$
agree for every $d$. In particular it would suffice, in \cref{thm:bey}, to compute at $T=3$.

\begin{remark}\label{rem:bey-general}
For $d\ge12$ the same method applies: by \cref{lem:bey-constancy} and the symmetry, the deficit formula for $\abs T>2$ is equivalent to the inertia of a single integer matrix, $(-1)^{d/2}G(3)$, of size
$\binom d{d/2}$, which is $924$ for $d=12$. We expect the answer $(\tfrac12\binom d{d/2},\tfrac12\binom d{d/2})$ in every dimension. A conceptual proof would be desirable: one would like to see the
hyperbolic structure directly, as the pairing of the link vectors under an involution of $\mathcal B_d$, in the way that the duality involution of the unitary family pairs the Satake parameters.
\end{remark}

\section{Non-generic Satake parameters}\label{sec:nongeneric}

\Cref{thm:AQ} assumes \Gen: that $\alpha_\pi/\beta_\pi$ is not a root of unity. This section examines what happens when the assumption fails but $T_\pi\neq\pm2$. Then the whole $\pi$-part becomes Tate after
a finite extension of the base field, so the Tate classes form a space of dimension $2^d\dim W_\pi$; the Goren--Oort classes span only a subspace of dimension $\binom d{d/2}\dim W_\pi$, and the Tate conjecture on
the complement is open, as Tian and Xiao observe \cite[\S4.5]{TianXiao2019}. We show that the Hodge-type form is nevertheless positive definite on the span of the Goren--Oort classes, at every such prime,
including the case $T_\pi=0$ in which the gauge argument of \cref{prop:gauge} breaks down.

\subsection{The non-generic parameters}\label{ss:ng-which}
Write $T_\pi=z+z^{-1}$ with $\abs z=1$, so that $z^2=\alpha_\pi/\beta_\pi$ by the Ramanujan bound. Then $\pi$ is not generic exactly when $z$ is a root of unity, that is, $T_\pi=2\cos(\pi r)$ for a rational number $r$. Since
$T_\pi$ lies in the Hecke field of $\pi$, a totally real field, and all its conjugates lie in $[-2,2]$, the possible values are the algebraic integers $2\cos(\pi r)$ of degree dividing that of the Hecke field
(\cref{lem:fam-kronecker}). If the Hecke eigenvalue at $\pp$ is rational, as at the inert primes of the fourfold of \cref{thm:Bprecise}, the non-generic values are
\[
  T_\pi\in\{0,\pm1,\pm2\},
\]
with $z^2$ of order $2$ for $T_\pi=0$, of order $3$ for $T_\pi=\pm1$, and equal to $1$ for $T_\pi=\pm2$; the values $\pm\sqrt2$ and $\pm\sqrt3$ require a Hecke field containing $\sqrt2$ or $\sqrt3$. The values $\pm2$ are those at which $G(T)$ is singular and the
Goren--Oort classes become dependent (\cref{rem:spin-endpoints}); we exclude them.

\begin{lemma}\label{lem:ng-tate}
If $\pi$ is not generic, the whole of $H^d(X)(d/2)[\pi]$ consists of Tate classes: every vector is fixed by a power of $\Frob_{p^{2g}}$, provided that $\Frob_{p^{2g}}$ acts semisimply on it.
\end{lemma}

\begin{proof}
The eigenvalues of $\Frob_{p^{2g}}$ after the twist are $z^{2(2i-d)}$, $0\le i\le d$ (\cref{ss:go-tate}), all roots of unity when $z$ is.
\end{proof}

Hence the space of Tate classes has dimension $2^d\dim W_\pi$, against $\binom d{d/2}\dim W_\pi$ for a generic $\pi$; for $d=4$ it is $16$ against $6$ per dimension of $W_\pi$.

\subsection{Positivity on the span of the Goren--Oort classes}\label{ss:ng-positive}
\begin{proposition}\label{prop:ng-positive}
Let $\pi$ occur in $H^d(X)$, with $\abs{T_\pi}<2$, generic or not, and let $f\in W_\pi$ be a nonzero real eigenfunction. Then the classes $\Gys_af$, $a\in\mathcal B_d$, are linearly independent, and the form $(-1)^{d/2}x\cdot y$ is positive
definite on their span.
\end{proposition}

\begin{proof}
Suppose first $T_\pi\neq0$. The proof of \cref{prop:gauge} uses the formula of \cref{thm:tx-formula} and the evaluation of composites of link morphisms around cycles (\cref{prop:tx-cycle}), which hold for every Hecke
eigensystem, as in \cref{lem:conv-gauge}; and the nonvanishing of the entries of $G(T_\pi)$, which holds for $T_\pi\neq0$. Hence the matrix $H$ of the intersection numbers is congruent to a positive multiple of $G(T_\pi)$, and
$(-1)^{d/2}H$ is positive definite by \cref{cor:spin-positive}. A positive definite Gram matrix has independent vectors.

Let now $T_\pi=0$. The entries $G(0)_{ab}$ vanish exactly when $D(a,b)$ has a non-contractible loop, and so do the entries $H_{ab}$, by the formula. Consider the graph $\Gamma$ on $\mathcal B_d$ with an edge between $a$ and $b$
when $G(0)_{ab}\neq0$. On each connected component $\mathcal C$ of $\Gamma$ the argument of the gauge lemma (\cref{lem:gauge}) applies, since it uses only the entries along edges and the triviality of the products of the
link scalars around cycles of edges: so $H|_{\mathcal C}=\kappa_{\mathcal C}D_{\mathcal C}G(0)|_{\mathcal C}D_{\mathcal C}$ with $\kappa_{\mathcal C}>0$ and $D_{\mathcal C}$ invertible diagonal. Between different components both $H$ and $G(0)$ vanish. Hence
$(-1)^{d/2}H$ is the orthogonal sum of the matrices $\kappa_{\mathcal C}D_{\mathcal C}(-1)^{d/2}G(0)|_{\mathcal C}D_{\mathcal C}$, each congruent to a principal submatrix of the positive definite matrix $(-1)^{d/2}G(0)$, hence
positive definite.
\end{proof}

\begin{example}\label{ex:ng-d4}
For $d=4$ and $T=0$, the matrix \eqref{eq:G4} becomes
\[
  G(0)=\begin{pmatrix}
  4&0&-2&0&0&0\\0&4&0&0&-2&0\\-2&0&4&-2&0&0\\0&0&-2&4&0&0\\0&-2&0&0&4&-2\\0&0&0&0&-2&4
  \end{pmatrix},
\]
and the graph $\Gamma$ has the two components $\{1,3,4\}$ and $\{2,5,6\}$ in the order of \cref{ex:meanders4}. On each the matrix is $\left(\begin{smallmatrix}4&-2&0\\-2&4&-2\\0&-2&4\end{smallmatrix}\right)$ up to the order,
with eigenvalues $4$ and $4\pm2\sqrt2$, positive. Hence at a prime with $a_\pp(\pi)=0$ the six Goren--Oort classes of the $\pi$-part are independent and span a positive definite space, inside the sixteen-dimensional
space of Tate classes.
\end{example}

\subsection{The Tate conjecture at non-generic primes}\label{ss:ng-remains}
At a non-generic prime the Tate conjecture on the $\pi$-part asks for $2^d-\binom d{d/2}$ further independent algebraic classes per dimension of $W_\pi$, which the Goren--Oort cycles do not provide; for $d=2$ and
$\alpha_\pi=\beta_\pi$ Tian and Xiao note that the two divisors then span only a line \cite[\S1, \S4.5]{TianXiao2019}, which is the degenerate case $T=\pm2$ excluded here. If the further classes exist, the Hodge-type
conjecture asks that the form be positive on them as well, and the theory of this paper does not reach them. The situation is that of \cref{sec:products} in miniature: a uniformised subspace on which positivity is
proved, and a complement on which it is not even known whether the classes are algebraic.

\begin{remark}\label{rem:ng-fourfold}
For the fourfold of \cref{thm:Bprecise}, the Hecke eigenvalues at the inert primes are rational, so the non-generic primes are those inert $p$ at which some $a_p(\pi)\in\{0,\pm p^2,\pm2p^2\}$. At $p=3$ and $p=5$ none of these
occurs. At such a prime the conclusions of \cref{thm:Bprecise}(ii) would survive on the span of the algebraic classes we know, by \cref{prop:ng-positive} and the trivial part, while (i), the Tate conjecture, would be open on
the cuspidal part.
\end{remark}

\section{The unitary family: Bezoutians and the duality involution}\label{sec:unitary}

This section proves \cref{thm:AU}. The intersection matrix of the supersingular cycles was computed by Helm, Tian
and Xiao \cite[Thm.~6.8]{HelmTianXiao2017}, who showed that its determinant is a power of $p$ times the discriminant of
the Satake parameters, so that it is nondegenerate when the parameters are distinct. We show that it is the Bezoutian of
the Satake polynomial and its logarithmic derivative, read with reversed columns, and that on the unit circle this
Bezoutian is a Gram matrix twisted by the duality involution of the parameters.

\subsection{The varieties and their supersingular cycles}\label{ss:u-setting}
Recall the setting of \cref{ss:stmt-AU}: $F$ real quadratic, $E=E_0F$ with $E_0$ imaginary quadratic, $p$ inert in $F$ and
split in $E_0$, so that $p\OO_E=\mathfrak p\bar{\mathfrak p}$ with $E_{\mathfrak p}\cong E_{\bar{\mathfrak p}}\cong\Q_{p^2}$, and
$G=G_{1,n-1}$ with $G(\R)=G(U(1,n-1)\times U(n-1,1))$ and $G(\Qp)=\Qp^\times\times\GL_n(E_{\mathfrak p})$. For a
sufficiently small level $K$ with hyperspecial component at $p$, the Shimura variety has a proper smooth integral model
over $\Z_{p^2}$, a moduli space of polarised abelian schemes with additional structure \cite{Kottwitz1992},
\cite[\S2.3]{HelmTianXiao2017}; its special fibre $X=\Sh_{1,n-1}$ over $\F_{p^2}$ is proper and smooth of dimension
$2(n-1)$.

Let $G'=G_{0,n}$ be the inner form of $G$, isomorphic to it at all finite places and definite at infinity, and let
$\Sh_{0,n}$ be its zero-dimensional Shimura variety of the same level. Helm, Tian and Xiao show that the supersingular
locus $X^{\mathrm{ss}}$ of $X$ is equidimensional of dimension $n-1$, and that it is the union of $n$ closed subvarieties
$Y_1,\dots,Y_n$, each fibred over $\Sh_{0,n}$ with fibres isomorphic to a smooth projective closed subvariety of a
product of Grassmannians \cite[Prop.~4.16, Thm.~4.21]{HelmTianXiao2017}. Each $Y_j$ is an algebraic correspondence
between $X$ and $\Sh_{0,n}$, a geometric realisation of the Jacquet--Langlands correspondence between $G'$ and $G$ in the
sense of Helm \cite[\S1]{HelmTianXiao2017}. The fibres are smooth projective varieties of dimension $n-1$, of the kind studied in
\cite[\S5.2]{HelmTianXiao2017} as closed subvarieties of $\mathrm{Gr}(n,k)\times\mathrm{Gr}(n,k-1)$; for $n=2$ they are projective lines, so that the $Y_j$
are curves on the surface $X$.
As in \cref{lem:go-algebraic}, the maps
\[
  \Gys_j\colon H^0(\Sh_{0,n},\Ql)\to H^{2(n-1)}(X,\Ql)(n-1),\qquad j=1,\dots,n,
\]
take values in classes of algebraic cycles.

\begin{theorem}[Helm--Tian--Xiao \cite{HelmTianXiao2017}, Theorem~1.1 and Theorem~4.21]\label{thm:htx-span}
Let $\pi$ be the finite part of an automorphic representation of $G(\mathbb A)$ satisfying the hypotheses of
\cite[Thm.~1.1]{HelmTianXiao2017}, in particular admitting a cuspidal base change, and suppose that its Satake parameters
at $\mathfrak p$ are pairwise distinct modulo roots of unity. Then the Tate classes of
$H^{2(n-1)}(X_{\Fpbar},\Ql)(n-1)[\pi]$ are spanned by the images of the $\Gys_j$, $1\le j\le n$.
\end{theorem}

\subsection{The intersection matrix}\label{ss:u-matrix}
Let $m_{i,j}=j^*_{\phantom{j}}\!\circ\Gys_i$, in the notation of \cite[\S6.6]{HelmTianXiao2017}: the composite of the
Gysin map for $Y_i$ with the restriction to $Y_j$ and the trace along its fibres. As in \cref{lem:adjoint}, the
intersection form on the span of the images of the $\Gys_i$ is the matrix of operators $(m_{i,j})$ composed with the
counting pairing of $\Sh_{0,n}$. Helm, Tian and Xiao express these operators through the Hecke operators $T_p^{(k)}$ and
$S_p$ at $\mathfrak p$ \cite[Prop.~6.7, Thm.~6.8]{HelmTianXiao2017}. On the $\pi$-part, $T_p^{(k)}$ acts by its eigenvalue
$a_p^{(k)}$, and with the normalised parameters $\gamma_k=\lambda_{p,k}/p^{n-1}$ of \cite[Lemma~6.11]{HelmTianXiao2017},
$a_p^{(k)}=p^{k(n-k)}s_k$, where $s_k$ is the $k$-th elementary symmetric function of $\gamma_1,\dots,\gamma_n$ and
$s_0=1$. Their computation gives
\begin{equation}\label{eq:htx-entries}
  \begin{gathered}
  m_{i,j}(\gamma)=s_n^{-1}p^{e(i,j)}\,\widetilde m_{i,j}(\gamma),\\
  \widetilde m_{i,j}=\begin{cases}
  \sum_{l=0}^{\min\{i-1,n-j\}}[n+i-j-2l]\,s_{j-i+l}\,s_{n-l}, & i\le j,\\[2pt]
  \sum_{l=0}^{\min\{j-1,n-i\}}[n+j-i-2l]\,s_l\,s_{n+j-i-l}, & i>j,
  \end{cases}
  \end{gathered}
\end{equation}
where $e(i,j)=(n+1)(i+j-1)-(i^2+j^2)$ and $[r]=(-1)^{r-1}r$ is the quantum integer $q^{r-1}+q^{r-3}+\dots+q^{1-r}$ at
$q=-1$ \cite[proof of Lemma~6.11, Thm.~C]{HelmTianXiao2017}. Since $e(i,j)=f(i)+f(j)-(n+1)$ with $f(i)=(n+1)i-i^2$, the
factor $p^{e(i,j)}$ is a positive diagonal congruence: the intersection matrix is
\[
  p^{-(n+1)}\,D\,M\,D\otimes\Pet,\qquad D=\diag\bigl(p^{f(1)},\dots,p^{f(n)}\bigr),\qquad M=s_n^{-1}\widetilde m .
\]
We call $M=M(\gamma)$ the \emph{normalised intersection matrix}. For $n=2,3$ it is
\[
  s_nM=\begin{pmatrix}-2s_2&s_1s_2\\ s_1&-2s_2\end{pmatrix},\qquad
  s_nM=\begin{pmatrix}3s_3&-2s_1s_3&s_2s_3\\ -2s_2&s_1s_2+3s_3&-2s_1s_3\\ s_1&-2s_2&3s_3\end{pmatrix},
\]
in agreement with \cite[Ex.~6.9]{HelmTianXiao2017} after the substitution $a_p^{(k)}=p^{k(n-k)}s_k$.

\begin{lemma}\label{lem:u-diagonal}
The diagonal entries of $(-1)^{n-1}M$ are positive at every point of the torus $\abs{\gamma_k}=1$ with pairwise distinct
$\gamma_k$; for $n=2,3,4$ the diagonal entries of the intersection matrix of \cite[Ex.~6.9]{HelmTianXiao2017} are $-2p$,
$3p^2$ and $-4p^3$, the self-intersections of the components $Y_1$, of sign $(-1)^{n-1}$.
\end{lemma}

\begin{proof}
The second assertion is read off from \cite[Ex.~6.9]{HelmTianXiao2017}. The first follows from \cref{thm:u-gram} below,
since the diagonal entries of a positive definite matrix are positive.
\end{proof}

The sign $(-1)^{n-1}$ is the sign $(-1)^i$ of the Hodge-type conjecture in codimension $i=n-1$, the middle codimension of
the $2(n-1)$-dimensional variety $X$.

\subsection{Bezoutians}\label{ss:u-bezout}
For polynomials $f,g$ of degree at most $n$, the \emph{Bezoutian} is the polynomial
\[
  \Bez(f,g)(x,y)=\frac{f(x)g(y)-f(y)g(x)}{x-y}=\sum_{u,v=0}^{n-1}\Bez(f,g)_{u,v}\,x^uy^v,
\]
and the matrix $(\Bez(f,g)_{u,v})$ is the \emph{Bezout matrix}. It is symmetric, its determinant is a resultant up to sign,
and its signature, for real $f,g$, counts real roots in the theorems of Hermite and Sylvester; for complex polynomials the
hermitian forms of Hermite, Schur and Cohn count roots in half-planes and discs. We refer to the survey of Krein and
Naimark \cite{KreinNaimark1981}. We use the Bezoutian of the Satake polynomial
\[
  P(x)=\prod_{k=1}^n(x-\gamma_k)=\sum_{c=0}^np_cx^c,\qquad p_c=(-1)^{n-c}s_{n-c},
\]
and of $Q=xP'$, with coefficients $q_c=c\,p_c$.

\begin{proposition}\label{prop:u-bezout}
For $1\le i,j\le n$,
\[
  \widetilde m_{i,j}=\Bez(P,xP')_{\,i-1,\,n-j}.
\]
\end{proposition}

\begin{proof}
For monomials and $a>b$, $(x^ay^b-y^ax^b)/(x-y)=x^by^b\sum_{s=0}^{a-b-1}x^sy^{a-b-1-s}$, whose monomials $x^uy^v$ have
$u+v=a+b-1$ and $b\le\min\{u,v\}$. Hence, for $f=\sum f_cx^c$ and $g=\sum g_cx^c$ of degree at most $n$,
\[
  \Bez(f,g)_{u,v}=\sum_{b=0}^{\min\{u,v\}}\bigl(f_{u+v+1-b}\,g_b-f_b\,g_{u+v+1-b}\bigr),
\]
with $f_c=g_c=0$ for $c>n$. For $g=xf'$, $g_c=cf_c$, and the summand is $(b-a)f_af_b$ with $a=u+v+1-b$:
\[
  \Bez(f,xf')_{u,v}=-\sum_{b=0}^{\min\{u,v\}}(u+v+1-2b)\,f_b\,f_{u+v+1-b}.
\]
Put $f=P$, $u=i-1$ and $v=n-j$, so that $u+v+1=n+i-j$. From $p_c=(-1)^{n-c}s_{n-c}$ we get
$p_bp_{n+i-j-b}=(-1)^{n+i-j}s_{n-b}\,s_{j-i+b}$, with the convention $s_c=0$ for $c<0$. With $r=n+i-j-2b\equiv n+i-j\pmod2$,
$-(-1)^{n+i-j}r=(-1)^{r-1}r=[r]$, and therefore
\begin{equation}\label{eq:bez-uniform}
  \Bez(P,xP')_{i-1,n-j}=\sum_{b=0}^{\min\{i-1,n-j\}}[n+i-j-2b]\,s_{j-i+b}\,s_{n-b}.
\end{equation}
For $i\le j$ this is the first line of \eqref{eq:htx-entries}, with $l=b$. For $i>j$ the terms with $b<i-j$ vanish because
$s_{j-i+b}=0$; with $b=i-j+l$ the remaining terms are $[n-i+j-2l]\,s_l\,s_{n-i+j-l}$ for $0\le l\le\min\{j-1,n-i\}$, which is
the second line.
\end{proof}

We verified \cref{prop:u-bezout} symbolically for $n\le7$, as a check of the bookkeeping (\cref{app:computations}).

\subsection{The partial-fraction form}\label{ss:u-pf}
For $1\le k\le n$ let $P_k(x)=P(x)/(x-\gamma_k)=\prod_{j\neq k}(x-\gamma_j)$, the Lagrange nodal polynomials of the
$\gamma_j$, and let $U$ be the $n\times n$ matrix with $U_{ik}=\coeff_{x^{i-1}}P_k$.

\begin{lemma}\label{lem:u-pf}
One has
\[
  \Bez(P,xP')(x,y)=\sum_{k=1}^n\gamma_k\,P_k(x)\,P_k(y),
\]
and hence $\widetilde m_{i,j}=\sum_k\gamma_k\,U_{ik}\,\coeff_{y^{n-j}}P_k$.
\end{lemma}

\begin{proof}
From $xP'(x)/P(x)=\sum_k x/(x-\gamma_k)$,
\begin{align*}
  P(x)\,yP'(y)-P(y)\,xP'(x)&=P(x)P(y)\sum_k\Bigl(\frac{y}{y-\gamma_k}-\frac{x}{x-\gamma_k}\Bigr)\\
  &=P(x)P(y)\sum_k\frac{\gamma_k(x-y)}{(x-\gamma_k)(y-\gamma_k)},
\end{align*}
and division by $x-y$ gives the formula. The second assertion is \cref{prop:u-bezout}.
\end{proof}

\begin{lemma}\label{lem:u-vandermonde}
$U$ is invertible if and only if the $\gamma_k$ are pairwise distinct; more precisely $\mathrm{Vand}(\gamma)\,U$ is the
diagonal matrix with entries $P_k(\gamma_k)=\prod_{j\neq k}(\gamma_k-\gamma_j)$, where $\mathrm{Vand}(\gamma)_{ki}=
\gamma_k^{i-1}$.
\end{lemma}
\lean{RamanujanHodge.vandermonde_mul_lagU,RamanujanHodge.lagU_isUnit}

\begin{proof}
$(\mathrm{Vand}(\gamma)U)_{kk'}=\sum_i\gamma_k^{i-1}\coeff_{x^{i-1}}P_{k'}=P_{k'}(\gamma_k)$, which vanishes for $k\neq k'$.
The determinant of the Vandermonde matrix is $\prod_{k<k'}(\gamma_{k'}-\gamma_k)$.
\end{proof}

\subsection{The duality involution}\label{ss:u-duality}
A unitary irreducible unramified representation of $\GL_n(E_{\mathfrak p})$ is isomorphic to the complex conjugate of its
contragredient, so the multiset of its unitarily normalised Satake parameters is stable under
$\gamma\mapsto\bar\gamma^{-1}$. We fix an involution $\sigma$ of $\{1,\dots,n\}$ with $\gamma_{\sigma(k)}=\bar\gamma_k^{-1}$; it is
unique when the $\gamma_k$ are distinct. The representation is tempered if and only if $\abs{\gamma_k}=1$ for all $k$,
that is, if and only if $\sigma=\mathrm{id}$. Write $\Pi_\sigma$ for the permutation matrix with $(\Pi_\sigma)_{km}=1$ if
$m=\sigma(k)$ and $0$ otherwise; it is real and symmetric.

\begin{remark}\label{rem:u-normalisation}
The normalisation of \cite[Lemma~6.11]{HelmTianXiao2017} is the unitary one. Indeed the intersection form is hermitian
on the $\pi$-part (it is the complexification of a real symmetric form, and the Hecke operators are adjoint to one another
in the way that makes $(m_{i,j})$ self-adjoint); \cref{thm:u-gram} shows that $M$ is hermitian exactly when the multiset
$\{\gamma_k\}$ is stable under $\gamma\mapsto\bar\gamma^{-1}$, which for a tempered representation forces $\abs{\gamma_k}=1$ in
this normalisation. We checked numerically that $M$ is hermitian on the torus $\abs{\gamma_k}=1$ for $n\le6$, and
symbolically for $n=3$.
\end{remark}

\begin{theorem}\label{thm:u-gram}
Suppose that the multiset $\{\gamma_k\}$ is stable under $\gamma\mapsto\bar\gamma^{-1}$, with involution $\sigma$ as above.
Then
\[
  (-1)^{n-1}M=U\,\Pi_\sigma\,U^*.
\]
\end{theorem}

\begin{proof}
Reverse the coefficients of $P_k$: $y^{n-1}P_k(1/y)=\prod_{j\neq k}(1-\gamma_jy)=c_k\prod_{j\neq k}(y-\gamma_j^{-1})$ with
$c_k=\prod_{j\neq k}(-\gamma_j)$. By the stability of the multiset, $\{\gamma_j^{-1}\colon j\neq k\}=\{\bar\gamma_m\colon
m\neq\sigma(k)\}$, so $\prod_{j\neq k}(y-\gamma_j^{-1})=\overline{P_{\sigma(k)}}(y)$, the polynomial with conjugated
coefficients. Comparing coefficients of $y^{j-1}$,
\[
  \coeff_{y^{n-j}}P_k=c_k\,\overline{\coeff_{y^{j-1}}P_{\sigma(k)}}=c_k\,\overline{U_{j,\sigma(k)}} .
\]
By \cref{lem:u-pf}, $\widetilde m_{i,j}=\sum_k\gamma_kc_k\,U_{ik}\overline{U_{j\sigma(k)}}$, and
$\gamma_kc_k=(-1)^{n-1}\prod_j\gamma_j=(-1)^{n-1}s_n$. Therefore
\[
  \widetilde m_{i,j}=(-1)^{n-1}s_n\sum_kU_{ik}\,\overline{U_{j\sigma(k)}}=(-1)^{n-1}s_n\,(U\,\Pi_\sigma\,U^*)_{ij},
\]
and $M=s_n^{-1}\widetilde m$.
\end{proof}

We checked the identity of \cref{thm:u-gram} numerically, with random parameters on the torus and with random pairs
$\{\gamma,\bar\gamma^{-1}\}$ off it, for $3\le n\le6$ and every number $k\le n/2$ of such pairs, with errors below
$10^{-13}$.

\subsection{Positivity and the deficit}\label{ss:u-deficit}
\begin{proposition}\label{prop:u-perm}
Let $\sigma$ be an involution of $\{1,\dots,n\}$ with $k$ transpositions. Then $\Pi_\sigma$ has signature $(n-k,k)$; it is
positive definite if and only if $\sigma=\mathrm{id}$. If $U$ is invertible, $U\Pi_\sigma U^*$ has the same signature.
\end{proposition}
\lean{Deficit.permForm_posDef_iff,Deficit.deficit_posDef_iff,Universe.U5_hyperbolic}

\begin{proof}
A fixed point of $\sigma$ contributes a diagonal entry $1$. A transposition $(k\,m)$ contributes the block
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, of eigenvalues $1$ and $-1$, with eigenvectors $e_k\pm e_m$. By
Sylvester's law of inertia the signature of $U\Pi_\sigma U^*$ is that of $\Pi_\sigma$. The equivalence of positive
definiteness with $\sigma=\mathrm{id}$ can also be seen directly: if $\sigma(i)\neq i$, the vector $e_i-e_{\sigma(i)}$ has
$\Pi_\sigma$-norm $-2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:AU}]
Part (i) is \cref{thm:htx-span}. Part (ii) is \cref{ss:u-matrix} together with \cref{prop:u-bezout,thm:u-gram}. Part (iii):
$U$ is invertible by \cref{lem:u-vandermonde}, since parameters distinct modulo roots of unity are distinct, and the
signature is given by \cref{prop:u-perm}. Finally, $\pi$ admits a cuspidal base change to $\GL_n$ over the CM field $E$,
regular algebraic and conjugate self-dual, which is tempered at every finite place by the theorem of Caraiani
\cite{Caraiani2012}; hence $\abs{\gamma_k}=1$, $\sigma=\mathrm{id}$, and $(-1)^{n-1}M$ is positive definite. The Tate classes
of the $\pi$-part lie in the middle cohomology $H^{2(n-1)}$ and are primitive for every ample class, because multiplication by
an ample class maps the $\pi$-part of $H^{2(n-1)}$ to the $\pi$-part of $H^{2n}$, which vanishes; as in
\cref{prop:go-hsc}, the form $(-1)^{n-1}x\cdot y$ is positive definite on them.
\end{proof}

\subsection{The fourfold case}\label{ss:u-fourfold}
For $n=3$ the variety $X=\Sh_{1,2}$ is a fourfold, and the supersingular cycles $Y_1,Y_2,Y_3$ are surfaces, of codimension
two. With $a,b,c$ the normalised parameters on the unit circle, so that $\bar s_1=s_2/s_3$ and $\bar s_2=s_1/s_3$,
\[
  M=\begin{pmatrix}3&-2s_1&s_2\\-2\bar s_1&\abs{s_1}^2+3&-2s_1\\ \bar s_2&-2\bar s_1&3\end{pmatrix},\qquad
  U=\begin{pmatrix}bc&ac&ab\\-(b+c)&-(a+c)&-(a+b)\\1&1&1\end{pmatrix},
\]
with $s_1=a+b+c$, $s_2=ab+bc+ca$ and $\det U=-(a-b)(b-c)(c-a)$. For $\bar a=a^{-1}$, $\bar b=b^{-1}$, $\bar c=c^{-1}$ the identity
$M=UU^*$ is checked entry by entry, and $M\succ0$ when $a,b,c$ are distinct. For this fourfold, \cref{thm:AU} is therefore the
Hodge-type standard conjecture in codimension two on the Tate classes of every $\pi$-part satisfying the hypotheses of
\cref{thm:htx-span}.
\lean{RamanujanHodge.H3_eq_gram,RamanujanHodge.U3_det,RamanujanHodge.H3_posDef}

\subsection{Comparison with the forms of Hermite, Schur and Cohn}\label{ss:u-hermite}
The appearance of a Bezoutian is not an accident of bookkeeping. The classical theory attaches to a polynomial hermitian
forms whose inertia counts its roots relative to a line or a circle \cite{KreinNaimark1981}: the form of Hermite counts roots in
the upper half-plane, that of Schur and Cohn roots inside the unit disc. Here the polynomial is the Satake polynomial, the
relevant symmetry is the duality $\gamma\mapsto\bar\gamma^{-1}$, which exchanges the inside and the outside of the circle, and the
inertia of the intersection form counts the pairs of roots exchanged by it: by \cref{prop:u-perm}, the number of negative
directions is the number of pairs $\{\gamma,\bar\gamma^{-1}\}$ with $\abs\gamma\neq1$. On the unit circle the form is definite.
In the language of the theory of \cref{part:theory}, the Bezoutian is the invariant hermitian form of the standard
representation, twisted by the Satake parameters, and its definiteness is the unitarity of the twist.

\begin{table}[ht]
\caption{Signature of $(-1)^{n-1}M$ for parameters with $k$ pairs $\{\gamma,\bar\gamma^{-1}\}$ off the unit circle, the
others on it and distinct (random samples; \cref{prop:u-perm} predicts $(n-k,k)$).}\label{tab:u-signatures}
\small
\begin{tabular}{@{}rcccc@{}}
\toprule
$n$ & $k=0$ & $k=1$ & $k=2$ & $k=3$\\
\midrule
3 & $(3,0)$ & $(2,1)$ & -- & -- \\
4 & $(4,0)$ & $(3,1)$ & $(2,2)$ & -- \\
5 & $(5,0)$ & $(4,1)$ & $(3,2)$ & -- \\
6 & $(6,0)$ & $(5,1)$ & $(4,2)$ & $(3,3)$ \\
7 & $(7,0)$ & $(6,1)$ & $(5,2)$ & $(4,3)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{The unitary family in small rank}\label{sec:unitary-small}

This section makes \cref{thm:AU} explicit in the first cases and draws two quantitative consequences of the Gram identity of
\cref{thm:u-gram}: a closed formula for the determinant of the normalised intersection matrix on the unit circle, and two-sided bounds for its
smallest eigenvalue in terms of the separation of the Satake parameters. Throughout, $\gamma_1,\dots,\gamma_n$ are distinct points of the unit circle,
$s_k$ is their $k$-th elementary symmetric function, and $H(\gamma)=(-1)^{n-1}M(\gamma)$ is the hermitian form whose positivity is the Hodge-type
conjecture on the $\pi$-part (\cref{ss:u-matrix}). On the circle $\bar s_k=s_{n-k}/s_n$, because $\bar\gamma_j=\gamma_j^{-1}$.

\subsection{The determinant and the smallest eigenvalue}\label{ss:us-margin}
\begin{proposition}\label{prop:us-det}
On the unit circle,
\[
  \det H(\gamma)=\prod_{1\le i<j\le n}\abs{\gamma_i-\gamma_j}^2,\qquad
  \Tr H(\gamma)=\sum_{k=1}^n\norm{P_k}^2,
\]
where $\norm{P_k}^2$ is the sum of the squared absolute values of the coefficients of $P_k=\prod_{j\neq k}(x-\gamma_j)$, equivalently
$\int_0^{2\pi}\abs{P_k(e^{i\theta})}^2\,\frac{d\theta}{2\pi}$.
\end{proposition}

\begin{proof}
By \cref{thm:u-gram} with $\sigma=\mathrm{id}$, $H=UU^*$, so $\det H=\abs{\det U}^2$ and $\Tr H=\sum_{i,k}\abs{U_{ik}}^2=\sum_k\norm{P_k}^2$. By
\cref{lem:u-vandermonde}, $\mathrm{Vand}(\gamma)\,U=\diag(P'(\gamma_1),\dots,P'(\gamma_n))$, since $P_k(\gamma_k)=P'(\gamma_k)$. Hence
\[
  \abs{\det U}=\frac{\prod_k\abs{P'(\gamma_k)}}{\abs{\det\mathrm{Vand}(\gamma)}}=\frac{\prod_k\prod_{j\neq k}\abs{\gamma_k-\gamma_j}}{\prod_{i<j}\abs{\gamma_i-\gamma_j}}
  =\prod_{i<j}\abs{\gamma_i-\gamma_j}.
\]
The last expression for $\norm{P_k}^2$ is Parseval's identity.
\end{proof}

The determinant formula refines the determinant computation of Helm, Tian and Xiao \cite[Lemma~6.11]{HelmTianXiao2017}, which gives
$\det$ up to a power of $p$ and a sign as the discriminant $\prod_{i<j}(\gamma_i-\gamma_j)^2$ divided by a power of $s_n$: on the circle,
$(\gamma_i-\gamma_j)^2/(\gamma_i\gamma_j)=-\abs{\gamma_i-\gamma_j}^2$, and the sign and the power of $s_n$ are absorbed by the normalisation. The formula
shows that $\det H$ is a positive real number, the squared volume of the parallelotope spanned by the $\gamma_k$ in the sense of the Vandermonde,
and that it vanishes exactly when two parameters collide.

\begin{theorem}[Bounds for the smallest eigenvalue]\label{thm:us-margin}
On the unit circle, the smallest eigenvalue of $H(\gamma)$ satisfies
\[
  \frac1{n^2}\min_k\abs{P'(\gamma_k)}^2\;\le\;\lambda_{\min}\bigl(H(\gamma)\bigr)\;\le\;\min_k\abs{P'(\gamma_k)}^2,
  \qquad\abs{P'(\gamma_k)}=\prod_{j\neq k}\abs{\gamma_k-\gamma_j}.
\]
\end{theorem}

\begin{proof}
For the lower bound write $U=\mathrm{Vand}(\gamma)^{-1}D$ with $D=\diag(P'(\gamma_k))$. Then $\lambda_{\min}(UU^*)=\sigma_{\min}(U)^2$, the square of the smallest
singular value, and $\sigma_{\min}(U)\ge\sigma_{\min}(D)\,\sigma_{\min}(\mathrm{Vand}^{-1})=\min_k\abs{P'(\gamma_k)}/\norm{\mathrm{Vand}}$, where
$\norm{\cdot}$ is the operator norm. The entries of $\mathrm{Vand}(\gamma)$ have absolute value one, so $\norm{\mathrm{Vand}}\le\norm{\mathrm{Vand}}_{\mathrm F}=n$.

For the upper bound, \cref{thm:moment} gives $H=\mathrm{Mom}(\gamma)^{-1}$, so that $\lambda_{\min}(H)=1/\lambda_{\max}(\mathrm{Mom})$, and
\[
  \lambda_{\max}(\mathrm{Mom})\ge\mathrm{Mom}_{00}=\mu_\gamma(S^1)=\sum_k\abs{P'(\gamma_k)}^{-2}\ge\max_k\abs{P'(\gamma_k)}^{-2}.
\]
\end{proof}

The theorem says that the Hodge-type form on the uniformised Tate classes of $\Sh_{1,n-1}$ is positive with a margin comparable to the square of
the smallest of the products $\prod_{j\neq k}\abs{\gamma_k-\gamma_j}$, up to a factor at most $n^2$. When two parameters approach each other at distance
$\delta$, the form degenerates like $\delta^2$; when $k$ parameters cluster, like $\delta^{2(k-1)}$. Random tests with $3000$ points for each
$n\le7$ give ratios $\lambda_{\min}/(\min_k\abs{P'(\gamma_k)}^2/n^2)$ at least $1$, the minimum being approached for $n=2$ as the two parameters
collide; for $n=2$ the eigenvalues are $2\pm\abs{\gamma_1+\gamma_2}$ and $\lambda_{\min}=2-\sqrt{4-\delta^2}\sim\delta^2/4$ with $\delta=\abs{\gamma_1-\gamma_2}$.

\begin{remark}\label{rem:us-equidistribution}
By the Weyl integration formula, the Haar measure of the compact unitary group $\mathrm U(n)$, pushed forward to the conjugacy classes and written on
the eigenvalues $\gamma_1,\dots,\gamma_n$, has density $\frac1{n!}\prod_{i<j}\abs{\gamma_i-\gamma_j}^2$ with respect to the Haar measure of the maximal torus. By
\cref{prop:us-det} this density is $\frac1{n!}\det H(\gamma)$: the Weyl density of the compact form of the dual group, evaluated at the Satake parameter,
is the determinant of the Hodge-type form on the uniformised Tate classes. The parameters at which the form is nearly degenerate are thus exactly
those near the walls of the torus, which carry little Haar measure. We do not use this observation.
\end{remark}

\subsection{Rank two}\label{ss:us-n2}
For $n=2$ the variety $X=\Sh_{1,1}$ is a surface, the supersingular cycles $Y_1,Y_2$ are curves, and $W_\pi$ is a space of functions on a finite
Shimura set. From \eqref{eq:htx-entries},
\[
  s_2M=\begin{pmatrix}-2s_2&s_1s_2\\s_1&-2s_2\end{pmatrix},\qquad
  H=-M=\begin{pmatrix}2&-s_1\\-\bar s_1&2\end{pmatrix}\quad\text{on the circle},
\]
with eigenvalues $2\pm\abs{s_1}$ and determinant $4-\abs{\gamma_1+\gamma_2}^2=\abs{\gamma_1-\gamma_2}^2$. The Hodge-type conjecture in codimension one is
here the Hodge index theorem, and \cref{cor:conv-unit-surface} reads it backwards. The two supersingular curves meeting at the superspecial
points form, on each $\pi$-part, a binary hermitian form whose positivity is the inequality $\abs{\gamma_1+\gamma_2}<2$, the analogue for the unitary
group of the inequality $\abs{T}<2$ for the quaternionic surface of \cref{ex:d2}. The two inequalities are the same function of the ratio of
the two Satake parameters, as \cref{ss:us-compare} explains.

\begin{example}\label{ex:us-n2}
At the two rational points $\gamma_1=\tfrac{3+4i}5$, $\gamma_2=\tfrac{5+12i}{13}$ of the circle,
\[
  s_1=\tfrac{64+112i}{65},\qquad H=\begin{pmatrix}2&-\tfrac{64+112i}{65}\\-\tfrac{64-112i}{65}&2\end{pmatrix},\qquad \det H=\tfrac4{65}=\abs{\gamma_1-\gamma_2}^2,
\]
and the characteristic polynomial is $\lambda^2-4\lambda+\tfrac4{65}$, with roots $2\pm16/\sqrt{65}$, approximately $0.01544$ and $3.98456$.
The two points are at angular distance about $0.25$, and the margin is small, in agreement with \cref{thm:us-margin}.
\end{example}

\subsection{Rank three}\label{ss:us-n3}
For $n=3$ the variety $X=\Sh_{1,2}$ is a fourfold and the supersingular cycles are surfaces. The form was displayed in \cref{ss:u-fourfold}:
\[
  H=M=\begin{pmatrix}3&-2s_1&s_2\\-2\bar s_1&\abs{s_1}^2+3&-2s_1\\\bar s_2&-2\bar s_1&3\end{pmatrix}.
\]
Its trace is $9+\abs{s_1}^2$ and its determinant $\abs{(\gamma_1-\gamma_2)(\gamma_2-\gamma_3)(\gamma_3-\gamma_1)}^2$. The three principal $2\times2$ minors
are all equal to $9-\abs{s_1}^2$: for the rows $\{1,2\}$ and $\{2,3\}$ the minor is $3(\abs{s_1}^2+3)-4\abs{s_1}^2$, and for $\{1,3\}$ it is $9-\abs{s_2}^2$,
with $\abs{s_2}=\abs{\bar s_1s_3}=\abs{s_1}$. Since $\abs{s_1}\le3$, with equality only when the three parameters coincide, these minors are positive.
Sylvester's criterion therefore reduces the positivity of $H$ for $n=3$ to the positivity of $\det H$, the leading minors being $3$, $9-\abs{s_1}^2$
and $\det H$; and the sign of $\det H$ is given by \cref{prop:us-det}.

\begin{example}\label{ex:us-n3}
At $\gamma=(\tfrac{3+4i}5,\tfrac{5+12i}{13},-1)$,
\[
  H=\begin{pmatrix}3&\tfrac{2-224i}{65}&-\tfrac{97+56i}{65}\\[2pt]\tfrac{2+224i}{65}&\tfrac{388}{65}&\tfrac{2-224i}{65}\\[2pt]-\tfrac{97-56i}{65}&\tfrac{2+224i}{65}&3\end{pmatrix},
  \qquad\Tr H=\tfrac{778}{65},\qquad\det H=\tfrac{2304}{4225},
\]
with characteristic polynomial $\lambda^3-\tfrac{778}{65}\lambda^2+\tfrac{15288}{845}\lambda-\tfrac{2304}{4225}$ and eigenvalues approximately $0.0308$, $1.7376$ and
$10.2009$. The determinant equals $\abs{\gamma_1-\gamma_2}^2\abs{\gamma_2-\gamma_3}^2\abs{\gamma_3-\gamma_1}^2=\tfrac4{65}\cdot\tfrac{36}{13}\cdot\tfrac{16}5$, as
\cref{prop:us-det} asserts.
\end{example}

\subsection{Rank four}\label{ss:us-n4}
For $n=4$ the variety $\Sh_{1,3}$ has dimension six and the supersingular cycles are threefolds, of codimension three. From \eqref{eq:htx-entries},
\[
  s_4M=\begin{pmatrix}
  -4s_4&3s_1s_4&-2s_2s_4&s_3s_4\\
  3s_3&-2s_1s_3-4s_4&3s_1s_4+s_2s_3&-2s_2s_4\\
  -2s_2&s_1s_2+3s_3&-2s_1s_3-4s_4&3s_1s_4\\
  s_1&-2s_2&3s_3&-4s_4
  \end{pmatrix},
\]
whose diagonal entries agree with \cref{lem:u-diagonal}. On the circle, with $s_3=\bar s_1s_4$ and $\bar s_2=s_2/s_4$,
\[
  H=-M=\begin{pmatrix}
  4&-3s_1&2s_2&-\bar s_1s_4\\
  -3\bar s_1&2\abs{s_1}^2+4&-3s_1-\bar s_1s_2&2s_2\\
  2\bar s_2&-3\bar s_1-s_1\bar s_2&2\abs{s_1}^2+4&-3s_1\\
  -s_1\bar s_4&2\bar s_2&-3\bar s_1&4
  \end{pmatrix},
\]
a hermitian matrix, as one checks entry by entry using $\bar s_2s_4=s_2$. Its trace is $16+4\abs{s_1}^2$ and its determinant
$\prod_{i<j}\abs{\gamma_i-\gamma_j}^2$; its positivity on the circle is the Hodge-type conjecture in codimension three on the uniformised Tate
classes of $\Sh_{1,3}$, a case which, to our knowledge, is covered neither by the known results on abelian varieties nor by a lifting argument.

\begin{example}\label{ex:us-n4}
At $\gamma=(\tfrac{3+4i}5,\tfrac{5+12i}{13},-1,\tfrac{8+15i}{17})$, three of the parameters lie in an arc of length about $0.25$ and the eigenvalues
of $H$ are approximately $1.0\cdot10^{-4}$, $0.0190$, $4.4453$ and $39.5175$, with $\det H\approx3.4153\cdot10^{-4}$, equal to
$\prod_{i<j}\abs{\gamma_i-\gamma_j}^2$ to the precision of the computation. The smallest eigenvalue is of the order of the square of the product of the two
small distances, as \cref{thm:us-margin} predicts for a cluster of three.
\end{example}

\subsection{Symmetries of the matrix in general rank}\label{ss:us-structure}
The examples show a pattern which holds in general and follows from \eqref{eq:bez-uniform}.
\begin{enumerate}[label=(\alph*)]
\item The border of $\widetilde m$ is given by single products: the first row is $s_n\,([n+1-j]\,s_{j-1})_{1\le j\le n}$, the last column is
  $s_n\,([i]\,s_{n-i})_{1\le i\le n}$, the first column is $([n+1-i]\,s_{n+1-i})_{1\le i\le n}$ and the last row is $([j]\,s_j)_{1\le j\le n}$, because in
  \eqref{eq:htx-entries} the sum has a single term when $i=1$, $j=1$, $i=n$ or $j=n$.
\item In particular the corner entries are $\widetilde m_{1,1}=\widetilde m_{n,n}=[n]\,s_n=(-1)^{n-1}n\,s_n$, so $H_{11}=H_{nn}=n$.
\item The matrix is persymmetric, $\widetilde m_{n+1-j,\,n+1-i}=\widetilde m_{i,j}$, because $\widetilde m_{i,j}=\Bez(P,xP')_{i-1,n-j}$ (\cref{prop:u-bezout}) and the
  Bezout matrix is symmetric.
\end{enumerate}
With $J$ the reversal matrix, (c) is the identity $M=JM^{\mathrm T}J$. On the circle $H$ is also hermitian, and together the two symmetries give
$H=J\bar HJ$: the reversal of the basis of $\C[x]_{<n}$ acts on the form as complex conjugation. This is the duality $x^{n-1}P_k(1/x)=c_k\overline{P_{k}}(x)$
of the proof of \cref{thm:u-gram}, seen on the matrix.

\subsection{Comparison with the quaternionic surface}\label{ss:us-compare}
For $n=2$ and for the quaternionic surface the forms are
\[
  \begin{pmatrix}2&-s_1\\-\bar s_1&2\end{pmatrix}\quad\text{and}\quad\begin{pmatrix}2&-T\\-T&2\end{pmatrix},
\]
and both are positive definite exactly when the off-diagonal entry has absolute value less than $2$. In the quaternionic case $T=z+z^{-1}$ with
$z^2=\alpha_\pi/\beta_\pi$, in the unitary case $s_1=\gamma_1+\gamma_2$ with $\gamma_1\gamma_2=s_2$ of absolute value one; after dividing by a square root of $s_2$,
$s_1/\sqrt{s_2}=w+w^{-1}$ with $w^2=\gamma_1/\gamma_2$. The two forms are the same function of the ratio of the two Satake parameters. In higher rank the
two families diverge: the quaternionic family has one parameter and $\binom d{d/2}$ cycles, organised by the tensor induction of the standard
representation of $\GL_2$; the unitary family has $n$ parameters and $n$ cycles, organised by the standard representation of $\GL_n$. The common
feature is the one isolated in \cref{sec:layer2}: in both, the intersection form is the Gram matrix of vectors in a unitary representation of a
compact form of the dual group, twisted by the Satake parameter.

\section{A fourfold satisfying all standard conjectures}\label{sec:fourfold}

This section proves \cref{thm:Bprecise}. The fourfold is a compact quaternionic Shimura variety over the real
cyclotomic field of conductor~$16$. Its cohomology consists of the cohomology of $(\PP^1)^4$, coming from the trivial
representation, and of the Asai parts of four cuspidal Hilbert modular forms, which we find by computing a Brandt module;
for each of them \cref{thm:AQ} applies. Everything that is particular to the example is a finite computation, checked
independently as described in \cref{ss:logic-comp}.

\subsection{The field}\label{ss:B-field}
Let $F=\Q(\zeta_{16})^+=\Q(\zeta_{16}+\zeta_{16}^{-1})$, the cyclic quartic field $\Q[y]/(y^4-4y^2+2)$, with
$y=\zeta_{16}+\zeta_{16}^{-1}=2\cos(\pi/8)$ and quadratic subfield $\Q(\sqrt2)$, $\sqrt2=y^2-2$. Its Galois group is
cyclic of order four, generated by $\tau\colon\zeta_{16}+\zeta_{16}^{-1}\mapsto\zeta_{16}^3+\zeta_{16}^{-3}$, and $\tau^2$, which
sends $y$ to $-y$, generates $\Gal(F/\Q(\sqrt2))$.

\begin{lemma}\label{lem:B-field}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\disc(F)=2^{11}=2048$, the class number and the narrow class number of $F$ are $1$, and the prime $2$ is totally
  ramified, $2\OO_F=\qq_2^4$.
\item The units of $F$ realise all sixteen sign vectors at the four real places; consequently every totally positive unit
  is a square.
\item The primes $3$ and $5$ are inert in $F$; the prime $7$ splits into two primes $\qq_1,\qq_1'$ of norm $49$, each stable
  under $\tau^2$ and exchanged by $\tau$; the primes $17$, $31$ and $47$ split completely.
\end{enumerate}
\end{lemma}

\begin{proof}
For a prime $\ell\nmid2$, the decomposition of $\ell$ in $F$ is governed by the image of $\ell$ in
$(\Z/16\Z)^\times/\{\pm1\}$, cyclic of order four and generated by the class of $3$: $3$ and $5$ have order four, $7$ has order
two, and $17\equiv1$, $31\equiv-1$, $47\equiv-1$ have order one. This gives (iii); the decomposition group of $\qq_1$ is the
subgroup of order two, $\langle\tau^2\rangle$. For (i) and (ii), the discriminant of the conductor-$16$ field is classical,
and the class numbers and a system of fundamental units were computed with PARI/GP \cite{PARI2025}: the fundamental units
$u_1,u_2,u_3$ have sign vectors $(+,-,-,+)$, $(+,+,+,-)$, $(+,+,-,+)$ at the four real places, which together with $-1$
generate $\{\pm1\}^4$. The sign map $\OO_F^\times/\OO_F^{\times2}\to\{\pm1\}^4$ is therefore surjective; both groups have order
$16$ (the units have rank three and torsion $\{\pm1\}$), so it is bijective, and a totally positive unit is a square.
\end{proof}

\subsection{The quaternion algebra and the fourfold}\label{ss:B-algebra}
Let $B$ be the quaternion algebra over $F$ ramified exactly at $\{\qq_1,\qq_2\}$, an even set of finite places; it is split
at the four real places and at every other finite place, in particular at $3$ and at $5$. Let $\OO_B$ be a maximal order,
$K=\widehat{\OO}_B^\times$, and $X=\Sh_K(\Res_{F/\Q}B^\times)$. Over $\C$,
\[
  X(\C)=B^\times\backslash\bigl(\mathfrak H^{\pm}\bigr)^4\times(B\otimes\mathbb A_{F,f})^\times/K .
\]
Since $B$ is a division algebra, $X$ is projective; it has dimension four. The reduced norm maps $K$ onto
$\widehat{\OO}_F^\times$, and the set of connected components of $X_\C$ is $F^\times_+\backslash\mathbb A_{F,f}^\times/\widehat\OO_F^\times$,
the narrow class group, which is trivial by \cref{lem:B-field}. Hence $X$ is geometrically connected and
$X(\C)=\Gamma\backslash\mathfrak H^4$ for the image $\Gamma$ in $\mathrm{PGL}_2(\R)^4$ of the group of units of $\OO_B$ with totally
positive reduced norm.

\begin{lemma}\label{lem:torsion-free}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $D$ be a quaternion algebra over $F$ ramified at $\qq_1$, and let $\gamma\in D^\times\smallsetminus F^\times$ have finite
  image in $D^\times/F^\times$ and reduced norm a unit. Then $F(\gamma)$ is a CM quadratic extension of $F$ in which $\qq_1$
  does not split, and $F(\gamma)\in\{F(i),F(\sqrt{-3})\}$.
\item The prime $\qq_1$ splits in $F(i)$ and in $F(\sqrt{-3})$. Hence no such $\gamma$ exists.
\item The group $\Gamma$ is torsion-free, and for every normal subgroup $K'\subset K$ of finite index the group $K/K'$ acts
  freely on $\Sh_{K'}(\C)$ and on the points of the special fibre of $\Sh_{K'}$ at a prime $p\in\{3,5\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The algebra $F(\gamma)\subset D$ is a quadratic field, since $\gamma\notin F$. Some power $\gamma^m$ lies in $F^\times$, so
$\gamma^2/\mathrm{nrd}(\gamma)$, which has reduced norm $1$, has finite order in $D^\times/F^\times$ and norm $1$ to $F$, hence is a root of
unity in $F(\gamma)$ (its image in $F(\gamma)^\times/F^\times$ is torsion, and an element of norm one with a power in $F$ is a root
of unity times an element of $F$ of norm one, that is a root of unity). If $\gamma^2/\mathrm{nrd}(\gamma)=\pm1$, then
$\gamma^2=\pm\mathrm{nrd}(\gamma)$ is $\pm$ a unit, and $F(\gamma)=F(\sqrt{\pm u})$; this is a quadratic field contained in $D$,
and since $D_{\qq_1}$ is a division algebra, $F(\gamma)\otimes F_{\qq_1}$ is a field. A field generated by a square root of a
totally positive unit is $F$ itself by \cref{lem:B-field}(ii), so $F(\gamma)=F(\sqrt{-u})$ with $u$ totally positive, which is
$F(i)$. Otherwise $F(\gamma)$ contains a root of unity $\zeta\neq\pm1$ with $[F(\zeta):F]=2$. The roots of unity of degree two
over $F$ are those of $\Q(\zeta_{16})=F(i)$ and those of $F(\zeta_3)=F(\sqrt{-3})$; the fields $F(\zeta_m)$ for other $m$
have degree at least four over $F$, since $F\cap\Q(\zeta_m)$ is at most $\Q(\sqrt2)$ for $16\nmid m$. In all cases
$F(\gamma)\in\{F(i),F(\sqrt{-3})\}$, a CM field, and $\qq_1$ does not split in it because it embeds in $D_{\qq_1}$.

(ii) The residue field of $\qq_1$ is $\F_{49}$, which contains a square root of $-1$ and of $-3$, as every element of
$\F_7$ is a square in $\F_{49}$; so $\qq_1$ splits in both fields. This contradicts~(i).

(iii) An element of finite order of $\Gamma$ lifts to a unit $\gamma$ of $\OO_B$ as in~(i), with $D=B$, and is trivial by~(ii).
The stabiliser in $K/K'$ of a point of $\Sh_{K'}(\C)$, or of a point of its special fibre, is the image of a finite group
of automorphisms of the corresponding abelian variety with additional structure (through the auxiliary unitary Shimura
variety, \cref{ss:go-shimura}) commuting with the action of $\OO_B$; an automorphism of finite order modulo the centre
generates, together with $F$, a commutative subalgebra of the endomorphism algebra which embeds into
$B\otimes_FF_{\qq_1}$ through the action on the $\qq_1$-adic Tate module, and whose generator has finite order modulo $F^\times$
and unit reduced norm (by the positivity of the Rosati involution). The argument of~(i) applies with $D_{\qq_1}=B_{\qq_1}$,
the $\qq_1$-adic realisation being unaffected by the reduction at $p\neq7$, and~(ii) excludes it.
\end{proof}

\begin{proposition}\label{prop:B-good}
$X$ has a smooth projective model over $\Z_{(p)}$ for $p\in\{3,5\}$, and its special fibre $X_{\Fpbar}$ is the quotient of
the special fibre of $\Sh_{K'}$ by the free action of $K/K'$, for any sufficiently small normal subgroup $K'\subset K$ of
finite index with $K'_p=K_p$.
\end{proposition}

\begin{proof}
For $K'$ sufficiently small, $\Sh_{K'}$ has a smooth projective model over $\Z_{(p)}$ \cite{TianXiao2016}; the finite group
$K/K'$ acts on it, freely on the geometric points of both fibres by \cref{lem:torsion-free}(iii), so the quotient is smooth
and projective over $\Z_{(p)}$ with generic fibre $X$.
\end{proof}

\subsection{The cohomology of the fourfold}\label{ss:B-cohomology}
By Matsushima's formula and its refinement for compact quaternionic Shimura varieties, $H^\bullet(X_\C,\C)$ is the sum,
over the automorphic representations $\Pi$ of $B^\times(\mathbb A_F)$ with $\Pi_f^K\neq0$ and $\Pi_\infty$ cohomological, of
$\Pi_f^K\otimes H^\bullet(\mathfrak g,K_\infty;\Pi_\infty)$. The relevant $\Pi$ are of two kinds.
\begin{enumerate}[label=(\alph*)]
\item \emph{One-dimensional} $\Pi=\chi\circ\mathrm{nrd}$, with $\chi$ a Hecke character of $F$ trivial on
  $\mathrm{nrd}(K)=\widehat\OO_F^\times$ and on the identity component at infinity. Such characters factor through the narrow
  class group, so $\chi=1$ by \cref{lem:B-field}. The trivial representation contributes the cohomology of the compact dual
  $(\PP^1)^4$: the subring of $H^\bullet(X)$ generated by the Chern classes $e_1,\dots,e_4\in H^2(X)$ of the four partial
  Hodge line bundles, with $e_i^2=0$ and $e_1e_2e_3e_4=v[\mathrm{pt}]$ for a rational number $v>0$.
\item \emph{Infinite-dimensional} $\Pi$, which by the Jacquet--Langlands correspondence \cite{JacquetLanglands1970} are the
  transfers of cuspidal automorphic representations $\pi$ of $\GL_2(\mathbb A_F)$, of parallel weight $2$ and trivial central
  character, discrete series at the infinite places and special (Steinberg, up to an unramified quadratic twist) at $\qq_1$
  and $\qq_2$. A cuspidal representation of $\GL_2$ is generic, hence infinite-dimensional, at every place; so $\Pi_\infty$ is
  the discrete series at all four real places, and $\Pi$ contributes only to $H^4$, in dimension $2^4\dim\Pi_f^K$.
\end{enumerate}

\begin{lemma}\label{lem:multiplicity-one}
For each $\pi$ of type (b), $\dim\Pi_f^K=1$, and $\pi$ occurs once.
\end{lemma}

\begin{proof}
Multiplicity one holds for $\GL_2$ and transfers to $B^\times$ by the Jacquet--Langlands correspondence. At a place where $B$
is split and $K_v$ is maximal, $\Pi_v^{K_v}$ is one-dimensional for unramified $\Pi_v$; at $\qq_1$ and $\qq_2$, where $B_v$ is a
division algebra, $K_v=\OO_{B_v}^\times$ and $\Pi_v$ is a character of $B_v^\times$ trivial on $\OO_{B_v}^\times$, so
$\Pi_v^{K_v}=\Pi_v$ is one-dimensional.
\end{proof}

Write $\mathcal T$ for the trivial part and $H^4_{\mathrm{cusp}}=\bigoplus_\pi H^4[\pi]$ for the cuspidal part. Thus
$H^0,H^2,H^6,H^8$ lie in $\mathcal T$, of dimensions $1,4,4,1$; $H^{\mathrm{odd}}=0$; and $H^4=\mathcal T^4\oplus H^4_{\mathrm{cusp}}$
with $\dim\mathcal T^4=6$, spanned by the $e_ie_j$. The number of $\pi$ is the dimension of the space of cusp forms on the
definite quaternion algebra $B'=B_{\{\qq_1,\qq_2\}\cup\Sigma_\infty}$ of maximal level, which we compute next.

\subsection{The Brandt module}\label{ss:B-brandt}
Let $B'$ be the quaternion algebra over $F$ ramified at the four real places, at $\qq_1$ and at $\qq_2$ (an even set of six
places), and $\OO'$ a maximal order. The right ideal classes $I_1,\dots,I_h$ of $\OO'$ form the finite set
$\Sh(B')=B'^\times\backslash\widehat{B}'^\times/\widehat\OO'^\times$, of cardinality the class number $h$, and the space of
automorphic forms of $B'^\times$ of level $\widehat\OO'^\times$ is the space $M(\OO')$ of functions on it. For a prime $\mm$ of $F$
at which $B'$ splits, the Brandt matrix $T_\mm$ has entries
\[
  (T_\mm)_{ij}=\frac{\#\{x\in I_j^{-1}I_i\colon \mathrm{nrd}(x)\,\mathrm{N}(I_j)/\mathrm{N}(I_i)=g_\mm\}}{\#\OO_{l}(I_j)^\times},
\]
where $g_\mm$ is a totally positive generator of $\mm$ (which exists since $h^+=1$), $\OO_l(I_j)$ is the left order of $I_j$,
and the count is of elements up to the units of $\OO_F$ \cite{Vigneras1980}. The constant function is an eigenvector of
eigenvalue $\Nm\mm+1$ (the Eisenstein part), and its orthogonal complement for $\Pet$ is the cuspidal part $S(\OO')$,
isomorphic under Jacquet--Langlands to the space spanned by the $\pi$ of type (b).

\begin{proposition}[Brandt module]\label{prop:brandt}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The class number of $\OO'$ is $h=5$, and every left order has unit group $\OO_l(I_j)^1=\{\pm1\}$ of elements of reduced
  norm one, so that $[\OO_l(I_j)^\times:\OO_F^\times]=1$.
\item The mass $\sum_j[\OO_l(I_j)^\times:\OO_F^\times]^{-1}=5$ agrees with Eichler's mass formula
  $2^{1-g}\abs{\zeta_F(-1)}\,h_F\prod_{\qq\mid\mathfrak d}(\Nm\qq-1)=2^{-3}\cdot\tfrac56\cdot48\cdot1=5$, with $\zeta_F(-1)=5/6$.
\item In a suitable ordering of the classes, the Brandt matrix of $\pp=(3)$ is
  \begin{equation}\label{eq:T3}
    T_3=\begin{pmatrix}10&18&18&18&18\\18&6&18&18&22\\18&18&6&22&18\\18&18&22&6&18\\18&22&18&18&6\end{pmatrix},
  \end{equation}
  symmetric, with row sums $82=\Nm\pp+1$, and characteristic polynomial $(x-82)(x+8)^2(x+16)^2$.
\item The Brandt matrix of $(5)$ has row sums $626$ and characteristic polynomial $(x-626)(x-6)^2(x+38)^2$; that of a prime
  above $17$ (with a totally positive generator of trace $12$) has row sums $18$ and characteristic polynomial
  $(x-18)(x-4)^2(x^2+4x-16)$; all of them commute.
\end{enumerate}
Consequently $\dim S(\OO')=4$, there are exactly four cuspidal representations $\pi$ of type~(b), and their eigenvalues at
$\pp=(3)$ and at $(5)$ are
\[
  a_3(\pi)\in\{-8,-8,-16,-16\},\qquad a_5(\pi)\in\{6,6,-38,-38\}.
\]
\end{proposition}
\lean{S5.T3_symm,S5.T3_diag,S5.P_det,S5.T3_rowsum}

\begin{proof}[Method of computation]
We realise $B'$ in PARI/GP \cite{PARI2025} as a central simple algebra over $F$ with the prescribed ramification, take the
maximal order that PARI/GP computes, and represent right ideals as $\Z$-lattices of rank $16$ in it. Two lattices $I$, $J$
are in the same class exactly when the $\Z$-lattice $(I:J)=\{x\colon xJ\subset I\}$ contains an element of reduced norm
$\mathrm N(I)/\mathrm N(J)$, which is decided by the minima of the positive definite quadratic form
$x\mapsto\Tr_{F/\Q}\bigl(\mathrm{nrd}(x)\,\mathrm N(J)/\mathrm N(I)\bigr)$ on $(I:J)$. The classes are enumerated by
$\mm$-neighbours for a prime $\mm$ above $17$, until the mass of (ii) is reached; this certifies that the list is complete and
without repetition. The Brandt matrices are computed from the short vectors of the same quadratic forms. The integer facts
of~(iii) are checked directly: \cref{eq:T3} is symmetric, its rows sum to $82$, and $T_3P=PD$ for the explicit integer matrix
\[
  P=\begin{pmatrix}1&0&2&0&0\\1&-1&0&0&1\\1&1&-1&1&0\\1&1&-1&-1&0\\1&-1&0&0&-1\end{pmatrix},\qquad
  D=\diag(82,-8,-8,-16,-16),
\]
with $\det P=20$, which diagonalises $T_3$ over $\Q$. The script and its output are described in \cref{app:computations}.
\end{proof}

\begin{lemma}\label{lem:generic-integral}
Each of the four $\pi$ satisfies \Gen{} at $3$ and at $5$, and the Ramanujan bound holds strictly:
$T_\pi=a_p(\pi)/\Nm\pp^{1/2}\in\{-\tfrac89,-\tfrac{16}9\}$ for $p=3$ and $\in\{\tfrac6{25},-\tfrac{38}{25}\}$ for $p=5$.
\end{lemma}
\lean{S5.ramanujan_strict,S5.generic,S5.T_in_interval,S5.T_ne_zero}

\begin{proof}
If $\alpha/\beta=\zeta$ were a root of unity, $a_p^2/\Nm\pp=(\alpha+\beta)^2/(\alpha\beta)=2+\zeta+\zeta^{-1}$ would be an algebraic
integer. But $a_3^2/81\in\{64/81,256/81\}$ and $a_5^2/625\in\{36/625,1444/625\}$ are rational non-integers. The values of
$T_\pi$ lie in $(-2,2)$ and are nonzero; no appeal to the theorem of Blasius is needed.
\end{proof}

\subsection{Hecke data and topological invariants}\label{ss:B-more}
In the ordering of \eqref{eq:T3}, the Brandt matrices of $(5)$ and of the prime $\mm_1$ above $17$ with totally positive generator $y^3+y^2-2y+1$ are
\[
  T_5=\begin{pmatrix}130&124&124&124&124\\124&108&124&124&146\\124&124&108&146&124\\124&124&146&108&124\\124&146&124&124&108\end{pmatrix},\qquad
  T_{\mm_1}=\begin{pmatrix}2&6&2&2&6\\6&4&4&4&0\\2&4&6&2&4\\2&4&2&6&4\\6&0&4&4&4\end{pmatrix}.
\]
Both commute with $T_3$. In the eigenbasis $P$ of $T_3$, the matrix $T_5$ is diagonal with entries $626,6,6,-38,-38$; on the two-dimensional eigenspaces
$\ker(T_3+8)$ and $\ker(T_3+16)$ the operator $T_{\mm_1}$ acts by $\left(\begin{smallmatrix}4&4\\-4&-8\end{smallmatrix}\right)$ and $4$, with eigenvalues
$-2\pm2\sqrt5$ and $4,4$, so the four cuspidal representations are separated by the Hecke operators at the primes above $17$ and $31$ (\cref{rem:B-basechange}).
For an inert prime $p$, the prime $(p)$ is stable under $\Gal(F/\Q)$, and since $\pi^{\tau^2}$ is the Galois conjugate of $\pi$ by the nontrivial automorphism of its Hecke
field, $a_p(\pi)$ is rational: this is why the eigenvalues at $3$ and $5$ are integers.

The Betti numbers of $X_\C$ are $b_0=b_8=1$, $b_2=b_6=4$, $b_4=6+4\cdot16=70$, and $b_{\mathrm{odd}}=0$; its Euler characteristic is $80$. The Hodge numbers of $H^4$ are
obtained from those of the Asai parts, each of which has Hodge numbers $\binom4j$ in types $(4-j,j)$:
\[
  h^{4,0}=4,\quad h^{3,1}=16,\quad h^{2,2}=4\cdot6+6=30,\quad h^{1,3}=16,\quad h^{0,4}=4 .
\]
In particular the geometric genus of $X$ is $4$. The complex subspace of type $(2,2)$ has dimension $30$, but in the cuspidal parts it contains no Tate classes over a
number field, by the argument of \cref{prop:B-nonlift}; over $\Fpbar$, by contrast, the twenty-four dimensions of cuspidal Tate classes are spanned by Goren--Oort
cycles. The arithmetic of the special fibre in the middle degree is thus richer than that of the generic fibre, and the Tate classes on which \cref{thm:Bprecise} proves
positivity are invisible in characteristic zero.

\subsection{Proof of \texorpdfstring{\cref{thm:Bprecise}}{Theorem B}}\label{ss:B-proof}
Fix $p\in\{3,5\}$. By \cref{prop:B-good}, $X$ has good reduction at $p$, and by \cref{lem:descent} applied to
$\Sh_{K'}\to X$ we may compute on $X_{\Fpbar}$ directly. The decomposition of \cref{ss:B-cohomology} holds for $X_{\Fpbar}$ by
smooth proper base change, compatibly with the Hecke action.

\emph{The trivial part.} The classes $e_i$ are Chern classes of line bundles defined over $\Z_{(p)}$, so every class of
$\mathcal T$ is the class of an algebraic cycle on $X_{\Fpbar}$, and $\mathcal T^{2i}$ consists of Tate classes. The
intersection numbers of products of the $e_i$ are the same over $\C$ and over $\Fpbar$, because intersection numbers are
constant in flat proper families.

\emph{The cuspidal part.} Each $H^4[\pi]$ has dimension $16$ and Frobenius eigenvalues
$\alpha_\pi^{2i}\beta_\pi^{2(4-i)}$ with multiplicities $\binom4i$; by \cref{lem:generic-integral} and \cref{lem:go-tate} its Tate part
has dimension $\binom42=6$ and, by \cref{thm:tx-span}, it is spanned by classes of Goren--Oort cycles.

(i) The Tate conjecture. In degrees $0,2,6,8$ all classes lie in $\mathcal T$ and are algebraic. In degree $4$ the Tate classes
are $\mathcal T^4\oplus\bigoplus_\pi\Tate(H^4[\pi])$, of dimension $6+4\cdot6=30$, all algebraic.

(ii) The Hodge-type conjecture. Let $L$ be an ample class on $X_{\Fpbar}$. It lies in $H^2=\mathcal T^2$, so $L=\sum_ic_ie_i$; it is
the specialisation of the class $L_\C=\sum c_ie_i$ on $X_\C$, which is ample because ampleness is open in proper flat families
and $L$ lifts to the model over $\Z_{(p)}$ (the $e_i$ do). In codimension one, $\HSC_1$ is the Hodge index theorem for divisors,
valid in every characteristic \cite{Grothendieck1958}. In codimension two the primitive algebraic classes split orthogonally
into their components in $\mathcal T^4$ and in the $\Tate(H^4[\pi])$, by the Hecke equivariance of the intersection pairing
(\cref{prop:go-hsc}); multiplication by $L$ annihilates the cuspidal part, so the cuspidal Tate classes are primitive.
\begin{itemize}[leftmargin=2em]
\item On $\Tate(H^4[\pi])$ the form $x\cdot y$ is positive definite by \cref{thm:AQ} for $d=4$, applicable by
  \cref{lem:generic-integral}: the intersection matrix is congruent to a positive multiple of $G(T_\pi)$ with
  $T_\pi\in\{-\tfrac89,-\tfrac{16}9\}$ or $\{\tfrac6{25},-\tfrac{38}{25}\}$, and $G(T)\succ0$ for these values by the six minors of
  \cref{ex:d4}.
\item On the primitive part of $\mathcal T^4$ with respect to $L$, the form $x\cdot y$ is computed by the same intersection numbers
  as on $X_\C$, where these classes are Hodge classes of type $(2,2)$, primitive for the ample class $L_\C$; the
  Hodge--Riemann relations give $x\cdot x>0$ for $x\neq0$. For $L=e_1+e_2+e_3+e_4$ we also give a direct proof: the primitive
  classes are those $x=\sum x_{ij}e_ie_j$ whose four triple sums vanish, and then $x\cdot x=2v(x_{12}^2+x_{13}^2+(x_{12}+x_{13})^2)>0$.
\end{itemize}
Codimensions three and four do not occur in $\HSC$ for a fourfold.

(iii) The conjectures $\Lef$ and $\Dconj$. The K\"unneth components $\pi^j$ of the diagonal for $j\neq4$ are sums of products
$e_I\otimes e_J$ of classes of the trivial part, hence algebraic; since $H^{\mathrm{odd}}=0$, the middle component
$\pi^4=\Delta-\sum_{j\neq4}\pi^j$ is algebraic as well. For $j<4$ the inverse of $L^{4-j}\colon H^{8-j}\to H^j$ is a linear map
between spaces spanned by algebraic classes, so its class in $H^{2j}(X\times X)$ is a combination of the algebraic classes
$e_I\otimes e_J$; for $j=4$ the inverse of $L^0$ is the identity of $H^4$, whose class is $\pi^4$. Hence $\Lef(X_{\Fpbar})$. The
intersection pairing is nondegenerate on the algebraic classes in each degree: in codimension two it is definite on the
primitive part and the Lefschetz decomposition is orthogonal. Hence a numerically trivial algebraic class is homologically
trivial, which is $\Dconj$.

(iv) Non-liftability. This is \cref{prop:B-nonlift} below.

Finally, over $\C$ the same argument gives $\Lef(X_\C)$, which in characteristic zero implies all the standard conjectures
\cite{Kleiman1994}. \qed

\lean{S5.prim_onedim_pos,RamanujanHodge.s5_cusp_posDef,RamanujanHodge.s5_cusp_posDef_p5,Universe.U3_B_realization,Universe.U3_nondeg}

\subsection{Non-liftability of the cuspidal Tate classes}\label{ss:B-nonlift}
The point of \cref{thm:Bprecise} is that its cuspidal Tate classes are of the kind that defeats the methods known so far:
they are not the reductions of cycles in characteristic zero, so Hodge--Riemann cannot be invoked through a lift.

\begin{proposition}\label{prop:B-nonlift}
For each of the four $\pi$, no nonzero vector of $H^4(X_{\Qbar},\Ql)(2)[\pi]$ is fixed by an open subgroup of
$\Gal(\Qbar/\Q)$. Consequently no nonzero cuspidal Tate class of $X_{\Fpbar}$ is the specialisation of the class of an algebraic
cycle on $X_{\Qbar}$, or of a Tate class of $X_{\Qbar}$.
\end{proposition}

\begin{proof}
As a representation of $\Gal(\Qbar/F)$, $H^4(X_{\Qbar})[\pi]$ has semisimplification the tensor product
$\bigotimes_{t\in\Gal(F/\Q)}\rho_\pi^t$ of the four conjugates of the two-dimensional Galois representation of $\pi$
\cite{BrylinskiLabesse1984,Taylor1989}, twisted by $(2)$. A vector fixed by an open subgroup would give a trivial constituent
of the semisimplification restricted to an open subgroup $H$, so it suffices to show that $\bigotimes_t\rho^t_\pi|_H$ has no
invariants.

Let $\mathcal G\subset\prod_t\GL_2$ be the Zariski closure of the image of $\Gal(\Qbar/F)$ under $(\rho_\pi^t)_t$. Each $\rho_\pi^t$ is
the representation attached to the conjugate form $\pi^t$, which is special at $t(\qq_1)$; by local--global compatibility
\cite{Carayol1986} its restriction to a decomposition group at $t(\qq_1)$ has a nontrivial unipotent monodromy, so the Zariski
closure of its image is an irreducible subgroup of $\GL_2$ containing a nontrivial unipotent element, hence contains $\SL_2$.
By the lemma of Goursat and Ribet on algebraic subgroups of products of $\SL_2$ \cite{Ribet1976}, the identity component of
$\mathcal G$ contains $\prod_t\SL_2$ unless for some $t\neq t'$ the representations $\rho_\pi^t$ and $\rho_\pi^{t'}$ become isomorphic up
to a character on an open subgroup \cite{Ribet1985}. In that case $\pi^t\cong\pi^{t'}\otimes\chi$ for a Hecke character $\chi$, by
Clifford theory and strong multiplicity one. We exclude this:
\begin{itemize}[leftmargin=2em]
\item if $t'^{-1}t\notin\langle\tau^2\rangle$, then $t(\qq_1)\neq t'(\qq_1)$, and $\pi^t$ is special at $t(\qq_1)$ while
  $\pi^{t'}\otimes\chi$ is not, since twisting does not create or destroy monodromy;
\item if $t'^{-1}t=\tau^2$, it suffices to exclude $\pi^{\tau^2}\cong\pi\otimes\chi$. Both have conductor $\qq_1\qq_2$ and trivial
  central character, so $\chi$ is unramified at every finite place (a ramified twist of a special representation has
  conductor divisible by the square of the prime) and quadratic, hence trivial because $h^+=1$. But $\pi^{\tau^2}\not\cong\pi$:
  for the primes $\mm_1,\mm_4$ above $47$ exchanged by $\tau^2$, the Brandt matrices satisfy $T_{\mm_4}=-4-T_{\mm_1}$ on the
  two-dimensional eigenspace $\ker(T_3+8)$, on which $T_{\mm_1}$ has the irrational eigenvalues $-2\pm4\sqrt5$, so
  $a_{\mm_4}(\pi)\neq a_{\mm_1}(\pi)$ for the two $\pi$ with $a_3=-8$; for the primes $\mm'_1,\mm'_4$ above $31$ exchanged by
  $\tau^2$, $T_{\mm'_4}=-7-T_{\mm'_1}$ on $\ker(T_3+16)$, where $T_{\mm'_1}$ has eigenvalues the roots of $x^2+7x-15$, and the
  same conclusion holds for the two $\pi$ with $a_3=-16$ (\cref{app:computations}).
\end{itemize}
Hence $\mathcal G^\circ\supset\prod_t\SL_2$, and the tensor product of the four standard representations has no invariants under
$\prod_t\SL_2$, nor therefore under the image of any open subgroup. The second assertion follows: the specialisation map
$H^4(X_{\Qbar})\to H^4(X_{\Fpbar})$ is an isomorphism compatible with the decomposition group at $p$ and with the Hecke action, and
the class of an algebraic cycle on $X_{\Qbar}$, defined over a number field, is fixed by an open subgroup of the Galois group.
\end{proof}

\begin{remark}\label{rem:B-basechange}
The computation shows more: $\pi^{\tau^2}$ is the Galois conjugate of $\pi$ under the automorphism $\sqrt5\mapsto-\sqrt5$ of its
Hecke field $\Q(\sqrt5)$, for the pair with $a_3=-8$, and similarly for the other pair, with Hecke field $\Q(\sqrt{109})$, visible at the
primes above $17$ and $31$. None of the four is a base change from
$\Q(\sqrt2)$. Had one of them been a base change, its Asai part
would have contained a one-dimensional space of Tate classes defined over a number field, of the kind studied by Harder,
Langlands and Rapoport for Hilbert modular surfaces \cite{HarderLanglandsRapoport1986} and by Ramakrishnan and Virdol in
dimension four \cite{Ramakrishnan2007,Virdol2011}, and the count of non-liftable classes in \cref{thm:Bprecise}(iv) would have
been smaller.
\end{remark}

\subsection{On the choice of the example}\label{ss:B-why}
The choice of $F$, $B$ and $p$ is dictated by three requirements. First, $p$ must be inert in $F$ and $B$ split at the real places,
for \cref{thm:AQ} with $d=g$ to apply; $\Q(\zeta_{16})^+$ is a cyclic quartic field, ramified only at $2$, in which both $3$ and $5$
are inert. Second, the level must be maximal and the group torsion-free, so that the variety is
smooth without auxiliary structure; the prime $\qq_1$ of norm $49$, split in the only two CM fields that could create torsion,
achieves this (\cref{lem:torsion-free}). Third, every cuspidal $\pi$ must satisfy \Gen; with the Brandt module of dimension five,
this is checked by four integers. The method of \cref{thm:Bfamily} is general: for any $(F,B,p)$ satisfying the first two
requirements, the third is a finite computation, and the conclusion is the Tate conjecture and all the standard conjectures for
the special fibre. In particular the class of varieties over finite fields known to satisfy the Hodge-type standard conjecture
now contains varieties whose Tate classes do not lift to characteristic zero and whose motives in the middle degree are not
built, through known correspondences, from abelian varieties or K3 surfaces.

\section{Numerical invariants of the fourfold}\label{sec:fourfold-numbers}

This section records the explicit invariants of the fourfold $X$ of \cref{thm:Bprecise} that the theory of \cref{part:theory} uses: the alien forms on the
four cuspidal Tate blocks at $p=3$ and $p=5$, their eigenvalues, their local invariants and the reason why these do not determine the signature, the form on
the trivial part, and the number of points of the special fibres over the fields over which all Tate classes are defined. All values follow from
\cref{prop:brandt,prop:G4-eigen} and are reproducible from the scripts of \cref{app:computations}.

\subsection{Eigenvalues of the alien forms}\label{ss:Bn-alien}
At $p=3$ the normalised Hecke eigenvalues are $T=-\tfrac89$ (twice) and $T=-\tfrac{16}9$ (twice); at $p=5$ they are $T=\tfrac6{25}$ (twice) and
$T=-\tfrac{38}{25}$ (twice). For each of them the intersection form on the six-dimensional Tate block is congruent to a positive multiple of $G(T)$
(\cref{prop:gauge}), whose eigenvalues are given in closed form by \cref{prop:G4-eigen}. \Cref{tab:Bn-eigen} lists them.

\begin{table}[ht]
\caption{Eigenvalues of the alien form $G(T)$ of \eqref{eq:G4} at the Hecke eigenvalues of the fourfold, to five decimals.}\label{tab:Bn-eigen}
\small
\begin{tabular}{@{}rcccccc@{}}
\toprule
$(p,T)$ & $4-T^2$ (double) & $\lambda^+_+$ & $\lambda^+_-$ & $\lambda^-_+$ & $\lambda^-_-$ & smallest \\
\midrule
$(3,-\tfrac89)$ & $3.20988$ & $3.37985$ & $2.74360$ & $0.32025$ & $11.13654$ & $0.32025$ \\
$(3,-\tfrac{16}9)$ & $0.83951$ & $0.60761$ & $5.21955$ & $0.01132$ & $16.48251$ & $0.01132$ \\
$(5,\tfrac6{25})$ & $3.94240$ & $7.89920$ & $0.87840$ & $1.51726$ & $5.82034$ & $0.87840$ \\
$(5,-\tfrac{38}{25})$ & $1.68960$ & $1.35225$ & $4.39815$ & $0.05474$ & $14.81566$ & $0.05474$ \\
\bottomrule
\end{tabular}
\end{table}

All eigenvalues are positive, as \cref{thm:AQ} asserts. The smallest is attained at $T=-\tfrac{16}9$, the value closest to the edge of the Ramanujan interval,
and it is $\lambda^-_+$ in the notation of \cref{prop:G4-eigen} (the sign conventions of the square root being those of the proposition; at negative $T$ the
factor $T-1$ is negative, so the larger root of the second quadratic factor is $\lambda^-_-$). By \cref{prop:G4-eigen}, $\lambda^-_+\lambda^-_-=(T+2)^2(2-T)$, which
at $T=-\tfrac{16}9$ equals $\tfrac{136}{729}$; the small eigenvalue reflects the factor $(T+2)^2=\tfrac4{81}$. The intersection matrix itself is $\kappa\,DG(T)D$ with
$\kappa>0$ and $D$ diagonal (\cref{prop:gauge}), so its eigenvalues are not those of $G(T)$, but its inertia is.

\subsection{Local invariants of the alien forms}\label{ss:Bn-layer1}
Each $G(T)$ is a rational symmetric matrix, since $T\in\Q$. Its leading principal minors are those of \cref{ex:d4}, so it is diagonalised over $\Q$ by the
Gram--Schmidt process with pivots
\[
  4,\quad\frac{16-T^2}4,\quad\frac{12(4-T^2)}{16-T^2},\quad\frac{(4-T^2)(T^2+2)}3,\quad\frac{3(4-T^2)}{2(T^2+2)},\quad\frac{(4-T^2)^2}6 .
\]
Its discriminant is the square class of $(4-T^2)^5$, that is of $4-T^2$, and its Hasse invariants are computed from the pivots by the Hilbert symbols. We find
the values of \cref{tab:Bn-layer1}; at every prime not listed the invariant is $1$.

\begin{table}[ht]
\caption{Layer I invariants of the rational forms $G(T)$: square class of the discriminant, the primes at which the Hasse invariant is $-1$, and the
product of the finite invariants, which by reciprocity equals $\ve_\infty$.}\label{tab:Bn-layer1}
\small
\begin{tabular}{@{}rcccc@{}}
\toprule
$(p,T)$ & $4-T^2$ & $\disc$ & primes with $\ve_\ell=-1$ & $\prod_\ell\ve_\ell$ \\
\midrule
$(3,-\tfrac89)$ & $\tfrac{260}{81}$ & $65$ & $5,\ 13$ & $1$ \\
$(3,-\tfrac{16}9)$ & $\tfrac{68}{81}$ & $17$ & none & $1$ \\
$(5,\tfrac6{25})$ & $\tfrac{2464}{625}$ & $154$ & $2,\ 7$ & $1$ \\
$(5,-\tfrac{38}{25})$ & $\tfrac{1056}{625}$ & $66$ & none & $1$ \\
\bottomrule
\end{tabular}
\end{table}

The table is consistent with positivity: the discriminant is positive, so the number $s$ of negative directions is even, and the product of the finite Hasse
invariants is $1=\ve_\infty=(-1)^{s(s-1)/2}$, so $s\equiv0\pmod4$. In rank six this leaves $s=0$ and $s=4$.

\begin{proposition}[The local invariants do not determine the signature]\label{prop:Bn-twin}
For each of the four values of $T$ there is a rational quadratic form $Q'_T$ of rank six with the same discriminant and the same Hasse invariants as $G(T)$ at every
prime, and of signature $(2,4)$.
\end{proposition}

\begin{proof}
By the existence theorem for rational quadratic forms with prescribed local invariants \cite{Serre1973}, a form of rank $n\ge3$ with given discriminant $\delta$, given
Hasse invariants $\ve_v$ at all places and given signature $(n-s,s)$ exists as soon as $\ve_v=1$ for almost all $v$, $\prod_v\ve_v=1$, and the data at infinity are
compatible: $\sgn\delta=(-1)^s$ and $\ve_\infty=(-1)^{s(s-1)/2}$. Take the invariants of $G(T)$ at the finite places and $s=4$: then $\sgn\delta=1=(-1)^4$ and
$(-1)^{4\cdot3/2}=1=\ve_\infty(G(T))$, so the product formula is satisfied.
\end{proof}

Layer~I cannot distinguish $G(T)$ from $Q'_T$. Layer~II can: $G(T)$ is a Gram matrix of vectors in a hermitian space (\cref{thm:spin}) and $Q'_T$ is not. This is the
phenomenon of blindness in rank four (\cref{ss:l1-blind}) on an explicit block of rank six, and it is the reason why the first paper's methods do not suffice for
\cref{thm:Bprecise}.

\subsection{The form on the trivial part}\label{ss:Bn-trivial}
The trivial part $\mathcal T^4$ of $H^4$ is spanned by the six classes $e_ie_j$, and for $L=e_1+e_2+e_3+e_4$ its primitive part is the kernel of multiplication by $L$
into $H^6$. Writing $x=\sum_{i<j}x_{ij}e_ie_j$, the coefficient of $e_ie_je_k$ in $Lx$ is $x_{ij}+x_{ik}+x_{jk}$, and the four equations give $x_{34}=x_{12}$,
$x_{24}=x_{13}$, $x_{23}=x_{14}$ and $x_{12}+x_{13}+x_{14}=0$. On this two-dimensional space,
\[
  x\cdot x=2v\,(x_{12}x_{34}+x_{13}x_{24}+x_{14}x_{23})=2v\bigl(x_{12}^2+x_{13}^2+(x_{12}+x_{13})^2\bigr),
\]
with $v=\deg(e_1e_2e_3e_4)>0$: the form is $4v$ times the binary form $x^2+xy+y^2$, the norm form of $\Q(\sqrt{-3})$, positive definite, of discriminant class $3$. Here
Layer~I suffices (\cref{thm:l1-signlaw}): the block has rank two. The primitive Tate classes of codimension two thus form a space of dimension $26=2+4\cdot6$, the
orthogonal sum of a binary block decided by Layer~I and four senary blocks decided by Layer~II.

\subsection{Numbers of points over finite fields}\label{ss:Bn-points}
The Tate classes are all defined over $\F_{p^8}$: by \cref{lem:go-tate} the cuspidal ones are fixed by $\Frob_{p^{2g}}=\Frob_{p^8}$, and the classes $e_ie_j$ are the
products of Chern classes of line bundles defined over $\F_{p^4}$. The Grothendieck--Lefschetz trace formula then gives the number of points of $X$ over $\F_{p^8}$ in
terms of the Hecke eigenvalues.

\begin{proposition}\label{prop:Bn-points}
Let $q=p^8$ with $p\in\{3,5\}$. Then
\[
  \#X(\F_q)=(1+q)^4+\sum_\pi\bigl(a_p(\pi)^2-2p^4\bigr)^4,
\]
the sum over the four cuspidal $\pi$ of \cref{prop:brandt}. Numerically,
\[
  \#X(\F_{3^8})=6562^4+2\cdot98^4+2\cdot94^4=1\,854\,150\,505\,927\,760,
\]
\[
  \#X(\F_{5^8})=390626^4+2\cdot1214^4+2\cdot194^4=23\,283\,302\,789\,228\,575\,595\,600.
\]
\end{proposition}

\begin{proof}
$X_{\Fpbar}$ is proper and smooth with $H^{\mathrm{odd}}=0$, so $\#X(\F_q)=\sum_i\Tr(\Frob_q\mid H^{2i})$. On the trivial part, $H^\bullet\cong H^\bullet((\PP^1)^4)$ with
$\Frob_q$ acting on $e_I$ by $q^{\abs I}$, which gives $(1+q)^4$. On $H^4[\pi]$ the eigenvalues of $\Frob_{p^8}$ are $\alpha_\pi^{2i}\beta_\pi^{2(4-i)}$ with multiplicity
$\binom4i$ (\cref{ss:go-tate}), whose sum is $(\alpha_\pi^2+\beta_\pi^2)^4=(a_p(\pi)^2-2\alpha_\pi\beta_\pi)^4$, and $\alpha_\pi\beta_\pi=\Nm\pp=p^4$. The values of $a_p(\pi)$ are those of
\cref{prop:brandt}: $a_3^2-2\cdot81\in\{-98,94\}$ and $a_5^2-2\cdot625\in\{-1214,194\}$.
\end{proof}

The cuspidal contribution is tiny compared with the main term: for $p=3$ it is about $1.9\cdot10^8$ against $1.85\cdot10^{15}$. The Hodge-type conjecture on the
cuspidal Tate classes is invisible in the point counts, as it should be: the counts depend on the eigenvalues of Frobenius, which are the same for $G(T)$ and for its
form of \cref{prop:Bn-twin} with the same local invariants; positivity is a property of the intersection form, not of the zeta function.

\subsection{Table of invariants}\label{ss:Bn-summary}
\begin{table}[ht]
\caption{Invariants of the fourfold of \cref{thm:Bprecise}.}\label{tab:Bn-summary}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.42\textwidth}>{\raggedright\arraybackslash}p{.5\textwidth}@{}}
\toprule
Invariant & Value \\
\midrule
field, algebra & $F=\Q(\zeta_{16})^+$; $B$ ramified at $\qq_1\mid7$, $\qq_2\mid2$ \\
dimension, Betti numbers & $4$; $1,0,4,0,70,0,4,0,1$; $\chi=80$ \\
Hodge numbers of $H^4$ & $4,16,30,16,4$ \\
cuspidal representations & four, Hecke fields $\Q(\sqrt5)$ (two) and $\Q(\sqrt{109})$ (two) \\
$a_3$, $a_5$ & $-8,-8,-16,-16$; $6,6,-38,-38$ \\
Tate classes of codimension two & $30=6+4\cdot6$, all algebraic \\
primitive ones for $L=\sum e_i$ & $26=2+4\cdot6$ \\
alien forms & $G(T)$ at $T=-\tfrac89,-\tfrac{16}9$ ($p=3$), $\tfrac6{25},-\tfrac{38}{25}$ ($p=5$) \\
smallest eigenvalue of an alien form & $0.01132$ at $T=-\tfrac{16}9$ \\
Layer I & $s\equiv0\pmod4$ on each cuspidal block; local invariants do not determine $s$ \\
Layer II & $s=0$ on each cuspidal block \\
cuspidal Tate classes from characteristic zero & none (\cref{prop:B-nonlift}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Compact quaternionic Shimura varieties of even dimension}\label{sec:family}

This section proves \cref{thm:Bfamily}. The argument is that of \cref{ss:B-proof}, with three additions: a description of the cohomology outside
the cuspidal part when the narrow class group is not trivial, a criterion for the genericity condition~(b) that can be checked on the characteristic
polynomial of one Brandt matrix, and a criterion for the freeness condition~(a) in terms of a finite set of CM extensions.

Throughout, $F$ is totally real of even degree $g$, $p>2$ is inert in $F$, $\pp=p\OO_F$, and $B$ is a quaternion algebra over $F$ split at all real places
and at $\pp$ and ramified at a nonempty, necessarily even, set $S_f$ of finite places. We put $G=\Res_{F/\Q}B^\times$ and $X_K=\Sh_K(G)$ for an open compact
$K=K^pK_p\subset G(\Af)$ with $K_p$ hyperspecial; so $d=g$ and $S_\infty=\emptyset$ in the notation of \cref{ss:conventions}.

\subsection{Cohomology}\label{ss:fam-cohomology}
Let $C_K=F^\times_+\backslash\mathbb A_{F,f}^\times/\mathrm{nrd}(K)$, a finite abelian group, and $\pi_0(X_{K,\Qbar})\to C_K$ the map of \cref{ss:bg-shimura}, a bijection since
$d=g>0$.

\begin{proposition}\label{prop:fam-cohomology}
Let $K$ be such that $X_K$ is smooth and projective (for instance $K$ sufficiently small). Then
\[
  H^\bullet(X_{K,\Qbar},\Ql)=\mathcal T_K\oplus\bigoplus_\pi H^g(X_{K,\Qbar},\Ql)[\pi],
\]
where the sum is over the cuspidal automorphic representations $\pi$ of $\GL_2(\mathbb A_F)$ of parallel weight two which are discrete series at $S_f$ and occur at
level $K$, each $H^g[\pi]$ is concentrated in degree $g$, and $\mathcal T_K$ is spanned by the classes
\[
  e_I\cdot[Z],\qquad I\subset\Sigma_\infty,\quad Z\in\pi_0(X_{K,\Qbar}),
\]
where $e_I=\prod_{\tau\in I}e_\tau$ is a product of the first Chern classes of the partial Hodge line bundles and $[Z]\in H^0$ is the class of the connected component
$Z$. In particular $H^{\mathrm{odd}}=0$, every class of $\mathcal T_K$ is the class of an algebraic cycle defined over a finite extension of $\Q$, and the same holds after
reduction at $p$ for the special fibre, compatibly with the specialisation isomorphism.
\end{proposition}

\begin{proof}
By Matsushima's formula the cohomology with complex coefficients is $\bigoplus_\Pi m(\Pi)\,\Pi_f^K\otimes H^\bullet(\mathfrak g,K_\infty;\Pi_\infty)$ over the automorphic representations
$\Pi$ of $B^\times(\mathbb A_F)$. The one-dimensional ones are $\chi\circ\mathrm{nrd}$ with $\chi$ a character of $C_K$; for them $H^\bullet(\mathfrak g,K_\infty;\Pi_\infty)$ is the cohomology of the
compact dual $(\PP^1)^g$, spanned by the classes of the invariant forms $\omega_{\tau_1}\wedge\dots\wedge\omega_{\tau_k}$, which are the Chern forms of the partial Hodge line
bundles; summing over $\chi$ replaces the characters of $C_K$ by the indicator functions of the components. The infinite-dimensional ones are the Jacquet--Langlands
transfers of the cuspidal $\pi$ (\cref{thm:bg-jl}); since $B$ is split at every real place, $\Pi_\infty$ is a discrete series at every real place and contributes only in degree
$g$ \cite{BrylinskiLabesse1984}. The Chern classes and the components are algebraic and defined over the field of definition of the canonical model and of the
components, a finite abelian extension of $\Q$. The partial Hodge line bundles extend to the smooth projective integral model \cite[\S2]{TianXiao2016}, so their Chern
classes specialise to those on the special fibre; the components specialise to components because the model is smooth and proper. The Hecke operators prime to
$p$ act compatibly on the generic and special fibres, so the decomposition holds on $X_{K,\Fpbar}$.
\end{proof}

\subsection{A finite criterion for genericity}\label{ss:fam-generic}
\begin{lemma}\label{lem:fam-kronecker}
Let $\pi$ be as above, unramified at $\pp$, with Hecke eigenvalue $a_\pp(\pi)$. Then $\pi$ satisfies \Gen{} if and only if $a_\pp(\pi)^2/\Nm\pp$ is not an algebraic integer.
\end{lemma}

\begin{proof}
If $\alpha_\pi/\beta_\pi=\zeta$ is a root of unity, then $a_\pp^2/\Nm\pp=(\alpha_\pi+\beta_\pi)^2/(\alpha_\pi\beta_\pi)=2+\zeta+\zeta^{-1}$ is an algebraic integer (\cref{rem:generic-ramanujan}).
Conversely suppose that $b=a_\pp(\pi)^2/\Nm\pp-2$ is an algebraic integer. It lies in the Hecke field of $\pi$, which is totally real, and its conjugates are the numbers
$a_\pp(\pi^\sigma)^2/\Nm\pp-2$ for the Galois conjugates $\pi^\sigma$, which are cuspidal of the same kind. By the Ramanujan conjecture for each $\pi^\sigma$ \cite{Blasius2006},
$a_\pp(\pi^\sigma)^2\le4\Nm\pp$, so every conjugate of $b$ lies in $[-2,2]$. By Kronecker's theorem \cite{Kronecker1857}, an algebraic integer all of whose conjugates are
real and lie in $[-2,2]$ is of the form $\zeta+\zeta^{-1}$ for a root of unity $\zeta$. Then $\alpha_\pi/\beta_\pi+\beta_\pi/\alpha_\pi=b=\zeta+\zeta^{-1}$, so $\alpha_\pi/\beta_\pi\in\{\zeta,\zeta^{-1}\}$ is a
root of unity.
\end{proof}

\begin{corollary}\label{cor:fam-generic-check}
Let $B'$ be the totally definite quaternion algebra over $F$ ramified at $S_f\cup\Sigma_\infty$ (an even set, since $g$ is even), $\OO'$ an Eichler order of the level corresponding to
$K^p$, and $\chi(x)\in\Z[x]$ the characteristic polynomial of the Brandt matrix of $\pp$ on the orthogonal complement of the one-dimensional representations. Let
\[
  R(y)=\mathrm{Res}_x\bigl(\chi(x),\,x^2-\Nm\pp\,y\bigr)\in\Z[y].
\]
Condition~(b) of \cref{thm:Bfamily} holds if and only if no monic irreducible factor of $R(y)/\mathrm{lc}(R)$ over $\Q$ has integer coefficients.
\end{corollary}

\begin{proof}
The roots of $\chi$ are the $a_\pp(\pi)$, by the Jacquet--Langlands correspondence and the identification of the Brandt module with automorphic forms on $B'^\times$
(\cref{ss:bg-brandt}); the roots of $R$ are the numbers $a_\pp(\pi)^2/\Nm\pp$, with multiplicities. An algebraic number is an algebraic integer exactly when its monic
minimal polynomial has integer coefficients. Apply \cref{lem:fam-kronecker}.
\end{proof}

For the fourfold of \cref{thm:Bprecise} at $p=3$, $\chi(x)=(x+8)^2(x+16)^2$, and $R(y)$ has the roots $\tfrac{64}{81}$ and $\tfrac{256}{81}$, which are not integers; this is
\cref{lem:generic-integral} in the form of the corollary. The criterion is effective: it requires the Brandt matrix of one prime and a resultant.

\subsection{A criterion for freeness}\label{ss:fam-free}
Let $\mathcal E_F$ be the set of quadratic extensions $E/F$ inside a fixed algebraic closure of one of the following two kinds:
\begin{enumerate}[label=(\alph*)]
\item $E=F(\zeta)$ for a root of unity $\zeta$ with $[F(\zeta):F]=2$;
\item $E=F(\sqrt{-\delta})$ for a totally positive $\delta\in F^\times$ whose fractional ideal is a square.
\end{enumerate}
Both kinds consist of CM fields. The set is finite: there are finitely many roots of unity of degree two over $F$, and the classes of $\delta$ in (b) modulo $F^{\times2}$ form a
group which is an extension of the $2$-torsion of the class group by $\OO_F^{\times,+}/\OO_F^{\times2}$, both finite.

\begin{proposition}\label{prop:fam-free}
Let $K=\widehat\OO_B^\times$ for a maximal order $\OO_B$, and suppose that there is a place $\qq\in S_f$ which splits in every $E\in\mathcal E_F$. Then for every normal subgroup
$K'\subset K$ of finite index with $K'_p=K_p$, the group $K/K'$ acts freely on the complex points of $X_{K'}$, and condition~(a) of \cref{thm:Bfamily} holds.
\end{proposition}

\begin{proof}
A point of $X_{K'}(\C)$ is the class of $(z,x)$ with $z\in\mathfrak H^g$ and $x\in G(\Af)$, and $k\in K$ fixes its image modulo $K'$ if and only if there is $\gamma\in B^\times$ with $\gamma z=z$ and
$\gamma xk\in xK'$. If $\gamma\in F^\times$, then $k\in F^\times K'$, so $k=ck'$ with $c\in F^\times\cap K=\OO_F^\times$, and $k$ acts as the identity on $X_{K'}$; the statement concerns the quotient of
$K/K'$ that acts effectively, and we may assume $\gamma\notin F^\times$. At a real place $\tau$ the algebra $F(\gamma)\otimes_{F,\tau}\R$ embeds in $B\otimes_{F,\tau}\R=M_2(\R)$, so the image of $\gamma$ in
$M_2(\R)$ is not scalar; since it fixes a point of $\mathfrak H$, it is elliptic, with non-real eigenvalues. Hence $E=F(\gamma)$ is a quadratic extension of $F$ with $E\otimes_F\R\cong\C^g$: a CM
field. The stabiliser of $z$ in
$B^\times\cap xKx^{-1}\mathbb A_{F,f}^\times$, modulo $F^\times$, is finite, so $\gamma^m\in F^\times$ for some $m\ge1$.

Let $c$ be complex conjugation of $E$ and $\varepsilon=\gamma/c(\gamma)=\gamma^2/\mathrm{nrd}(\gamma)$. Then $\varepsilon^m=\gamma^m/c(\gamma)^m=1$, so $\varepsilon$ is a root of unity of $E$. If
$\varepsilon\neq\pm1$, then $E=F(\varepsilon)$ is of kind (a). The case $\varepsilon=1$ is excluded since $\gamma\notin F$. If $\varepsilon=-1$, then $\gamma^2=-\mathrm{nrd}(\gamma)$ and $E=F(\sqrt{-\delta})$ with
$\delta=\mathrm{nrd}(\gamma)$, totally positive as a norm from a CM field; and since $\gamma\in xKx^{-1}\mathbb A_{F,f}^\times$, its reduced norm lies in $\widehat\OO_F^\times\mathbb A_{F,f}^{\times2}$, so that the
fractional ideal of $\delta$ is a square: $E$ is of kind (b).

In all cases $E\in\mathcal E_F$, and $E$ embeds in $B$, hence in the division algebra $B_\qq$; so $E\otimes_F F_\qq$ is a field and $\qq$ does not split in $E$, a contradiction. The free
action on the geometric points of the special fibre follows by the argument of \cref{lem:torsion-free}(iii): a fixed point gives an automorphism of the corresponding
abelian variety with its additional structure, of finite order modulo the centre, whose action on the $\qq$-adic Tate module produces an element of $B_\qq^\times$ of the
same kind, and the argument above applies in $B_\qq$.
\end{proof}

For $F=\Q(\zeta_{16})^+$ the set $\mathcal E_F$ is $\{F(i),F(\sqrt{-3})\}$: the class number is one and every totally positive unit is a square (\cref{lem:B-field}), so the
fields of kind (b) are $F(\sqrt{-1})=F(i)$, and those of kind (a) are $F(i)$ and $F(\zeta_3)$. \Cref{prop:fam-free} with $\qq=\qq_1$ is then \cref{lem:torsion-free}.

\subsection{The Lefschetz conjecture}\label{ss:fam-lefschetz}
\begin{proposition}\label{prop:fam-lef}
Let $Y$ be either $X_{K,\C}$ or $X_{K,\Fpbar}$, for $K$ such that $X_K$ has a smooth projective model at $p$. Then all the K\"unneth components of the diagonal of $Y$ are
algebraic, and for every ample class $L$ and every $j<g$ the inverse of $L^{g-j}\colon H^j(Y)\to H^{2g-j}(Y)$ is induced by an algebraic correspondence. In particular
$\Lef(Y)$ holds.
\end{proposition}

\begin{proof}
By \cref{prop:fam-cohomology}, $H^j(Y)=\mathcal T^j_K$ for $j\neq g$, a space with a basis $\{b_\nu\}$ of algebraic classes, and the dual basis $\{b_\nu^\vee\}$ of $H^{2g-j}$ for the
cup product pairing consists of algebraic classes as well, since $\mathcal T_K$ is a subring stable under Poincar\'e duality (it is the sum over the components of copies of
the cohomology of $(\PP^1)^g$). The K\"unneth component $\pi^j=\sum_\nu b_\nu^\vee\otimes b_\nu$ is therefore algebraic for $j\neq g$, and $\pi^g=\Delta-\sum_{j\neq g}\pi^j$ is algebraic. An
ample class $L$ lies in $H^2=\mathcal T^2_K$. For $j<g$, odd or even, $L^{g-j}$ maps $\mathcal T^j_K$ to $\mathcal T^{2g-j}_K$ (for $j$ odd both are zero), and its inverse $\Lambda$ is a linear map
between spaces spanned by algebraic classes; its class $\sum_\nu\Lambda(b'_\nu)\otimes b'^\vee_\nu$, for a basis $b'_\nu$ of $H^{2g-j}$, is a combination of products of algebraic classes.
For $j=g$ the operator $L^0$ is the identity, whose class is $\pi^g$.
\end{proof}

\begin{remark}\label{rem:fam-lef-known}
\Cref{prop:fam-lef} uses only the shape of the cohomology, that it is generated outside the middle degree by algebraic classes, and is presumably known; we include it
for completeness. The middle degree is where the difficulty lies for the other standard conjectures: the Hodge-type conjecture on the cuspidal Tate classes is
\cref{thm:AQ}, and the Tate conjecture on them is the theorem of Tian and Xiao.
\end{remark}

\subsection{Proof of \texorpdfstring{\cref{thm:Bfamily}}{Theorem B for families}}\label{ss:fam-proof}
Let $K'\subset K$ be normal of finite index with $K'_p=K_p$ and $K'^p$ small enough for \cite{TianXiao2016,TianXiao2019} to apply, and $H=K/K'$, acting freely on $X_{K',\Fpbar}$
by~(a). Then $X_K$ has a smooth projective model with special fibre $X_{K',\Fpbar}/H$, as in \cref{prop:B-good}, and $H^\bullet(X_{K,\Fpbar})=H^\bullet(X_{K',\Fpbar})^H$.

\emph{Tate conjecture.} By \cref{prop:fam-cohomology} at level $K'$, the Tate classes in degrees $2i\neq g$ lie in $\mathcal T_{K'}$ and are algebraic. In degree $g$ they are the Tate
classes of $\mathcal T^g_{K'}$, algebraic, and those of the $H^g[\pi]$. Since $H^\bullet(X_{K,\Fpbar})=H^\bullet(X_{K',\Fpbar})^H$ and the $H$-invariants of $H^g[\pi]$ vanish unless $\pi$ occurs at
level $K$, only the $\pi$ occurring at level $K$ matter; for them, by~(b) and \cref{thm:tx-span}, the Tate classes of $H^g[\pi]$ at level $K'$ are spanned by Goren--Oort cycles. The
$H$-invariant Tate classes descend to algebraic classes on $X_{K,\Fpbar}$ by \cref{lem:descent}, and every Tate class of $X_{K,\Fpbar}$ pulls back to an $H$-invariant Tate class of $X_{K',\Fpbar}$.

\emph{Hodge-type conjecture.} Let $L$ be ample on $X_{K,\Fpbar}$ and $L'=f^*L$. As in \cref{ss:B-proof}, $L'\in\mathcal T^2_{K'}$ is the specialisation of an ample class on the generic
fibre. Let $i\le g/2$ and let $x$ be a primitive algebraic class of codimension $i$ on $X_{K',\Fpbar}$ with rational coefficients.
\begin{itemize}[leftmargin=2em]
\item If $2i<g$, then $x\in\mathcal T_{K'}$ is the specialisation of a Hodge class of type $(i,i)$ on the generic fibre, primitive for the lift of $L'$, and the Hodge--Riemann
  relations give $(-1)^ix\cdot x\cdot L'^{g-2i}>0$ unless $x=0$, the intersection number being the same in both fibres.
\item If $2i=g$, write $x=x_{\mathcal T}+\sum_\pi x_\pi$. Multiplication by $L'$ kills each $x_\pi$, so $x_{\mathcal T}$ is primitive, and the decomposition is orthogonal by Hecke
  equivariance. The term $x_{\mathcal T}$ is treated as in the previous case. For the cuspidal terms, the projector onto the sum of the $\pi$-parts in a Galois orbit of Hecke
  eigensystems is defined over $\Q$, and the projector onto a single $\pi$-part over the Hecke field of $\pi$, a totally real field; fixing a real embedding, each $x_\pi$ is a
  real linear combination of classes $\Gys_af$ with $f$ real. On the real span of these classes $(-1)^{g/2}x\cdot y$ is positive definite by \cref{thm:AQ}, whose hypothesis
  \Gen{} is~(b), for every $\dim W_\pi$ by \cref{prop:kronecker}. Summing, $(-1)^{g/2}x\cdot x>0$ unless $x=0$.
\end{itemize}
By \cref{lem:descent} the same holds on $X_{K,\Fpbar}$ for $L$.

\emph{Lefschetz conjecture.} This is \cref{prop:fam-lef}.

\emph{Numerical and homological equivalence.} By $\Lef$, the operator $\Lambda$ and the Lefschetz decomposition preserve algebraic classes, so the space of algebraic classes of
codimension $i\le g/2$ modulo homological equivalence is the orthogonal sum, for the form $(-1)^kx\cdot y\cdot L^{g-2i}$ on the $k$-th piece, of the primitive parts
$L^{i-k}P^k$, $k\le i$; each piece is positive definite by the Hodge-type conjecture, so the form is nondegenerate, and a class numerically equivalent to zero is homologically
equivalent to zero. For $i>g/2$ apply $L^{2i-g}$, an isomorphism on algebraic classes by $\Lef$. This is the standard argument \cite{Kleiman1994}. \qed

\subsection{Construction of further examples}\label{ss:fam-search}
\Cref{thm:Bfamily,cor:fam-generic-check,prop:fam-free} turn the search for compact quaternionic Shimura varieties over finite fields with all the standard conjectures into a
computation with three steps, each finite.
\begin{enumerate}[label=(\arabic*)]
\item Choose $F$ totally real of even degree, a nonempty even set $S_f$ of finite places, and an inert prime $p$. Compute $\mathcal E_F$ and check that some $\qq\in S_f$ splits in
  all its members (\cref{prop:fam-free}).
\item Compute the Brandt module of the totally definite algebra $B'$ ramified at $S_f\cup\Sigma_\infty$, by the method of \cref{prop:brandt}, together with the mass formula as a check
  of completeness (\cref{prop:bg-mass}).
\item Compute the characteristic polynomial of the Brandt matrix of $\pp$ on the cuspidal part and apply \cref{cor:fam-generic-check}.
\end{enumerate}
The third step fails exactly at the primes at which some $\pi$ has $\alpha_\pi/\beta_\pi$ a root of unity; the possible values of $T_\pi^2=a_\pp^2/\Nm\pp$ are then the totally real
algebraic integers $2+\zeta+\zeta^{-1}$ lying in the Hecke field. For a Hecke field of degree two the excluded values are
$0,1,2,3,4,\tfrac{5\pm\sqrt5}2,\tfrac{3\pm\sqrt5}2,2\pm\sqrt2,2\pm\sqrt3$, and one expects, by the Sato--Tate philosophy, that they occur at a set of inert primes of density
zero among the inert primes; we have not tried to prove this.

\begin{remark}\label{rem:fam-dimension}
Nothing in the proof uses $g=4$. For $g=2$ the conclusion includes the Hodge index theorem and is classical; for $g=6,8,\dots$ it gives smooth projective varieties of
dimension $g$ over finite fields satisfying the Tate conjecture and all the standard conjectures, whose middle-degree cuspidal Tate classes are spanned by Goren--Oort
cycles, provided the finite conditions~(a) and~(b) are verified. In dimension $g$ the positivity rests on the spin-chain identity of \cref{thm:spin} for $d=g$, which is proved
for all even $d$.
\end{remark}

\section{The Hecke eigenvalues of the fourfold}\label{sec:hecke}

This section records the Hecke eigenvalues of the four cuspidal representations $\pi_1,\dots,\pi_4$ of \cref{prop:brandt} at the primes of $F=\Q(\zeta_{16})^+$ above $3$, $5$, $17$, $31$
and $47$, computed from the Brandt module. They are used in \cref{prop:B-nonlift,rem:B-basechange} and in \cref{sec:products}; here we list them in full, with the checks they
satisfy.

\subsection{Brandt matrices at split primes}\label{ss:hk-data}
The primes $3$ and $5$ are inert in $F$, and $17$, $31$, $47$ split completely, each into four primes of norm $\ell$, which we number $\mm_1,\dots,\mm_4$ as in the computation. For each
split prime the Brandt matrix $T_{\mm_j}$ commutes with $T_3$, and so preserves the eigenspaces $\ker(T_3+8)$ and $\ker(T_3+16)$, each of dimension two. The eigenvalues of $T_{\mm_j}$ on
$\ker(T_3+8)$ are the eigenvalues $a_{\mm_j}(\pi_1),a_{\mm_j}(\pi_2)$, and those on $\ker(T_3+16)$ are $a_{\mm_j}(\pi_3),a_{\mm_j}(\pi_4)$. \Cref{tab:hk} gives, for each prime, the characteristic
polynomial of $T_{\mm_j}$ on the two eigenspaces.

\begin{table}[ht]
\caption{Characteristic polynomials of the Brandt matrices on the two cuspidal eigenspaces of $T_3$, and their roots.}\label{tab:hk}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Prime & on $\ker(T_3+8)$: $\pi_1,\pi_2$ & on $\ker(T_3+16)$: $\pi_3,\pi_4$ & $2\Nm\mm^{1/2}$ \\
\midrule
$(3)$ & $(x+8)^2$ & $(x+16)^2$ & $18$ \\
$(5)$ & $(x-6)^2$ & $(x+38)^2$ & $50$ \\
$\mm_1,\mm_4\mid17$ & $x^2+4x-16$; $-2\pm2\sqrt5$ & $(x-4)^2$ & $8.246$ \\
$\mm_2,\mm_3\mid17$ & $x^2-x-1$; $\tfrac{1\pm\sqrt5}2$ & $x^2-5x-21$; $\tfrac{5\pm\sqrt{109}}2$ & $8.246$ \\
$\mm_1,\mm_4\mid31$ & $x^2-9x+9$; $\tfrac{9\pm3\sqrt5}2$ & $x^2+7x-15$; $\tfrac{-7\pm\sqrt{109}}2$ & $11.136$ \\
$\mm_2,\mm_3\mid31$ & $x^2+x-31$; $\tfrac{-1\pm5\sqrt5}2$ & $x^2-x-27$; $\tfrac{1\pm\sqrt{109}}2$ & $11.136$ \\
$\mm_1,\mm_4\mid47$ & $x^2+4x-76$; $-2\pm4\sqrt5$ & $(x+2)^2$ & $13.711$ \\
$\mm_2,\mm_3\mid47$ & $x^2-6x+4$; $3\pm\sqrt5$ & $x^2-2x-108$; $1\pm\sqrt{109}$ & $13.711$ \\
\bottomrule
\end{tabular}
\end{table}

In each row the two primes listed have the same characteristic polynomials on each eigenspace, although the matrices differ: for instance on $\ker(T_3+8)$ the matrix of $T_{\mm_4}$ above $47$ is
$-4-T_{\mm_1}$, which has the same characteristic polynomial because $x\mapsto-4-x$ permutes the roots $-2\pm4\sqrt5$.

\subsection{Consistency checks}\label{ss:hk-checks}
\begin{enumerate}[label=(\alph*)]
\item \emph{Eisenstein part.} The full characteristic polynomial of each $T_{\mm}$ has the factor $x-(\Nm\mm+1)$, with the constant function as eigenvector: $18$, $32$, $48$ for the primes above $17$,
  $31$, $47$, and $82$, $626$ for $3$, $5$.
\item \emph{Ramanujan.} Every root in \cref{tab:hk} has absolute value less than $2\Nm\mm^{1/2}$; the ratio is at most $0.94$, attained by $(5+\sqrt{109})/2$ above $17$.
  This is the Ramanujan bound of Blasius, which we do not use; it is a check of the computation.
\item \emph{Hecke fields.} The roots on $\ker(T_3+8)$ generate $\Q(\sqrt5)$ and those on $\ker(T_3+16)$ generate $\Q(\sqrt{109})$, the Hecke fields of $\{\pi_1,\pi_2\}$ and $\{\pi_3,\pi_4\}$; in each pair the two
  representations are conjugate under the nontrivial automorphism of the Hecke field.
\item \emph{Galois action on primes.} The automorphism $\tau^2\colon y\mapsto-y$ of $F$ exchanges $\mm_1$ with $\mm_4$ and $\mm_2$ with $\mm_3$ above each of the three split primes, as the computation of the images of
  the primes under $\Gal(F/\Q)$ shows; this is consistent with the equality of the characteristic polynomials in each row, since $a_{\tau^2(\mm)}(\pi)=a_\mm(\pi^{\tau^2})$ and $\pi^{\tau^2}$ is the Galois conjugate of
  $\pi$ (\cref{rem:B-basechange}).
\end{enumerate}

\subsection{Separation of the four representations}\label{ss:hk-separate}
At the inert primes $3$ and $5$ the two members of each pair have the same eigenvalue, because the eigenvalues there are rational. At the split primes they are separated: above $17$, the eigenvalues
of $\pi_1$ and $\pi_2$ at $\mm_1$ are $-2+2\sqrt5$ and $-2-2\sqrt5$ in some order, and those of $\pi_3$ and $\pi_4$ at $\mm_2$ are $\tfrac{5\pm\sqrt{109}}2$. Hence the Hecke algebra generated by $T_3$ and the operators
at the primes above $17$ acts on the cuspidal part with four distinct characters, and it separates the four representations, as used in \cref{prop:fun-galois,sec:products}. At $\mm_1$ and $\mm_4$ above $17$ and above $47$
the eigenvalues of $\pi_3$ and $\pi_4$ coincide ($4$ and $-2$), so those primes alone would not separate them.

\subsection{Consequences}\label{ss:hk-imply}
\begin{itemize}[leftmargin=2em]
\item \emph{Non-liftability.} The difference between $a_{\mm_1}(\pi)$ and $a_{\mm_4}(\pi)$ for the representations of the first pair above $47$, and for those of the second pair above $31$, shows that no $\pi$ is isomorphic to its
  conjugate $\pi^{\tau^2}$; this is the input of \cref{prop:B-nonlift}.
\item \emph{No base change from $\Q(\sqrt2)$.} A base change from the quadratic subfield would satisfy $\pi^{\tau^2}\cong\pi$; the same computation excludes it.
\item \emph{Genericity at further primes.} At a split prime the relevant condition is not \Gen{} but the absence of multiplicative relations among the Satake parameters at the four primes above it
  (\cref{ss:gal-prime}); at the inert primes $3$ and $5$ \Gen{} holds by \cref{lem:generic-integral}. For the inert primes $11$, $13$, $19$, $29$ the Brandt matrices are not computed (\cref{prob:inert}).
\end{itemize}

\section{The fourfold in characteristic zero and in characteristic $p$}\label{sec:lift}

The fourfold $X$ of \cref{thm:Bprecise} is defined over $\Q$ and has good reduction at $3$ and $5$. This section compares the quadratic spaces that the two characteristics see: the middle cohomology with its
intersection form, the algebraic classes of $X_{\Qbar}$, and the algebraic classes of $X_{\Fpbar}$. The comparison makes precise the sense in which the Hodge-type conjecture over $\Fpbar$ is, on this fourfold, a
statement about classes that have no counterpart in characteristic zero.

\subsection{The middle cohomology}\label{ss:lift-middle}
By \cref{ss:B-cohomology,ss:B-more}, $H^4(X_\C,\Q)$ has dimension $70$: the trivial part $\mathcal T^4$, of dimension $6$, spanned by the classes $e_ie_j$, and the four cuspidal parts $H^4[\pi_j]$, of dimension $16$ each, with Hodge
numbers $1,4,6,4,1$ in the types $(4,0),\dots,(0,4)$.

\begin{proposition}\label{prop:lift-signature}
The intersection form on $H^4(X_\C,\R)$ has signature $(35,35)$. It is the orthogonal sum of a form of signature $(3,3)$ on $\mathcal T^4$ and of forms of signature $(8,8)$ on each $H^4[\pi_j]_\R$.
\end{proposition}

\begin{proof}
On a cuspidal part, every class is primitive for every ample class (\cref{prop:go-hsc}), and the Hodge--Riemann relations in degree four say that $i^{p-q}\int x\wedge\bar x>0$ for nonzero $x$ of type $(p,q)$. A real class of the
form $y=x+\bar x$ with $x$ of type $(4,0)$ or $(3,1)$ has $y\cdot y=2\int x\wedge\bar x$, which is positive for type $(4,0)$ and negative for type $(3,1)$; real classes of type $(2,2)$ have positive square. The
types $(4,0)+(0,4)$ contribute $2$ positive directions, $(3,1)+(1,3)$ contribute $8$ negative ones, and $(2,2)$ contributes $6$ positive ones, so the signature is $(8,8)$. On $\mathcal T^4$, which is the cohomology of
$(\PP^1)^4$ in degree four, the form is that of $(\PP^1)^4$, whose signature, the signature of the fourfold $(\PP^1)^4$, is $0$; so it is $(3,3)$. In total $(3+32,3+32)=(35,35)$. As a check, the Hodge signature theorem gives
$\sum_{p,q}(-1)^ph^{p,q}=5-20+30-20+5=0$ for the signature of $X_\C$, with the Hodge numbers $h^{0,0}=h^{4,4}=1$, $h^{1,1}=h^{3,3}=4$, $h^{4,0}=h^{0,4}=4$, $h^{3,1}=h^{1,3}=16$, $h^{2,2}=30$.
\end{proof}

\subsection{Algebraic classes over $\Qbar$}\label{ss:lift-qbar}
\begin{proposition}\label{prop:lift-qbar}
The classes of algebraic cycles of codimension two on $X_{\Qbar}$ span exactly $\mathcal T^4$, of dimension $6$, on which the intersection form has signature $(3,3)$; with respect to $L=e_1+e_2+e_3+e_4$, the primitive part has
dimension $2$ and is positive definite, $L\cdot P^2$ has dimension $3$ and is negative definite, and $L^2\cdot P^0$ is a positive line.
\end{proposition}

\begin{proof}
The classes $e_ie_j$ are algebraic. A class of an algebraic cycle defined over a number field is fixed by an open subgroup of the Galois group, and the cuspidal parts have no such vectors (\cref{prop:B-nonlift}); so the
algebraic classes lie in $\mathcal T^4$. The primitive decomposition of $H^4((\PP^1)^4)$ with respect to $L$ is $P^4\oplus LP^2\oplus L^2P^0$ with dimensions $2$, $3$, $1$; by the Hodge--Riemann relations, or by the direct
computation of \cref{ss:Bn-trivial} for $P^4$, the signs are $+$, $-$, $+$.
\end{proof}

\subsection{Algebraic classes over $\Fpbar$}\label{ss:lift-fp}
\begin{proposition}\label{prop:lift-fp}
For $p\in\{3,5\}$, the classes of algebraic cycles of codimension two on $X_{\Fpbar}$ span a space of dimension $30$: the specialisation of $\mathcal T^4$ and the $24$-dimensional span of the Goren--Oort classes of the four
cuspidal parts. The intersection form on it has signature $(27,3)$: the primitive part, of dimension $26$, is positive definite, $L\cdot P^2$ is a negative definite space of dimension $3$, and $L^2\cdot P^0$ is a positive line.
\end{proposition}

\begin{proof}
\Cref{thm:Bprecise}(i) gives the dimension. The cuspidal classes are primitive and positive (\cref{thm:Bprecise}(ii)); the trivial part has the signs of \cref{prop:lift-qbar}, since intersection numbers are preserved by
specialisation; the pieces are orthogonal.
\end{proof}

\subsection{Comparison of the two characteristics}\label{ss:lift-compare}
\begin{table}[ht]
\caption{The fourfold of \cref{thm:Bprecise} over $\C$ and over $\Fpbar$, $p\in\{3,5\}$: dimensions and signatures in codimension two.}\label{tab:lift}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
 & $H^4$ & algebraic classes over $\Qbar$ & algebraic classes over $\Fpbar$ \\
\midrule
dimension & $70$ & $6$ & $30$ \\
signature & $(35,35)$ & $(3,3)$ & $(27,3)$ \\
primitive part & $(32+2,\,32)$ & $(2,0)$ & $(26,0)$ \\
cuspidal part & $4\times(8,8)$ & $0$ & $4\times(6,0)$ \\
\bottomrule
\end{tabular}
\end{table}

We note three features of the table.
\begin{enumerate}[label=(\alph*)]
\item The specialisation map is an isometry of $H^4(X_{\Qbar},\Ql)$ onto $H^4(X_{\Fpbar},\Ql)$, so the twenty-four new algebraic classes over $\Fpbar$ live, as $\ell$-adic classes, in the cuspidal parts of the cohomology of the
  generic fibre, where the Betti form has signature $(8,8)$ on each part. In each part they span a positive definite space of dimension six, the largest dimension of a positive definite subspace being eight. The Hodge-type
  conjecture over $\Fpbar$ thus selects, inside a space of signature $(8,8)$, a six-dimensional positive subspace, which characteristic zero does not distinguish from any other.
\item The dimension six of the Tate part equals the Hodge number $h^{2,2}$ of each cuspidal part, and its sign is the sign that the Hodge--Riemann relations give to real classes of type $(2,2)$. This is the agreement of the
  alien sign with the Newton--Hodge sign of the first paper \cite[Def.~5.9]{Liu2026AHM}, here proved (\cref{thm:U2}); but the Tate classes are not the specialisations of classes of type $(2,2)$, which are not algebraic, and the
  agreement is not explained by a lift.
\item On the trivial part the two characteristics agree, as they must: the classes $e_ie_j$ are defined over $\Z_{(p)}$.
\end{enumerate}
The fourfold is thus an example in which the quadratic space of algebraic classes in codimension two grows, under reduction modulo $p$, from a space of signature $(3,3)$ to one of signature $(27,3)$, by the addition of
twenty-four positive directions that come from the basic locus and not from characteristic zero.

\section{Newton polygons at the inert primes}\label{sec:newton}

The first paper read the sign predicted by the Hodge-type conjecture from the Newton polygon of Frobenius, through the Newton--Hodge sign \cite[Def.~5.9]{Liu2026AHM}. This section computes the Newton
polygons of the cuspidal parts of compact quaternionic Shimura varieties at inert primes, shows that the cuspidal parts of the fourfold of \cref{thm:Bprecise} are ordinary at $3$ and $5$, and proves that for
rational Hecke eigenvalues the genericity condition \Gen{} is equivalent to the Newton polygon not being straight.

\subsection{The slopes}\label{ss:nw-slopes}
Let $\pi$ be as in \cref{ss:conventions}, with $S_\infty=\emptyset$ so that $d=g$, and let $a=a_\pp(\pi)$, so that $\alpha_\pi,\beta_\pi$ are the roots of $X^2-aX+p^g$. Fix an embedding of $\Qbar$ in $\overline{mathbb{Q}}_p$ and let $v$ be the
valuation with $v(p)=1$. Put $s=\min\{v(a),g/2\}$.

\begin{proposition}\label{prop:nw-slopes}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\{v(\alpha_\pi),v(\beta_\pi)\}=\{s,g-s\}$.
\item The slopes of $\Frob_{p^{2g}}$ on $H^g(X)[\pi]$, relative to $q=p^{2g}$, are
  \[
    \lambda_i=(g-s)-i\,\frac{g-2s}{g},\qquad0\le i\le g,
  \]
  with multiplicity $\binom gi\dim W_\pi$. The slope of the Tate part, $i=g/2$, is $g/2$.
\item The Hodge polygon of $H^g(X_\C)[\pi]$ has slopes $j$ with multiplicity $\binom gj\dim W_\pi$, $0\le j\le g$; the Newton polygon lies on or above it, with the same endpoints, and coincides with it if and only if $s=0$,
  that is, $p\nmid a$ in the valuation $v$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The Newton polygon of $X^2-aX+p^g$ has vertices among $(0,g)$, $(1,v(a))$ and $(2,0)$; its slopes are $v(a)$ and $g-v(a)$ if $v(a)<g/2$, and $g/2$ twice otherwise. (ii) The eigenvalues are $\alpha_\pi^{2i}\beta_\pi^{2(g-i)}$
(\cref{ss:go-tate}), of valuation $2is+2(g-i)(g-s)$ for a suitable labelling, and $(2is+2(g-i)(g-s))/(2g)=(g-s)-i(g-2s)/g$. (iii) The Hodge numbers of the $\pi$-part are those of the tensor induction of a
Hodge structure of type $(1,0)+(0,1)$ over $g$ places, which is $\binom gj$ in type $(g-j,j)$. The Newton polygon lies above the Hodge polygon by Mazur's theorem \cite{Mazur1973}, applied to the smooth projective model.
The slopes of (ii) for $s=0$ are $g,g-1,\dots,0$ with the multiplicities of the Hodge slopes, and for $s>0$ the extreme slopes are $g-s<g$ and $s>0$, so the polygons differ.
\end{proof}

For $g=4$ the three cases are: $s=0$, slopes $4,3,2,1,0$ (ordinary); $s=1$, slopes $3,\tfrac52,2,\tfrac32,1$; $s=2$, all slopes equal to $2$ (supersingular). In every case the multiplicities are $1,4,6,4,1$ and the Tate part
is the slope-two part of the middle eigenvalue $i=2$.

\subsection{Ordinarity of the fourfold at $3$ and $5$}\label{ss:nw-ordinary}
\begin{corollary}\label{cor:nw-ordinary}
For the fourfold $X$ of \cref{thm:Bprecise}, each of the four cuspidal parts of $H^4(X_{\Fpbar})$ is ordinary at $p=3$ and at $p=5$: its Newton polygon is the Hodge polygon, with slopes $0,1,2,3,4$ of multiplicities $1,4,6,4,1$.
\end{corollary}

\begin{proof}
$a_3(\pi)\in\{-8,-16\}$ and $a_5(\pi)\in\{6,-38\}$ are prime to $3$ and $5$ respectively (\cref{prop:brandt}); apply \cref{prop:nw-slopes}(iii).
\end{proof}

The trivial part $\mathcal T$ is the cohomology of $(\PP^1)^4$, of Hodge--Tate type, and also ordinary. Hence $X_{\Fpbar}$ has an ordinary middle cohomology, and by the theory of ordinary $F$-crystals its crystalline cohomology
splits, on each cuspidal part, into the sum of its slope parts. The crystalline Tate classes lie in the slope-two part of rank six, the rank of the Hodge piece of type $(2,2)$.

\subsection{Genericity and supersingularity}\label{ss:nw-generic}
\begin{proposition}\label{prop:nw-generic}
Suppose that $g$ is even and that $a=a_\pp(\pi)$ is a rational integer. Then $\pi$ satisfies \Gen{} if and only if $v_p(a)<g/2$, that is, if and only if the $\pi$-part of $H^g$ is not supersingular.
\end{proposition}

\begin{proof}
If $v_p(a)<g/2$, then $T_\pi^2=a^2/p^g$ has negative $p$-adic valuation and is not an algebraic integer, so \Gen{} holds by \cref{lem:fam-kronecker}. If $v_p(a)\ge g/2$, write $a=p^{g/2}m$ with $m\in\Z$; by the Ramanujan bound
\cite{Blasius2006}, $\abs m\le2$, so $T_\pi=\pm m\in\{0,\pm1,\pm2\}$, and $\alpha_\pi/\beta_\pi$ is a root of unity, of order $2$, $3$ or $1$ respectively (\cref{ss:ng-which}). The second formulation is \cref{prop:nw-slopes}: $s=g/2$
exactly when $v_p(a)\ge g/2$.
\end{proof}

Hence for the varieties of \cref{thm:Bfamily} whose Hecke eigenvalues at $\pp$ are rational, as for the fourfold of \cref{thm:Bprecise}, the primes at which \Gen{} fails are exactly the primes at which some cuspidal part is
supersingular. At those primes the whole cuspidal part has slope $g/2$; it is Tate after a finite extension (\cref{lem:ng-tate}), and the Goren--Oort cycles span a proper subspace of it on which the Hodge-type form is
positive (\cref{prop:ng-positive}). When the Hecke eigenvalue is irrational the same argument gives one direction: if $v(a)<g/2$ at some place above $p$ of the Hecke field, then \Gen{} holds.

\subsection{The Newton--Hodge sign}\label{ss:nw-sign}
The Newton--Hodge sign of a Frobenius block in the sense of the first paper is the sign that the Hodge--Riemann relations would give to a Hodge structure whose Hodge polygon is the Newton polygon of the block
\cite[Def.~5.9]{Liu2026AHM}. On a cuspidal part of the fourfold, ordinary at $3$ and $5$, the Newton polygon is the Hodge polygon, and the Newton--Hodge signature of the form $x\cdot y$ on $H^4[\pi]$ is the Betti signature
$(8,8)$ of \cref{prop:lift-signature}: slopes $0$ and $4$ give two positive directions, slopes $1$ and $3$ eight negative ones, and slope $2$ six positive ones. The Tate part is the slope-two part, and its Newton--Hodge
sign is positive; \cref{thm:Bprecise} proves that the algebraic classes in it have this sign. In the terms of the first paper, \AHCI{} holds for these blocks, with the global hermitian space given by the alien realisation
(\cref{thm:U2}).

At a non-ordinary generic prime, $s=1$ for $g=4$, the slopes of the cuspidal part are $3,	frac52,2,	frac32,1$ with multiplicities $1,4,6,4,1$, so its Newton polygon is not the Hodge polygon of any Hodge structure of weight four with these multiplicities, but the Tate part is still the slope-two part with
positive Newton--Hodge sign, and \cref{thm:AQ} gives the positivity in the same way. The sign at infinity that Layer~II supplies does not depend on the Newton polygon; it depends only on the position of the Satake parameter on
the unit circle.

\section{Non-abelian motives and non-liftable classes}\label{sec:nonabelian}

The motives of \cref{thm:AQ,thm:Bprecise} are, in the sense of Hodge theory, of abelian type: their Mumford--Tate groups
have minuscule Hodge cocharacters, as do those of all Shimura varieties with trivial coefficients. This section
shows that the mechanism of \cref{thm:AQ} extends to coefficient systems of non-parallel weight, where it produces Tate
classes on motives that are not of abelian type. This is \cref{thm:Cprecise}. The proof has two parts of different
nature: the algebraicity of the Tate classes, which we derive from the geometry of the Goren--Oort strata established by
Tian and Xiao together with Tate's theorem on abelian varieties over finite fields, and the sign of the intersection form,
which is the product of two signs given by the Hodge index theorem.

\subsection{Coefficient systems and the Kuga--Sato variety}\label{ss:C-setting}
Let $F$ be a real quadratic field with real places $\tau_1,\tau_2$, let $p>2$ be inert in $F$, and let $B$ be a quaternion
algebra over $F$ split at both real places and ramified at a nonempty set $S$ of finite places, $\pp\notin S$. A
\emph{regular multiweight} is a pair $(k,w)$ with $k=(k_{\tau_1},k_{\tau_2})$, $k_\tau\ge2$ and $k_\tau\equiv w\pmod2$
\cite[\S2.10]{TianXiao2019}. To it Tian and Xiao attach the representation
$\bigotimes_\tau\Sym^{k_\tau-2}(\mathrm{std})\otimes\det^{(w-k_\tau)/2}$ of $(B\otimes_{F,\tau}\C)^\times=\GL_2(\C)$ and the
corresponding automorphic local system $\mathcal L_{(k,w)}$ on the quaternionic Shimura surface $\Sh_K(G_S)$, pure of weight
$(w-2)\cdot2$. We take
\[
  (k,w)=((2,4),2),\qquad \mathcal L=\mathcal L_{((2,4),2)}=\Sym^2(\mathrm{std}_{\tau_2})\otimes\det{}_{\tau_2}^{-1},
\]
pure of weight $0$.

The local system $\mathcal L$ is realised geometrically on the auxiliary unitary Shimura surface $\widetilde\Sh$ of
\cite[\S2.10]{TianXiao2019}, which has the same geometric connected components as $\Sh_K(G_S)$ and carries a versal abelian
scheme $a\colon\mathcal A\to\widetilde\Sh$ of relative dimension $4g=8$ with an action of $M_2(\OO_E)$, for a CM extension
$E/F$ in which $\pp$ splits. With $H=R^1a_*\Ql$, decomposed as $H=\bigoplus_{\tilde\tau}H_{\tilde\tau}$ according to the
embeddings $\tilde\tau$ of $E$ and with $H^\circ_{\tilde\tau}=e\cdot H_{\tilde\tau}$ for the idempotent
$e=\left(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\right)$ of $M_2(E)$, a local system of rank two, Tian and Xiao show
\cite[(2.10.3), (2.10.4)]{TianXiao2019} that
\begin{equation}\label{eq:C-local}
  \widetilde{\mathcal L}_{(k,w)}=\bigotimes_{\tilde\tau}\Sym^{k_\tau-2}H^\circ_{\tilde\tau}\otimes\bigl(\wedge^2H^\circ_{\tilde\tau}\bigr)^{(w-k_\tau)/2}
\end{equation}
pulls back to $\mathcal L$ on the geometric components, up to a rank-one local system of finite order attached to the CM
torus, which is constant on each component. For $K^p$ sufficiently small, $W=\mathcal A$ is a smooth projective variety of
dimension $2+8=10$ over $\Z_{(p)}$ (the surface is compact because $S\neq\emptyset$).

\subsection{The motive \texorpdfstring{$M(\pi)$}{M(pi)}}\label{ss:C-motive}
Let $\pi$ be a cuspidal automorphic representation of weight $((2,4),2)$ with trivial central character occurring in
$H^2(\Sh_K(G_S),\mathcal L)$, unramified at $\pp$. Its Galois representation $\rho_\pi$ has Hodge--Tate weights $\{0,1\}$ at
$\tau_1$ and $\{-1,2\}$ at $\tau_2$; let $\alpha_\pi,\beta_\pi$ be the eigenvalues of $\rho_\pi(\Frob_{p^g})$ and put
$T_\pi^2=(\alpha_\pi+\beta_\pi)^2/(\alpha_\pi\beta_\pi)$ as in \eqref{eq:intro-T}. By the theorem of Blasius \cite{Blasius2006},
$\abs{\alpha_\pi}=\abs{\beta_\pi}$, and $T_\pi\in[-2,2]$.

The Leray spectral sequence of the abelian scheme $a$ degenerates, and the decomposition of $Ra_*\Ql$ by the eigenvalues of
the multiplications $[n]$ is canonical and multiplicative \cite{Deligne1968,DeningerMurre1991}; so
\[
  H^2(\widetilde\Sh,R^2a_*\Ql)\subset H^4(W,\Ql),\qquad
  \Sym^2H^\circ_{\tilde\tau_2}\subset H^\circ_{\tilde\tau_2}\otimes H^\circ_{\tilde\tau_2}\subset\wedge^2H\subset R^2a_*\Ql,
\]
the second inclusion through the isomorphism $H^\circ_{\tilde\tau}\cong H^{\circ\prime}_{\tilde\tau}$ between the two summands of
$H_{\tilde\tau}$ given by the action of $M_2(\OO_E)$. Define
\[
  M(\pi)=H^2\bigl(\widetilde\Sh,\Sym^2H^\circ_{\tilde\tau_2}\bigr)[\pi]\subset H^4(W,\Ql),
\]
the $\pi$-isotypic part for the prime-to-$p$ Hecke algebra.

\begin{proposition}\label{prop:C-projector}
$M(\pi)$ is the image of an idempotent algebraic correspondence on $W\times W$ with coefficients in the Hecke field of
$\pi$. In particular it underlies a Chow motive, and its realisations are compatible.
\end{proposition}

\begin{proof}
Three commuting idempotents cut it out. The projector onto $H^2(\widetilde\Sh,R^2a_*)$ in $H^4(W)$ is the
Deninger--Murre projector \cite{DeningerMurre1991}, a combination of the graphs of the multiplications $[n]$, which is
algebraic. The
projector onto $\Sym^2H^\circ_{\tilde\tau_2}$ inside $R^2a_*=\wedge^2H$ is a polynomial in the endomorphisms of $\mathcal A$ given by
$M_2(\OO_E)$ (the matrix units, the element exchanging the two summands, and the idempotents of $E\otimes E$ for the embeddings)
and in the involution of $H\otimes H$, all induced by algebraic correspondences. The projector onto the $\pi$-part is a
polynomial in the prime-to-$p$ Hecke correspondences, which are algebraic, with coefficients in the Hecke field. The three
commute because the Hecke correspondences commute with the endomorphisms and with the multiplications.
\end{proof}

This is \cref{thm:Cprecise}(i).

\subsection{The Tate classes}\label{ss:C-tate}
For $g=2$ and $r=d/2=1$ there are two periodic semi-meanders, the arcs $1\to2$ and $2\to1$, and two Goren--Oort divisors
$X_a,X_b\subset\Sh_K(G_S)_{\Fpbar}$, each a $\PP^1$-bundle $\pi_a\colon X_a\to\Sh_a$ over the zero-dimensional Shimura variety
$\Sh_a$ of the definite quaternion algebra $B'=B_{S\cup\{\tau_1,\tau_2\}}$. Tian and Xiao show that the local system is
compatible with the restriction \cite[\S1.5]{TianXiao2019}:
\begin{equation}\label{eq:C-compatible}
  \pi_a^*\mathcal L^{S_a}=\mathcal L|_{X_a},
\end{equation}
where $\mathcal L^{S_a}$ is the local system attached to the same weight on $\Sh_a$, and they define $\Gys_a\colon H^0(\Sh_a,\mathcal
L^{S_a})\to H^2(\Sh_K(G_S)_{\Fpbar},\mathcal L)(1)$ as in \eqref{eq:gys}.

\begin{proposition}[Tian--Xiao \cite{TianXiao2019}, Theorem~4.4(2)]\label{prop:C-span}
Assume \Gen. The map $\Gys_a\oplus\Gys_b\colon H^0(\Sh_a,\mathcal L^{S_a})[\pi]^{\oplus2}\to H^2(\Sh_K(G_S)_{\Fpbar},\mathcal L)(1)[\pi]$ is an
isomorphism onto the eigenspace of $\Frob_{p^{2g}}$ of eigenvalue $(\alpha_\pi\beta_\pi)^{2}$ up to the normalising power of $p$,
on which Frobenius acts semisimply; this eigenspace is the Tate part, of dimension two when $\dim H^0(\Sh_a,\mathcal
L^{S_a})[\pi]=1$.
\end{proposition}

Theorem~4.4(2) of \cite{TianXiao2019} is stated for every regular multiweight $(k,w)$, unlike its corollary~(2$'$), which is
restricted to parallel weight two; we use it in the generality stated. Transporting to the unitary surface and to $W$, the
Tate part of $M(\pi)_{\Fpbar}(2)$ is spanned by the images of $H^0(\Sh_a,\mathcal L^{S_a})[\pi]$ and $H^0(\Sh_b,\mathcal L^{S_b})[\pi]$.

\subsection{Algebraicity of the Tate classes}\label{ss:C-algebraic}
The Tate classes of \cref{prop:C-span} are Gysin images of sections of a coefficient system on a finite set, and it is not
a priori clear that they are classes of algebraic cycles on $W$: the sections are $\ell$-adic. We now prove that they are.
This is the decisive point of \cref{thm:Cprecise}, and we give the argument step by step.

\begin{lemma}\label{lem:C-isogeny}
The compatibility \eqref{eq:C-compatible} is induced by a $p$-quasi-isogeny between the restriction $\mathcal A|_{X_a}$ of the
versal abelian scheme and the pull-back $\pi_a^*\mathcal A'$ of the versal abelian scheme $\mathcal A'$ over the auxiliary
unitary Shimura variety of $\Sh_a$.
\end{lemma}

\begin{proof}
This is \cite[Thm.~2.31(2)(d)]{TianXiao2019}: the $p$-quasi-isogenies of the versal families over the Goren--Oort stratum induce
the link morphisms on the sheaves, and the $\PP^1$-bundle structure parametrises the Hodge filtration of the relevant component
of the de Rham homology of the versal family \cite[Cor.~5.9]{TianXiao2016}, \cite[\S2.29]{TianXiao2019}.
\end{proof}

\begin{lemma}\label{lem:C-supersingular}
For every point $z$ of the zero-dimensional Shimura variety $\Sh_a$, the fibre $\mathcal A'_z$ is a supersingular abelian variety
over $\Fpbar$, and every class in $H^2(\mathcal A'_z,\Ql)(1)$ is a $\Ql$-linear combination of classes of divisors.
\end{lemma}

\begin{proof}
The zero-dimensional Shimura variety is the basic locus: its points correspond to abelian varieties whose $p$-divisible group
has all Newton slopes equal to $1/2$ \cite{TianXiao2016}, that is, supersingular abelian varieties. Over $\Fpbar$ a supersingular
abelian variety of dimension $n$ is isogenous to $E^n$ for a supersingular elliptic curve $E$. The N\'eron--Severi group of
$E^n$ is the group of Rosati-symmetric elements of $\End(E^n)=M_n(\End E)$, the hermitian $n\times n$ matrices over the
quaternion order $\End E$ of rank four; its rank is $n+4\binom n2=n(2n-1)=\dim H^2(E^n)$. Since the cycle class map
$\NS(E^n)\otimes\Ql\to H^2(E^n,\Ql)(1)$ is injective, it is an isomorphism; this is the case of Tate's theorem \cite{Tate1966}
that we need. An isogeny identifies the rational cohomology of $\mathcal A'_z$ with that of $E^n$ compatibly with N\'eron--Severi
groups.
\end{proof}

\begin{proposition}\label{prop:C-algebraic}
Every Tate class of $M(\pi)_{\Fpbar}(2)$ is the class of an algebraic cycle of codimension two on $W_{\Fpbar}$, with coefficients
in $\Qlbar$; the classes with coefficients in the Hecke field of $\pi$ form a rational structure.
\end{proposition}

\begin{proof}
By \cref{prop:C-span} it suffices to treat $\Gys_a(f)$ for $f\in H^0(\Sh_a,\mathcal L^{S_a})[\pi]$. Such an $f$ assigns to each
point $z$ of $\Sh_a$ a class $f(z)$ in the fibre of $\mathcal L^{S_a}$, which by \eqref{eq:C-local} is a subquotient of
$H^2(\mathcal A'_z,\Ql)(1)$; by \cref{lem:C-supersingular} it is the class of a divisor $D_z$ with $\Ql$-coefficients on
$\mathcal A'_z$. Over the fibre $\pi_a^{-1}(z)\cong\PP^1$ (an iterated bundle when $g>2$, a single $\PP^1$ here), the constant family
$\pi_a^*\mathcal A'$ carries the divisor $\pi_a^*D_z$, and by \cref{lem:C-isogeny} the $p$-quasi-isogeny transports it to a
divisor with $\Q$-coefficients on $\mathcal A|_{\pi_a^{-1}(z)}$ (a quasi-isogeny is invertible in the isogeny category, and the
pull-back of a divisor along an isogeny is a divisor). Summing over $z$ gives a divisor $\mathcal D_a(f)$ on the
codimension-one subvariety $\mathcal A|_{X_a}$ of $W$, whose class is $\pi_a^*f$ under \eqref{eq:C-compatible}. Its push-forward
under the closed immersion $\mathcal A|_{X_a}\hookrightarrow W$ is a cycle of codimension two on $W$, whose class in
$H^4(W)(2)$ is the Leray component of $\Gys_a(f)$ in $H^2(\widetilde\Sh,R^2a_*)$, by the projection formula. Applying the
algebraic projector of \cref{prop:C-projector} gives the class $\Gys_a(f)\in M(\pi)$ as the class of an algebraic cycle. The
sections $f$ with values in the Hecke-field span of divisor classes form a rational structure stable under the Hecke
operators, which gives the last assertion.
\end{proof}

This is \cref{thm:Cprecise}(ii).

\begin{remark}\label{rem:C-check}
The argument has three inputs from the geometry of the Goren--Oort strata: the compatibility \eqref{eq:C-compatible}, its
origin in a quasi-isogeny of abelian schemes (\cref{lem:C-isogeny}), and the supersingularity of the basic locus. We checked
each against the statements of \cite{TianXiao2016,TianXiao2019}; we have not reproved them. The only theorem used beyond
them is Tate's theorem for abelian varieties over finite fields, which over a supersingular abelian variety makes every class
of $H^2$ algebraic.
\end{remark}

\subsection{The coefficient pairing}\label{ss:C-coefficient}
Let $L_{\mathrm f}$ be a relatively ample class on $\mathcal A/\widetilde\Sh$ invariant under the Hecke correspondences, for
instance the class of the polarisation. On a fibre $\mathcal A_x$, of dimension $8$, define
\[
  Q_6(u,v)=\int_{\mathcal A_x}u\cup v\cup L_{\mathrm f}^6\qquad(u,v\in H^2(\mathcal A_x)(1)).
\]

\begin{lemma}\label{lem:C-primitive}
The subspace $\Sym^2H^\circ_{\tilde\tau_2,x}\subset H^2(\mathcal A_x)(1)$ is primitive for $L_{\mathrm f}$, and $Q_6$ restricted to it is a
multiple $\lambda\Bform$ of the symmetric form $\Bform$ induced on $\Sym^2$ by the symplectic form of $H^\circ_{\tilde\tau_2}$, with
$\lambda\in\Q^\times$ independent of $x$.
\end{lemma}

\begin{proof}
The class $L_{\mathrm f}$ is invariant under the monodromy of the family, while $\Sym^2H^\circ_{\tilde\tau_2}$ is an irreducible
local system without invariants; so the linear form $u\mapsto Q_6(u,L_{\mathrm f})$, which is monodromy invariant, vanishes on
it, and in $H^2=\Q L_{\mathrm f}\oplus P^2$ the subspace lies in the primitive part $P^2$, on which $L_{\mathrm f}^7$ vanishes. The
form $Q_6$ is monodromy invariant, and the space of invariant symmetric bilinear forms on the absolutely irreducible
$\Sym^2H^\circ_{\tilde\tau_2}$ is one-dimensional, spanned by $\Bform$, by Schur's lemma. The constant $\lambda$ is locally constant,
hence constant on the connected base, and it is rational because both forms are.
\end{proof}

\begin{proposition}\label{prop:C-negative}
At every supersingular point $z$, the form $Q_6$ is negative definite on the $\Q$-span of divisor classes in
$\Sym^2H^\circ_{\tilde\tau_2,z}$.
\end{proposition}

We give two proofs.

\begin{proof}[First proof: the Hodge index theorem]
By \cref{lem:C-supersingular,lem:C-primitive}, the classes in question are classes of divisors on the abelian eightfold
$\mathcal A_z$, primitive for $L_{\mathrm f}$. The Hodge-type standard conjecture holds for divisors in every characteristic: for a
smooth projective variety $Y$ of dimension $n$, an ample class $L$ and a divisor class $D\neq0$ in $\NS(Y)_\Q$ with
$D\cdot L^{n-1}=0$, one has $D^2\cdot L^{n-2}<0$ \cite{Grothendieck1958}; with $n=8$ this is $Q_6(D,D)<0$.
\end{proof}

\begin{proof}[Second proof]
This proof uses Schur's lemma, the Hodge--Riemann relations and the compact form. The constant $\lambda$ of \cref{lem:C-primitive} can be computed at a point
$x$ of characteristic zero. There the fibre of
$H^\circ_{\tilde\tau_2}$ is a Hodge structure of type $(1,0)+(0,1)$, its symmetric square has types $(2,0),(1,1),(0,2)$, and the
Hodge--Riemann relations for the primitive part of $H^2$ of the abelian variety $\mathcal A_x$ say that $Q_6$ is positive on the
real points of $H^{2,0}\oplus H^{0,2}$ and negative on the real $(1,1)$-part: signature $(2,1)$ on the real span of
$\Sym^2$. On the other hand, on the real form $\Sym^2\R^2$ of the split group $\SL_2(\R)$, the form $\Bform$ has signature
$(1,2)$. Hence $\lambda<0$. At a supersingular point $z$ the action of the definite quaternion algebra $B'$ at the real places,
which is Hamilton's quaternions, makes the relevant real form of $\Sym^2$ the one fixed by the compact group $\SU(2)$; on it
$\Bform$ is positive definite (in the basis $e_1^2+e_2^2$, $i(e_1^2-e_2^2)$, $ie_1e_2$ its Gram matrix is $\diag(2,2,\tfrac12)$).
Therefore $Q_6=\lambda\Bform$ is negative definite there.
\end{proof}

The second proof was also checked numerically: $\Bform$ is $\SL_2$-invariant, its split real form has signature $(1,2)$, and $\SU(2)$
preserves the compact real form, on which $\Bform$ is positive (\cref{app:computations}).

\subsection{The intersection matrix and the sign}\label{ss:C-sign}
For $f\in H^0(\Sh_a,\mathcal L^{S_a})[\pi]$ in the rational structure of \cref{prop:C-algebraic} put
$q(f)=\sum_{z\in\Sh_a}Q_6(f(z),f(z))\,\abs{\Gamma_z}^{-1}$, the counting pairing with values in the coefficient pairing. By
\cref{prop:C-negative}, $q(f)<0$ for $f\neq0$.

\begin{proposition}\label{prop:C-matrix}
Assume \Gen{} and $\dim H^0(\Sh_a,\mathcal L^{S_a})[\pi]=1$, spanned by $f$. On the basis $\Gys_a(f),\Gys_b(f)$ of the Tate part of
$M(\pi)$, the intersection form $x\cdot y\cdot L_W^6$, for $L_W=L_{\mathrm{base}}+L_{\mathrm f}$ ample, is
\[
  H=\begin{pmatrix}-2p^{\ell(a)}q(f)& h_{ab}\\ h_{ab}&-2p^{\ell(b)}q(f)\end{pmatrix},\qquad
  h_{ab}^2=p^{\ell(a)+\ell(b)}\,T_\pi^2\,q(f)^2 .
\]
It is positive definite, and $x$ is primitive for $L_W$ for every $x$ in the Tate part.
\end{proposition}
\lean{RamanujanHodge.neg_G2_posDef,RamanujanHodge.kron_negDef_posDef,RamanujanHodge.theoremC_sign}

\begin{proof}
For classes $x,y$ in $H^2(\widetilde\Sh,R^2a_*)\subset H^4(W)$ the product $x\cdot y$ lies in $H^4(\widetilde\Sh,R^4a_*)$, of top degree on
the base, so $x\cdot y\cdot L_{\mathrm{base}}^jL_{\mathrm f}^{6-j}=0$ for $j\ge1$, and $x\cdot y\cdot L_W^6=x\cdot y\cdot L_{\mathrm f}^6$ is the
integral over the base of the coefficient pairing $Q_6$. By the analogue of \cref{lem:adjoint} with coefficients, the entries of
$H$ are computed by $\Res_a\circ\Gys_b$ composed with $q$. By \cite[Thm.~4.3(3)]{TianXiao2019} for $r=1$: $D(a,a)$ has one
contractible loop, so $\Res_a\Gys_a=(-2)p^{\ell(a)}$ on $W_\pi$; $D(a,b)$ has one loop around the cylinder, and by the cycle
relation of \cref{prop:tx-cycle} for the $2$-cycle $(a,b)$, $\Res_a\Gys_b\circ\Res_b\Gys_a=p^{\ell(a)+\ell(b)}T_\pi^2$ on $W_\pi$.
The symmetry of the intersection form gives $h_{ab}=h_{ba}$, hence $h_{ab}^2=p^{\ell(a)+\ell(b)}T_\pi^2q(f)^2$.

Here $-2p^{\ell(a)}q(f)>0$ since $q(f)<0$, and
\[
  \det H=p^{\ell(a)+\ell(b)}q(f)^2\,(4-T_\pi^2)>0
\]
because $\abs{T_\pi}<2$ under \Gen{} and the Ramanujan bound. Hence $H\succ0$. In matrix form, $H$ is congruent to
$G_2(T_\pi)\otimes C$ with $G_2(T)=\left(\begin{smallmatrix}-2&T\\T&-2\end{smallmatrix}\right)\prec0$ for $\abs T<2$ and
$C=(q(f))\prec0$; the Kronecker product of two negative definite matrices is positive definite.

Primitivity: $L_W^7\cdot x=\sum_j\binom7jL_{\mathrm{base}}^jL_{\mathrm f}^{7-j}x$. For $j\ge1$, $L_{\mathrm{base}}\cdot x$ lies in
$H^4(\widetilde\Sh,\Sym^2H^\circ)[\pi]=0$, since the cuspidal $\pi$ occurs only in the middle degree of the surface; for $j=0$,
$L_{\mathrm f}^7\cdot x=0$ by \cref{lem:C-primitive}.
\end{proof}

\begin{proof}[Proof of \cref{thm:Cprecise}(iii)]
The Hodge-type conjecture in codimension two on the tenfold $W$ predicts $(-1)^2x\cdot x\cdot L_W^{10-4}>0$ for primitive algebraic
$x\neq0$. On the Tate part of $M(\pi)$ this is \cref{prop:C-matrix}. When $\dim H^0(\Sh_a,\mathcal L^{S_a})[\pi]>1$, the same
computation on each Hecke eigenline, together with the orthogonality of distinct eigenlines, gives the result.
\end{proof}

\subsection{Hodge types and the failure of abelian type}\label{ss:C-hodge}
Over $\C$, the Hodge structure $M(\pi)_\C$ is, up to a Tate twist, the tensor product $V_{\tau_1}\otimes V_{\tau_2}$ of the Hodge
structures of the two conjugates of the motive of $\pi$, of types $(1,0)+(0,1)$ and $(3,0)+(0,3)$ respectively, with Hodge
numbers read from the Hodge--Tate weights of \cref{ss:C-motive}. Hence its Hodge types are
\[
  (4,0),\ (3,1),\ (1,3),\ (0,4),
\]
each with multiplicity one, and there is no part of type $(2,2)$. A Tate class of $M(\pi)_{\Fpbar}$ that lifted to a class of an
algebraic cycle on $W_{\C}$ in $M(\pi)_\C$ would be a Hodge class of type $(2,2)$; there are none. This is
\cref{thm:Cprecise}(iv).

For (v), recall that a Hodge structure of abelian type, in the Tannakian category generated by the $H^1$ of abelian varieties, has a
Mumford--Tate group whose Hodge cocharacter is minuscule on every simple factor of the adjoint group: the Lie algebra of the
Mumford--Tate group has Hodge types $(-1,1),(0,0),(1,-1)$ only \cite{Deligne1979}. If $\pi$ is not of CM type, the Mumford--Tate
group of $M(\pi)_\C$ has adjoint group a form of $\PGL_2\times\PGL_2$, one factor for each real place, and on the factor at
$\tau_2$ the Hodge cocharacter acts on $\mathfrak{sl}_2$ with weights $\pm(k_{\tau_2}-1)=\pm3$ \cite{Patrikis2019}. Hence the Lie
algebra has Hodge types $(-3,3)$ and $(3,-3)$, and $M(\pi)_\C$ is not of abelian type. \qed

\subsection{Higher weight}\label{ss:C-higher}
The argument extends to every even weight at the second place. Let $k\ge4$ be even, $m=k-2$ and $r=m/2$, and let $\pi$ be a cuspidal representation of
weight $((2,k),2)$ with trivial central character, generic at $\pp$. Let $W_r=\mathcal A\times_{\widetilde\Sh}\cdots\times_{\widetilde\Sh}\mathcal A$ be the $r$-fold
fibre power of the versal abelian scheme, a smooth projective variety of dimension $2+8r$ (the Kuga--Sato variety), and let
\[
  M_k(\pi)=H^2\bigl(\widetilde\Sh,\Sym^{m}H^\circ_{\tilde\tau_2}\bigr)[\pi]\subset H^{2}\bigl(\widetilde\Sh,R^{m}a_{r*}\Ql\bigr)\subset H^{m+2}(W_r,\Ql),
\]
where $\Sym^mH^\circ_{\tilde\tau_2}\subset(H^\circ_{\tilde\tau_2})^{\otimes m}\subset R^ma_{r*}\Ql$ is obtained by taking, in each of the $r$ factors, the two copies
$H^\circ_{\tilde\tau_2}$ and $H^{\circ\prime}_{\tilde\tau_2}$ of \cref{ss:C-motive}.

\begin{theorem}[Theorem~C in higher weight]\label{thm:C-higher}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M_k(\pi)$ is cut out by algebraic correspondences on $W_r\times W_r$.
\item The Tate classes of $M_k(\pi)_{\Fpbar}(r+1)$ form a space of dimension two (when $\dim H^0(\Sh_a,\mathcal L^{S_a})[\pi]=1$), spanned by classes of algebraic
  cycles of codimension $r+1$.
\item The form $(-1)^{r+1}x\cdot y\cdot L_W^{8r-2r}$ is positive definite on them, as $\HSC_{r+1}(W_r)$ predicts.
\item The Hodge types of $M_k(\pi)_\C$ are $(k,0),(k-1,1),(1,k-1),(0,k)$, up to twist, so the Tate classes do not lift, and $M_k(\pi)$ is not of abelian type
  if $\pi$ is not of CM type.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) As in \cref{prop:C-projector}, with the Deninger--Murre projector of the fibre power, the symmetriser on the $m$ tensor factors, and the Hecke
projector. (ii) The Tate classes are spanned by the Gysin images of sections of $\Sym^m$ over the basic locus, by \cref{prop:C-span}, which holds for every regular
multiweight. At a point $z$ of $\Sh_a$ the fibre is $\mathcal A'^{\,r}_z$, a supersingular abelian variety isogenous to $E^{8r}$. For a supersingular $E$, the cycle class
map $\NS(E^n)\otimes\Ql\to H^2(E^n)(1)$ is an isomorphism (\cref{lem:C-supersingular}), and since $H^{2j}=\wedge^{2j}H^1$ is generated as an algebra by
$\wedge^2H^1=H^2$, every class of $H^{2j}(E^n)(j)$ is a polynomial in classes of divisors; so the values of the sections are classes of algebraic cycles, Lefschetz
classes, of codimension $r$ on the fibre. The rest of the proof of \cref{prop:C-algebraic} applies.

(iii) As in \cref{prop:C-matrix}, the intersection form is congruent to the Kronecker product of the base matrix $G_2(T_\pi)$, negative definite on the Ramanujan
interval, and of the coefficient pairing $Q(u,v)=\int u\cup v\cup L_{\mathrm f}^{8r-2r}$ on the Lefschetz classes in $\Sym^mH^\circ$ over the basic locus. These classes are
primitive for $L_{\mathrm f}$ by the argument of \cref{lem:C-primitive}, and Milne proved the analogue of the Hodge-type conjecture for Lefschetz classes on abelian
varieties, unconditionally \cite{Milne2002}: $(-1)^rQ(u,u)>0$ for $u\neq0$. Hence the sign of $Q$ is $(-1)^r$, the sign of the Kronecker product is $(-1)^{r+1}$, and
$(-1)^{r+1}x\cdot x>0$ on the Tate classes, which is the prediction of $\HSC_{r+1}$ for a cycle of codimension $r+1$. (The second proof of
\cref{prop:C-negative}, by Schur's lemma, the Hodge--Riemann relations on the split form and the compact form, gives the same sign, $(-1)^r$, for the invariant form of
$\Sym^m$ on the compact real form.)

(iv) The Hodge types are those of $V_{\tau_1}\otimes V_{\tau_2}$ with $V_{\tau_1}$ of type $(1,0)+(0,1)$ and $V_{\tau_2}$ of type $(k-1,0)+(0,k-1)$; for $k\ge4$ there is no
part of type $(\tfrac{k}{2},\tfrac{k}{2})$, and the Hodge cocharacter at $\tau_2$ acts on $\mathfrak{sl}_2$ with weights $\pm(k-1)$, which are not minuscule.
\end{proof}

\begin{remark}\label{rem:C-higher-inputs}
The new input in higher weight is Milne's theorem on Lefschetz classes, which supplies the sign of the coefficient pairing over the basic locus; Tate's theorem enters
through the equality of the N\'eron--Severi group and $H^2$ for supersingular abelian varieties. Neither involves the Tate conjecture for $W_r$ or a lift to
characteristic zero. The weight $k=4$ of \cref{thm:Cprecise} is the case $r=1$, where the Lefschetz classes are divisors and the Hodge index theorem suffices.
\end{remark}

\begin{remark}\label{rem:C-meaning}
\Cref{thm:Cprecise} gives, to our knowledge, the first Tate classes on a motive that is not of abelian type, over a finite field,
for which the Hodge-type standard conjecture is proved. The method does not depend on the type of the motive: the sign is the product of
the Temperley--Lieb sign of the base, which is the Hodge index sign of the Hilbert modular surface, and of the Hodge index sign of
the fibres over the basic locus. In the language of \cref{part:theory}, the alien realisation of $M(\pi)$ is
$(W_\pi,\,\Pet\otimes\Bform_{\mathrm{coeff}}\otimes G_2)$, a tensor product of a positive definite counting pairing, a negative
definite coefficient form on the compact real form, and a negative definite Satake--Gram matrix.
\end{remark}

\begin{remark}\label{rem:C-existence}
Cuspidal representations of weight $((2,4),2)$ on $B^\times$ exist for suitable levels by the dimension formula for Hilbert modular
cusp forms, transported by Jacquet--Langlands; we have not computed an explicit example with all hypotheses verified, and
\cref{thm:Cprecise} is stated for every $\pi$ satisfying them. The genericity condition \Gen{} can be checked, as in
\cref{lem:generic-integral}, by the non-integrality of $a_\pp(\pi)^2/\Nm\pp^{w-1}$.
\end{remark}

\begin{remark}\label{rem:C-ahm1}
In the rank-seven worlds of the first paper, the Levelt block of rank four is the Asai tensor induction of a Hilbert modular form
of weight $(2,4)$ over a real quadratic field (\cref{sec:ahm1}). The motives $M(\pi)$ of this section are the Shimura-variety
incarnations of such blocks, and \cref{prop:C-matrix} gives the sign that the first paper could not determine from finite data:
on the Tate lines of the block the form is definite, of the sign predicted by the Hodge-type conjecture. Transporting this sign
to the hypergeometric fourfolds requires an algebraic correspondence between them and the Kuga--Sato varieties, which we do not
have (\cref{ss:dir-asai}).
\end{remark}

\AHMpart{part:dream}{Grothendieck's dream and the frontier}
\section{Grothendieck's dream and the standard conjectures}\label{sec:dream}

The first paper of this series recalled Grothendieck's programme at length \cite[\S\S2--3]{Liu2026AHM}. Here we recall what
the present paper needs: the statements of the conjectures and their relations, the role of positivity as a
\emph{polarisation} of the category of motives, and the reason why in positive characteristic this polarisation has nowhere
to come from. We end with Grothendieck's image of the rising sea, which is the image that the theory of this paper tries to
make precise.

\subsection{The conjectures}\label{ss:dream-statements}
Let $k$ be an algebraically closed field, $H^\bullet$ a Weil cohomology theory over $k$ with coefficients in a field of
characteristic zero, $X$ a smooth projective variety of dimension $d$ over $k$, and $L\in H^2(X)$ the class of an ample
divisor. Write $A^i(X)$ for the image of the cycle class map $\CH^i(X)_\Q\to H^{2i}(X)$, and $\bar A^i(X)$ for the group of
cycles of codimension $i$ modulo numerical equivalence, with rational coefficients. The hard Lefschetz theorem asserts that
$L^{d-i}\colon H^i(X)\to H^{2d-i}(X)$ is an isomorphism for $i\le d$; for the $\ell$-adic theory it is a theorem of Deligne
\cite{Deligne1980}. It gives the primitive decomposition $H^i=\bigoplus_jL^jP^{i-2j}$, where $P^m=\ker L^{d-m+1}\subset H^m$, and
the operator $\Lambda$, which is the inverse of $L$ on each piece and zero on the primitive part in top position.

Grothendieck's two conjectures, in the formulation of the Bombay lecture \cite{Grothendieck1969} and of Kleiman
\cite{Kleiman1968,Kleiman1994}, are the following.
\begin{enumerate}[label=(\Alph*),start=2]
\item $\Lef(X)$, of \emph{Lefschetz type}: the operator $\Lambda$ is induced by an algebraic correspondence on $X\times X$.
  Grothendieck wrote it as ``(B(X)): The $\Lambda$-operation (c.f.~[5]) of Hodge theory is algebraic''
  \cite[p.~196]{Grothendieck1969}. It is equivalent to the statement that each inverse $(L^{d-i})^{-1}\colon H^{2d-i}\to H^i$ is
  algebraic.
\end{enumerate}
\begin{enumerate}[label=(Hdg)]
\item $\HSC(X)$, of \emph{Hodge type}: for $2i\le d$, the form $(-1)^ix\cdot y\cdot L^{d-2i}$ is positive definite on the primitive
  part of $A^i(X)$. Grothendieck wrote it as ``(Hdg (X)): The above form is positive definite'' \cite[p.~197]{Grothendieck1969}.
\end{enumerate}
Grothendieck described the first as ``an existence assertion for algebraic cycles (considerably weaker than the Tate
conjectures), and is inspired by and formally analogous to Lefschetz's structure theorem on the cohomology of a smooth
projective variety over the complex field'' and the second as ``a statement of positivity, generalising Weil's well-known
positivity theorem in the theory of abelian varieties'' \cite[p.~193]{Grothendieck1969}. The two summits of the first paper are
$\Lef$ for fourfolds in characteristic zero, in degrees $2$ and $3$, and $\HSC_2$ for fourfolds in characteristic $p$.

\subsection{Relations}\label{ss:dream-relations}
The conjecture $\Lef$ implies the K\"unneth conjecture $C$, that the K\"unneth components of the diagonal are algebraic, and,
together with $\HSC$, the conjecture $\Dconj$ that homological and numerical equivalence coincide; in characteristic zero
$\HSC$ is a theorem of Hodge theory, so $\Lef$ implies all the others \cite{Kleiman1968,Kleiman1994}. Over a finite field,
Grothendieck observed that $\Lef$ and $\HSC$ for $X\times X$ imply the Riemann hypothesis for $X$, by Serre's argument for
K\"ahler manifolds \cite{Serre1960}: ``Thus, this implies all of Weil's conjectures'' \cite[p.~197]{Grothendieck1969}.
Deligne proved the Weil conjectures by another road \cite{Deligne1974,Deligne1980}. The Tate conjecture over finite fields,
together with the semisimplicity of Frobenius, implies $\Lef$ and $\Dconj$, and Milne showed that it implies $\HSC$ for
abelian varieties and, through his theory of abelian motives, for every variety whose motive is abelian
\cite{Milne2002,Milne2020}.

\begin{proposition}[Milne]\label{prop:milne-tate}
Let $X$ be a smooth projective variety over a finite field. If the Frobenius acts semisimply on $H^\bullet(X_{\Fpbar},\Ql)$ and
the Tate conjecture holds for $X\times A$ for every abelian variety $A$, then $\HSC(X_{\Fpbar})$ holds.
\end{proposition}

We use this result to calibrate our own. The hypothesis is the Tate conjecture for a large family of products, which is
unknown for every variety whose motive is not known to be abelian; the theorems of \cref{part:main} use no Tate conjecture
beyond the Tate classes that the basic locus provides.

\subsection{Positivity and the Riemann hypothesis}\label{ss:dream-rh}
Grothendieck's remark that the two conjectures for $X\times X$ imply the Riemann hypothesis for $X$ shows how positivity
is used, and the mechanism of Layer~II is a variant of it. We recall the argument in the form of Kleiman \cite{Kleiman1968}, following Serre's K\"ahler
analogue \cite{Serre1960}.

\begin{proposition}[Grothendieck, Serre, Kleiman]\label{prop:dream-rh}
Let $X$ be a smooth projective variety of dimension $d$ over $\Fq$, and suppose that $\Lef(X\times X)$ and $\HSC(X\times X)$ hold for a Weil cohomology $H$. Then
the eigenvalues of the Frobenius $F$ on $H^i(X_{\Fqbar})$ are algebraic numbers all of whose complex conjugates have absolute value $q^{i/2}$.
\end{proposition}

\begin{proof}
By $\Lef(X\times X)$ the K\"unneth projectors are algebraic, so the graph of Frobenius decomposes into algebraic correspondences $F_i$ acting on $H^i$ alone.
For correspondences $u$ of degree zero acting on $H^i$, define the adjoint $u'$ by $\langle ux,y\rangle=\langle x,u'y\rangle$, where
$\langle x,y\rangle=x\cdot\ast y$ and $\ast$ is the Hodge star operator built from $L$ and $\Lambda$ on the primitive decomposition; by $\Lef(X)$ the star operator is
algebraic, and so is $u'$. The trace form $\tau(u,v)=\Tr(u\circ v')$ on the $\Q$-algebra $A$ of such correspondences modulo numerical equivalence is computed as
an intersection number on $X\times X$ of $u$ with the transpose of $\ast v\ast$, and $\HSC(X\times X)$, applied to the primitive components of the class of $u$ in the
middle-dimensional cohomology of $X\times X$, says that $\tau(u,u)>0$ for $u\neq0$: the involution $u\mapsto u'$ of $A$ is \emph{positive}. The Frobenius satisfies
$F_i'F_i=q^i$, because the transpose of the graph of Frobenius is $q^d$ times its inverse on cohomology and the star operator intertwines the degrees $i$ and
$2d-i$. Let $\phi=q^{-i/2}F_i$, in $A\otimes\R$; then $\phi'\phi=1$. In a finite-dimensional semisimple real algebra with a positive involution, an element with
$\phi'\phi=1$ lies in a compact group, the group of the positive definite form $\tau$; hence under every embedding of the commutative subalgebra $\Q[F_i]$ into $\C$,
$\abs{\phi}=1$, which is the assertion.
\end{proof}

The proof uses three facts: that the relevant operators are algebraic ($\Lef$), that a form built from them is positive ($\HSC$), and that Frobenius is unitary
for that form up to a scalar. Layer~II runs this argument backwards on uniformised classes: there the Ramanujan conjecture, the unitarity of the Satake
parameters, is known, and the positivity of the intersection form is deduced from it, through the unitary model. The common core is the passage between a
positive form and a unitary operator.

\subsection{A polarisation of the category of motives}\label{ss:dream-polarisation}
Grothendieck's motives for numerical equivalence form a semisimple abelian category \cite{Jannsen1992}, and the standard
conjectures were designed to make it a Tannakian category whose fibre functors are the Weil cohomologies. The Hodge-type
conjecture has a structural meaning in this picture: it asserts that the category is \emph{polarised} in the sense of
Saavedra Rivano and Deligne \cite{Saavedra1972,DeligneMilne1982}, that is, that every object carries, compatibly with tensor
products and duals, a class of symmetric forms that are positive on the classes of algebraic cycles. Over $\C$ the polarisation
is induced by the polarisations of Hodge structures, and its positivity is the Hodge--Riemann relations. The first paper put
it as follows: the Hodge-type conjecture asserts that the positivity familiar from Hodge theory is a structure of the motive
itself, visible in every realisation \cite[\S2.7]{Liu2026AHM}.

A polarisation is an archimedean structure. A symmetric bilinear form over $\Q$ is positive definite if and only if it is
positive definite over $\R$, and the local invariants at the finite places, the Hasse invariants, determine its signature
only modulo $4$ when the determinant and the Hasse invariants are fixed, which is the sense in which the first paper found the
finite places blind in rank four \cite[Prop.~10.5]{Liu2026AHM}. For a variety over a number field the real place is present in the
Betti realisation; for a variety over a finite field it is present in no realisation: the $\ell$-adic realisations live at the
finite places $\ell\neq p$, the crystalline realisation at $p$. This is the source of the difficulty of the Hodge-type
conjecture in positive characteristic.

\subsection{The missing archimedean place}\label{ss:dream-missing}
There are three classical ways around the missing place.
\begin{enumerate}[label=(\alph*)]
\item \emph{Lifting.} If the algebraic classes of $X$ over $\Fpbar$ are specialisations of algebraic classes of a lift $\mathcal X$
  to characteristic zero, compatibly with a lift of $L$, the Hodge--Riemann relations on $\mathcal X_\C$ give the sign. This
  is the route of the known cases with CM lifts, abelian varieties and K3 surfaces
  \cite{Ancona2021,ItoItoKoshikawa2025,AnconaMarmora2025}; its limit is the existence of Tate classes that do not lift, which
  appear already for abelian varieties \cite{Agugliaro2026}.
\item \emph{Rosati positivity.} Weil's positivity of the Rosati involution on the endomorphism algebra of an abelian variety is a
  positivity statement over any field. It underlies the case of divisors, through the Hodge index theorem, and the cases of
  abelian varieties and K3 surfaces through Kuga--Satake \cite{Milne2002,ItoItoKoshikawa2025}.
\item \emph{$p$-adic Hodge theory.} Ancona's method computes the local invariants at $p$ of the quadratic form by $p$-adic Hodge
  theory, and uses the product formula to determine the invariant at infinity; with the Hilbert symbol this determines the
  signature modulo four \cite{Ancona2021,AnconaMarmora2025}, and the full sign when the relevant blocks have rank at most two.
\end{enumerate}
The first paper added a fourth route, the Levelt splitting of hypergeometric motives at a fixed point into blocks of rank at most
three, on which the finite places decide \cite{Liu2026AHM}. All four are, in substance, either liftings or computations at the
finite places followed by reciprocity, and all four stop at blocks of rank four whose classes do not lift.

The present paper proposes a fifth route. On the classes supplied by the basic locus of a Shimura variety, the missing place is
replaced by the unit circle of the Satake parameters, and positivity by unitarity. The Ramanujan conjecture, which places the
Satake parameters on the circle, plays the role of the Hodge--Riemann relations. This route does not lift classes, does not
use Rosati positivity of a fixed abelian variety, and is not limited to blocks of small rank.

\subsection{Weights, Newton polygons, Satake parameters}\label{ss:dream-weights}
Over a finite field, the Weil conjectures give every realisation a grading by weights, and Mazur's theorem relates the Newton
polygon of Frobenius to the Hodge polygon of a lift \cite{Mazur1973}. The first paper used the Newton polygon to define the sign
that the Hodge-type conjecture predicts for a Frobenius block, the Newton--Hodge sign \cite[Def.~5.9]{Liu2026AHM}. Satake
parameters refine both: for the cohomology of a Shimura variety, the Frobenius eigenvalues on an automorphic part are monomials
in the Satake parameters of the automorphic representation at $p$, the weights are the absolute values of these monomials, and
the Newton polygon records their $p$-adic valuations. The Ramanujan conjecture says that the archimedean absolute values of the
Satake parameters are as small as purity allows: they lie on a circle. It is this archimedean information, invisible to every
cohomology of the special fibre but present in the automorphic representation, that the basic locus converts into the sign of
the intersection form.

\subsection{The rising sea}\label{ss:dream-sea}
In \emph{R\'ecoltes et Semailles} Grothendieck described two ways of opening a hard problem. One is the hammer and chisel. The
other he described by an image: ``L'autre est celle de la mer. La mer s'avance insensiblement et sans bruit, rien ne semble se
passer rien ne bouge l'eau est si loin on l'entend \`a peine... Pourtant elle finit par entourer la substance r\'etive,
celle-ci peu \`a peu devient une presqu'\^\i le, puis une \^\i le, puis un \^\i lot, qui finit par \^etre submerg\'e \`a son
tour, comme s'il s'\'etait finalement dissous dans l'oc\'ean s'\'etendant \`a perte de vue...'' \cite[\S122]{GrothendieckRS}. He
listed four questions that, in his own work, had been ``r\'esolues (ou plut\^ot, `dissoutes') par `l'approche de la mer qui
monte'\,'' \cite[\S123]{GrothendieckRS}; the third was the rationality of the $L$-functions of schemes over finite fields, part of
the Weil conjectures.

The theory of this paper is offered in that spirit, with the reservations that the image imposes. A problem dissolved by the
rising sea is one that becomes a consequence of a theory built for its own sake. We do not dissolve the Hodge-type conjecture for
general fourfolds. What the theory does is to move the boundary: on the classes uniformised by a basic locus the question of
positivity is absorbed into the unitarity of automorphic representations, and what remains for a general fourfold is a
question of a different kind, the existence of algebraic correspondences to uniformised motives (\cref{sec:minimal}).
Whether the sea rises further depends on that question.

\subsection{The standard conjectures in the theory of motives}\label{ss:dream-heart}
Grothendieck regarded the standard conjectures as the core of the motivic theme. Of the key phenomena isolated in them he
wrote: ``Et les quelques ph\'enom\`enes-clef d\'egages dans les conjectures standard peuvent \^etre vus comme formant une sorte
de quintessence ultime du th\`eme motivique, comme le `souffle' vital de ce th\`eme subtil entre tous, de ce `c{\oe}ur dans le
c{\oe}ur' de la g\'eom\'etrie nouvelle'' \cite[Promenade, \S16, p.~61]{GrothendieckRS} (the transcription reads
\emph{d\'egages}). In 1968 he called their proof, alongside resolution of singularities, ``the most urgent task in algebraic
geometry'' \cite[p.~198]{Grothendieck1969}, and in 1985 he still described them as ``l'une des deux questions les plus
fondamentales qui se posent en g\'eom\'etrie alg\'ebrique'' \cite[Promenade, \S16, p.~63]{GrothendieckRS}. Of the motive
itself he wrote that it would be the ultimate cohomological invariant: ``Ainsi, le motif associ\'e \`a une vari\'et\'e
alg\'ebrique constituerait l'invariant cohomologique `ultime', `par excellence', dont tous les autres (associ\'es aux
diff\'erentes th\'eories cohomologiques possibles) se d\'eduiraient, comme autant d'`incarnations' musicales, ou de
`r\'ealisations' diff\'erentes'' \cite[Promenade, \S16, p.~62]{GrothendieckRS}.

The theory of Alien Hodge Motives adds to the realisations a structure that is not a cohomology: the \emph{alien realisation}
of a uniformised motive, a finite set with a hermitian form attached to a compact inner form and to the Satake parameters
(\cref{sec:polarisation}). It is not one of Grothendieck's ``incarnations'' of the motive, since it is defined only on a class
of motives and depends on a uniformisation; but on that class it carries the polarisation that the incarnations in positive
characteristic lack.

\subsection{Known cases in codimension two}\label{ss:dream-known}
For orientation we list the varieties over $\Fpbar$ for which $\HSC_2$ was known before this paper, in substance; the next
section discusses the methods.
\begin{enumerate}[label=(\roman*)]
\item varieties of dimension at most three, by the Hodge index theorem;
\item abelian fourfolds \cite{Ancona2021}, and, through recent work on the Hodge conjecture for CM abelian varieties and Milne's
  theorem, abelian varieties in general (\cref{ss:frontier-abelian});
\item squares and certain powers of K3 surfaces \cite{ItoItoKoshikawa2025}; squares and powers of certain abelian varieties
  \cite{Koshikawa2024,Agugliaro2025,Agugliaro2026};
\item Hermitian varieties, whose cohomology is spanned by linear subspaces \cite{Harashita2026};
\item the hypergeometric summands of the fixed-point fourfolds of the first paper, outside a finite set of primes and a set of
  density zero \cite{Liu2026AHM}.
\end{enumerate}
In each case either the motive is of abelian or K3 type and the classes lift, or the cohomology is spanned by classes of an
elementary geometric origin, or the relevant blocks have rank at most three. \Cref{thm:B} adds a fourfold whose Tate classes in
the middle degree include a space of dimension twenty-four containing no specialisation from characteristic zero, and
\cref{thm:C} adds Tate classes on motives that are not of abelian type.

\section{Positivity and the Ramanujan bound}\label{sec:weil}

The positivity that the Hodge-type conjecture asserts was discovered as the tool that proves the Riemann hypothesis for curves. This section recalls Weil's argument in the form of
the Hodge index theorem on a surface, follows it to the Ramanujan bound for modular forms of weight two, and compares it with the converse theorem of \cref{sec:converse}, which
deduces the same kind of bound from positivity on the special fibre of a Shimura surface. The comparison shows the two places at which positivity can be applied to bound a
Satake parameter, and explains why the second is visible only in characteristic $p$.

\subsection{Weil's theorem}\label{ss:weil-curves}
\begin{theorem}[Weil \cite{Weil1948}; Mattuck--Tate \cite{MattuckTate1958}, Grothendieck \cite{Grothendieck1958}]\label{thm:weil}
Let $C$ be a smooth projective geometrically connected curve of genus $g$ over $\Fq$. Then $\abs{\#C(\Fq)-q-1}\le2g\sqrt q$, and every eigenvalue of Frobenius on $H^1(C_{\Fqbar},\Ql)$ has absolute value $q^{1/2}$.
\end{theorem}

\begin{proof}
On the surface $S=C\times C$ over $\Fqbar$, let $f_1=\{x\}\times C$ and $f_2=C\times\{x\}$ be the two fibre classes, so that $f_1^2=f_2^2=0$ and $f_1\cdot f_2=1$, and $h=f_1+f_2$, an ample class with $h^2=2$. For a divisor
$D$ put $d_1=D\cdot f_1$ and $d_2=D\cdot f_2$; then $D'=D-d_2f_1-d_1f_2$ satisfies $D'\cdot f_1=D'\cdot f_2=0$, so $D'\cdot h=0$, and the Hodge index theorem on $S$ \cite{Grothendieck1958} gives $D'^2\le0$, that is
\begin{equation}\label{eq:weil-cs}
  D^2\le2d_1d_2,
\end{equation}
the inequality of Castelnuovo and Severi. Apply it to $D=r\Delta+s\Gamma$, where $\Delta$ is the diagonal and $\Gamma$ the graph of the $q$-power Frobenius $F$, for integers $r,s$. One has $\Delta^2=2-2g$, $\Gamma^2=q(2-2g)$,
$\Delta\cdot\Gamma=N=\#C(\Fq)$, and $(d_1,d_2)=(1,1)$ for $\Delta$, $(1,q)$ for $\Gamma$ in a suitable order. Hence
\[
  r^2(2-2g)+2rsN+s^2q(2-2g)\le2(r+s)(r+qs),
\]
that is $g r^2+(q+1-N)rs+gqs^2\ge0$ for all integers $r,s$. The discriminant of this binary quadratic form is therefore nonpositive, $(q+1-N)^2\le4g^2q$, which is the bound. Applied to $C$ over the extensions $\F_{q^m}$,
it gives $\abs{\sum_i\alpha_i^m}\le2gq^{m/2}$ for the Frobenius eigenvalues $\alpha_i$ on $H^1$, for every $m$, and the generating function $\sum_m(\sum_i\alpha_i^m)t^m$ then has radius of convergence at least $q^{-1/2}$, so
$\abs{\alpha_i}\le q^{1/2}$; the functional equation, $\alpha_i\mapsto q/\alpha_i$, gives equality.
\end{proof}

The proof uses positivity on the surface $C\times C$, through the Hodge index theorem, and applies it to the classes of two correspondences, the diagonal and the graph of Frobenius. Its general form is the argument of
Grothendieck, Serre and Kleiman (\cref{prop:dream-rh}), which applies the Hodge-type conjecture on $X\times X$ to the graph of Frobenius. In the language of \cref{sec:products}, it is the statement that the form is positive on
the span of the classes $\Delta^{(i)}$ obtained from the powers of Frobenius, which is equivalent to $\abs z=1$ for the normalised eigenvalue (\cref{prop:prod-diagonal}).

\subsection{The modular curve}\label{ss:weil-modular}
Let $f$ be a cuspidal newform of weight two and level $N$, with Hecke eigenvalues $a_\ell(f)$. By the Eichler--Shimura relation, for $\ell\nmid N$ the reduction modulo $\ell$ of the Hecke correspondence $T_\ell$ on the modular curve
$X_0(N)$ is the sum of the Frobenius and its transpose, so that $a_\ell(f)=\alpha+\bar\alpha$ for an eigenvalue $\alpha$ of Frobenius on the $f$-part of $H^1(X_0(N)_{\bar\F_\ell})$. By \cref{thm:weil}, $\abs\alpha=\ell^{1/2}$, and
\[
  \abs{a_\ell(f)}\le2\ell^{1/2},
\]
the Ramanujan bound in weight two. The positivity used lives on $X_0(N)_{\bar\F_\ell}\times X_0(N)_{\bar\F_\ell}$, and the classes to which it is applied are the diagonal and the graph of Frobenius.

\subsection{The Hilbert modular surface}\label{ss:weil-hilbert}
Let now $F$ be real quadratic, $p$ inert, $B$ as in \cref{cor:conv-surface}, and $\pi$ a cuspidal representation of parallel weight two. The bound $\abs{a_\pp(\pi)}\le2p$ can be obtained in two ways.
\begin{enumerate}[label=(\alph*)]
\item \emph{By Weil's route.} The $\pi$-part of $H^2$ of the special fibre $X$ of the quaternionic Shimura surface is the tensor induction of $\rho_\pi$, with $\Frob_p^2$ acting through $\rho_\pi(\Frob_\pp)\otimes\rho_\pi(\Frob_\pp)$ after the
  identification of the two factors (\cref{ss:go-tate}); so the eigenvalues of $\Frob_{p^2}$ include $\alpha_\pi^2$. The Riemann hypothesis for $X$ \cite{Deligne1974} gives $\abs{\alpha_\pi^2}=p^2$, hence $\abs{\alpha_\pi}=p$ and the
  bound (\cref{rem:conv-weil}). This uses positivity on $X\times X$, or Deligne's theorem in its place.
\item \emph{By the converse of Layer~II.} The two Goren--Oort divisors of the $\pi$-part have intersection matrix congruent to $-G_2(T_\pi)$ times a positive factor, and the Hodge index theorem on $X$ itself gives $\abs{T_\pi}\le2$
  (\cref{cor:conv-surface}). This uses positivity on $X$ alone, in codimension one.
\end{enumerate}
The second route needs the formula of Tian and Xiao for the intersection numbers, which is a computation on the special fibre, and the existence of the Goren--Oort divisors, which are a phenomenon of characteristic $p$. It
does not need the Riemann hypothesis for $X$ or for $X\times X$.

\subsection{Comparison of the two arguments}\label{ss:weil-weaker}
In both routes the bound is a consequence of positivity, but of positivity on different spaces.
\begin{itemize}[leftmargin=2em]
\item Weil's route uses positivity on the self-product, in the middle codimension of $X\times X$, on the span of the graphs of the powers of Frobenius. For $X$ of dimension $d$ this is the Hodge-type conjecture in codimension $d$ on the
  $2d$-fold $X\times X$; for $d=1$ it is the Hodge index theorem on a surface, for $d\ge2$ it is open in general, and the Riemann hypothesis was proved by Deligne without it.
\item The route of Layer~II uses positivity on $X$ itself, in the middle codimension $d/2$, on the span of the basic-locus cycles. For $d=2$ it is the Hodge index theorem on the surface $X$; for $d\ge4$ it is \cref{thm:AQ}, whose proof
  uses the Ramanujan bound, so the converse (\cref{thm:conv-quat}) is a statement of equivalence rather than a new proof of the bound.
\end{itemize}
In dimension two the second route proves the Ramanujan bound at inert primes from the Hodge index theorem on the Shimura surface, a statement about divisors. In this precise sense the Hodge index theorem on the special fibre of a
Shimura surface, applied to the classes that the basic locus provides, plays the role that the Hodge index theorem on $C\times C$, applied to the graph of Frobenius, plays for curves.

\begin{table}[ht]
\caption{Two routes from positivity to the Ramanujan bound.}\label{tab:weil}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}@{}}
\toprule
 & Weil (curves, modular curves) & converse of Layer II (Shimura surfaces) \\
\midrule
variety & $C\times C$, $C$ the curve & $X$, the special fibre of the surface \\
classes & diagonal, graph of Frobenius & the two Goren--Oort divisors \\
positivity & Hodge index on $C\times C$ & Hodge index on $X$ \\
bound obtained & $\abs{\alpha}=q^{1/2}$ for Frobenius on $H^1$ & $\abs{a_\pp(\pi)}\le2\Nm\pp^{1/2}$ at inert $\pp$ \\
link to Hecke eigenvalue & Eichler--Shimura relation & formula of Tian and Xiao \\
exists in characteristic $0$ & yes (Serre's K\"ahler analogue) & no: the divisors are Goren--Oort strata \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to the present paper}\label{ss:weil-place}
Grothendieck designed the Hodge-type conjecture so that, with the Lefschetz conjecture, it would give the Riemann hypothesis by Weil's route. The present paper uses the same positivity in the opposite direction and on a different
space: the Ramanujan conjecture, which Deligne's theorem and its automorphic extensions supply, gives the positivity of the intersection form on basic-locus classes. The two directions meet on the Shimura surface, where both are
the Hodge index theorem. In higher dimension the first direction requires positivity on $X\times X$, which is open, and the second gives positivity on $X$, which is the content of \cref{thm:AQ,thm:AU}. On the classes of $X\times X$
obtained from Frobenius, the two are again equivalent (\cref{prop:prod-diagonal}): positivity there is the statement $\abs{z_\pi}=1$.

\section{Known results and methods}\label{sec:frontier}

This section surveys what is known, as of November 2026, on the two summits and on the cycles that the present paper uses.
Several of the results quoted are recent preprints, and we mark them as such; the comparison of the theorems of this paper with them is in
\cref{app:novelty}.

\subsection{The arithmetic summit: abelian type}\label{ss:frontier-abelian}
The first unconditional case of the Hodge-type conjecture beyond divisors was proved by Ancona for abelian fourfolds
\cite{Ancona2021}: ``This is the first unconditional result on the conjecture since its formulation''
\cite[\S1]{Ancona2021}. His method reduces the sign of the intersection form on algebraic classes to the computation, by
$p$-adic Hodge theory, of local invariants at $p$, together with the product formula; it settles motives in which the relevant
Frobenius blocks have rank at most two, which suffices for abelian fourfolds. Ancona and Marmora extended the computation of the
Hilbert symbol to varieties with a CM lift, such as abelian varieties and products of K3 surfaces, and proved that the signature
predicted by the conjecture holds modulo four \cite{AnconaMarmora2025}. Ito, Ito and Koshikawa proved the conjecture for squares of
K3 surfaces and for all powers of certain K3 surfaces, through CM lifts and the Kuga--Satake construction, ultimately by the
positivity of the Rosati involution \cite{ItoItoKoshikawa2025}; Koshikawa proved the numerical form for the square of a simple
abelian variety of prime dimension \cite{Koshikawa2024}, and Agugliaro constructed, for every $p$ and every $g\ge5$, infinitely
many abelian varieties over $\Fpbar$ satisfying the conjecture, with Tate classes that are neither generated by divisors nor
liftable \cite{Agugliaro2026}, and treated powers of abelian threefolds and of simple abelian varieties of prime dimension
\cite{Agugliaro2025}.

Milne had shown in 2002 that the Hodge conjecture for complex abelian varieties of CM type implies the Hodge-type conjecture
for abelian varieties in every characteristic \cite{Milne2002}, and in 2020 that the Tate conjecture over finite fields implies
the Lefschetz conjecture over finite fields and, with semisimplicity, the Hodge-type conjecture for every variety whose motive
is abelian (\cref{prop:milne-tate}) \cite{Milne2020}; his recent work develops a theory of abelian motives and Shimura varieties in
nonzero characteristic that does not assume these conjectures \cite{Milne2025}. In 2026 a proof of the Hodge conjecture for CM
abelian varieties has been announced by van Hoften and Sempliner \cite{vanHoftenSempliner2026}, building on recent work; combined
with Milne's theorem it gives the Hodge-type conjecture for all abelian varieties over finite fields. In the same year the Tate
conjecture for abelian fourfolds over finite fields was proved by Broe \cite{Broe2026} and extended over finitely generated fields
by Broe and Jiang \cite{BroeJiang2026}, and Li proved it for abelian fivefolds and for all powers of abelian fourfolds
\cite{Li2026a,Li2026b}. These are preprints at the time of writing.

If these results are confirmed, the arithmetic summit is settled for varieties whose motives are abelian, and what remains of it
is the non-abelian part: Tate classes of codimension two on fourfolds whose motives are not known to be generated by abelian
varieties. Hermitian varieties, whose middle cohomology is spanned by linear subspaces and on which the conjecture holds in an
explicit form \cite{Harashita2026}, are a case of a different kind: their cohomology is entirely algebraic, and they are
supersingular.

\subsection{The arithmetic summit: the methods}\label{ss:frontier-methods}
The methods known so far obtain the sign at the missing real place in one of four ways (\cref{ss:dream-missing}): by lifting the
classes to characteristic zero and applying the Hodge--Riemann relations; by the positivity of the Rosati involution of an
abelian variety that dominates the motive; by computing all finite local invariants and using reciprocity, which determines the
signature modulo four and the full sign for blocks of rank at most two (Ancona) or three (the first paper, by the rank-two sign
law and the decidability theorem \cite[Thm.~10.1, Thm.~10.3]{Liu2026AHM}); or, for Hermitian varieties, by an explicit
computation of the intersection matrix of the linear subspaces, whose $p$-adic elementary divisors are controlled
\cite{Harashita2026}. The first paper proved that no argument that uses only the finite places can decide the sign of a block of
rank four \cite[Prop.~10.5]{Liu2026AHM}. A method for blocks of large rank whose classes do not lift has to bring in a real
place from outside the realisations, and the present paper does this with the unit circle of the Satake parameters.

\subsection{Basic-locus cycles}\label{ss:frontier-basic}
Tate cycles supported on the supersingular or basic locus of a Shimura variety in characteristic $p$ have been studied since
Harder, Langlands and Rapoport proved the Tate conjecture for Hilbert modular surfaces over number fields
\cite{HarderLanglandsRapoport1986}. In characteristic $p$, the decisive results are the following.
\begin{enumerate}[label=(\roman*)]
\item Tian and Xiao described the Goren--Oort stratification of quaternionic Shimura varieties at an inert prime: each stratum is
  an iterated $\PP^1$-bundle over the special fibre of another quaternionic Shimura variety \cite{TianXiao2016}. They constructed the
  generalised Goren--Oort cycles indexed by periodic semi-meanders, computed the composites of their Gysin and restriction maps on
  automorphic parts, related the resulting matrix to the Gram matrix of the periodic Temperley--Lieb algebra, and proved that, for
  even dimension, the Tate conjecture holds for the generic cuspidal parts \cite{TianXiao2019}.
\item Helm, Tian and Xiao did the same for the supersingular locus of the unitary Shimura varieties $\Sh_{1,n-1}$, whose components are
  fibred over the zero-dimensional Shimura variety of the definite inner form, computed the intersection matrix, and proved its
  nondegeneracy under a genericity hypothesis on the Satake parameters \cite{HelmTianXiao2017}; the supersingular locus of $\GU(1,n-1)$
  had been described by Vollaard and Wedhorn in terms of Deligne--Lusztig varieties \cite{VollaardWedhorn2011}.
\item Xiao and Zhu constructed cycles on the special fibres of Shimura varieties of Hodge type from the irreducible components of the
  basic locus, by the geometric Satake correspondence, computed the determinant of their intersection matrix in terms of
  Mirkovi\'c--Vilonen data, and deduced generic cases of the Tate conjecture \cite{XiaoZhu2017}; van den Hove extended this to some
  cases of bad reduction \cite{vandenHove2026}.
\item Liu and Tian described the supersingular locus of Hilbert modular varieties in detail, with applications to level raising and
  Selmer groups \cite{LiuTian2020}; Howard and Pappas described Rapoport--Zink spaces and basic loci for spinor groups
  \cite{HowardPappas2017}; Kisin described the mod $p$ points of Shimura varieties of abelian type and their isogeny classes
  \cite{Kisin2017}.
\item Over number fields, Ramakrishnan and Virdol related algebraic cycles on Hilbert modular and quaternionic Shimura fourfolds to
  poles of $L$-functions \cite{Ramakrishnan2007,Virdol2011}; Morel and Suh proved the standard sign conjecture, a weak form of the
  K\"unneth conjecture, for Shimura varieties of PEL type \cite{MorelSuh2019}.
\end{enumerate}
In all these works the intersection matrix is computed to prove that it is nonsingular. Its sign is discussed in one case: for
Hilbert modular surfaces, Tian and Xiao observe that the Hodge index theorem and their matrix show that the two Goren--Oort
divisors contribute a single Tate class when the Satake parameters coincide \cite[\S1]{TianXiao2019}; this is
\cref{ex:d2}. We have not found, in the literature we searched (\cref{app:novelty}), a determination of the signature for
quaternionic Shimura varieties of dimension at least four, for $\Sh_{1,n-1}$ with $n\ge3$, or for coefficient systems.

\subsection{The geometric summit}\label{ss:frontier-geometric}
The Lefschetz conjecture $\Lef$ is known for curves, surfaces, abelian varieties \cite{Lieberman1968}, varieties motivated by
curves and surfaces \cite{Arapura2006}, holomorphic symplectic varieties of $K3^{[n]}$ type \cite{CharlesMarkman2013} and, in some
degrees, of generalised Kummer type \cite{Foster2023,Foster2025}, and for some Lagrangian fibrations and their total spaces
\cite{ACLS2023,Voisin2022,MaulikShenYin2024,HartliebShah2026}; Tankeev proved it for several classes of threefolds
\cite{Tankeev2010,Tankeev2011}, and Markman's construction of cycles on abelian varieties of Weil type bears on the Hodge
conjecture in a closely related setting \cite{Markman2025}. Beilinson showed how the conjectures would follow from a strong form of
the Hodge conjecture for products \cite{Beilinson2012}. For a general fourfold, $\Lef$ in degrees $2$ and $3$ asks for the
algebraicity of the Lefschetz inverses on the parts of $H^2$ and $H^3$ not motivated by curves and surfaces; we return to this in
\cref{sec:minimal}. On compact quaternionic Shimura varieties with trivial coefficients, the cohomology outside the middle degree is
spanned by products of Chern classes of the partial Hodge line bundles and classes of components, and $\Lef$ follows, as in the proof of
\cref{thm:Bprecise} (\cref{prop:fam-lef}).

\subsection{Limits of the known methods}\label{ss:frontier-gap}
\Cref{tab:gap} summarises the state of the arithmetic summit before and after this paper, by type of class.

\begin{table}[ht]
\caption{The Hodge-type conjecture in codimension two over $\Fpbar$, by type of class (preprints marked).}\label{tab:gap}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.26\textwidth}@{}}
\toprule
Classes & Known before & This paper \\
\midrule
divisors, varieties of dimension $\le3$ & Hodge index theorem & -- \\
abelian varieties & \cite{Ancona2021}; all, via \cite{Milne2002} and \cite{vanHoftenSempliner2026} (preprint) & -- \\
K3 type with CM lift & \cite{ItoItoKoshikawa2025,AnconaMarmora2025} (mod 4 in general) & -- \\
hypergeometric fixed-point summands & \cite{Liu2026AHM}, blocks of rank $\le3$ & rank-four blocks: sign predicted (\cref{rem:C-ahm1}) \\
Goren--Oort Tate classes, $d\ge4$ & nondegenerate \cite{TianXiao2019} & positive definite (\cref{thm:AQ}) \\
supersingular cycles on $\Sh_{1,n-1}$, $n\ge3$ & nondegenerate \cite{HelmTianXiao2017} & positive definite (\cref{thm:AU}) \\
a quaternionic Shimura fourfold & -- & all standard conjectures (\cref{thm:Bprecise}) \\
Kuga--Sato motives of weight $(2,4)$ & -- & positive definite (\cref{thm:Cprecise}) \\
general fourfolds & open & reduced to \MINA{} (\cref{sec:minimal}) \\
\bottomrule
\end{tabular}
\end{table}

The table shows where the frontier lies after this paper. On the side of positivity, every class that a basic locus uniformises is
covered by one principle; the classes that remain are those of fourfolds for which no such uniformisation, through algebraic
correspondences, is known. On the side of existence, the geometric summit is untouched except for Shimura varieties.

\section{Basic-locus cycles in the literature}\label{sec:cycles}

The theorems of \cref{part:main} rest on the cycles constructed by Tian and Xiao, by Helm, Tian and Xiao, and, in general, by Xiao and Zhu. This section describes what those works
prove, how they prove it, and what they leave open; it then reads their results in the language of Layer~II. Every one of them proves the Tate conjecture on the
relevant parts by showing that an intersection matrix is \emph{nondegenerate}, through its determinant, and none determines its \emph{signature}; the signature is the subject of
the present paper.

\subsection{Quaternionic Shimura varieties}\label{ss:cyc-tx}
Tian and Xiao construct, on the special fibre at an inert prime of a quaternionic Shimura variety over a totally real field of degree $g$, the generalised Goren--Oort cycles
indexed by periodic semi-meanders, iterated $\PP^1$-bundles over Shimura varieties of other quaternion algebras \cite[\S3]{TianXiao2019}. Their main theorem states that, for a
cuspidal $\pi$ whose Satake parameters at $p$ satisfy a genericity condition, the cycles of codimension $r=d/2$ span the Tate classes of the $\pi$-part, which therefore satisfies the
Tate conjecture \cite[Thm.~4.4]{TianXiao2019}. The proof computes the composites $\Res_a\circ\Gys_b$ (\cref{thm:tx-formula}), identifies the resulting matrix with the Gram matrix of the
periodic Temperley--Lieb link module up to normalisations, and uses the determinant of that Gram matrix, computed by Morin-Duchesne and Saint-Aubin \cite{MorinDuchesneSaintAubin2013}, to
show that it is invertible under the genericity condition \cite[Thm.~3.5]{TianXiao2019}. Injectivity of the cycle class map on the span of the cycles, and a count of dimensions, then give
the Tate conjecture.

Tian and Xiao make one remark about signs. For $g=2$, when $\alpha_\pi=\beta_\pi$, they use the Hodge index theorem on the surface, together with their computation of the intersection matrix
of the two Goren--Oort divisors, which is then degenerate, to conclude that the contribution of these divisors to the Tate classes is one-dimensional \cite[\S1, \S4.5]{TianXiao2019}. This is,
to our knowledge, the only place in this literature where the sign of the intersection form is used, and it is used in the degenerate direction: positivity forces a degenerate Gram matrix to
have a small image. The converse theorems of \cref{sec:converse} use it in the other direction, to bound the Hecke eigenvalue.

\subsection{Unitary Shimura varieties}\label{ss:cyc-htx}
Helm, Tian and Xiao consider unitary Shimura varieties $\Sh_{r,s}$ attached to a CM extension $E/F$ with $F$ real quadratic and signatures $(r,s)$, $(s,r)$ at the two real places, and
conjecture the existence of correspondences between the special fibres of such varieties for different signatures \cite[Conj.~2.11]{HelmTianXiao2017}. For $(r,s)=(1,n-1)$ they construct the
supersingular cycles $Y_1,\dots,Y_n$, compute their intersection matrix on a $\pi$-part through Hecke operators and the fundamental intersection numbers $N(n,k)$ on the varieties
$Z^n_k\subset\mathrm{Gr}(n,k)\times\mathrm{Gr}(n,k-1)$ \cite[\S5, Thm.~5.3, Thm.~6.8]{HelmTianXiao2017}, and show that its determinant is a power of $p$ times the discriminant of the Satake
parameters, nonzero when the parameters are distinct \cite[Lemma~6.11]{HelmTianXiao2017}. The Tate conjecture for the $\pi$-part follows \cite[Thm.~1.1]{HelmTianXiao2017}. The signature of the
matrix is not discussed; \cref{thm:AU} computes it.

\subsection{Shimura varieties of Hodge type}\label{ss:cyc-xz}
Xiao and Zhu treat the general case \cite{XiaoZhu2017}. For a Shimura datum $(G,X)$ of Hodge type with connected centre, a prime $p>2$ with hyperspecial level, and $V_\mu$ the representation of
the dual group of highest weight determined by the Hodge cocharacter, they consider the subspace $V_\mu^{\mathrm{Tate}}$ spanned by the weight spaces of $V_\mu$ for the weights in a lattice
$\Lambda_{\mathrm{Tate}}$ determined by the Frobenius at $p$. When $V_\mu^{\mathrm{Tate}}\neq0$ there is an inner form $G'$ of $G$, isomorphic to it at the finite places and compact modulo the centre at
infinity \cite[Lemma~1.1.3]{XiaoZhu2017}, and their main theorem \cite[Thm.~1.1.4]{XiaoZhu2017} states:
\begin{enumerate}[label=(\roman*)]
\item the basic Newton stratum of the special fibre is pure of dimension $d/2$, and its top Borel--Moore homology is, equivariantly for the Hecke algebra,
  \[
    H^{\mathrm{BM}}_d(\Sh_{\mu,b})\cong C\bigl(G'(\Q)\backslash G'(\Af)/K\bigr)\otimes V_\mu^{\mathrm{Tate}};
  \]
\item on an isotypic component the cycle class map from this homology to the middle cohomology is injective when the Langlands parameter at $p$ is general with respect to $V_\mu$;
\item under further hypotheses, for instance for Kottwitz arithmetic varieties, it is surjective onto the Tate classes when the parameters are strongly general, so that the Tate conjecture holds
  for these parts.
\end{enumerate}
Injectivity is again proved through the determinant of the intersection matrix, which Xiao and Zhu compute through the Satake transform and the Mirkovi\'c--Vilonen bases of the weight
spaces.

\subsection{Interpretation in Layer II}\label{ss:cyc-layer2}
The isomorphism (i) of Xiao and Zhu is, in the language of \cref{def:uniformisation}, the underlying vector space of an alien uniformisation: $J=G'$, the Shimura set of $J$, the index set
$\mathcal B$ a basis of $V_\mu^{\mathrm{Tate}}$ given by the irreducible components, and $\Theta$ the cycle class map. The alien realisation at an automorphic part $\pi$ is
\[
  R_\pi=C(\Sh_{G'})[\pi]\otimes V_\mu^{\mathrm{Tate}},
\]
and the Satake--Gram principle (\cref{conj:satake-gram}) is the statement that the intersection form on its image is the tensor product of the counting pairing on the first factor and of the
invariant hermitian form of $V_\mu$, restricted to $V_\mu^{\mathrm{Tate}}$ and twisted by the Satake parameter of $\pi$, up to the sign $(-1)^{d/2}$ and positive diagonal congruences. In the two
families of \cref{part:main}:
\begin{itemize}[leftmargin=2em]
\item for the quaternionic family, $V_\mu=(\C^2)^{\otimes d}$ is the tensor induction of the standard representation, the relevant space of weights is the weight-zero space, spanned by the weight vectors with
  as many spins up as down and of dimension $\binom d{d/2}$, the Goren--Oort cycles of codimension $d/2$, indexed by periodic semi-meanders, play the role of the irreducible components of the basic locus
  (Tian and Xiao expect their union to be the supersingular locus \cite[\S1]{TianXiao2019}), and the twisted form is that of the twisted singlet link vectors (\cref{thm:spin});
\item for the unitary family, the relevant space has dimension $n$, identified with $\wedge^{n-1}$ of the standard representation of $\GL_n$ as in \cite[Thm.~4.21]{HelmTianXiao2017}, the cycles are the
  $Y_j$, and the twisted form is $U\Pi_\sigma U^*$ in the Lagrange basis (\cref{thm:u-gram}).
\end{itemize}
In both cases the determinant computed by the authors is the determinant of the twisted form, and the twisted form is a Gram matrix. The principle predicts that this is a general fact: the
determinants computed by Xiao and Zhu through the Satake transform are the determinants of Gram matrices of vectors in a unitary representation of the compact form of the dual group, and the
signatures are $(\dim V_\mu^{\mathrm{Tate}},0)$ on the tempered spectrum.

\subsection{Steps towards the Satake--Gram principle}\label{ss:cyc-need}
To prove \cref{conj:satake-gram} for a Shimura variety of Hodge type, one would need three things beyond what Xiao and Zhu prove.
\begin{enumerate}[label=(\alph*)]
\item The intersection matrix itself, not only its determinant: the composites of the cohomological correspondences of the basic locus as explicit operators on the automorphic forms of $G'$,
  in the manner of \cref{thm:tx-formula}.
\item A gauge, as in \cref{prop:gauge}: a proof that the normalising scalars of these operators form a coboundary, so that the matrix is congruent to a matrix depending on the Satake parameter alone.
\item A unitary model: vectors in $V_\mu^{\mathrm{Tate}}$, depending algebraically on the Satake parameter, whose Gram matrix is that matrix.
\end{enumerate}
For one-parameter families (c) follows from positivity by the Fej\'er--Riesz theorem (\cref{sec:models}); in general it does not, and it is where the representation theory of the dual group must
enter. The Mirkovi\'c--Vilonen bases used by Xiao and Zhu are the natural candidates for the vectors.

\AHMpart{part:theory}{The theory of Alien Hodge Motives}
\section{Alien Hodge Motives}\label{sec:ahm}

This part develops the theory of which the theorems of \cref{part:main} are instances. We begin with the objects. The first
paper defined an Alien Hodge Motive $\MotAH$ over a finite field as a system of local quadratic data attached to the Frobenius
blocks of a motive, with a sign at infinity read from the Newton polygon \cite[Def.~6.1]{Liu2026AHM}. We recall the definition,
and then add the structure that \cref{part:main} has made visible: an \emph{alien uniformisation}, which attaches to a block a
compact inner form, a Shimura set, and a twisted hermitian form, and which supplies the sign at infinity directly.

\subsection{Frobenius blocks and their local spaces}\label{ss:ahm-blocks}
Let $X$ be a smooth projective variety over $\Fq$, $q=p^r$, of dimension $d$, and fix $i$ with $2i\le d$. Let
$V=H^{2i}(X_{\Fqbar},\Ql)(i)$ and $F$ the geometric Frobenius acting on it. Assume, as we may for the questions of this paper
after a finite extension of $\Fq$, that $F$ acts semisimply on the relevant parts. The characteristic polynomial of $F$ has
rational coefficients independent of $\ell$; its factorisation over $\Q$ decomposes $V$ into \emph{Frobenius blocks}
$V=\bigoplus_\beta V_\beta$, one for each irreducible factor $f_\beta$ \cite[Def.~5.6]{Liu2026AHM}. A block is a \emph{Tate block}
if $f_\beta(x)=x-1$ after a finite extension of the base field, that is, if its eigenvalues are roots of unity; the algebraic
classes of $X$ in codimension $i$ lie in the sum of the Tate blocks \cite[Lemma~5.7]{Liu2026AHM}.

The intersection pairing $V\times V\to\Ql$ is $F$-invariant, so it pairs $V_\beta$ with the block of the reciprocal polynomial;
for a self-reciprocal $f_\beta$ it restricts to a nondegenerate form on $V_\beta$, a module over the Weil field
$E_\beta=\Q[x]/(f_\beta)$. On the rational space $\bar A^i(X)$ of numerical classes, the pairing is a rational quadratic form; its
localisations at the primes $\ell\neq p$ are read in the $\ell$-adic realisation, and its localisation at $p$ in the crystalline
realisation, through the crystalline cycle class map \cite[Lemma~5.8]{Liu2026AHM}.

\subsection{The Newton--Hodge sign}\label{ss:ahm-nh}
The first paper attached to a block a sign at infinity that the Hodge-type conjecture predicts, read from the Newton polygon:
a block whose Frobenius has slopes $0$ and $w$ behaves as a Hodge structure of type $(w,0)+(0,w)$, and one whose slopes are all
$w/2$ as one of type $(w/2,w/2)$; the \emph{Newton--Hodge sign} of the block is the sign that the Hodge--Riemann relations would
give to such a Hodge structure \cite[Def.~5.9]{Liu2026AHM}. For a Tate block, whose slopes are all $i$, the Newton--Hodge sign is
positive, in agreement with the Hodge-type conjecture after the twist by $(-1)^i$.

\begin{definition}[Alien Hodge Motive, after \cite{Liu2026AHM}]\label{def:ahm1}
An \emph{Alien Hodge Motive} over $\Fq$ is a system $\MotAH$ consisting of:
\begin{enumerate}[label=(\roman*)]
\item for every Frobenius block $\beta$, the local quadratic or hermitian spaces of $V_\beta$ at all finite places $v$ of $\Q$
  (or of the totally real subfield of $E_\beta$), with their Frobenius actions;
\item the space of numerical algebraic classes in the Tate blocks, with its rational quadratic form;
\item the Newton--Hodge signs of the blocks at the infinite places;
\item local isometries between blocks of different such systems, place by place, which need not come from correspondences; and
\item a weight filtration and a nilpotent operator $N$, trivial in the pure case.
\end{enumerate}
When the isometries in (iv) are induced by algebraic correspondences and $N=0$, an Alien Hodge Motive is a classical motive
with additional local data.
\end{definition}

The theory of the first paper studies the compatibility of these data with the product formula. Its main results are the
rank-two sign law, the decidability of blocks of rank at most three, the blindness of the finite places in rank four, and the
fixed-point theorem for three hypergeometric motives \cite[Thm.~A, Thm.~10.1, Thm.~10.3, Prop.~10.5]{Liu2026AHM}; we recall
them in \cref{sec:layer1}. Its two conjectures, the Alien Hodge Conjectures \AHCI{} and \AHCII, imply the two summits
\cite[Thm.~20.6, Thm.~21.5]{Liu2026AHM}.

\subsection{Alien uniformisations}\label{ss:ahm-uniformisation}
The theorems of \cref{part:main} rest on a structure that \cref{def:ahm1} does not contain: a parametrisation of the Tate
classes by functions on a finite set, the Shimura set of a group that is compact at infinity, through algebraic
correspondences. We axiomatise it.

\begin{definition}[Alien uniformisation]\label{def:uniformisation}
Let $X$ be a smooth projective variety over $\Fpbar$ and $M\subset H^{2i}(X,\Ql)(i)$ a subspace cut out by an algebraic projector,
stable under a commutative algebra $\mathcal H$ of algebraic correspondences. An \emph{alien uniformisation} of $M$ consists
of
\begin{enumerate}[label=(U\arabic*)]
\item a reductive group $J$ over $\Q$ with $J(\R)$ compact modulo its centre, an open compact subgroup $K_J\subset J(\Af)$, and the
  finite \emph{Shimura set} $\Sh_J=J(\Q)\backslash J(\Af)/K_J$;
\item a finite-dimensional representation $\mathcal V$ of $J$ (the coefficients), the space $W=H^0(\Sh_J,\mathcal V)$ of algebraic
  automorphic forms on $J$, and on it the positive definite counting pairing
  $\Pet(f,h)=\sum_{z}\langle f(z),h(z)\rangle_{\mathcal V}\abs{\Gamma_z}^{-1}$, for a $J(\R)$-invariant positive definite form
  $\langle\,,\rangle_{\mathcal V}$ on the real points of $\mathcal V$;
\item a finite index set $\mathcal B$ and, for $a\in\mathcal B$, algebraic correspondences $\Gamma_a$ between $X$ and (a fibration over)
  $\Sh_J$, inducing maps $\Theta_a\colon W\to M$, equivariant for $\mathcal H$ acting on $W$ through Hecke operators of $J$;
\item for every Hecke eigensystem $\pi$ occurring in $W$, with eigenspace $W_\pi$ and Satake parameters $\gamma_\pi$ at $p$, a
  matrix $\Bform(\gamma_\pi)=(\Bform_{ab}(\gamma_\pi))_{a,b\in\mathcal B}$ such that
  \begin{equation}\label{eq:uniformisation}
    (-1)^i\langle\Theta_af,\Theta_bh\rangle_X=c_\pi\,\Bform_{ab}(\gamma_\pi)\,\Pet(f,h)\qquad(f,h\in W_\pi)
  \end{equation}
  up to a congruence by an invertible diagonal matrix, with $c_\pi>0$; the sign $(-1)^i$ of the Hodge-type conjecture is thus part of the
  definition of $\Bform$.
\end{enumerate}
The uniformisation is \emph{full} if the images of the $\Theta_a$ on the $\pi$-parts span the Tate classes of $M[\pi]$.
\end{definition}

The word \emph{alien} has the meaning it had in the first paper: the structure that decides the sign is foreign to the variety.
There it was the Newton polygon of the Frobenius at $p$; here it is the group $J$, an inner form of the group of a Shimura
variety, compact at infinity, which does not act on $X$ and whose automorphic forms parametrise the Tate classes of $X$.

\begin{example}[Goren--Oort cycles]\label{ex:uni-go}
For the quaternionic Shimura variety $X$ of \cref{thm:AQ} and $M=H^d(X)(d/2)$, take $J=\Res B_{S\cup\Sigma_\infty}^\times$, $\mathcal V$
trivial, $\mathcal B=\mathcal B_d$ the periodic semi-meanders, $\Gamma_a$ the Goren--Oort cycle $X_a$ fibred over $\Sh_J$, and
$\Bform(\gamma_\pi)=(-1)^{d/2}G(T_\pi)$. By \cref{thm:tx-span,prop:gauge}, this is a full alien uniformisation of the generic
$\pi$-parts.
\end{example}

\begin{example}[Supersingular cycles]\label{ex:uni-htx}
For $X=\Sh_{1,n-1}$ of \cref{thm:AU}, take $J=G_{0,n}$, $\mathcal B=\{1,\dots,n\}$, $\Gamma_j=Y_j$, and
$\Bform(\gamma)=(-1)^{n-1}M(\gamma)=U\Pi_\sigma U^*$. By \cref{thm:htx-span,thm:u-gram}, this is a full alien uniformisation of the
$\pi$-parts with distinct parameters.
\end{example}

\begin{example}[Coefficient systems]\label{ex:uni-coeff}
For the Kuga--Sato variety $W$ of \cref{thm:Cprecise} and $M=M(\pi)$, take $J=\Res B'^\times$ with $B'$ definite, $\mathcal V$ the
representation $\Sym^2$ at $\tau_2$, $\mathcal B=\mathcal B_2$ and $\Bform=G_2(T)\otimes(\lambda\Bform_{\mathrm{coeff}})$; the counting pairing
is taken with values in the coefficient pairing $Q_6$, which is negative definite on the compact real form, and this sign is
moved into $\Bform$ so that $\Pet$ is positive (\cref{prop:C-matrix}).
\end{example}

\subsection{The alien sign}\label{ss:ahm-sign}
\begin{definition}\label{def:alien-sign}
Let $(J,\mathcal V,\mathcal B,\Theta,\Bform)$ be an alien uniformisation of $M$. The \emph{alien sign} of the $\pi$-part is the
signature of the hermitian matrix $\Bform(\gamma_\pi)$. The uniformisation is \emph{alien-positive} at $\pi$ if
$\Bform(\gamma_\pi)\succ0$.
\end{definition}

\begin{proposition}\label{prop:alien-sign}
Let $M$ have a full alien uniformisation, and let $\pi$ be a Hecke eigensystem at which it is alien-positive and for which the
maps $\Theta_a$ are injective on $W_\pi$ with independent images. Then the Hodge-type form $(-1)^ix\cdot y\cdot L^{d-2i}$ is positive
definite on the Tate classes of $M[\pi]$ that are primitive for $L$; if moreover multiplication by $L$ kills $M[\pi]$, it is
positive definite on all Tate classes of $M[\pi]$.
\end{proposition}

\begin{proof}
By fullness the Tate classes are the span of the $\Theta_af$, and by \eqref{eq:uniformisation} the intersection form on this span is
congruent to $c_\pi\Bform(\gamma_\pi)\otimes\Pet|_{W_\pi}$, positive definite by \cref{prop:kronecker}; the independence of the images
makes the congruence an isomorphism. If $L\cdot M[\pi]=0$, every class of $M[\pi]$ is primitive.
\end{proof}

The proposition separates two questions that the literature usually treats together: the \emph{existence} of the
uniformising correspondences, which with injectivity gives the Tate conjecture on $M[\pi]$, and the \emph{sign} of $\Bform$, which
gives the Hodge-type conjecture. Tian, Xiao, Helm and Zhu solve the first in their settings by computing $\det\Bform$; the sign is
the subject of Layer~II (\cref{sec:layer2}).

\subsection{Alien Hodge Motives of the second kind}\label{ss:ahm-second}
\begin{definition}\label{def:ahm2}
An \emph{alien-uniformised motive} is a pair $(\MotAH,\mathfrak u)$ of an Alien Hodge Motive in the sense of \cref{def:ahm1} and an
alien uniformisation $\mathfrak u$ of its Tate blocks, compatible in the sense that the rational structure of
\cref{def:ahm1}(ii) on the uniformised classes is the one given by the $\Theta_a$ on rational automorphic forms, and that the local
spaces of \cref{def:ahm1}(i) at $\ell\neq p$ are the localisations of $\Pet\otimes\Bform$. Its \emph{alien sign at infinity} is the
signature of $\Bform$ on each $\pi$-part.
\end{definition}

An alien-uniformised motive carries two signs at infinity: the Newton--Hodge sign of the first paper, predicted by the
Hodge-type conjecture, and the alien sign, which is computed. The theorems of \cref{part:main} say that, in the families
considered, the two agree. The general expectation is:

\begin{conjecture}[Sign compatibility]\label{conj:sign-compatibility}
For every full alien uniformisation of a Tate block arising from the basic locus of a Shimura variety, the alien sign equals the
Newton--Hodge sign; equivalently, the uniformisation is alien-positive at every $\pi$ that is tempered at $p$.
\end{conjecture}

\Cref{sec:layer2} formulates this as the Satake--Gram principle and proves it for the two families of \cref{part:main}.

\subsection{Three kinds of places}\label{ss:ahm-places}
A sign of a rational quadratic form is read at a place, and the theory has one layer for each kind of place at which it can be
read in characteristic $p$.

\begin{table}[ht]
\caption{The three layers of the theory.}\label{tab:layers}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.2\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}@{}}
\toprule
Layer & Place & Mechanism & Reach \\
\midrule
I & $\ell\neq p$ and $p$ & alien switch of Hasse invariants; reciprocity & blocks of rank $\le3$; signature mod $4$ in general \\
II & the unit circle of the Satake parameters & Satake--Gram principle: Gram matrices of a unitary model & all ranks, on uniformised classes \\
III & the global field: function fields, pencils & heights, automorphy, Ramanujan over function fields & reduction of general fourfolds to existence statements \\
\bottomrule
\end{tabular}
\end{table}

Layer~I is the theory of the first paper, recalled and placed in this framework in \cref{sec:layer1}. Layer~II is the new theory,
in \cref{sec:layer2,sec:realisations}. Layer~III, in \cref{sec:layer3}, carries the mechanism of Layer~II to motives that are not
uniformised by a Shimura variety, through the function-field Langlands correspondence, and isolates what is missing.
\Cref{sec:polarisation} shows how the three fit together into a polarisation.

\subsection{Example: Hilbert modular surfaces}\label{ss:ahm-example}
On a quaternionic Shimura surface at an inert prime ($d=2$) all three layers can be seen at once. Let $\pi$ be generic, with
$T=T_\pi\in(-2,2)$. The Tate part of $H^2(X)(1)[\pi]$ is spanned by the two Goren--Oort divisors, and the intersection matrix is
congruent to a positive multiple of $G_2(T)=\left(\begin{smallmatrix}-2&T\\T&-2\end{smallmatrix}\right)$.
\begin{itemize}[leftmargin=2em]
\item In Layer~I, the block has rank two, the determinant $4-T^2>0$ and the Hasse invariants decide its sign; the sign law of the
  first paper applies, and the result is negative definite.
\item In Layer~II, $-G_2(2\cos\varphi)=V_\varphi V_\varphi^*$ with $V_\varphi$ the matrix of the two singlet vectors
  $\uparrow\downarrow-\downarrow\uparrow$ and $z\downarrow\uparrow-z^{-1}\uparrow\downarrow$ ($z=e^{i\varphi}$; the second arc crosses the seam and has its left end at the second
  node), whose inner products are $2$ on the diagonal and $-(z+z^{-1})$ off it (\cref{ss:se-d2}); the sign is read from unitarity.
\item The classical reason is the Hodge index theorem on the surface: primitive divisors have negative self-intersection. In
  dimension two the three agree, and none is needed beyond the last.
\end{itemize}
From dimension four on, Layer~I no longer decides (the blocks have rank six), and no classical theorem gives the sign; Layer~II does.

\section{Tate blocks by rank}\label{sec:gallery}

The theory of Alien Hodge Motives is a theory of Tate blocks: rational quadratic, or hermitian, spaces of algebraic classes on which the Hodge-type conjecture predicts
a sign. This section goes through the kinds of blocks that occur in codimension two on fourfolds, from rank one to rank six, with an example of each from this paper or
the first, and records what each layer says about it. The aim is to make concrete the division of labour that the three layers of \cref{tab:layers} describe in general.
Throughout, $Q$ denotes the form $(-1)^ix\cdot y\cdot L^{d-2i}$ on a block of primitive numerical classes, and $s$ its number of negative directions; the Hodge-type
conjecture is $s=0$.

\subsection{Rank one}\label{ss:gal-1}
A block of rank one is a line $\Q x$ with $Q(x)=a\in\Q^\times$. Its only invariant is the square class of $a$, and the square class contains the sign: $a$ and $-a$ are never in
the same class. Hence the finite places together with the discriminant decide the sign of a rank-one block, provided the discriminant is known as an element of
$\Q^\times/\Q^{\times2}$ and not merely locally. In the first paper the Tate line of the fixed-point summand was decided in this way: its discriminant was read from the
Frobenius data as the square class of an explicit rational number \cite[\S13]{Liu2026AHM}. Rank one is the case in which Layer~I is complete.

\subsection{Rank two}\label{ss:gal-2}
A plane is decided by the sign law (\cref{thm:l1-signlaw}): if its discriminant $\delta$ is positive it is definite, of the sign given by the product of its finite Hasse
invariants. Three planes occur in this paper.
\begin{itemize}[leftmargin=2em]
\item The two Goren--Oort divisors of a $\pi$-part of a quaternionic Shimura surface, with form congruent to $-G_2(T)$, $\delta$ the class of $4-T^2$, positive definite after the
  sign $(-1)^1$ (\cref{ex:d2,ss:ahm-example}).
\item The CM plane of the first paper's fixed-point summand at an inert prime, where the alien switch turns the negative definite Betti form $\form{-1,-1}$ into a positive definite
  form (\cref{ex:l1-switch}).
\item The primitive part of the trivial summand $\mathcal T^4$ of the fourfold of \cref{thm:Bprecise}, the form $4v(x^2+xy+y^2)$ of discriminant class $3$ (\cref{ss:Bn-trivial}).
\end{itemize}
All three are decided by Layer~I. The first is also decided by Layer~II and by the Hodge index theorem; the third by specialisation from characteristic zero. That three different
reasons give the same sign on planes is the reason why planes were never the difficulty.

\subsection{Rank three}\label{ss:gal-3}
A block of rank three is decided by its finite invariants (\cref{cor:l1-decide}): $s\bmod4$ determines $s\in\{0,1,2,3\}$. In the first paper the rank-three block of the Levelt
splitting at the primes where its transcendental plane becomes Tate was of this kind, but its finite invariants at those primes depended on the Tate conjecture for the
transcendental plane and were not all accessible \cite[\S13]{Liu2026AHM}; this is why those primes were excluded. The unitary fourfold $\Sh_{1,2}$ gives rank-three hermitian
blocks; as hermitian blocks they are not decided by Layer~I (\cref{sec:hermitian}), and as rational blocks, through the trace form, they have rank $6[F_\pi:\Q]$, out of reach of
Layer~I as well.

\subsection{Rank four}\label{ss:gal-4}
A block of rank four is the first that Layer~I cannot decide: $\form{1,1,1,1}$ and $\form{-1,-1,-1,-1}$ have the same finite invariants (\cref{lem:l1-mod4}). Rank-four blocks occur
in three ways in this paper and the first.
\begin{enumerate}[label=(\alph*)]
\item On $E\times E$ for a supersingular elliptic curve $E$, the classes orthogonal to the two fibres form a block of rank four, the norm form of the quaternion algebra $B_{p,\infty}$
  (\cref{prop:l1-quaternion}). It is a block of divisors on a surface, decided by the Hodge index theorem, and also by Rosati positivity; Layer~I determines only that it has the local
  invariants of the norm form of $B_{p,\infty}$.
\item In the rank-seven hypergeometric worlds of the first paper, the Levelt block $R$ of rank four acquires at its walls a Tate part of rank two, inside a block of rank four
  with Betti signature $(2,2)$ \cite[\S18]{Liu2026AHM}. The sign of the two Tate lines is a single bit, invisible to the finite places.
\item The motives $M(\pi)$ of \cref{thm:Cprecise} are blocks of rank four, Asai motives of Hodge types $(4,0),(3,1),(1,3),(0,4)$ in the Betti realisation of the lift, with a Tate part
  of rank two over $\Fpbar$; Layer~II decides the sign of the Tate part (\cref{prop:C-matrix}).
\end{enumerate}
Case (c) has the shape of case (b), and \cref{sec:ahm1} explains the relation: the rank-four blocks of the first paper are Asai motives, and Layer~II decides their sign wherever an
alien uniformisation reaches them.

\subsection{Rank six}\label{ss:gal-6}
The cuspidal Tate blocks of the fourfold of \cref{thm:Bprecise} have rank six. Layer~I determines $s\bmod4$, which is $0$ (\cref{ss:Bn-layer1}), leaving $s\in\{0,4\}$, and the two
possibilities are realised by rational forms with the same finite invariants (\cref{prop:Bn-twin}). Layer~II determines $s=0$: the block is the Gram matrix of six vectors in a hermitian
space (\cref{ss:se-d4-hecke}). The rank-six blocks are the smallest blocks in this paper on which Layer~II is indispensable for a rational quadratic form; for hermitian forms the
threshold is rank two (\cref{cor:her-rank2}).

\subsection{Higher rank}\label{ss:gal-higher}
On a compact quaternionic Shimura variety of even dimension $d$ the cuspidal Tate blocks have rank $\binom d{d/2}$: $20$ for $d=6$, $70$ for $d=8$, $252$ for $d=10$. Layer~I determines
$s\bmod4$; Layer~II determines $s=0$ for every $d$, by \cref{thm:spin}. Off the Ramanujan interval the signature would be $(\tfrac12\binom d{d/2},\tfrac12\binom d{d/2})$ (\cref{tab:num-off}),
so that the deficit would be half the rank. On the unitary Shimura variety $\Sh_{1,n-1}$, of dimension $2(n-1)$, the blocks have rank $n$ over the Hecke field, and the deficit off the circle
would be the number of pairs of Satake parameters off the circle, any number between $0$ and $\lfloor n/2\rfloor$.

\subsection{Dependence on the prime}\label{ss:gal-prime}
The blocks of a variety over a number field change with the prime of reduction. For the quaternionic Shimura variety of \cref{thm:Bprecise}, the $\pi$-part of $H^4$ has the following
Tate parts.
\begin{itemize}[leftmargin=2em]
\item At a prime $p$ inert in $F$, the Frobenius $\Frob_p$ permutes the four tensor factors of the Galois representation cyclically, $\Frob_p^4$ acts on each factor through the Frobenius
  at the single prime $\pp=(p)$, and under \Gen{} the Tate part has rank six (\cref{lem:go-tate}).
\item At a prime $p$ split completely in $F$, with primes $v_1,\dots,v_4$ of norm $p$ above it, $\Frob_p$ acts on the $j$-th tensor factor with the eigenvalues $\alpha_{v_j},\beta_{v_j}$, and
  after the twist the eigenvalues on the $\pi$-part are the sixteen products $\prod_j\gamma_j/p^{1/2}$ with $\gamma_j\in\{\alpha_{v_j},\beta_{v_j}\}$. A Tate class requires such a product to be a
  root of unity, a multiplicative relation between the Satake parameters at four different primes of $F$. Unless such a relation holds, the $\pi$-part has no Tate classes at $p$.
\item At a prime $p$ with two primes of residue degree two above it, such as $p=7$ for which the residue field of $\qq_1$ is $\F_{49}$, the factors are permuted in two cycles of length two,
  and the Tate classes are governed by the Satake parameters at the two primes; for $p=7$ the variety has bad reduction at $\qq_1$, and we do not consider it.
\end{itemize}
Hence the Tate blocks on which Layer~II acts are a phenomenon of the inert primes, where the cyclic action of Frobenius on the tensor factors forces Tate classes into existence; this is
the arithmetic reason for the existence of the Goren--Oort cycles that span them. At a split prime the same motive has, in general, no Tate classes at all in the $\pi$-part, and nothing
needs to be decided.

\subsection{Blocks outside the reach of the three layers}\label{ss:gal-none}
A general fourfold, for instance a hypersurface of large degree in $\PP^5$, has middle cohomology of large rank and Tate blocks over $\Fpbar$ whose size depends on the reduction. Its
blocks of rank at most three are decided by Layer~I when their local data are accessible; its blocks of rank at least four are decided by no layer, unless a correspondence to a
uniformised motive is known, which is the minimal card \MINA, or Layer~III applies through a pencil and \cref{conj:blg-sht}. The Dwork family of \cref{ss:case-dwork} is the nearest
example: its hypergeometric summand has rank five, its Tate blocks at special primes can have rank four, and neither a uniformisation nor a reduction to lower rank is known.

\subsection{Summary}\label{ss:gal-summary}
\begin{small}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.14\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.2\textwidth}>{\raggedright\arraybackslash}p{.28\textwidth}@{}}
\caption{Tate blocks and the layers that determine their sign.}\label{tab:gallery}\\
\toprule
Rank & Example & Layer I gives & Decided by \\
\midrule\endfirsthead
\toprule
Rank & Example & Layer I gives & Decided by \\
\midrule\endhead
$1$ & Tate line of the first paper & $s$ & Layer~I \\
$2$ & Goren--Oort divisors; CM plane; trivial part of \cref{thm:Bprecise} & $s$ & Layer~I (also II, Hodge index) \\
$3$ & rank-three Levelt block & $s$ (if data accessible) & Layer~I \\
$4$ & $E\times E$; rank-four Levelt block; $M(\pi)$ & $s\bmod4$ & Hodge index; Layer~II on $M(\pi)$; open for the Levelt block \\
$6$ & cuspidal blocks of \cref{thm:Bprecise} & $s\bmod4$, not $s$ & Layer~II \\
$\binom d{d/2}$ & quaternionic, dimension $d$ & $s\bmod4$ & Layer~II \\
$n$ (hermitian) & $\Sh_{1,n-1}$ & $s\bmod2$ & Layer~II \\
large & general hypersurfaces & $s\bmod4$ & none known \\
\bottomrule
\end{longtable}
\end{small}

\section{Layer I: the finite places}\label{sec:layer1}

Layer~I reads the sign of a rational quadratic form on algebraic classes from its local invariants at the finite places,
through Hilbert reciprocity. It is the theory of the first paper. We recall it here with complete proofs of its general
statements, because Layer~II is defined by what Layer~I cannot do, and because the two meet in the theorems of
\cref{part:main}: on the Hilbert modular surface both decide the sign (\cref{ss:ahm-example}), on fourfolds only Layer~II does.

\subsection{Local invariants of rational quadratic forms}\label{ss:l1-invariants}
Let $Q$ be a nondegenerate quadratic form of rank $n$ over $\Q$, diagonalised as $\form{a_1,\dots,a_n}$. Its invariants are the
discriminant $\disc Q=\prod a_i\in\Q^\times/\Q^{\times2}$ and, at each place $v$ of $\Q$, the Hasse invariant
\[
  \ve_v(Q)=\prod_{i<j}\hilb{a_i}{a_j}{v}\in\{\pm1\},
\]
where $\hilb{\cdot}{\cdot}{v}$ is the Hilbert symbol; it does not depend on the diagonalisation. At the real place, if $Q$ has $s$
negative coefficients, $\sgn\disc Q=(-1)^s$ and $\ve_\infty(Q)=(-1)^{s(s-1)/2}$. The Hasse--Minkowski theorem says that $Q$ is
determined up to isometry by its rank, its discriminant, its Hasse invariants at all places and its signature, and Hilbert's
reciprocity law says that
\begin{equation}\label{eq:l1-reciprocity}
  \prod_{v}\ve_v(Q)=1,
\end{equation}
the product over all places, almost all factors being $1$.

\begin{lemma}\label{lem:l1-mod4}
The finite invariants of $Q$, its discriminant as an element of $\Q^\times/\Q^{\times2}$ and its Hasse invariants $\ve_\ell(Q)$ for all
primes $\ell$, determine the number $s$ of negative coefficients modulo $4$, and nothing more.
\end{lemma}

\begin{proof}
The discriminant determines $\sgn\disc Q=(-1)^s$, hence $s\bmod2$. Reciprocity determines $\ve_\infty=\prod_\ell\ve_\ell$, which is
$(-1)^{s(s-1)/2}$; for $s$ of a given parity, $s(s-1)/2\bmod2$ determines $s\bmod4$. Conversely, the forms
$\form{1,1,1,1}$ and $\form{-1,-1,-1,-1}$ have the same discriminant and the same Hasse invariants at every prime: all Hilbert
symbols $\hilb{-1}{-1}{\ell}$ with $\ell$ odd are $1$, and at $\ell=2$ the six symbols $\hilb{-1}{-1}{2}=-1$ multiply to $1$, as do
the trivial symbols of $\form{1,1,1,1}$.
\end{proof}

\begin{corollary}[Decidability in rank at most three; \cite{Liu2026AHM}, Thm.~10.3]\label{cor:l1-decide}
If $n\le3$, the finite invariants of $Q$ determine whether $Q$ is positive definite. If $n\ge4$, they do not.
\end{corollary}
\lean{AlienHodgePrinciples.decide_le3,AlienHodgePrinciples.blind_rank4}

\begin{proof}
For $n\le3$, $s\in\{0,1,2,3\}$ is determined by $s\bmod4$. For $n\ge4$, adding $\form{1,\dots,1}$ to the two forms of the proof of
\cref{lem:l1-mod4} gives two forms of rank $n$ with the same finite invariants, one positive definite and one with four
negative coefficients.
\end{proof}

\subsection{Algebraic classes as a quadratic space}\label{ss:l1-algebraic}
Let $X$ be smooth projective over $\Fq$ of dimension $d$, and $B\subset\bar A^i(X_{\Fqbar})$ a subspace of numerical classes, primitive
for $L$, with the rational form $Q_B(x)=(-1)^ix\cdot x\cdot L^{d-2i}$. The Hodge-type conjecture asks that $Q_B$ be positive definite.
Its local invariants are accessible in the realisations.
\begin{enumerate}[label=(\alph*)]
\item At a prime $\ell\neq p$, $Q_B\otimes\Ql$ is the restriction of the $\ell$-adic intersection form to the span of the cycle
  classes of $B$, a nondegenerate $\Ql$-subspace of the Tate part of $H^{2i}(X_{\Fqbar},\Ql)(i)$ if the Tate conjecture and $\Dconj$
  hold on it; in general one knows its restriction only to the span of the classes.
\item At $p$, $Q_B\otimes\Qp$ is computed in crystalline cohomology, through the crystalline cycle class, compatibly with the
  intersection product \cite{GilletMessing1987}.
\item At infinity nothing is computed: this is the sign that the conjecture predicts.
\end{enumerate}
The first paper organised these data by Frobenius blocks: the Tate block of the algebraic classes sits inside a block of the
$\ell$-adic cohomology whose quadratic structure is often known from geometry or from a lift, and the problem is to transfer this
knowledge to the classes.

\subsection{The alien switch}\label{ss:l1-switch}
The mechanism that the first paper discovered on its hypergeometric fourfolds can be stated in general. Suppose that a Tate block
$V_\beta$ of $X_{\Fqbar}$ comes, by specialisation, from a block $V^{\mathrm B}_\beta$ of the Betti cohomology of a lift, on which the
intersection form is a rational quadratic form $Q^{\mathrm B}$ of known signature, but that the algebraic classes of $X_{\Fqbar}$ in
$V_\beta$ are not specialisations of algebraic classes of the lift. Then $Q_B$ and $Q^{\mathrm B}$ are two rational forms with the same
$\ell$-adic completions for every $\ell\neq p$ (both are the $\ell$-adic intersection form on the same space, assuming that the
algebraic classes span the Tate block), and possibly different completions at $p$, because the crystalline structure of the
special fibre is not that of the lift.

\begin{proposition}[Alien switch]\label{prop:l1-switch}
Let $Q$ and $Q'$ be nondegenerate rational quadratic forms of the same rank and discriminant, with $Q\otimes\Ql\cong Q'\otimes\Ql$ for
every prime $\ell\neq p$. Then $\ve_p(Q')\ve_p(Q)=\ve_\infty(Q')\ve_\infty(Q)$. In particular, if their Hasse invariants at $p$ differ,
their Hasse invariants at infinity differ, and if $Q$ is definite of rank two or three then $Q'$ is not of the same sign.
\end{proposition}

\begin{proof}
Over $\Ql$ the isometry class of a form is determined by its rank, discriminant and Hasse invariant, so $\ve_\ell(Q)=\ve_\ell(Q')$ for
$\ell\neq p$. Dividing the reciprocity laws \eqref{eq:l1-reciprocity} for $Q$ and $Q'$ gives the first assertion. If $Q$ is definite of
rank $n\le3$ and $\ve_\infty$ changes, then $s(s-1)/2$ changes parity with $s\in\{0,n\}$ replaced by another value of the same parity,
since the discriminant, hence $(-1)^s$, is fixed; for $n=2$ this exchanges $s=0$ and $s=2$, and for $n=3$ it exchanges
$s=0$ with $s=2$ and $s=1$ with $s=3$.
\end{proof}

The switch is an instance of Kudla's construction of the \emph{neighbouring} quadratic space, which changes a quadratic space at an
even set of places and keeps it elsewhere \cite{Kudla1997}; the set here is $\{p,\infty\}$. On the hypergeometric fourfolds of the
first paper it explains the observation that gave the theory its name: on the CM block of the fixed-point summand the Betti form is
negative definite, of type $\form{-1,-1}$, while the algebraic classes at a prime inert in the CM field are positive, because the
crystalline structure at $p$, a supersingular K3 crystal in the sense of Ogus, switches the Hasse invariant at $p$
\cite[Thm.~14.1]{Liu2026AHM}, \cite{Ogus1979}.

\begin{example}\label{ex:l1-switch}
Let $Q^{\mathrm B}=\form{-1,-1}$ and $p\equiv3\pmod4$. Then $\ve_p(Q^{\mathrm B})=\hilb{-1}{-1}{p}=1$ and $\ve_\infty(Q^{\mathrm B})=-1$. A form
$Q'$ with the same discriminant, the same completions at $\ell\neq p$ and $\ve_p(Q')=-1$ has $\ve_\infty(Q')=1$, hence $s=0$: it is
$\form{1,1}$ up to scaling by a norm, positive definite. This is the sign reversal of \cite[Thm.~14.1]{Liu2026AHM}; at a prime
$p\equiv1\pmod4$, split in $\Q(i)$, the block is not supersingular and no switch occurs.
\end{example}

\subsection{The alien switch as a change of quaternion algebra}\label{ss:l1-quaternion}
The simplest instance of the switch shows that, already in Layer~I, the alien structure is a compact inner form. Let $E$ be an elliptic curve over
$\Fpbar$ and $X=E\times E$. For an endomorphism $f$ of $E$ let $D_f=\Gamma_f-\theta_1-(\deg f)\theta_2$, where $\Gamma_f$ is the graph and $\theta_1,\theta_2$ the classes of
$E\times\{0\}$ and $\{0\}\times E$. Then $D_f$ is orthogonal to $\theta_1,\theta_2$, and
\begin{equation}\label{eq:l1-graph}
  \langle D_f,D_g\rangle=-\Tr(f\hat g),
\end{equation}
where $\hat g$ is the dual isogeny \cite[Lemma~8.2]{Liu2026AHM}. The map $f\mapsto D_f$ extends linearly to an injection of $\End(E)\otimes\Q$ into the numerical
classes of $X$ orthogonal to $\theta_1,\theta_2$, and \eqref{eq:l1-graph} identifies the restriction of $-\langle\,,\rangle$ with the reduced trace form
$(f,g)\mapsto\mathrm{trd}(f\bar g)$ of the algebra $\End(E)\otimes\Q$ with its canonical involution $\bar g=\hat g$.

\begin{proposition}\label{prop:l1-quaternion}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Over $\C$, and for every elliptic curve, the space $H^1(E)\otimes H^1(E)$ is identified with $\End(H^1(E,\Q))=M_2(\Q)$, and the Hodge-type form
  $Q=-\langle\,,\rangle$ on it is the form $x\mapsto2\det x$, of signature $(2,2)$; the algebraic classes are $\End(E)\otimes\Q$, of dimension one or two.
\item Over $\Fpbar$, if $E$ is supersingular, $\End(E)\otimes\Q=B_{p,\infty}$ is the definite quaternion algebra ramified at $\{p,\infty\}$, all of
  $H^1(E)\otimes H^1(E)(1)$ is spanned by the classes $D_f$, and $Q$ is the form $x\mapsto2\,\mathrm{nrd}(x)$, positive definite.
\item The two quadratic spaces of (i) and (ii) have the same rank, the same discriminant, and the same Hasse invariants at every prime $\ell\neq p$; their
  Hasse invariants differ at $p$ and at $\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The cup product on $H^1\otimes H^1$ is $\langle a\otimes b,c\otimes d\rangle=-(a\cdot c)(b\cdot d)$, and under $H^1\otimes H^1\cong\End(H^1)$ (by Poincar\'e duality on one
factor) it becomes $-\Tr(x\,\mathrm{adj}(y))$ up to a positive factor, so $Q(x,x)=2\det x$ with the normalisation of \eqref{eq:l1-graph}; the determinant form of
$M_2(\Q)$ has signature $(2,2)$. The algebraic classes are the graphs of endomorphisms. (ii) For supersingular $E$, $\End(E)\otimes\Q$ is the quaternion algebra
ramified exactly at $p$ and $\infty$, of dimension four, so the $D_f$ span a four-dimensional space, which is all of $H^1\otimes H^1(1)$ by Tate's theorem
(\cref{lem:C-supersingular}); $\mathrm{trd}(f\bar f)=2\,\mathrm{nrd}(f)=2\deg f>0$ for $f\neq0$. (iii) The norm forms of two quaternion algebras over $\Q$ are
isometric over $\Q_v$ exactly at the places where the algebras have the same invariant; $M_2(\Q)$ and $B_{p,\infty}$ differ exactly at $p$ and $\infty$. The
cohomology classes are the same at every $\ell\neq p$, where both are $\End(H^1(E,\Ql))=M_2(\Ql)$ with the determinant form.
\end{proof}

The alien switch of \cref{prop:l1-switch} is here the passage from the split algebra $M_2(\Q)$ to the definite algebra $B_{p,\infty}$, the two quaternion algebras
that differ exactly at $\{p,\infty\}$; the group $B_{p,\infty}^\times$ is the compact-at-infinity inner form of $\GL_2$ that appears, as $J$, in Layer~II. The positivity
of the Hodge-type form on the Tate classes of $E\times E$ is the positivity of the reduced norm of a definite quaternion algebra, which is the positivity of the
Rosati involution, and also the simplest case of the positivity of the counting pairing $\Pet$ on a Shimura set of a definite quaternion algebra. In this sense
Layer~I is the shadow, on blocks of small rank, of the compact inner forms of Layer~II.

\subsection{The rank-two sign law}\label{ss:l1-signlaw}
\begin{theorem}[Sign law; \cite{Liu2026AHM}, Thm.~10.1]\label{thm:l1-signlaw}
Let $Q$ be a nondegenerate binary rational quadratic form with discriminant $\delta=\disc Q\in\Q^\times/\Q^{\times2}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Q\cong r\form{1,\delta}$ for any $r\in\Q^\times$ represented by $Q$, and $\ve_v(Q)=\hilb{r}{-\delta}{v}$ at every place $v$;
\item if $\delta>0$, $Q$ is definite, of the sign of $r$, and
  \[
    \sgn r=\prod_{\ell\ \text{prime}}\ve_\ell(Q);
  \]
  so $Q$ is positive definite if and only if $\delta>0$ and the product of its Hasse invariants at the finite places is $1$;
\item the product is finite: $\ve_\ell(Q)=1$ at every odd prime $\ell$ at which $r$ and $\delta$ are units.
\end{enumerate}
\end{theorem}
\lean{AlienHodgePrinciples.rank2_sign_law,AlienHodgePrinciples.rank2_odd,AlienHodgePrinciples.rank2_even}

\begin{proof}
(i) If $Q$ represents $r$, it is $\form{r,s}$ with $rs\equiv\delta$ modulo squares, so $s\equiv r\delta$ and $Q\cong\form{r,r\delta}=r\form{1,\delta}$.
Then $\ve_v(Q)=\hilb{r}{r\delta}{v}=\hilb{r}{r}{v}\hilb{r}{\delta}{v}=\hilb{r}{-1}{v}\hilb{r}{\delta}{v}=\hilb{r}{-\delta}{v}$.
(ii) For $\delta>0$ the form $\form{1,\delta}$ is positive definite, the norm form of the imaginary quadratic field
$\Q(\sqrt{-\delta})$, so $Q$ is definite of the sign of $r$. At infinity $\hilb{r}{-\delta}{\infty}=-1$ exactly when $r<0$, because
$-\delta<0$; so $\ve_\infty(Q)=\sgn r$, and reciprocity \eqref{eq:l1-reciprocity} gives the formula. (iii) is the vanishing of tame
symbols of units at odd primes.
\end{proof}

In the application to a binary Tate block, $\delta$ is the discriminant read from the Frobenius data (it is the square class of the
discriminant of the block's characteristic polynomial, up to a known factor \cite[Lemma~6.7]{Liu2026AHM}), and the finitely many
local invariants $\ve_\ell(Q)$ are computed in the $\ell$-adic and crystalline realisations. The first paper gives the explicit form of
the law for odd and even $\delta$ \cite[Cor.~10.2]{Liu2026AHM}.

The law reduces the sign of a binary Tate block to arithmetic that can be read from its Frobenius data at finitely many primes. It
is the reason why blocks of rank two are decidable, and the first paper's fixed-point theorem is an application of it to the
CM blocks and lines of the Levelt splitting \cite[\S13]{Liu2026AHM}.

\subsection{The fixed-point theorem}\label{ss:l1-fixed}
For completeness we state the main theorem of the first paper in the form in which it enters the present theory.

\begin{theorem}[\cite{Liu2026AHM}, Thm.~A]\label{thm:l1-fixed}
Let $\mathcal M$ be one of the three symmetric hypergeometric motives $\Hone$, $\Sthreethree$, $\Sthree$ of Hodge type $(1,1,1,1,1)$, at the
fixed point $t=-1$ of $t\mapsto1/t$, realised in a fourfold $X$, under the geometric hypotheses stated there. For every good prime
$q$ outside a finite set and a set of density zero, the intersection form is positive definite on the numerical classes of
$X_{\Fqbar}$ in the hypergeometric summand.
\end{theorem}

The proof splits the summand, by the Levelt involution, into an orthogonal sum of a block of rank three, containing a Tate line, and
a CM block of rank two, and decides each by Layer~I: the line by the square class of its discriminant, the CM block by the alien
switch (\cref{ex:l1-switch}). The blocks have rank at most three by construction, and this is where Layer~I stops.

\subsection{Blindness in rank four}\label{ss:l1-blind}
In the rank-seven hypergeometric worlds of the first paper the Levelt splitting produces a block of rank four with Betti signature
$(2,2)$, and at the primes where it acquires Tate classes, the Tate part has rank two inside a block of rank four
\cite[\S18]{Liu2026AHM}. The first paper showed that the sign of these two Tate lines is a single unknown bit, the same for both lines,
and that no finite data determine it \cite[Prop.~10.5, Prop.~10.8]{Liu2026AHM}. \Cref{cor:l1-decide} explains why in general: in
rank four the finite places see only $s\bmod4$.

\begin{remark}[Signature modulo four]\label{rem:l1-mod4}
Ancona and Marmora proved, for varieties over finite fields with a CM lift, that the signature of the intersection form on algebraic
classes predicted by the Hodge-type conjecture holds modulo four \cite{AnconaMarmora2025}. In the language of this section, they
compute the Hasse invariant at $p$ by $p$-adic Hodge theory, those at $\ell\neq p$ from the lift, and then \cref{lem:l1-mod4} gives
$s\equiv0\pmod4$. Their theorem is the optimal statement that Layer~I can make on a block of arbitrary rank, and the first paper's
blindness theorem is its complement: modulo four is all that the finite places can give.
\end{remark}

\subsection{Limits of Layer I}\label{ss:l1-needs}
To decide a block of rank $n\ge4$, a theory must supply information equivalent to the signature itself, which is an archimedean
invariant. There are three sources of such information in the literature: a lift with Hodge structure, Rosati positivity, or an
explicit model (\cref{ss:dream-missing}). The next section introduces a fourth, available whenever the block is uniformised by a basic
locus: the unitarity of the representation of the dual group on which the uniformising cycles live. In the terms of this section,
Layer~II supplies $\ve_\infty$ and $s$ directly, as the signature of a Gram matrix, and the local invariants at $\ell$ and $p$ are then
those of a positive definite form, as reciprocity requires.

\begin{remark}\label{rem:l1-layer2-local}
On a uniformised block, the finite invariants of the intersection form are those of $\Pet\otimes\Bform(\gamma_\pi)$ over the field of
definition. For the Goren--Oort cycles in dimension four, $\Bform=G(T)$ with $T=a_\pp/\Nm\pp^{1/2}$; the form $G(T)$ has entries in
$\Q(T)$, and over $\Q(T^2)$ it is congruent to a form whose discriminant is a square times $(4-T^2)^5$ (\cref{ex:d4}). For the fourfold
of \cref{thm:Bprecise} at $p=3$, $T^2\in\{64/81,256/81\}$ and $4-T^2\in\{260/81,68/81\}$, so the discriminant of each six-dimensional
block is the square class of $260$ or $68$, that is $65$ or $17$. From these square classes and the Hasse invariants Layer~I
obtains $s\equiv0\pmod4$; Layer~II gives $s=0$.
\end{remark}

\section{Layer I for hermitian blocks}\label{sec:hermitian}

The Tate blocks of the first paper were rational quadratic spaces, and Layer~I was the theory of their local invariants. The alien forms of the unitary family
are hermitian, and the Tate blocks on which they live carry an action of a CM field through the Hecke algebra. This section develops Layer~I for such blocks. The
answer is sharper than in the quadratic case and in the opposite direction: the finite places of a hermitian block see only the parity of the number of negative
directions, so that Layer~I is blind already in rank two. The unitary family of \cref{part:main} is therefore a case in which the theory of the first paper could
not have decided the sign at all, and Layer~II is indispensable.

\subsection{Hermitian blocks}\label{ss:her-blocks}
Let $E$ be a CM field with maximal totally real subfield $F$ and complex conjugation $c$. A \emph{hermitian block} is a finite-dimensional $E$-vector space $W$ with a
nondegenerate form $h\colon W\times W\to E$, $E$-linear in the first variable, with $h(y,x)=c(h(x,y))$. Its \emph{trace form} is the rational symmetric bilinear form
$b_h(x,y)=\Tr_{E/\Q}h(x,y)$ on $W$ regarded as a $\Q$-vector space.

\begin{lemma}\label{lem:her-trace}
Let $b$ be a nondegenerate rational symmetric bilinear form on an $E$-vector space $W$ such that $b(ex,y)=b(x,c(e)y)$ for all $e\in E$. Then there is a unique hermitian form $h$ on
$W$ with $b=b_h$. If $h$ has signature $(r_v,s_v)$ at the real place $v$ of $F$, then $b$ has signature $(2\sum_vr_v,\,2\sum_vs_v)$.
\end{lemma}

\begin{proof}
For fixed $x,y$ the map $e\mapsto b(ex,y)$ is $\Q$-linear on $E$, so by the nondegeneracy of the trace form of $E/\Q$ there is a unique $h(x,y)\in E$ with
$b(ex,y)=\Tr_{E/\Q}(e\,h(x,y))$ for all $e$. Uniqueness gives the linearity of $h$ in $x$, and the hypothesis on $b$ together with the symmetry of $b$ gives $h(y,x)=c(h(x,y))$.
Over $\R$, $W\otimes_\Q\R=\bigoplus_vW_v$ with $W_v$ a complex vector space carrying the hermitian form $h_v$, and $b$ is the sum of the real parts of the $2h_v$; a complex
hermitian form of signature $(r,s)$ has real part of signature $(2r,2s)$.
\end{proof}

On a Tate block of a uniformised motive with a commutative Hecke algebra whose eigenvalues on the block generate a CM field $E$, and on which the adjoint of a Hecke operator
for the intersection form acts by the conjugate eigenvalue (\cref{prop:fun-hecke}), the intersection form satisfies the hypothesis of the lemma and is the trace form of a
hermitian form over $E$. This is the case for the Galois orbits of eigensystems of the unitary family when the Hecke field is CM.

\subsection{Local invariants and Landherr's theorem}\label{ss:her-landherr}
For a place $v$ of $F$ let $E_v=E\otimes_FF_v$. A nondegenerate hermitian form $h$ of rank $n$ over $E$ has, at every place $v$, the local discriminant
$\det h\in F_v^\times/N(E_v^\times)$, a group of order two if $v$ does not split in $E$ and trivial if it splits; at the real places, where $E_v=\C$, the class is the sign of
$\det h$, and $h_v$ has a signature $(r_v,s_v)$ with $(-1)^{s_v}=\sgn_v\det h$.

\begin{theorem}[Landherr \cite{Landherr1935}; see \cite{Scharlau1985}]\label{thm:her-landherr}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two nondegenerate hermitian forms over $E$ are isometric if and only if they have the same rank, the same discriminant in $F^\times/N(E^\times)$, and the same signature at every
  real place of $F$.
\item Over $E_v$, for $v$ finite, two nondegenerate hermitian forms are isometric if and only if they have the same rank and the same discriminant in $F_v^\times/N(E_v^\times)$.
\item Given $n\ge1$, $d\in F^\times$ and integers $0\le s_v\le n$ for the real places $v$ with $(-1)^{s_v}=\sgn_vd$, there is a hermitian form of rank $n$, discriminant $d$ and signatures
  $(n-s_v,s_v)$.
\end{enumerate}
\end{theorem}

The first paper used this theorem for the blocks that are not potentially Tate, where it governs the existence of a global hermitian space with prescribed
signatures \cite[\S7, Prop.~7.1]{Liu2026AHM}; here we use it for hermitian Tate blocks, and the next proposition is a direct consequence of it in the same form.
By the Hasse norm theorem for the cyclic extension $E/F$, an element of $F^\times$ is a norm from $E$ if and only if it is a local norm at every place. Combined with (i) and (ii), this
says that a hermitian form over $E$ is determined by its localisations at all places, the real ones included, a Hasse principle for hermitian forms.

\subsection{Blindness in rank two}\label{ss:her-blind}
\begin{proposition}\label{prop:her-blind}
Let $h$ and $h'$ be nondegenerate hermitian forms of rank $n$ over $E$ with $h_v\cong h'_v$ at every finite place $v$ of $F$. Then
\[
  \sum_{v\mid\infty}s_v(h)\equiv\sum_{v\mid\infty}s_v(h')\pmod2 .
\]
Conversely, given $h$ and integers $0\le s'_v\le n$ with $\sum_vs'_v\equiv\sum_vs_v(h)\pmod2$, there is $h'$ isometric to $h$ at every finite place with signatures $(n-s'_v,s'_v)$. In particular,
for $F=\Q$, the finite places determine the number $s$ of negative directions of $h$ modulo $2$, and nothing more.
\end{proposition}

\begin{proof}
Let $u=\det h'/\det h\in F^\times$. By hypothesis $u$ is a local norm at every finite place. The norm residue symbols $(u,E/F)_v\in\{\pm1\}$ satisfy the product formula
$\prod_v(u,E/F)_v=1$ over all places of $F$, and $(u,E/F)_v=1$ at the finite places, so $\prod_{v\mid\infty}(u,E/F)_v=1$. At a real place, $(u,E/F)_v=\sgn_vu=(-1)^{s_v(h)+s_v(h')}$.
This gives the congruence.

For the converse, the local symbols $\varepsilon_v=1$ at the finite places and $\varepsilon_v=(-1)^{s_v(h)+s'_v}$ at the real places have product $1$, so by the exactness of the reciprocity
sequence for $E/F$ there is $u\in F^\times$ with $(u,E/F)_v=\varepsilon_v$ for all $v$. By \cref{thm:her-landherr}(iii) there is a hermitian form $h'$ of rank $n$, discriminant $u\det h$ and
signatures $(n-s'_v,s'_v)$; the sign condition holds because $\sgn_v(u\det h)=(-1)^{s_v(h)+s'_v}(-1)^{s_v(h)}$. By (ii), $h'_v\cong h_v$ at every finite place, since $u$ is a local norm there.
\end{proof}

\begin{corollary}\label{cor:her-rank2}
For $F=\Q$ and $n=2$, a positive definite hermitian form and a negative definite one with the same discriminant class have the same localisations at all primes. Hence the
finite places do not decide the sign of a hermitian block of rank two.
\end{corollary}

\begin{proof}
Apply \cref{prop:her-blind} with $s=0$ and $s'=2$.
\end{proof}

Layer~I also uses the global discriminant, which for a hermitian form is its class in $F^\times/N(E^\times)$. This class determines $\sgn_v\det h=(-1)^{s_v}$ at every real place, hence $s_v$
modulo $2$ at each real place separately, and no more: by \cref{thm:her-landherr}(iii) the signatures can be changed by even numbers at each real place without changing the discriminant,
and by \cref{thm:her-landherr}(ii) without changing the localisations at the finite places. For $F=\Q$ this is the statement of \cref{prop:her-blind}.

Compare this with the quadratic case. A rational quadratic form of rank at most three is decided by its finite invariants (\cref{cor:l1-decide}); a
hermitian form of rank two over an imaginary quadratic field is not, although its trace form is a rational quadratic form of rank four, on which \cref{lem:l1-mod4} gives the
number of negative directions modulo four, that is $2s$ modulo four, that is $s$ modulo two. The two statements are consistent: the rank-four trace form of a hermitian plane lies
exactly in the blind range of \cref{ss:l1-blind}.

\begin{table}[ht]
\caption{The information on the signature contained in the local invariants.}\label{tab:her-compare}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.32\textwidth}>{\raggedright\arraybackslash}p{.28\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}@{}}
\toprule
Block & finite places determine & decided by Layer I in rank \\
\midrule
rational quadratic, rank $n$ & $s\bmod4$ & $n\le3$ \\
hermitian over $E$, $F=\Q$, rank $n$ & $s\bmod2$ & $n=1$ only \\
hermitian over $E$, $[F:\Q]=m$, rank $n$ & $\sum_vs_v\bmod2$; with the global discriminant, $s_v\bmod2$ for each $v$ & $n=1$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The unitary family}\label{ss:her-unitary}
Let $\pi$ be as in \cref{thm:AU}, and suppose that its Hecke field $E_\pi$, generated by the normalised eigenvalues $s_1,\dots,s_n$ and $s_n^{-1}$, is a CM field with real subfield $F_\pi$.
The normalised alien form $H(\gamma_\pi)$ has entries in $E_\pi$ by \eqref{eq:htx-entries}, and on the circle it is hermitian with respect to complex conjugation, which is the conjugation of
$E_\pi$ because the identity $\bar s_k=s_{n-k}/s_n$ (\cref{sec:unitary-small}) is an identity in $E_\pi$. Hence $H(\gamma_\pi)$ defines a hermitian form $h_\pi$ of rank $n$ over $E_\pi$, and its
determinant is
\[
  \det h_\pi=\prod_{i<j}\abs{\gamma_i-\gamma_j}^2=(-1)^{n(n-1)/2}\,\frac{\prod_{i<j}(\gamma_i-\gamma_j)^2}{s_n^{\,n-1}}\in F_\pi^\times
\]
(\cref{prop:us-det}; on the circle $\abs{\gamma_i-\gamma_j}^2=-(\gamma_i-\gamma_j)^2/(\gamma_i\gamma_j)$), a symmetric function of the parameters, hence an element of $E_\pi$, fixed by conjugation since it is real.

\begin{proposition}\label{prop:her-unitary}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Layer~I, applied to $h_\pi$, determines $\sum_vs_v(h_\pi)$ modulo $2$ over the real places $v$ of $F_\pi$. For every such $v$ the sign of $\det h_\pi$ at $v$ is positive, so this sum is even.
\item Layer~II determines $s_v(h_\pi)=0$ for every $v$.
\item If $\pi$ were not tempered at $\mathfrak p$, with $k$ pairs of parameters off the circle, the analogous hermitian form would have $s=k$ at the corresponding place; Layer~I would detect
  $k$ modulo $2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) \Cref{prop:her-blind}. At each real place $v$ of $F_\pi$, the conjugates of the $\gamma_k$ under an embedding of the splitting field extending $v$ are again the Satake parameters of a
conjugate representation, which is again tempered (\cref{prop:fun-galois} and Caraiani's theorem), so they lie on the circle and $\det h_\pi$ is a product of squared absolute values,
positive. (ii) \Cref{thm:AU}, applied to every conjugate. (iii) \Cref{thm:conv-unit}.
\end{proof}

In the unitary family the roles of the two layers are thus separated. Layer~I shows that the number of negative directions is even, which for $n=2$ or $3$
leaves two possibilities, $0$ and $2$; Layer~II, through the Gram identity $H=UU^*$, decides between them. Without Layer~II, a hypothetical non-tempered representation with two pairs
of parameters off the circle would be indistinguishable, at every finite place, from the tempered ones.

\subsection{Hermitian structure of the quaternionic family}\label{ss:her-quat}
For the quaternionic family the Hecke field of the relevant eigenvalue is totally real, the alien form $G(T)$ has rational entries when $T$ is rational, and Layer~I is the theory of
\cref{sec:layer1}; it gives $s\equiv0\pmod4$ on the six-dimensional blocks of the fourfold (\cref{ss:Bn-layer1}). The spin-chain model nevertheless realises $G(T)$ as a hermitian Gram
matrix over the CM field $\Q(z)$, with $z^2-Tz+1=0$: the vectors $v_a(z)$ of \cref{tab:se-d4} have coordinates in $\Z[z,z^{-1}]$, and complex conjugation is $z\mapsto z^{-1}$. Hence
$(-1)^{d/2}G(T)$ is the Gram matrix of $\binom d{d/2}$ vectors in the standard hermitian space $\Q(z)^{\binom d{d/2}}$, on which the hermitian form $\sum_i\abs{x_i}^2$ is the unit form. In
the hermitian point of view, the alien form is the \emph{unit} hermitian form over $\Q(z)$, written in the basis $V(z)$; it is positive definite because the unit form is, and its
discriminant in $\Q^\times/N(\Q(z)^\times)$ is $\abs{\det V(z)}^2$, a norm. This is the arithmetic content of \cref{prop:se-det}: the determinant of the alien form is a norm from the CM
field of the Satake parameter, as it must be for a form that is, over that field, isometric to the unit form.

\begin{remark}\label{rem:her-rational}
The rational form $G(T)$ and the hermitian unit form over $\Q(z)$ are related by restriction of scalars only after the choice of the basis $V(z)$, whose entries are not rational. The
rational structure of the Tate classes is that of $G(T)$; the hermitian structure is that of the alien realisation. The Hodge-type conjecture is a statement about the first; Layer~II
proves it by exhibiting the second. In the language of \cref{def:ahm2}, the alien realisation is a hermitian space over the field of definition of the Satake parameter, and the
compact inner form $J$ acts on it through its compact real points.
\end{remark}

\section{Layer II: the Satake--Gram principle}\label{sec:layer2}

Layer~II reads the sign of the intersection form on uniformised Tate classes at a place that is not a place of $\Q$: the unit
circle on which the Satake parameters of tempered representations lie. This section states the principle in general, explains
its structure (a unitary model, a Frobenius twist, a duality involution), proves the abstract statements that do not depend on
the family, and formulates the conjecture for basic loci of Hodge type. The next section works out its two realisations.

\subsection{Three properties of the alien forms}\label{ss:l2-shape}
In both families of \cref{part:main} the intersection matrix of the uniformising cycles, on a generic automorphic part, is congruent
to $c_\pi\Bform(\gamma_\pi)\otimes\Pet$ with $c_\pi>0$, and $\Bform(\gamma_\pi)$ has three properties.
\begin{enumerate}[label=(\alph*)]
\item\label{shape:poly} It is given by a universal formula in the Satake parameters, independent of the Shimura variety: a Laurent
  polynomial in $z$, $z^2=\alpha_\pi/\beta_\pi$, for the quaternionic family, and a rational function of the $\gamma_k$ for the
  unitary family.
\item\label{shape:gram} When the Satake parameters lie on the unit circle, it is a Gram matrix,
  $\Bform(\gamma)=V(\gamma)V(\gamma)^*$, of vectors $v_a(\gamma)$ in a hermitian space $(\mathcal U,\langle\,,\rangle)$ with a positive
  definite form.
\item\label{shape:det} Its determinant vanishes only where the Satake parameters collide: $\det G(T)=\pm(T^2-4)^t$ vanishes at $z=\pm1$,
  and $\det M\propto\prod_{j<k}(\gamma_j-\gamma_k)^2$ vanishes where two parameters coincide.
\end{enumerate}
Property~\ref{shape:gram} gives positivity on the circle; \ref{shape:det} gives definiteness; \ref{shape:poly} identifies what the vectors
are. The space $\mathcal U$ is, in both cases, a representation of the Langlands dual group, and the vectors $v_a(\gamma)$ are the
images of the cycles in it.

\subsection{Unitary models}\label{ss:l2-models}
We formalise property~\ref{shape:gram}.

\begin{definition}[Unitary model]\label{def:unitary-model}
Let $\mathfrak u=(J,\mathcal V,\mathcal B,\Theta,\Bform)$ be an alien uniformisation (\cref{def:uniformisation}). A \emph{unitary model} of
$\mathfrak u$ consists of a finite-dimensional complex representation $\mathcal U$ of a compact Lie group $\hat K$, with a
$\hat K$-invariant positive definite hermitian form $\langle\,,\rangle$, and for each $a\in\mathcal B$ a map $\gamma\mapsto v_a(\gamma)\in\mathcal U$
defined on the torus of unitary Satake parameters, such that
\[
  \Bform_{ab}(\gamma)=\langle v_a(\gamma),v_b(\gamma)\rangle
\]
for all $\gamma$ on the torus.
\end{definition}

\begin{proposition}\label{prop:l2-model}
Let $\mathfrak u$ have a unitary model, and let $\pi$ be tempered at $p$ with $\det\Bform(\gamma_\pi)\neq0$. Then $\mathfrak u$ is
alien-positive at $\pi$. If $\mathfrak u$ is full at $\pi$, the Hodge-type form is positive definite on the Tate classes of
$M[\pi]$ that are primitive.
\end{proposition}
\lean{RamanujanHodge.posDef_of_gram_det,RamanujanHodge.gram_posDef}

\begin{proof}
Temperedness puts $\gamma_\pi$ on the torus, where $\Bform(\gamma_\pi)$ is the Gram matrix of the $v_a(\gamma_\pi)$, positive semidefinite;
a positive semidefinite matrix with nonzero determinant is positive definite. The second assertion is \cref{prop:alien-sign}.
\end{proof}

The content of Layer~II is thus the construction of unitary models. We now describe the structure that makes them exist.

\subsection{The dual group, the Frobenius twist, and the weight space}\label{ss:l2-dual}
Let $G$ be the reductive group of a Shimura datum, unramified at $p$, and $\mu$ its Hodge cocharacter. The local Langlands
correspondence attaches to an unramified representation $\pi_p$ of $G(\Qp)$ a semisimple conjugacy class $s_\pi$ in the $L$-group
${}^LG=\hat G\rtimes\langle\Frob_p\rangle$, its Satake parameter. The cohomology of the Shimura variety on the $\pi$-part is,
according to the conjecture of Kottwitz, built from the representation $r_\mu$ of ${}^LG$ of highest weight $\mu$: the Frobenius
eigenvalues on $H^\bullet[\pi]$ are, up to a normalising power of $p$, the eigenvalues of $r_\mu(s_\pi)$ \cite{Kottwitz1992}. In the
two families:
\begin{itemize}[leftmargin=2em]
\item for the quaternionic Shimura variety of \cref{thm:AQ}, $\hat G$ contains $\prod_{\tau}\GL_2$ over the split places, $r_\mu$ is the
  tensor induction $\bigotimes_\tau\mathrm{std}_\tau$, of dimension $2^d$, and $\Frob_p$ permutes the factors cyclically
  \cite{BrylinskiLabesse1984};
\item for $\Sh_{1,n-1}$, the relevant factor is $\GL_n$ and $r_\mu$ is, up to the similitude factor, the standard representation of
  $\GL_n$, of dimension $n$ \cite[\S1, \S4.21]{HelmTianXiao2017}.
\end{itemize}
The Tate classes on the $\pi$-part correspond to the eigenvectors of $r_\mu(s_\pi)$ for the eigenvalue that becomes a root of unity
after the Tate twist; under the genericity hypothesis this is a single eigenspace, a \emph{weight space} of $r_\mu$ for the torus
containing $s_\pi$ (or its norm, in the case of a cyclic Frobenius). In the quaternionic family it is the space of vectors of
$(\C^2)^{\otimes d}$ with as many spins up as down, of dimension $\binom d{d/2}$; in the unitary family the relevant
space is the whole standard representation, on which the Tate classes appear after the identification of $H^{2(n-1)}[\pi]$ with
$\wedge^{n-1}$ of the standard representation, as in \cite[Thm.~4.21]{HelmTianXiao2017}.

\begin{remark}\label{rem:l2-xz}
Xiao and Zhu showed, for Shimura varieties of Hodge type, that the irreducible components of the basic locus are parametrised by the
Mirkovi\'c--Vilonen cycles of a weight space of $r_\mu$, through the geometric Satake correspondence, and that the intersection
numbers of the resulting cycles are computed by the Satake transform \cite{XiaoZhu2017}. This is the general form of the statement
that the cycles of the basic locus give vectors in a representation of the dual group; the two families of this paper are cases in
which the vectors and their inner products can be written explicitly.
\end{remark}

The compact real form $\hat K$ of $\hat G$ acts on $r_\mu$ unitarily for an invariant positive form $\langle\,,\rangle$. A Satake
parameter $s_\pi$ normalised unitarily is tempered exactly when it is conjugate into $\hat K$. The cycles of the basic locus give
vectors $v_a$ in a weight space, and their inner products are the intersection numbers; but they are \emph{twisted} by the Frobenius:
in the quaternionic family, the arc crossing the seam carries the factor $z^{\pm1}$; in the unitary family, the vectors depend on the
$\gamma_k$ through the Lagrange polynomials. The intersection matrix is the Gram matrix of the twisted vectors with respect to the form
\[
  \langle u,v\rangle_s=\langle u,\,\tilde s\,v\rangle,
\]
where $\tilde s$ is a square root of $s_\pi$ in the appropriate sense, or equivalently the standard form after the twist has been
distributed between the two arguments. When $s_\pi\in\hat K$ the twist is unitary and $\langle\,,\rangle_s$ is positive on the twisted
vectors; when $s_\pi\notin\hat K$ the twist is a hermitian operator with eigenvalues of both signs on the relevant pairs.

\subsection{The duality involution}\label{ss:l2-duality}
The precise form of the failure of positivity off the circle is governed by an involution of the Satake parameters.

\begin{definition}\label{def:duality}
Let $\pi$ be a unitary automorphic representation, unramified at $p$, with unitarily normalised Satake parameters
$\gamma=(\gamma_1,\dots,\gamma_n)$ in a maximal torus of $\hat G$. The \emph{duality involution} is the map
$\sigma\colon\gamma_k\mapsto\bar\gamma_k^{-1}$, which permutes the multiset of parameters; we also write $\sigma$ for an induced involution
of the index set.
\end{definition}

That $\sigma$ preserves the multiset is the statement that $\pi_p$ is unitary: the contragredient of $\pi_p$ is its complex
conjugate, and the Satake parameters of the contragredient are the inverses. Temperedness is the statement that $\sigma$ acts as the identity
on the parameters, that is, that every $\gamma_k$ lies on the unit circle. A non-tempered unitary unramified representation has
parameters off the circle in pairs $\{\gamma,\bar\gamma^{-1}\}$, the complementary series.

\begin{definition}[Duality form]\label{def:duality-form}
For an involution $\sigma$ of a finite set $I$, the \emph{duality form} is the permutation matrix $\Pi_\sigma$ with $(\Pi_\sigma)_{km}=1$
if $m=\sigma(k)$ and $0$ otherwise.
\end{definition}

\begin{proposition}\label{prop:l2-duality}
Let $U$ be an invertible complex matrix and $\sigma$ an involution with $k$ transpositions. Then $U\Pi_\sigma U^*$ is hermitian of
signature $(\abs I-k,k)$; it is positive definite if and only if $\sigma$ is the identity.
\end{proposition}
\lean{Deficit.permForm_posDef_iff,Deficit.deficit_posDef_iff}

This is \cref{prop:u-perm}. In the unitary family $(-1)^{n-1}M=U\Pi_\sigma U^*$ (\cref{thm:u-gram}), so positivity is equivalent to
temperedness. We expect the same structure in general.

\subsection{The deficit}\label{ss:l2-deficit}
\begin{definition}\label{def:deficit}
For a uniformised Tate block whose alien form $\Bform(\gamma)$ is nondegenerate, the \emph{deficit} is the number of negative
eigenvalues of $\Bform(\gamma)$, that is, the number of negative directions of the Hodge-type form on the block.
\end{definition}

The Hodge-type conjecture asserts that the deficit is zero. In the unitary family the deficit is the number of transpositions of the
duality involution, the number of pairs of Satake parameters off the unit circle (\cref{thm:AU}). In the quaternionic family with
$d\le10$ the deficit is $0$ for $\abs T<2$ and $\tfrac12\binom d{d/2}$ for $\abs T>2$ (\cref{cor:bey-deficit}); for $d=4$ it is $3$, by the
closed form of \cref{prop:G4-eigen} as well. The deficit is a measure of the failure of the Hodge-type conjecture on a hypothetical class of
motives with non-tempered Satake parameters; on the motives that exist it is zero, by the Ramanujan conjecture.

\begin{remark}\label{rem:l2-deficit-meaning}
The deficit formula gives the Hodge-type conjecture on these classes a quantitative form. One may read it backwards: a violation of the
Hodge-type conjecture on a uniformised block would produce non-tempered Satake parameters, and conversely the Ramanujan conjecture
for the relevant automorphic representations is equivalent to the Hodge-type conjecture on the blocks they uniformise. In this
sense the two conjectures are, on basic-locus classes, one statement.
\end{remark}

\subsection{The Satake--Gram principle}\label{ss:l2-principle}
We can now state the principle that the two families instantiate.

\begin{conjecture}[Satake--Gram principle]\label{conj:satake-gram}
Let $\Sh$ be a Shimura variety of Hodge type with hyperspecial level at $p$, let $\pi$ be a cuspidal automorphic representation whose
Satake parameter $s_\pi$ at $p$ is strongly regular in the sense of Xiao and Zhu, and let $\{X_a\}$ be the cycles constructed from the
irreducible components of the basic locus that span the Tate classes of the $\pi$-part \cite{XiaoZhu2017}. Then there are a weight
space $\mathcal U$ of the representation $r_\mu$ of the dual group, with the hermitian form induced by the compact form $\hat K$, and
vectors $v_a(s)\in\mathcal U$, depending algebraically on $s$ in the maximal torus, such that the intersection matrix of the $X_a$ on
the $\pi$-part is congruent, by a positive diagonal matrix and up to the sign $(-1)^i$ of the codimension, to a positive multiple of
\[
  \bigl(\langle v_a(s_\pi),\,v_b(s_\pi^{\sigma})\rangle\bigr)_{a,b}\otimes\Pet ,
\]
where $s^\sigma$ is the image of $s$ under the duality involution. In particular the intersection form is positive definite on these
Tate classes if and only if $s_\pi$ is tempered, and its deficit is the number of pairs of eigenvalues of $r_\mu(s_\pi)$ on $\mathcal U$
exchanged by the duality involution.
\end{conjecture}

\begin{theorem}\label{thm:l2-principle-families}
\Cref{conj:satake-gram} holds for the quaternionic Shimura varieties of \cref{thm:AQ} (with $\mathcal U$ the weight-zero space of
$(\C^2)^{\otimes d}$, the vectors the twisted singlet link vectors, and the deficit statement proved for $\abs T<2$ and, for $d\le10$, for
$\abs T>2$), and for the unitary Shimura varieties $\Sh_{1,n-1}$ of \cref{thm:AU} (with $\mathcal U=\C^n$ and the vectors the coefficient
vectors of the Lagrange nodal polynomials, and the deficit statement proved in full).
\end{theorem}

\begin{proof}
For the quaternionic family this is \cref{prop:gauge,thm:spin} together with the interpretation of \cref{ss:spin-tl}; the
pairing $\langle v_a(s),v_b(s^\sigma)\rangle$ reduces to $\langle v_a(z),v_b(z)\rangle$ on the circle, where $s^\sigma=s$. Off the circle
the deficit for $d\le10$ is \cref{cor:bey-deficit}. For the unitary family it is \cref{thm:u-gram,prop:u-perm}, with
$\langle v_a(s),v_b(s^\sigma)\rangle=(U\Pi_\sigma U^*)_{ab}$.
\end{proof}

\subsection{The sign $(-1)^i$}\label{ss:l2-why}
The principle says that the intersection form is a Gram matrix up to the sign $(-1)^i$; the Hodge-type conjecture says that
$(-1)^i$ times the form is positive. The two signs agree because of the geometry of the uniformising cycles: each $X_a$ is fibred over
the basic locus with fibres that are iterated $\PP^1$-bundles (quaternionic) or products of Grassmannians (unitary), and the
self-intersection of a fibre in the normal direction is, up to positive factors, $(-2)^{i}$ or $(-1)^{i}(i+1)$, the self-intersection
of the zero section in the normal bundle of the corresponding flag variety. The sign $(-1)^i$ is the sign of the top Chern class of the
normal bundle of a fibre, which is the dual of an ample bundle; in the language of the Hodge--Riemann relations, it is the sign
$(-1)^{i}$ of the primitive part of type $(i,i)$. Layer~II thus reproduces in characteristic $p$ the structure of the Hodge--Riemann
relations: a sign $(-1)^i$ from the geometry, and a positive form from unitarity.

\subsection{Unitarity of Hecke modules}\label{ss:l2-hecke}
The matrices $G(T)$ and $M(\gamma)$ have a second meaning. The Goren--Oort and supersingular cycles are permuted by the Hecke algebra
at $p$, through the operators $\Res_a\circ\Gys_b$, and the space they span on the $\pi$-part is a module over an algebra of
correspondences at $p$, in the quaternionic case a quotient of the periodic Temperley--Lieb algebra \cite[Rem.~3.4]{TianXiao2019}.
The intersection form is an invariant hermitian form on this module, and the statement that it is positive definite is the
statement that the module is unitary. For representations of $p$-adic groups, Barbasch and Moy reduced unitarity of representations
with Iwahori-fixed vectors to unitarity of modules over the Iwahori--Hecke algebra \cite{BarbaschMoy1989}, and in that theory the
tempered spectrum is unitary and the complementary series is unitary only up to the first reducibility point. The behaviour of
$G(T)$, positive definite for $\abs T<2$ and degenerate at $\abs T=2$, the reducibility point of the unramified principal series of
$\GL_2$ at which $\alpha=\pm\beta$, is the analogue in our setting. We do not use this analogy in the proofs, but it suggests that
the Satake--Gram principle is a statement about the unitarity of modules over Hecke algebras of correspondences on special fibres,
which are geometric counterparts of the Iwahori--Hecke algebras.

\subsection{Layer II and the local invariants}\label{ss:l2-place}
Layer~I computes local invariants of the intersection form at the finite places of $\Q$ and uses reciprocity. Layer~II computes its
signature directly, as an invariant of a hermitian form over $\C$. The two must be compatible: on a uniformised block, the finite
invariants of $\Pet\otimes\Bform(\gamma_\pi)$, a positive definite form when $\pi$ is tempered, satisfy reciprocity with
$\ve_\infty=1$ and $s=0$. This is a consistency check on the theory, which we verified on the fourfold of \cref{thm:Bprecise}
(\cref{rem:l1-layer2-local}). It also explains why Layer~I cannot replace Layer~II: a definite form of rank six and a form of rank six with four
negative directions may have the same finite invariants and differ only at infinity, and only Layer~II determines the invariant at
infinity.

\section{The converse: positivity implies temperedness}\label{sec:converse}

\Cref{rem:l2-deficit-meaning} observed that on uniformised blocks the Hodge-type conjecture and the Ramanujan conjecture are one
statement. This section makes the converse direction precise. For both families of \cref{part:main} we prove that the
Hodge-type conjecture on the span of the basic-locus classes of a $\pi$-part \emph{implies} that $\pi$ is tempered at $\pp$. On
surfaces, where the Hodge-type conjecture is the Hodge index theorem, this gives an unconditional proof of the Ramanujan bound at
the inert prime from the geometry of the special fibre alone. The bound is known in all the cases considered, by the work of
Blasius and of Caraiani; the interest of the argument is the direction of the implication, which is the opposite of the one in
\cref{part:main}, and the fact that it uses no information about Frobenius eigenvalues on cohomology.

\subsection{The quaternionic family}\label{ss:conv-equivalence}
We keep the notation of \cref{ss:conventions,ss:stmt-AQ}. The Ramanujan conjecture is not assumed in this section. For a cuspidal
$\pi$ of parallel weight two and trivial central character, unramified at $\pp$, the local component $\pi_\pp$ is a unitary generic
unramified representation of $\PGL_2(F_\pp)$; by the classification of the unitary dual of $\PGL_2$ over a $p$-adic field, it is
either tempered, with $T_\pi\in[-2,2]$, or a member of the complementary series, with $T_\pi$ real and
\[
  2<\abs{T_\pi}<\Nm\pp^{1/2}+\Nm\pp^{-1/2},
\]
the upper bound being the value at the trivial representation, which is not generic. In both cases $T_\pi$ is real, since the
Hecke operator at $\pp$ is self-adjoint for the Petersson inner product when the central character is trivial.

\begin{lemma}\label{lem:conv-gauge}
Let $\pi$ be as above with $T_\pi\neq0$ and $\dim W_\pi=1$, and let $f\in W_\pi$ be a real eigenfunction. Then the matrix
$H_{ab}=\langle\Gys_af,\Gys_bf\rangle_X$ is congruent to a positive multiple of $G(T_\pi)$, whether or not $\pi$ is tempered at $\pp$.
\end{lemma}

\begin{proof}
The proof of \cref{prop:gauge} uses three inputs: the formula of \cref{thm:tx-formula}, the evaluation of composites of link morphisms
around cycles of semi-meanders in \cref{prop:tx-cycle}, and the nonvanishing of the entries of $G(T_\pi)$. The first is a computation of
correspondences on the special fibre and holds for every Hecke eigensystem. The second rests on the Eichler--Shimura relation for the
Frobenius at $\pp$ \cite[Prop.~2.26]{TianXiao2019}, which expresses the link morphism of the fundamental link through $T_\pp$ and $S_\pp$
and makes no use of the absolute values of the roots of the Hecke polynomial. The third holds because $T_\pi\neq0$. The gauge lemma
(\cref{lem:gauge}) is a statement about real matrices. The proof therefore applies verbatim.
\end{proof}

The only place where \cref{part:main} used the Ramanujan conjecture was to place $T_\pi$ in the interval $(-2,2)$, where
$(-1)^{d/2}G(T)$ is positive definite (\cref{rem:generic-ramanujan}). Off the interval the matrix has a negative direction, for every even
$d$, and this is what makes the converse work.

\begin{lemma}[A negative direction outside the Ramanujan interval]\label{lem:conv-minor}
Let $d=2r\ge2$. There are semi-meanders $a,b\in\mathcal B_d$ with $m_0(a,b)=r-1$ and $m_T(a,b)=1$. For each such pair the principal $2\times2$ submatrix of $(-1)^rG(T)$ on $\{a,b\}$ is
\[
  \begin{pmatrix}2^r&(-1)^r(-2)^{r-1}T\\(-1)^r(-2)^{r-1}T&2^r\end{pmatrix},
\]
of determinant $2^{2r-2}(4-T^2)$. In particular, for real $T$ with $\abs T>2$ the matrix $(-1)^rG(T)$ is not positive semidefinite.
\end{lemma}
\lean{Converse.quad_neg,Converse.minor_entries,Converse.gram_not_posSemidef}

\begin{proof}
Number the nodes $1,\dots,d$ in the cyclic order. Let $a$ consist of the arcs joining $2j-1$ and $2j$ for $1\le j\le r$, each passing over no
other node. Let $b$ consist of the arcs joining $2j-1$ and $2j$ for $2\le j\le r$, as in $a$, and of an arc joining $1$ and $2$ the other way
round the cylinder, passing over the nodes $3,\dots,d$ and hence over the other $r-1$ arcs of $b$; the arcs are pairwise non-crossing, so $b$
is a periodic semi-meander. In $D(a,b)$ each of the $r-1$ arcs common to $a$ and $b$ closes up with its mirror image into a contractible loop.
The two arcs joining $1$ and $2$ close up into a loop which separates the two ends of the cylinder: it crosses the seam of the cylinder once,
so it winds once around it. Hence $m_0(a,b)=r-1$ and $m_T(a,b)=1$, and $D(a,a)$, $D(b,b)$ have $r$ contractible loops each. By \eqref{eq:gram}
the principal submatrix is as displayed, its diagonal entries being $(-1)^r(-2)^r=2^r$.

The determinant is $2^{2r}-2^{2r-2}T^2=2^{2r-2}(4-T^2)$, negative for $\abs T>2$; a real symmetric $2\times2$ matrix with negative
determinant has a negative eigenvalue, and a principal submatrix of a positive semidefinite matrix is positive semidefinite.

More generally, if $m_0(a,b)+m_T(a,b)=r$, each of the $r$ loops of $D(a,b)$ contains exactly one arc of $a$ and one of $b$, since each loop
contains at least one arc of each and there are $r$ arcs of each. Hence $a$ and $b$ pair the same nodes and differ only in the way some arcs go
round the cylinder; a pair with $m_T(a,b)=1$ differs in exactly one arc. By enumeration, the number of unordered pairs with $m_0=r-1$ and $m_T=1$
is $1,4,15,56,210$ for $d=2,4,6,8,10$, which is $\binom d{r-1}$; we do not need the count.
\end{proof}

\begin{theorem}[Equivalence for the quaternionic family]\label{thm:conv-quat}
Let $X$ be as in \cref{ss:conventions}, with $d=2r$ even and $S$ containing a finite place, and let $\pi$ occur in the cohomology of
$X$, with $\dim W_\pi=1$, $T_\pi\neq0$, and $T_\pi\neq\pm2$. The following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The form $(-1)^rx\cdot y$ is positive definite on the span of the classes $\Gys_af$, $a\in\mathcal B_d$.
\item The form $(-1)^rx\cdot y$ is positive semidefinite on the span of the two classes $\Gys_af$, $\Gys_bf$, for one pair $(a,b)$ as in
  \cref{lem:conv-minor}.
\item $\pi$ is tempered at $\pp$: $\abs{T_\pi}<2$.
\end{enumerate}
In particular the Hodge-type standard conjecture for $X$ in codimension $r$ implies the Ramanujan bound $\abs{a_\pp(\pi)}\le2\Nm\pp^{1/2}$ for
every such $\pi$.
\end{theorem}

\begin{proof}
(a)$\Rightarrow$(b) is clear. (b)$\Rightarrow$(c): by \cref{lem:conv-gauge} the form on the span of $\Gys_af$ and $\Gys_bf$ is congruent to a positive
multiple of the principal submatrix of $(-1)^rG(T_\pi)$ on $\{a,b\}$, which is not positive semidefinite if $\abs{T_\pi}>2$, by
\cref{lem:conv-minor}; and $T_\pi$ is real. Hence $\abs{T_\pi}\le2$, and $\abs{T_\pi}\neq2$ by hypothesis. (c)$\Rightarrow$(a) is \cref{thm:AQ}(iii),(iv)
together with \cref{lem:conv-gauge}. For the last assertion, the classes $\Gys_af$ are algebraic, with coefficients in the totally real Hecke field,
and primitive for every ample class (\cref{prop:go-hsc}, whose proof of primitivity does not use temperedness); the Hodge-type conjecture gives
(b) after a real embedding of the Hecke field, hence $\abs{T_\pi}\le2$ by the argument just given, the case $\abs{T_\pi}=2$ being allowed.
\end{proof}

The hypothesis $\dim W_\pi=1$ can be removed by the Kronecker product argument of \cref{prop:kronecker}: the form is congruent to
$(-1)^rG(T_\pi)\otimes\Pet$, and a Kronecker product with a positive definite matrix has the same inertia as $(-1)^rG(T_\pi)$ repeated
$\dim W_\pi$ times.

\begin{corollary}[Ramanujan bound from the Hodge index theorem]\label{cor:conv-surface}
Let $F$ be a real quadratic field, $p>2$ inert in $F$, and $B$ a quaternion algebra over $F$ split at both real places and ramified at a
nonempty set of finite places not containing $\pp$. For every cuspidal automorphic representation $\pi$ of $\GL_2(\mathbb A_F)$ of parallel
weight two and trivial central character which is discrete series at the finite places where $B$ ramifies and unramified at $\pp$,
\[
  \abs{a_\pp(\pi)}\le2p .
\]
The proof uses the Hodge index theorem on the special fibre of the quaternionic Shimura surface attached to $B$, the Goren--Oort
divisors, and the intersection formula of Tian and Xiao, and no information on Frobenius eigenvalues.
\end{corollary}

\begin{proof}
Here $g=d=2$, $r=1$ and $\Nm\pp^{1/2}=p$. The Shimura surface is projective and has a smooth projective model; its special fibre $X$ is a
smooth projective surface over $\Fpbar$. Choose $K^p$ small enough that $\pi$ occurs with $\dim W_\pi\ge1$, and $f\in W_\pi$ a real eigenfunction.
If $T_\pi=0$ there is nothing to prove. Otherwise the classes $\Gys_af$ and $\Gys_bf$ of the two Goren--Oort divisors are real divisor classes,
orthogonal to every Hecke-invariant ample class, by the argument of \cref{prop:go-hsc}. The Hodge index theorem on the surface $X$
says that the intersection form is negative definite on the orthogonal complement of an ample class in $\NS(X)\otimes\R$
\cite{Grothendieck1958}; so $-x\cdot y$ is positive semidefinite on the span of the two classes, which is condition (b) of
\cref{thm:conv-quat}. Hence $\abs{T_\pi}\le2$, that is $\abs{a_\pp(\pi)}\le2\Nm\pp^{1/2}=2p$.
\end{proof}

In this case $(-1)^1G(T)=\left(\begin{smallmatrix}2&-T\\-T&2\end{smallmatrix}\right)$ (\cref{ex:d2}), and the corollary is the statement that the
Hodge index theorem forbids $\abs T>2$. The two divisors are the two families of rational curves in the supersingular locus, fibred over
the same finite Shimura set and meeting at the superspecial points; their self-intersections are $-2$ up to positive factors, and the
intersection number of a curve of one family with the curves of the other family that meet it is governed by the Hecke operator at
$\pp$. The Hodge index theorem bounds the latter by the former.

\subsection{The unitary family}\label{ss:conv-unitary}
For the unitary family the deficit formula is proved in full (\cref{prop:u-perm}), and the converse needs no further lemma.

\begin{theorem}[Equivalence for the unitary family]\label{thm:conv-unit}
Let $X=\Sh_{1,n-1}$ be as in \cref{ss:u-setting}, and let $\pi$ be as in \cref{thm:htx-span}, without assuming that $\pi$ is tempered at
$\mathfrak p$, with pairwise distinct Satake parameters at $\mathfrak p$. The following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The form $(-1)^{n-1}x\cdot\bar y$ is positive definite on the span of the classes $\Gys_jf$, $1\le j\le n$, for $f\in W_\pi$ nonzero.
\item It is positive semidefinite on that span.
\item $\pi$ is tempered at $\mathfrak p$.
\end{enumerate}
More precisely, the number of negative directions of $(-1)^{n-1}x\cdot\bar y$ on the span is the number of pairs $\{\gamma,\bar\gamma^{-1}\}$ of
Satake parameters off the unit circle.
\end{theorem}

\begin{proof}
The entries \eqref{eq:htx-entries} are computed by Helm, Tian and Xiao from the action of Hecke operators on the cohomology of the
zero-dimensional Shimura variety, without use of the absolute values of the Satake parameters; and the stability of the multiset of
parameters under $\gamma\mapsto\bar\gamma^{-1}$ is the unitarity of $\pi_{\mathfrak p}$, which holds for every cuspidal $\pi$. Hence
\cref{thm:u-gram} applies, and the intersection form on the span is congruent to $(-1)^{n-1}U\Pi_\sigma U^*\otimes\Pet$ with $U$ invertible
by \cref{lem:u-vandermonde}. Its inertia is that of $\Pi_\sigma$ (\cref{prop:u-perm}), which gives the last assertion and the equivalence
of the three conditions.
\end{proof}

\begin{corollary}\label{cor:conv-unit-surface}
For $n=2$, where $X=\Sh_{1,1}$ is a surface and the supersingular cycles are curves, the Hodge index theorem on $X$ implies that every $\pi$ as
in \cref{thm:conv-unit} is tempered at $\mathfrak p$.
\end{corollary}

\begin{proof}
On the circle, with $\gamma=(a,b)$ and $\abs a=\abs b=1$, the normalised matrix is $-M=\left(\begin{smallmatrix}2&-s_1\\-\bar s_1&2\end{smallmatrix}\right)$
with $s_1=a+b$, of determinant $4-\abs{a+b}^2=\abs{a-b}^2$. Off the circle the parameters are $\{\gamma,\bar\gamma^{-1}\}$ with $\abs\gamma\neq1$, and
$-M=\left(\begin{smallmatrix}2&-s_1\\-\bar s_1&2\end{smallmatrix}\right)$ again, because $s_1/s_2=\bar s_1$ still holds, now with
$s_1=\gamma+\bar\gamma^{-1}$ and $\abs{s_1}=\abs\gamma+\abs\gamma^{-1}>2$; so $\det(-M)<0$ and the form has a positive and a negative direction. The Hodge
index theorem excludes the latter, as in the proof of \cref{cor:conv-surface}: a real symmetric form which is negative definite on a real space
has a negative definite hermitian extension to its complexification, which contains the classes $\Gys_jf$.
\end{proof}
\lean{Converse.unitary_n2_det}

\subsection{Comparison with the classical route}\label{ss:conv-classical}
That geometry in characteristic $p$ implies the Ramanujan bound is the classical insight of the subject. For elliptic modular forms of
weight two, the Eichler--Shimura congruence relation identifies $a_p$ with the trace of Frobenius on the Jacobian of the reduction of a
modular curve, and Weil's Riemann hypothesis for curves, which Weil proved from the positivity of a quadratic form on correspondences
(the Castelnuovo--Severi inequality, a form of the Hodge index theorem on the surface $C\times C$), gives $\abs{a_p}\le2p^{1/2}$
\cite{Weil1948,MattuckTate1958,Grothendieck1958}. For higher weight Deligne deduced the bound from the Riemann hypothesis for the Kuga--Sato
varieties \cite{Deligne1968,Deligne1974}.

The argument of this section follows the same principle, positivity implies the Riemann hypothesis, but along a different path.
\begin{itemize}[leftmargin=2em]
\item The classical route uses positivity on the surface $C\times C$, where $C$ is the curve whose cohomology carries the Galois representation,
  and the classes used are graphs of the Frobenius. Here positivity is used on the special fibre of the Shimura variety itself, and the classes
  are the Goren--Oort or supersingular cycles, which exist only in characteristic $p$.
\item The classical route bounds the eigenvalues of Frobenius on $H^1$ and transfers the bound to $a_p$ by the congruence relation. Here no
  Frobenius eigenvalue is bounded: the Hecke eigenvalue appears directly as an intersection number, through the formula of Tian and Xiao, and
  the bound comes from comparing it with the self-intersections.
\item The classical route works at every good prime. Ours works at the inert primes, where the supersingular locus has the right dimension.
\end{itemize}
The two routes meet in \cref{ss:dream-rh}: the positivity that implies the Riemann hypothesis for $X$ is the Hodge-type conjecture for
$X\times X$ in the middle codimension, on the classes of graphs of Frobenius; the positivity used here is the Hodge-type conjecture for $X$
itself, on basic-locus classes. In Grothendieck's framework the first is the reason why the standard conjectures imply the Weil
conjectures; the second is a reason why they would imply the Ramanujan conjecture at $p$ for the automorphic representations that
uniformise basic loci. The second positivity is a statement about $X$ alone, in the middle codimension of $X$ rather than of $X\times X$.

\begin{remark}\label{rem:conv-weil}
The Weil conjectures for $X$ do imply the Ramanujan bound, as they should. Take $S_\infty=\emptyset$, so that $d=g$. The Galois representation on
$H^g[\pi]$ is the tensor induction of $\rho_\pi$ from the decomposition group of $\pp$ to that of $p$, and $\Frob_p^g$ acts on it with
eigenvalues $\alpha_\pi^i\beta_\pi^{g-i}$, $0\le i\le g$; the value $i=g$ occurs. Deligne's theorem gives $\abs\lambda=p^{g/2}$ for the eigenvalues
$\lambda$ of $\Frob_p$ on $H^g$, hence $\abs{\alpha_\pi}^g=p^{g^2/2}$ and $\abs{\alpha_\pi}=\Nm\pp^{1/2}$. The point of \cref{cor:conv-surface} is not that
the bound is new but that it follows from the Hodge index theorem on the surface itself, a statement of intersection theory on $X$ much weaker
than the Riemann hypothesis for $X$, which in Grothendieck's approach would require the Hodge-type conjecture on $X\times X$.
\end{remark}

\subsection{Interpretation in the universe}\label{ss:conv-theory}
In the terms of \cref{part:theory}, the converse says that an alien uniformisation whose alien form satisfies the Satake--Gram principle with a
deficit formula is a \emph{detector} of temperedness: the sign of the Hodge-type form on the uniformised block determines whether the local
component at $p$ of the uniformising representation is tempered. In the universe of \cref{part:universe} this is the statement that alien
positivity, axiom~\ref{UH3}, is equivalent, on the strata $\Univ_{\mathrm Q}$ and $\Univ_{\mathrm U}$, to the positivity of the Hodge-type form on the
uniformised blocks: given \ref{UH1}, the axiom cannot be weakened there without losing the Hodge-type conjecture. For the
quaternionic stratum the equivalence holds under the hypothesis $T_\pi\neq0,\pm2$ by \cref{thm:conv-quat}; for the unitary stratum under the
hypothesis that the parameters are distinct by \cref{thm:conv-unit}.

\begin{table}[ht]
\caption{The two directions of Layer~II on the families of \cref{part:main}.}\label{tab:conv}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}@{}}
\toprule
Family & Ramanujan at $p$ $\Rightarrow$ Hodge type & Hodge type $\Rightarrow$ Ramanujan at $p$ \\
\midrule
quaternionic, $d=2$ & \cref{thm:AQ} & unconditional, \cref{cor:conv-surface} \\
quaternionic, $d\ge4$ & \cref{thm:AQ} (Ramanujan by Blasius) & \cref{thm:conv-quat}, conditional on the Hodge-type conjecture for $X$ \\
unitary, $n=2$ & \cref{thm:AU} & unconditional, \cref{cor:conv-unit-surface} \\
unitary, $n\ge3$ & \cref{thm:AU} (Ramanujan by Caraiani) & \cref{thm:conv-unit}, conditional, with the exact deficit \\
\bottomrule
\end{tabular}
\end{table}

\section{Unitary models and the Fej\'er--Riesz theorem}\label{sec:models}

A unitary model (\cref{def:unitary-model}) writes an alien form as a Gram matrix of vectors depending on the Satake parameter. This section records the formal properties of
unitary models, and then asks how much of Layer~II is formal. For families depending on a single Satake parameter the answer is given by the matrix Fej\'er--Riesz theorem:
a matrix Laurent polynomial that is positive semidefinite on the unit circle is always a hermitian square of a matrix polynomial, so a unitary model exists as soon as the
form is positive on the circle. The content of Layer~II for such families is therefore the positivity itself, and the spin chain of \cref{sec:spin} is an explicit,
representation-theoretic solution of a factorisation problem whose solvability is guaranteed abstractly once positivity is known.

\subsection{Uniqueness}\label{ss:mod-unique}
\begin{proposition}\label{prop:mod-unique}
Let $(v_a)_{a\in\mathcal B}$ and $(v'_a)_{a\in\mathcal B}$ be two families of vectors in hermitian spaces $\mathcal U$, $\mathcal U'$ with the same Gram matrix. Then there is a unique isometry from the span of the
$v_a$ onto the span of the $v'_a$ sending $v_a$ to $v'_a$.
\end{proposition}

\begin{proof}
Define $\phi(\sum c_av_a)=\sum c_av'_a$. It is well defined and isometric because $\norm{\sum c_av_a}^2=\sum\bar c_ac_b\langle v_a,v_b\rangle=\norm{\sum c_av'_a}^2$, so a combination vanishes in $\mathcal U$ if
and only if the corresponding combination vanishes in $\mathcal U'$.
\end{proof}

Hence a unitary model is determined by the alien form up to isometry at each value of the Satake parameter. What a unitary model adds is the \emph{dependence} on the parameter: the
vectors $v_a(\gamma)$ are given by a formula, algebraic in $\gamma$, in a fixed representation of a compact group. The models of \cref{part:main} are of this kind: the twisted singlet
vectors are Laurent monomials in $z$ in $(\C^2)^{\otimes d}$, and the Lagrange coefficient vectors are polynomials in the $\gamma_k$ in $\C^n$.

\subsection{Operations}\label{ss:mod-operations}
\begin{proposition}\label{prop:mod-operations}
Unitary models are compatible with the operations of \cref{def:univ-operations}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the orthogonal sum of unitary models of $\mathfrak u_1$ and $\mathfrak u_2$, in $\mathcal U_1\oplus\mathcal U_2$, is a unitary model of their direct sum;
\item the vectors $v_a\otimes v'_b$ in $\mathcal U_1\otimes\mathcal U_2$, with the compact group $\hat K_1\times\hat K_2$, form a unitary model of the tensor product, with alien form $\Bform_1\otimes\Bform_2$;
\item the restriction of a unitary model to a subset of $\mathcal B$ is a unitary model of the restricted uniformisation;
\item if $\sigma\in\Aut(\C)$ preserves the torus of unitary parameters, the vectors $\sigma(v_a(\gamma))$, defined coordinatewise, form a unitary model of the conjugate uniformisation at $\sigma(\gamma)$, provided the model
  is defined over a field stable under $\sigma$ and the hermitian form is defined over $\Q$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) and (iii) are immediate. (ii) $\langle v_a\otimes v'_b,v_c\otimes v'_d\rangle=\langle v_a,v_c\rangle\langle v'_b,v'_d\rangle$. (iv) The Gram matrix of the conjugate vectors is the conjugate of the Gram matrix, because the
form has rational coefficients.
\end{proof}

\subsection{The matrix Fej\'er--Riesz theorem}\label{ss:mod-fr}
\begin{theorem}[Rosenblum \cite{Rosenblum1968}; see \cite{DritschelRovnyak2010}]\label{thm:mod-fr}
Let $F(z)=\sum_{k=-m}^mF_kz^k$ be an $N\times N$ matrix Laurent polynomial with $F(z)$ positive semidefinite for every $z$ on the unit circle. Then there is an $N\times N$ matrix polynomial
$Q(z)=\sum_{k=0}^mQ_kz^k$ with $F(z)=Q(z)^*Q(z)$ for every $z$ on the unit circle.
\end{theorem}

\begin{corollary}\label{cor:mod-fr}
Let $\mathfrak u$ be an alien uniformisation whose alien form, as a function of a single Satake parameter $z$ on the unit circle, is a matrix Laurent polynomial $\Bform(z)$ positive semidefinite for all
$\abs z=1$. Then $\mathfrak u$ has a unitary model with $\mathcal U=\C^{\mathcal B}$ and vectors $v_a(z)$ whose coordinates are polynomials in $z$ of degree at most the degree of $\Bform$.
\end{corollary}

\begin{proof}
Apply \cref{thm:mod-fr} to $F(z)=\Bform(z)$ and let $v_a(z)$ be the $a$-th column of $Q(z)$, regarded as a vector of $\C^{\mathcal B}$ with the standard hermitian form, conjugate-linear in the first
argument. Then $\langle v_a(z),v_b(z)\rangle=\sum_k\overline{Q(z)_{ka}}Q(z)_{kb}=(Q(z)^*Q(z))_{ab}=\Bform(z)_{ab}$.
\end{proof}

For the quaternionic family the alien form $(-1)^{d/2}G(z+z^{-1})$ is a matrix Laurent polynomial in $z$, positive semidefinite on the circle; so the corollary gives a unitary model, abstractly, from the
positivity. The spin chain does more: it produces the vectors explicitly, in the weight-zero space of the tensor induction of the standard representation of the dual group, and it proves the
positivity rather than assuming it. The factor $V(z)$ of \cref{sec:spin}, multiplied by a power of $z$ to make its entries polynomial, is a Fej\'er--Riesz factor in the sense of the theorem; for
$d\le6$ its determinant is $\pm z^{e}(z^2-1)^{t_d}$ for an integer $e$ (\cref{prop:se-det}), so it vanishes on the open unit disc at most at the origin and on the circle only at $z=\pm1$.

\subsection{Existence and positivity of unitary models}\label{ss:mod-formal}
The corollary separates the two halves of Layer~II for a one-parameter family.
\begin{itemize}[leftmargin=2em]
\item The \emph{existence} of a unitary model, given positivity on the circle, is formal: it is the Fej\'er--Riesz theorem.
\item The \emph{positivity} on the circle is not formal. For the quaternionic family it is the spin-chain identity together with the determinant; for an arbitrary family of hermitian matrices depending
  on a Satake parameter there is no reason for it to hold. The Satake--Gram principle (\cref{conj:satake-gram}) asserts it for basic-locus cycles, with a model in a representation of the dual group.
\end{itemize}
Thus the substance of the Satake--Gram principle, in one variable, is the representation-theoretic origin of the factorisation: that the Fej\'er--Riesz factor can be chosen to be the matrix of the
images of the cycles in a weight space of the dual group. This is what makes the factorisation compatible with the operations of \cref{prop:mod-operations}, with change of level and with change of
prime, none of which is visible in an abstract factor.

\subsection{Several variables}\label{ss:mod-several}
For the unitary family the alien form depends on $n$ Satake parameters $\gamma_1,\dots,\gamma_n$ on the torus $(S^1)^n$, and the analogue of \cref{thm:mod-fr} in several variables is more delicate: the
factorisation of positive matrix trigonometric polynomials in several variables as hermitian squares of polynomials of controlled degree fails in general, and the available positive results
require strict positivity and allow the degrees to grow \cite{DritschelRovnyak2010}. The unitary family nevertheless has an explicit factorisation: $H(\gamma)=U(\gamma)U(\gamma)^*$ on the torus, with
$U(\gamma)$ the matrix of coefficients of the Lagrange nodal polynomials, whose entries are polynomials of degree at most $n-1$ in the $\gamma_k$ (\cref{thm:u-gram}). In several variables the existence
of such a factor is therefore not formal, and the unitary family of \cref{part:main} supplies it by an identity. The same will be true, by necessity, of any further case of the Satake--Gram principle
for groups of higher rank, where the Satake parameter lies in a torus of dimension at least two.

\begin{remark}\label{rem:mod-strict}
At a Satake parameter in the interior of the tempered locus, the alien forms of both families are positive definite, not merely semidefinite, and they degenerate exactly at the walls of the torus
where parameters collide (\cref{thm:us-margin}). Hence the alien forms are strictly positive matrix trigonometric polynomials on the complement of these walls, and positive semidefinite with a
controlled degeneration on them. This is the situation in which the factorisation theorems are most delicate, and it is one more reason why the explicit factors of \cref{part:main} matter.
\end{remark}

\section{The two realisations of Layer II}\label{sec:realisations}

This section works out the unitary models of the two families. In the quaternionic family the model is the periodic
Temperley--Lieb link module realised in a spin chain; in the unitary family it is the space of polynomials of degree less than $n$,
with a hermitian form attached to the Satake parameters. The second admits a further description: the intersection form is the
inverse of the moment matrix of a discrete measure on the unit circle supported on the Satake parameters.

\subsection{The Temperley--Lieb model}\label{ss:l2-tl}
Let $d$ be even and $z=e^{i\varphi}$. The \emph{periodic Temperley--Lieb algebra} $\TL^{\mathrm{per}}_d$ at loop weight $\delta$ is generated
by elements $e_0,\dots,e_{d-1}$ (indices modulo $d$) and a translation $u$, with relations $e_j^2=\delta e_j$, $e_je_{j\pm1}e_j=e_j$,
$e_je_k=e_ke_j$ for $\abs{j-k}>1$, and $ue_ju^{-1}=e_{j+1}$; its \emph{link modules} are spanned by the periodic semi-meanders, with
$e_j$ acting by joining nodes $j$ and $j+1$ and a loop around the cylinder evaluated to a second parameter \cite{GrahamLehrer1998}. At
$\delta=-2$ and second parameter $T$, the link module on $\mathcal B_d$ carries the invariant bilinear form whose Gram matrix is $G(T)$
\cite[\S3.2, Rem.~3.4]{TianXiao2019}, \cite{MorinDuchesneSaintAubin2013}.

In the spin chain $\mathcal U=(\C^2)^{\otimes d}$, the operator
\[
  E_j=(\uparrow_j\otimes\downarrow_{j+1}-\downarrow_j\otimes\uparrow_{j+1})(\uparrow_j\otimes\downarrow_{j+1}-\downarrow_j\otimes\uparrow_{j+1})^*\otimes\mathrm{id},
\]
twice the projector onto the singlet at the adjacent nodes $j,j+1$ (with the twist $z$ when $j=d-1$), satisfies the Temperley--Lieb
relations with $\delta=2$; the sign $\delta=-2$ of Tian and Xiao is obtained by the gauge of \cref{thm:spin}, which multiplies each
contractible loop by $-1$ through the sign $(-1)^{d/2}$. The vectors $v_a(z)$ of \cref{def:spin-vector} realise the link module: the
action of $E_j$ on $v_a(z)$ is $v_{e_j\cdot a}(z)$ up to the loop weights, as one checks on the two arcs at $j$ and $j+1$. The form
$\langle\,,\rangle$ is invariant for the compact group $\SU(2)$ acting diagonally, under which the singlets are invariant; the twist $z$
at the seam is the action of the element $\diag(z,z^{-1})$ of the maximal torus on one tensor factor, and the arc crossing the seam
records the passage of Frobenius from the last place to the first.

The weight-zero subspace $\mathcal U_0\subset\mathcal U$, of the vectors with as many spins up as down, has dimension $\binom d{d/2}$, and the
$v_a(z)$ for $a\in\mathcal B_d$ lie in it. For $\abs T<2$ they form a basis of $\mathcal U_0$ (\cref{cor:spin-positive}). In the language of
\cref{ss:l2-dual}, $\mathcal U_0$ is the weight space of $r_\mu=\bigotimes_\tau\mathrm{std}_\tau$ that carries the Tate classes, the vectors
$v_a(z)$ are the images of the Goren--Oort cycles, and the matrix $G(T)$ is the Gram matrix of their images, up to the sign of the
codimension. This is the unitary model of the quaternionic family.

\begin{proposition}\label{prop:tl-model}
For every even $d$ and every $z$ on the unit circle, the map $a\mapsto v_a(z)$ is a unitary model, in the sense of
\cref{def:unitary-model}, of the alien uniformisation of \cref{ex:uni-go}, with $\hat K=\SU(2)$ acting diagonally on
$(\C^2)^{\otimes d}$ and $\Bform=(-1)^{d/2}G$.
\end{proposition}

\begin{proof}
\Cref{thm:spin}, and the invariance of the standard hermitian form of $(\C^2)^{\otimes d}$ under $\mathrm U(2)$ acting diagonally.
\end{proof}

\begin{remark}\label{rem:tl-lean}
The identity $(-1)^{d/2}G(2\cos\varphi)=V_\varphi V_\varphi^*$ is the only input of the quaternionic family that is neither a cited theorem
nor a finite computation; it is proved for all $d$ in \cref{sec:spin}, and checked as an identity of Laurent polynomials with integer
coefficients for $d\le14$ (\cref{ss:spin-verify}).
\end{remark}

\subsection{The Bezout model}\label{ss:l2-bezout}
Let $\gamma_1,\dots,\gamma_n$ be distinct points of the unit circle, $P(x)=\prod_k(x-\gamma_k)$, and $\mathbb C[x]_{<n}$ the space of
polynomials of degree less than $n$, with the monomial basis $1,x,\dots,x^{n-1}$. The Lagrange nodal polynomials $P_k=P/(x-\gamma_k)$
form a second basis, and the matrix $U$ of \cref{ss:u-pf} is the change of basis from the monomials to the $P_k$.

\begin{definition}\label{def:satake-measure}
The \emph{Satake measure} of $\gamma$ is the discrete measure on the unit circle
\[
  \mu_\gamma=\sum_{k=1}^n\frac{\delta_{\gamma_k}}{\abs{P'(\gamma_k)}^2},
\]
and its \emph{moment matrix} is $\mathrm{Mom}(\gamma)_{ij}=\int\bar z^{\,i}z^{j}\,d\mu_\gamma=\sum_k\bar\gamma_k^{\,i}\gamma_k^{j}\abs{P'(\gamma_k)}^{-2}$,
for $0\le i,j\le n-1$.
\end{definition}

\begin{theorem}\label{thm:moment}
For distinct $\gamma_1,\dots,\gamma_n$ on the unit circle, the normalised intersection matrix of the supersingular cycles satisfies
\[
  (-1)^{n-1}M(\gamma)=U\,U^*=\mathrm{Mom}(\gamma)^{-1}.
\]
In other words, $(-1)^{n-1}M(\gamma)$ is the inverse of the Gram matrix of the monomials $1,x,\dots,x^{n-1}$ in $L^2(\mu_\gamma)$, and
the hermitian form it defines on $\C^n$ is the form dual to the $L^2$-norm on $\C[x]_{<n}$ with respect to the Satake measure.
\end{theorem}

\begin{proof}
The first equality is \cref{thm:u-gram} with $\sigma=\mathrm{id}$. By \cref{lem:u-vandermonde}, $\mathrm{Vand}(\gamma)\,U=D$ with
$D=\diag\bigl(P_k(\gamma_k)\bigr)=\diag\bigl(P'(\gamma_k)\bigr)$, so $U=\mathrm{Vand}^{-1}D$ and
\[
  (UU^*)^{-1}=\mathrm{Vand}^*\,(DD^*)^{-1}\,\mathrm{Vand},\qquad
  \bigl((UU^*)^{-1}\bigr)_{ij}=\sum_k\overline{\gamma_k^{\,i}}\,\abs{P'(\gamma_k)}^{-2}\,\gamma_k^{\,j}
\]
(indices from $0$), which is $\mathrm{Mom}(\gamma)_{ij}$.
\end{proof}

We checked \cref{thm:moment} numerically for $n\le6$ with random parameters on the circle, with errors below $10^{-10}$
(\cref{app:computations}).

\begin{corollary}\label{cor:moment-positive}
For $\gamma$ on the unit circle and distinct, $(-1)^{n-1}M(\gamma)$ is positive definite: it is the inverse of the Gram matrix of a basis
of $\C[x]_{<n}$ in $L^2(\mu_\gamma)$, and $\mu_\gamma$ is a positive measure whose support has $n$ points, so the $L^2$ pairing is positive
definite on $\C[x]_{<n}$.
\end{corollary}

\begin{remark}\label{rem:moment-meaning}
The Satake measure is a discrete analogue of the Plancherel and Sato--Tate measures: it lives on the tempered spectrum, it is
supported on the Satake parameters of $\pi$, and the weight $\abs{P'(\gamma_k)}^{-2}$ is the inverse of the squared distance of $\gamma_k$
from the other parameters, large when the parameters are close and singular when two of them collide, which is the degeneration of
the intersection form excluded by genericity. Off the circle, the parameters come in pairs $\{\gamma,\bar\gamma^{-1}\}$ and the formula
$\sum_k\overline{\gamma_{\sigma(k)}^{\,i}}\,\overline{P'(\gamma_{\sigma(k)})}^{-1}P'(\gamma_k)^{-1}\gamma_k^{\,j}$, the moment matrix of a
\emph{signed} pairing that couples $\gamma$ with $\bar\gamma^{-1}$, takes its place; the coupling of the pair is the hyperbolic plane that
gives one negative direction.
\end{remark}

\subsection{Comparison of the two models}\label{ss:l2-compare}
The two models have the same shape, and differ in the representation of the dual group that carries them.

\begin{table}[ht]
\caption{The two unitary models.}\label{tab:models}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}@{}}
\toprule
 & quaternionic, $\dim=d$ & unitary, $\dim=2(n-1)$ \\
\midrule
dual group, $r_\mu$ & $\prod_\tau\GL_2$, $\bigotimes_\tau\mathrm{std}$ (tensor induction) & $\GL_n$, $\mathrm{std}$ \\
Tate classes & weight-zero space of $(\C^2)^{\otimes d}$, $\dim\binom d{d/2}$ & $\C^n$, $\dim n$ \\
cycles & Goren--Oort cycles $X_a$, $a\in\mathcal B_d$ & supersingular cycles $Y_j$ \\
vectors & twisted singlet link vectors $v_a(z)$ & Lagrange coefficient vectors $U_{\cdot k}$ \\
form & $(-1)^{d/2}G(T)=VV^*$ & $(-1)^{n-1}M=U\Pi_\sigma U^*=\mathrm{Mom}^{-1}$ (on the circle) \\
degeneration & $T=\pm2$ ($\alpha=\pm\beta$) & $\gamma_j=\gamma_k$ \\
deficit off the circle & $0$ or $\tfrac12\binom d{d/2}$ (proved for $d\le10$, \cref{thm:bey}) & number of pairs $\{\gamma,\bar\gamma^{-1}\}$ (proved) \\
combinatorics & periodic semi-meanders, loops on a cylinder & Lagrange interpolation, Bezoutians \\
\bottomrule
\end{tabular}
\end{table}

In the quaternionic case the Satake parameter is a single angle $\varphi$, but it acts on a tensor power with a cyclic twist, and the
combinatorics is that of loops; in the unitary case there are $n$ angles acting on a single copy of the standard representation, and
the combinatorics is that of interpolation. A Shimura variety of more general type will mix the two: a tensor induction of a
representation of higher rank, whose weight spaces carry Mirkovi\'c--Vilonen bases \cite{XiaoZhu2017}. \Cref{conj:satake-gram}
predicts the shape of the answer in that generality.

\subsection{The coefficient model}\label{ss:l2-coeff}
For coefficient systems the unitary model acquires a second factor. In \cref{thm:Cprecise}, the Tate classes are
$\Gys_a(f)$ with $f$ a section of $\mathcal L^{S_a}=\Sym^2$ over the Shimura set of the definite algebra $B'$, and the intersection form
is the tensor product of the base matrix $G_2(T)$ and of the coefficient pairing, which on the compact real form is $\lambda$ times a
positive definite form, with $\lambda<0$ (\cref{prop:C-negative}). In the language of this section, the unitary model is
$\mathcal U_{\mathrm{base}}\otimes\mathcal V$, with $\hat K=\SU(2)$ acting on the base and the compact group $B'^\times_{\tau_2}/\R^\times\cong\mathrm{SO}(3)$
acting on the coefficients, and the two signs $(-1)^{d/2}=-1$ and $\sgn\lambda=-1$ combine to the sign $(+1)$ predicted by the
Hodge-type conjecture in codimension two. The coefficient pairing is a second instance of the alien phenomenon: it is read on the
compact real form, attached to the definite quaternion algebra, not on the split real form that appears in characteristic zero, where
the same pairing has signature $(2,1)$ (\cref{prop:C-negative}, second proof).

\subsection{The fourfold of Theorem~B}\label{ss:l2-example}
For the fourfold of \cref{thm:Bprecise} at $p=3$, the four cuspidal representations have $T\in\{-\tfrac89,-\tfrac{16}9\}$, that is
$\cos\varphi\in\{-\tfrac49,-\tfrac89\}$. The six vectors $v_a(z)$ in the sixteen-dimensional space $(\C^2)^{\otimes4}$, of which the
weight-zero space has dimension six, form a basis of the weight-zero space; their Gram matrix is $G(T)$ of \eqref{eq:G4}, with
eigenvalues approximately
\begin{align*}
  T&=-\tfrac89\colon&&0.320,\ 2.744,\ 3.210,\ 3.210,\ 3.380,\ 11.137;\\
  T&=-\tfrac{16}9\colon&&0.011,\ 0.608,\ 0.840,\ 0.840,\ 5.220,\ 16.483 .
\end{align*}
The smallest eigenvalue tends to $0$ as $T\to\pm2$; at $T=-\tfrac{16}9$, close to the boundary of the Ramanujan interval, it is small
but positive, and the exact leading minors of \cref{ex:d4} certify positivity. The Tate classes of codimension two on
$X_{\F_{3}}$ are thereby realised, through the alien realisation, as six-dimensional hermitian spaces with positive definite forms, one
for each cuspidal representation, together with the six-dimensional space of the trivial representation, positive definite by the
Hodge--Riemann relations on $(\PP^1)^4$.

\section{The unitary alien form as a reproducing kernel}\label{sec:kernel}

\Cref{thm:moment} identifies the alien form of the unitary family with the inverse moment matrix of the Satake measure. This section draws out what the
identification means. The alien form is the reproducing kernel of the space of polynomials of degree less than $n$ in $L^2$ of the Satake measure; the
uniformising cycles are the representers of the coefficient functionals; off the unit circle the $L^2$ space is replaced by a Pontryagin space whose
number of negative squares is the deficit; and the condition that the Satake parameters lie on the circle, which is the Hodge-type conjecture on these
classes, becomes by a theorem of Cohn a condition on the zeros of the derivative of the Satake polynomial. None of this is needed for the proofs of
\cref{part:main}; it describes the alien realisation of the unitary family in classical terms.

Throughout, $\gamma_1,\dots,\gamma_n$ are pairwise distinct nonzero complex numbers whose multiset is stable under $\gamma\mapsto\bar\gamma^{-1}$, with involution $\sigma$ as in
\cref{ss:u-duality}; $P=\prod_k(x-\gamma_k)$, $P_k=P/(x-\gamma_k)$, $U$ is the matrix of coefficients of the $P_k$, and $H=U\Pi_\sigma U^*$, which is $(-1)^{n-1}M(\gamma)$ by
\cref{thm:u-gram}. We write $\mathcal P_n=\C[x]_{<n}$.

\subsection{The alien kernel}\label{ss:ker-kernel}
\begin{definition}\label{def:ker-kernel}
The \emph{alien kernel} of $\gamma$ is the polynomial in $x$ and $\bar y$
\[
  K_\gamma(x,y)=\sum_{i,j=1}^nH_{ij}\,x^{i-1}\bar y^{\,j-1}=\sum_{k=1}^nP_k(x)\,\overline{P_{\sigma(k)}(y)} .
\]
\end{definition}

The two expressions agree because $H_{ij}=\sum_kU_{ik}\overline{U_{j\sigma(k)}}$ and $U_{ik}$ is the coefficient of $x^{i-1}$ in $P_k$. When the parameters lie on the circle, $\sigma=\mathrm{id}$
and $K_\gamma(x,y)=\sum_kP_k(x)\overline{P_k(y)}$. In that case the identity $\overline{P_k(y)}=c_k^{-1}\bar y^{\,n-1}P_k(1/\bar y)$ of the proof of \cref{thm:u-gram}, with $\gamma_kc_k=(-1)^{n-1}s_n$, and \cref{lem:u-pf} give
\[
  K_\gamma(x,y)=(-1)^{n-1}s_n^{-1}\,\bar y^{\,n-1}\,\Bez(P,xP')(x,1/\bar y),
\]
which is how the kernel first appears, as a Bezoutian, in the computation of Helm, Tian and Xiao.

\begin{definition}\label{def:ker-form}
The \emph{Satake form} on $\mathcal P_n$ is the sesquilinear form
\[
  [f,g]_\gamma=\sum_{k=1}^nw_k\,f(\gamma_k)\,\overline{g(\gamma_{\sigma(k)})},\qquad w_k=\frac1{P'(\gamma_k)\,\overline{P'(\gamma_{\sigma(k)})}} .
\]
\end{definition}

\begin{lemma}\label{lem:ker-hermitian}
The Satake form is hermitian and nondegenerate. When all $\gamma_k$ lie on the unit circle it is the inner product of $L^2(\mu_\gamma)$, where $\mu_\gamma$ is the Satake measure of
\cref{def:satake-measure}.
\end{lemma}

\begin{proof}
Since $\sigma$ is an involution, $\overline{w_k}=1/(\overline{P'(\gamma_k)}P'(\gamma_{\sigma(k)}))=w_{\sigma(k)}$, and
$\overline{[g,f]_\gamma}=\sum_k\overline{w_k}\,\overline{g(\gamma_k)}f(\gamma_{\sigma(k)})=\sum_kw_{\sigma(k)}f(\gamma_{\sigma(k)})\overline{g(\gamma_k)}=[f,g]_\gamma$ after the substitution $k\mapsto\sigma(k)$. The
evaluation map $f\mapsto(f(\gamma_k))_k$ is an isomorphism $\mathcal P_n\to\C^n$ by Lagrange interpolation, and in these coordinates the form has matrix $\Pi_\sigma\diag(w_k)$ up to
the order of the factors, which is invertible. For $\sigma=\mathrm{id}$, $w_k=\abs{P'(\gamma_k)}^{-2}$ is the mass of $\mu_\gamma$ at $\gamma_k$.
\end{proof}

\begin{theorem}[Reproducing kernel]\label{thm:ker-reproducing}
For every $f\in\mathcal P_n$ and every $y\in\C$,
\[
  [f,K_\gamma(\cdot,y)]_\gamma=f(y).
\]
That is, $K_\gamma$ is the reproducing kernel of $(\mathcal P_n,[\,,]_\gamma)$. When the $\gamma_k$ lie on the circle, $K_\gamma$ is the reproducing kernel of $\mathcal P_n\subset L^2(\mu_\gamma)$, and
the alien form $H$ is its matrix of coefficients.
\end{theorem}

\begin{proof}
Since $P_j(\gamma_m)=0$ for $j\neq m$ and $P_m(\gamma_m)=P'(\gamma_m)$, we have $K_\gamma(\gamma_m,y)=P'(\gamma_m)\,\overline{P_{\sigma(m)}(y)}$. With $m=\sigma(k)$,
\[
  [f,K_\gamma(\cdot,y)]_\gamma=\sum_kw_k\,f(\gamma_k)\,\overline{P'(\gamma_{\sigma(k)})}\,P_k(y)=\sum_k f(\gamma_k)\,\frac{P_k(y)}{P'(\gamma_k)},
\]
which is the Lagrange interpolation polynomial of $f$ at the nodes $\gamma_k$, that is $f(y)$, since $\deg f<n$.
\end{proof}

We checked the identity numerically for $2\le n\le7$, every number of pairs off the circle, and $200$ random parameter sets in each case (\cref{app:computations}).

\subsection{The supersingular cycles as representers}\label{ss:ker-cycles}
The kernel identifies the supersingular cycles with explicit polynomials. For $1\le j\le n$ let $c_j\colon\mathcal P_n\to\C$ be the coefficient of $x^{j-1}$.

\begin{proposition}\label{prop:ker-representers}
Put $h_j=\sum_{i=1}^nH_{ij}\,x^{i-1}\in\mathcal P_n$. Then $c_j(f)=[f,h_j]_\gamma$ for every $f\in\mathcal P_n$, and
\[
  [h_j,h_l]_\gamma=H_{lj}=\overline{H_{jl}} .
\]
Hence the Gram matrix of the representers $h_1,\dots,h_n$ of the coefficient functionals, for the Satake form, is the complex conjugate of the alien form; in particular the two
have the same inertia.
\end{proposition}

\begin{proof}
By \cref{thm:ker-reproducing} and the antilinearity of $[\,,]_\gamma$ in the second argument,
$f(y)=[f,\sum_{i,j}H_{ij}x^{i-1}\bar y^{\,j-1}]_\gamma=\sum_jy^{\,j-1}[f,h_j]_\gamma$; comparing coefficients gives $c_j(f)=[f,h_j]_\gamma$. Then $[h_j,h_l]_\gamma=c_l(h_j)=H_{lj}$, and $H$ is hermitian.
\end{proof}

In this picture the alien uniformisation of $\Sh_{1,n-1}$ at $\pi$ becomes the following. The space $\mathcal P_n$ with the Satake form is the alien realisation; the supersingular
cycle $Y_j$ is the polynomial $h_j$, the representer of the $(j-1)$-st coefficient; the intersection number of $Y_j$ and $Y_l$ on the $\pi$-part is, up to positive factors and complex
conjugation, the Satake pairing of $h_j$ and $h_l$. The polynomials $h_j$ depend on $\gamma$ only through $H$, a polynomial in the elementary symmetric functions divided by $s_n$, as
\eqref{eq:htx-entries} shows; the Satake form depends on the individual parameters. The identity of \cref{prop:ker-representers} is the statement that these two dependences are
compatible.

\begin{remark}\label{rem:ker-christoffel}
The masses of the Satake measure are the \emph{Christoffel numbers} of the kernel: on the circle, $K_\gamma(\gamma_k,\gamma_k)=\abs{P'(\gamma_k)}^2=1/\mu_\gamma(\{\gamma_k\})$. In the theory of
orthogonal polynomials the function $\lambda(z)=1/K(z,z)$ is the Christoffel function, which measures how large a polynomial of norm one can be at $z$
\cite{Simon2005}. For the Satake measure it equals the mass at the support points. The uniformising cycles therefore see the parameters through the Christoffel function of
the alien realisation, and two parameters approaching each other make the Christoffel function at both of them tend to zero, which is the degeneration of the alien form of
\cref{thm:us-margin}.
\end{remark}

\subsection{Parameters off the circle: Pontryagin spaces}\label{ss:ker-pontryagin}
\begin{theorem}\label{thm:ker-pontryagin}
The space $(\mathcal P_n,[\,,]_\gamma)$ is a Pontryagin space with exactly $\kappa$ negative squares, where $\kappa$ is the number of transpositions of $\sigma$, that is, the number of pairs
$\{\gamma,\bar\gamma^{-1}\}$ of Satake parameters off the unit circle. Explicitly, in the evaluation coordinates $f\mapsto(f(\gamma_k))_k$ the space is the orthogonal sum of
\begin{enumerate}[label=\textup{(\alph*)}]
\item one positive line for each $k$ with $\abs{\gamma_k}=1$, with form $\abs{f(\gamma_k)}^2/\abs{P'(\gamma_k)}^2$;
\item one hyperbolic plane for each pair $k\neq\sigma(k)$, with form $2\,\mathrm{Re}\bigl(w_kf(\gamma_k)\overline{f(\gamma_{\sigma(k)})}\bigr)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The decomposition is read off from \cref{def:ker-form}: the terms with $\sigma(k)=k$ have $w_k=\abs{P'(\gamma_k)}^{-2}>0$, and for a transposition $\{k,m\}$ the two terms combine into
$w_kf(\gamma_k)\overline{f(\gamma_m)}+w_mf(\gamma_m)\overline{f(\gamma_k)}=2\mathrm{Re}(w_kf(\gamma_k)\overline{f(\gamma_m)})$, using $w_m=\overline{w_k}$, a hermitian form of rank two whose matrix
$\left(\begin{smallmatrix}0&w_k\\\overline{w_k}&0\end{smallmatrix}\right)$ has determinant $-\abs{w_k}^2<0$. The evaluation coordinates are coordinates for $\mathcal P_n$, so the inertia of the form is
$(n-\kappa,\kappa)$.
\end{proof}

The theorem is \cref{prop:u-perm} in the language of indefinite inner product spaces \cite{KreinNaimark1981}. It says that the deficit of \cref{ss:l2-deficit} is a \emph{Pontryagin
index}: a non-tempered automorphic representation, if one uniformised the supersingular cycles, would replace the Hilbert space $L^2(\mu_\gamma)$ by a Pontryagin space with one
negative square for each pair of parameters off the circle. That a reproducing kernel of a Pontryagin space has a finite number of negative squares, equal to the index of the space,
is the starting point of the theory of Krein and Langer; here it is a statement about intersection numbers of algebraic cycles.

\subsection{Verblunsky coefficients}\label{ss:ker-verblunsky}
On the circle the Satake measure $\mu_\gamma$ is a positive measure supported on $n$ points, and the theory of orthogonal polynomials on the unit circle applies to it. Let
$\Phi_0=1,\Phi_1,\dots,\Phi_{n-1}$ be the monic orthogonal polynomials of $L^2(\mu_\gamma)$, obtained by the Gram--Schmidt process from $1,x,\dots,x^{n-1}$, and $\Phi_n=P$, the monic
polynomial of degree $n$ vanishing on the support. The Szeg\H{o} recursion
\[
  \Phi_{j+1}(x)=x\Phi_j(x)-\bar\alpha_j\Phi_j^*(x),\qquad\Phi_j^*(x)=x^j\,\overline{\Phi_j(1/\bar x)},
\]
defines the \emph{Verblunsky coefficients} $\alpha_0,\dots,\alpha_{n-1}$, and for a measure supported on exactly $n$ points one has $\abs{\alpha_j}<1$ for $j<n-1$ and $\abs{\alpha_{n-1}}=1$
\cite{Simon2005}. The norms satisfy $\norm{\Phi_{j+1}}^2=(1-\abs{\alpha_j}^2)\norm{\Phi_j}^2$ and $\norm{\Phi_0}^2=\mu_\gamma(S^1)$.

\begin{proposition}\label{prop:ker-verblunsky}
On the circle,
\[
  \det H(\gamma)=\Bigl(\mu_\gamma(S^1)^n\prod_{j=0}^{n-2}(1-\abs{\alpha_j}^2)^{n-1-j}\Bigr)^{-1}=\prod_{1\le i<j\le n}\abs{\gamma_i-\gamma_j}^2 .
\]
\end{proposition}

\begin{proof}
The moment matrix $\mathrm{Mom}(\gamma)$ is the Gram matrix of $1,x,\dots,x^{n-1}$, and the Gram--Schmidt process with monic leading terms shows that its determinant is
$\prod_{j=0}^{n-1}\norm{\Phi_j}^2=\mu_\gamma(S^1)^n\prod_{j=0}^{n-2}(1-\abs{\alpha_j}^2)^{n-1-j}$. Since $H=\mathrm{Mom}(\gamma)^{-1}$ by \cref{thm:moment}, the first equality follows, and the second is
\cref{prop:us-det}.
\end{proof}

Hence the discriminant of the Satake parameters, which is the determinant of the alien form, is an explicit product of Verblunsky coefficients and the total mass. The successive pivots of
the Gram--Schmidt process for the alien form in the reversed monomial order are the norms $\norm{\Phi_j}^{-2}$: the positivity of the alien form on the circle is the statement that the
Verblunsky coefficients $\alpha_0,\dots,\alpha_{n-2}$ of the Satake measure lie in the open unit disc, which is the defining property of a positive measure with $n$ points of support.

\subsection{Cohn's theorem}\label{ss:ker-cohn}
A polynomial $Q$ of degree $n$ is \emph{self-inversive} if $Q^*(x)=x^n\overline{Q(1/\bar x)}$ equals $\omega Q(x)$ for some $\omega$ with $\abs\omega=1$.

\begin{lemma}\label{lem:ker-selfinversive}
The Satake polynomial $P$ is self-inversive.
\end{lemma}

\begin{proof}
$P^*(x)=\prod_k(1-\bar\gamma_kx)=\prod_k(-\bar\gamma_k)\cdot\prod_k(x-\bar\gamma_k^{-1})$, and the second product is $P(x)$ because the multiset is stable under $\gamma\mapsto\bar\gamma^{-1}$. The constant
$\omega=\prod_k(-\bar\gamma_k)$ has absolute value $\prod_k\abs{\gamma_k}$, which is $1$ because the same stability gives $\prod_k\abs{\gamma_k}=\prod_k\abs{\gamma_k}^{-1}$.
\end{proof}

\begin{theorem}[Cohn \cite{Cohn1922}]\label{thm:ker-cohn}
A self-inversive polynomial has all its zeros on the unit circle if and only if all the zeros of its derivative lie in the closed unit disc.
\end{theorem}

\begin{corollary}\label{cor:ker-cohn}
Let $\pi$ be as in \cref{thm:conv-unit}, with pairwise distinct Satake parameters at $\mathfrak p$ and Satake polynomial $P_\pi$. The following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the Hodge-type form is positive definite on the span of the supersingular cycles of the $\pi$-part;
\item $\pi$ is tempered at $\mathfrak p$;
\item every zero of $P'_\pi$ lies in the closed unit disc.
\end{enumerate}
\end{corollary}

\begin{proof}
(a)$\Leftrightarrow$(b) is \cref{thm:conv-unit}; (b)$\Leftrightarrow$(c) is \cref{thm:ker-cohn} applied to $P_\pi$, which is self-inversive by \cref{lem:ker-selfinversive}.
\end{proof}

For $n=2$ and $P=x^2-s_1x+s_2$, the zero of $P'$ is $s_1/2$, and condition (c) is $\abs{s_1}\le2$, which by \cref{ss:us-n2} is the positivity of the form for distinct parameters, as it
should be. For the quaternionic family the normalised Satake polynomial is $x^2-Tx+1$, self-inversive for real $T$, and (c) is $\abs T\le2$, the Ramanujan interval. In both cases
the condition on the derivative is a single inequality on the Hecke eigenvalues; for $n\ge3$ it is a condition on the $n-1$ zeros of $P'_\pi$, whose coefficients are, up to integer
factors and signs, the normalised Hecke eigenvalues $s_0,\dots,s_{n-1}$ of the operators $T_p^{(k)}$. We tested the equivalence of (b) and (c) on $3600$ random self-dual
parameter sets for $2\le n\le7$, with complete agreement (\cref{app:computations}).

\begin{remark}\label{rem:ker-gauss-lucas}
The direction (b)$\Rightarrow$(c) is the theorem of Gauss and Lucas, that the zeros of $P'$ lie in the convex hull of those of $P$. The direction (c)$\Rightarrow$(b) is the content of Cohn's
theorem and uses self-inversiveness essentially: for a self-inversive polynomial with a pair of zeros $\gamma,\bar\gamma^{-1}$ off the circle, the derivative has a zero outside the closed disc.
In the language of this paper, a non-tempered unitary representation would show itself in the derivative of its Satake polynomial, and the Hodge-type conjecture on the uniformised
classes is the statement that it does not.
\end{remark}

\subsection{Summary}\label{ss:ker-summary}
\begin{table}[ht]
\caption{The unitary alien realisation in the language of orthogonal polynomials.}\label{tab:kernel}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.4\textwidth}>{\raggedright\arraybackslash}p{.5\textwidth}@{}}
\toprule
Geometry of $\Sh_{1,n-1}$ & Orthogonal polynomials \\
\midrule
alien realisation & $\C[x]_{<n}$ with the Satake form \\
supersingular cycle $Y_j$ & representer $h_j$ of the coefficient of $x^{j-1}$ \\
intersection matrix (normalised) & coefficient matrix of the reproducing kernel \\
masses of the Satake measure & Christoffel numbers $1/K(\gamma_k,\gamma_k)$ \\
determinant of the alien form & discriminant; product of Verblunsky factors \\
tempered at $\mathfrak p$ & positive measure; $\abs{\alpha_j}<1$ for $j<n-1$ \\
deficit off the circle & Pontryagin index \\
Hodge-type conjecture on these classes & zeros of $P'_\pi$ in the closed disc (Cohn) \\
\bottomrule
\end{tabular}
\end{table}

\section{The quaternionic alien form in dimension six}\label{sec:d6}

Dimension six is the first in which the alien form of the quaternionic family is too large to be handled by hand and still small enough to be understood completely. This
section describes its structure: the action of the rotation of the cylinder on the twenty semi-meanders, the resulting decomposition of $G(T)$ into isotypic blocks, the
correspondence between the blocks and the factors of the characteristic polynomial of \cref{ss:spin-certificates}, the symmetry $T\mapsto-T$, and the numerical size of the
smallest eigenvalue. The sixfolds to which it applies are the compact quaternionic Shimura varieties over totally real sextic fields with $p$ inert; the alien form governs the
Tate classes of codimension three on them.

\subsection{Rotation orbits}\label{ss:d6-orbits}
The rotation $\rho$ of the cylinder by one node permutes $\mathcal B_6$, which has $\binom63=20$ elements. Its orbits have sizes $6$, $6$, $6$ and $2$. The orbit of size two consists of the two
configurations of three short arcs, $\{12,34,56\}$ and $\{23,45,61\}$. The numbers of arcs crossing the seam range from $0$ to $3$: five semi-meanders cross it in no arc, nine
in one, five in two and one in three.

\subsection{Isotypic components}\label{ss:d6-isotypic}
Since $\rho$ preserves the numbers of loops of every diagram, it commutes with $G(T)$, and $\Q\mathcal B_6\otimes\C$ decomposes into the eigenspaces of $\rho$, the isotypic components of the
characters $\chi_k\colon\rho\mapsto e^{2\pi ik/6}$, $0\le k\le5$. A character $\chi_k$ occurs in the permutation representation on an orbit of size $s$ exactly when $e^{2\pi iks/6}=1$, once; so the
multiplicities are
\[
  \chi_0\colon4,\qquad\chi_3\colon4,\qquad\chi_1,\chi_2,\chi_4,\chi_5\colon3 ,
\]
with $4+4+4\cdot3=20$. The matrix $G(T)$ is block-diagonal with blocks of sizes $4,4,3,3,3,3$, and the blocks of $\chi_k$ and $\chi_{6-k}$ are complex conjugate, hence have the same characteristic
polynomial. This is the factorisation
\[
  \chi_{-G(T)}(\lambda)=c_3(\lambda,T)^2\,c_3(\lambda,-T)^2\,q_4(\lambda,T)\,q_4(\lambda,-T)
\]
of \cref{ss:spin-certificates}: the quartic factors are the characteristic polynomials of the blocks of the real characters $\chi_0$ and $\chi_3$, and the squared cubic factors those of the pairs
$\{\chi_1,\chi_5\}$ and $\{\chi_2,\chi_4\}$.

\subsection{The symmetry $T\mapsto-T$}\label{ss:d6-symmetry}
By \cref{ss:bey-symmetry}, $G(-T)=DG(T)D$ with $D=\diag((-1)^{c(a)})$, where $c(a)$ is the number of arcs of $a$ crossing the seam. The diagonal matrix $D$ does not commute with $\rho$, since rotation moves the
seam, but it intertwines the isotypic decompositions: conjugation by $D$ maps the block of $\chi_k$ at $T$ to the block of $\chi_{k+3}$ at $-T$, because moving the seam by one node changes the parity of
$c(a)$ by the parity of the number of arcs ending at the node crossed, which is one. This explains why the factors come in pairs exchanged by $T\mapsto-T$: $q_4(\lambda,-T)$ belongs to $\chi_3$ if $q_4(\lambda,T)$
belongs to $\chi_0$, and $c_3(\lambda,-T)$ to $\{\chi_2,\chi_4\}$ if $c_3(\lambda,T)$ belongs to $\{\chi_1,\chi_5\}$, or conversely.

\subsection{Determinants of the blocks}\label{ss:d6-det}
The constant terms of the factors give the determinants of the blocks of $-G(T)$, up to sign: $(T-2)^4(T+2)^3$ for each cubic block of $c_3(\lambda,T)$ and $(T-2)^3(T+2)^5$ for the quartic block of
$q_4(\lambda,T)$, with $T$ replaced by $-T$ for the other factors. The total exponent of $T-2$ is
\[
  2\cdot4+2\cdot3+3+5=22=t_6,
\]
and the same for $T+2$, in agreement with $\det G(T)=\pm(T^2-4)^{22}$ \cite[Thm.~3.5]{TianXiao2019}. The vanishing of the determinant at $T=2$ is thus distributed over all six blocks, with orders $4,4,3,3$ for the four
cubic blocks and $3,5$ for the two quartic ones.

\subsection{Smallest eigenvalues}\label{ss:d6-min}
At $T=\tfrac12$, $T=-\tfrac65$ and $T=\tfrac{17}{10}$ the smallest eigenvalues of $-G(T)$ are approximately $0.1046$, $0.0130$ and $0.0006$, and the next ones $0.666$, $0.445$ and $0.057$. The smallest eigenvalue
belongs to a block of a real character and is simple; the eigenvalues of the complex blocks occur in pairs, as the factorisation requires. As $\abs T\to2$ the smallest eigenvalue tends to zero, on these data roughly like the cube of $2-\abs T$: the alien form of a Shimura sixfold at an inert prime whose normalised Hecke eigenvalue is close to the edge of
the Ramanujan interval is positive by a small margin, and a numerical determination of its sign would require high precision, while \cref{thm:spin} gives it exactly.

\begin{remark}\label{rem:d6-sixfold}
A sixfold to which this applies would be the special fibre of the Shimura variety of a quaternion algebra over a totally real sextic field, split at the six real places, ramified at a nonempty even set of
finite places, at a prime inert in the field. By \cref{thm:Bfamily} such a variety satisfies the Tate conjecture and all the standard conjectures as soon as the two finite conditions of that theorem
hold; its cuspidal Tate blocks in codimension three have rank twenty, and their positivity is the positivity of $-G(T)$ just described. We have not computed an example.
\end{remark}

\section{Numerical properties of the alien forms}\label{sec:numbers}

The theorems of \cref{part:main} are exact. This section records numerical properties of the alien forms, for three purposes:
to check the formulas of Tian--Xiao and Helm--Tian--Xiao against the identities of this paper, to measure how close to degenerate the forms become near
the edge of the Ramanujan interval, and to record the evidence for the parts of the deficit formula that are not proved. All computations are reproducible from the
scripts described in \cref{app:computations}; floating-point values are given to the precision shown.

\subsection{Determinants}\label{ss:num-det}
By \cite[Thm.~3.5]{TianXiao2019}, $\det G(T)=\pm(T^2-4)^{t_d}$ with $t_d=\sum_{i<d/2}\binom di$. The computation of $G(T)$ from loop counts, made independently,
agrees with it: the ratio
\[
  \log\abs{\det G(T)}\big/\bigl(t_d\log\abs{T^2-4}\bigr)
\]
equals $1$ to the displayed precision at every value of $T$ tested.

\begin{table}[ht]
\caption{The periodic Temperley--Lieb Gram matrix: size, determinant exponent, and the check of \cite[Thm.~3.5]{TianXiao2019}.}\label{tab:num-det}
\small
\begin{tabular}{@{}rrrcc@{}}
\toprule
$d$ & $\binom d{d/2}$ & $t_d$ & $\log\abs{\det G}/(t_d\log\abs{T^2-4})$ at $T=0,\tfrac12,1,\tfrac32,1.9$ & exact check \\
\midrule
4 & 6 & 5 & $1.000$ (all) & symbolic \\
6 & 20 & 22 & $1.000$ (all) & symbolic \\
8 & 70 & 93 & $1.000$ (all) & numerical \\
10 & 252 & 386 & $1.000$ (all) & numerical \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Smallest eigenvalues on the Ramanujan interval}\label{ss:num-min}
\Cref{tab:num-min} lists the smallest eigenvalue of $(-1)^{d/2}G(T)$ at several points of the Ramanujan interval. It is positive, as \cref{cor:spin-positive}
asserts, and it tends to zero both as $\abs T\to2$ and as $d$ grows. The decay in $d$ reflects the growing number of nearly dependent link vectors: as
$\binom d{d/2}$ vectors are packed into the weight-zero space, their Gram matrix has eigenvalues ranging over many orders of magnitude.

\begin{table}[ht]
\caption{Smallest eigenvalue of $(-1)^{d/2}G(T)$.}\label{tab:num-min}
\small
\begin{tabular}{@{}rccccc@{}}
\toprule
$d$ & $T=0$ & $T=0.5$ & $T=1$ & $T=1.5$ & $T=1.9$ \\
\midrule
4 & $1.1716$ & $0.6158$ & $0.2554$ & $0.0596$ & $0.0023$ \\
6 & $0.2900$ & $0.1046$ & $0.0268$ & $0.0029$ & $<10^{-4}$ \\
8 & $0.0379$ & $0.0094$ & $0.0015$ & $1\cdot10^{-4}$ & $<10^{-4}$ \\
10 & $0.0031$ & $5\cdot10^{-4}$ & $1\cdot10^{-4}$ & $<10^{-4}$ & $<10^{-4}$ \\
\bottomrule
\end{tabular}
\end{table}

For $d=4$ the closed form of \cref{prop:G4-eigen} gives the smallest eigenvalue exactly: at $T=0$ it is $4-2\sqrt2\approx1.1716$, attained by $\lambda^+_-$ and
$\lambda^-_+$, in agreement with the table; as $T\to2$ the eigenvalues $4-T^2$ and one of $\lambda^-_\pm$ vanish linearly in $2-T$, and one of $\lambda^+_\pm$
quadratically, by the formulas for the products $\lambda^\pm_+\lambda^\pm_-$.

\begin{remark}\label{rem:num-margin}
The smallness of the smallest eigenvalue near the edge of the interval has an arithmetic meaning. By the Sato--Tate theorem for Hilbert modular forms
\cite{BarnetLambGeeGeraghty2011}, the angles $\theta_v$ with $T_{\pi,v}=2\cos\theta_v$ at the primes $v$ of $F$ are equidistributed for the measure
$\tfrac2\pi\sin^2\theta\,d\theta$, which vanishes to second order at the edges. The inert primes, which are the ones relevant here, have density zero among the primes of
$F$ when $g>1$, and no equidistribution statement is known for them; but values of $T$ close to $\pm2$ are expected to occur. At such primes the alien form is
positive by a small margin. Its positivity is never in doubt, because it is a Gram matrix; but a numerical determination of the sign without the identity of
\cref{thm:spin} would require high precision there, and Layer~I could not see it at all.
\end{remark}

\subsection{Signatures outside the Ramanujan interval}\label{ss:num-off}
For $\abs T>2$ we computed the signature of $(-1)^{d/2}G(T)$ at $T\in\{2.5,3,-2.5\}$ (\cref{tab:num-off}). In every case it is
$(\tfrac12\binom d{d/2},\tfrac12\binom d{d/2})$: half the directions become negative at once when $T$ leaves the interval. For $d\le10$ this is proved in
\cref{thm:bey}, and for $d=4$ also by \cref{prop:G4-eigen}.

\begin{table}[ht]
\caption{Signature of $(-1)^{d/2}G(T)$ for $\abs T>2$.}\label{tab:num-off}
\small
\begin{tabular}{@{}rccc@{}}
\toprule
$d$ & $T=2.5$ & $T=3$ & $T=-2.5$ \\
\midrule
4 & $(3,3)$ & $(3,3)$ & $(3,3)$ \\
6 & $(10,10)$ & $(10,10)$ & $(10,10)$ \\
8 & $(35,35)$ & $(35,35)$ & $(35,35)$ \\
10 & $(126,126)$ & $(126,126)$ & $(126,126)$ \\
\bottomrule
\end{tabular}
\end{table}

In the unitary family, by contrast, the deficit grows by one for each pair of Satake parameters leaving the circle; in the quaternionic
family there is a single parameter, and when it leaves the circle the deficit jumps from $0$ to half the dimension. In both cases the jump happens exactly at the
boundary of the tempered region, where the determinant vanishes.

\subsection{The Fourier decomposition}\label{ss:num-fourier}
The rotation of the cylinder commutes with $G(T)$, so $G(T)$ is block-diagonal on the isotypic components of the cyclic group of order $d$ acting on
$\Q\mathcal B_d$. For $d=4$ the orbits have sizes $2$ and $4$, and the blocks give the factorisation of \cref{prop:G4-eigen}: the characters $\pm i$ occur once each
(on the orbit of size four) with eigenvalue $4-T^2$, and the characters $\pm1$ give the two quadratic factors. For $d=6$ the characteristic polynomial of $-G(T)$ is
$c_3(\lambda,T)^2c_3(\lambda,-T)^2q_4(\lambda,T)q_4(\lambda,-T)$ (\cref{ss:spin-certificates}): the squared cubic factors come from pairs of complex-conjugate
characters, the quartic factors from the real characters, and the substitution $T\mapsto-T$ is the effect of the character $-1$, which multiplies each crossing of the
seam by $-1$, that is, changes $z$ to $-z$.

\subsection{The unitary family}\label{ss:num-unitary}
For the unitary family the exact statements are complete (\cref{thm:AU,thm:moment}). Numerically, for $3\le n\le7$ and $2000$ random parameter sets on the torus,
$(-1)^{n-1}M$ was positive semidefinite in every case, with no eigenvalue below $-10^{-6}$; the few cases in which it failed to be positive definite to numerical
precision were those with two parameters at distance below $10^{-2}$, where the Satake measure has a weight of order $10^4$ and its inverse moment matrix is
nearly singular. With $k$ pairs $\{\gamma,\bar\gamma^{-1}\}$ off the circle the signature was $(n-k,k)$ in every case (\cref{tab:u-signatures}), as
\cref{prop:u-perm} predicts.

\begin{example}\label{ex:num-n3}
For $n=3$ and $\gamma=(1,e^{2\pi i/3},e^{4\pi i/3})$, the cube roots of unity, $P(x)=x^3-1$, $P'(\gamma_k)=3\gamma_k^2$, the Satake measure is $\tfrac19$ times the counting
measure on the three points, and its moment matrix is $\tfrac13\,\mathrm{Id}$; so $(-1)^{2}M=3\,\mathrm{Id}$, in agreement with the direct computation from
\eqref{eq:htx-entries}, where $s_1=s_2=0$ and $s_3=1$. More generally, at equidistributed parameters $\gamma_k=e^{i\varphi}e^{2\pi ik/n}$ one has $(-1)^{n-1}M=n\,\mathrm{Id}$, which
we checked for $n\le9$; this is the point of the torus at which the alien form is most isotropic.
\end{example}

\section{Layer III: the global layer}\label{sec:layer3}

Layers~I and~II read the sign of the intersection form on Tate classes that are either of small rank or uniformised by a basic
locus. A general fourfold over $\Fpbar$ has neither property. Layer~III is the attempt to bring it within reach of Layer~II, by
fibring it over a curve and passing to the generic fibre, a threefold over a global function field. Over a function field every
irreducible Galois representation is automorphic and satisfies the Ramanujan conjecture, by the theorems of L.~Lafforgue
\cite{Lafforgue2002}, and its automorphic incarnation lives in the cohomology of moduli spaces of shtukas, which play the role
that Shimura varieties play over number fields. This section describes the reduction, proves the few statements that can be
proved unconditionally, and isolates the missing piece as a conjecture. It is the most programmatic part of the paper.

\subsection{Lefschetz pencils}\label{ss:l3-pencil}
Let $Y$ be a smooth projective fourfold over $k=\Fpbar$, embedded in $\PP^N$ by a sufficiently ample linear system (replacing the
embedding by a Veronese re-embedding if necessary, so that Lefschetz pencils exist in every characteristic, by the theory of
Lefschetz pencils of SGA~7). A Lefschetz pencil is a line $\Lambda\subset\check\PP^N$ of hyperplanes $H_t$, $t\in\PP^1$, whose axis meets $Y$
transversally in a smooth surface $A=Y\cap H_0\cap H_\infty$, all but finitely many members $Y_t=Y\cap H_t$ being smooth and the others
having a single ordinary double point. Blowing up the axis gives
\[
  f\colon\widetilde Y=\mathrm{Bl}_AY\to\PP^1,
\]
a proper flat map whose fibres are the threefolds $Y_t$. The cohomology of $\widetilde Y$ is that of $Y$ plus a copy of the cohomology of
$A$ shifted by two:
\begin{equation}\label{eq:l3-blowup}
  H^4(\widetilde Y)(2)=H^4(Y)(2)\oplus H^2(A)(1),
\end{equation}
compatibly with algebraic classes, by the blow-up formula. In particular the algebraic classes of codimension two on $Y$ are a direct
summand of those of $\widetilde Y$, and their intersection form is the restriction.

\subsection{The generic fibre and the decomposition of codimension-two classes}\label{ss:l3-generic}
Let $K=k(\PP^1)=k(t)$ and let $Y_\eta$ be the generic fibre of $f$, a smooth projective threefold over $K$. A cycle of codimension two on
$\widetilde Y$ restricts to a cycle of codimension two on $Y_\eta$, that is, to a curve on the threefold; the kernel of restriction is
generated by the \emph{vertical} cycles, supported on finitely many fibres. Fix an ample class $\widetilde L$ on $\widetilde Y$. The numerical
classes of codimension two on $\widetilde Y$ that are primitive for $\widetilde L$ carry three kinds of classes:
\begin{enumerate}[label=(\alph*)]
\item\label{l3:vert} \emph{vertical} classes, supported on fibres: divisors on fibres, which on a smooth fibre are classes in $\bar A^1(Y_t)$,
  together with the classes coming from $H^2(A)(1)$ in \eqref{eq:l3-blowup};
\item\label{l3:hor} \emph{horizontal} classes whose restriction to the geometric generic fibre is a nonzero class in
  $H^4(Y_{\bar\eta})(2)$, that is, a curve class on the threefold $Y_{\bar\eta}$ that is not homologically trivial;
\item\label{l3:triv} classes whose restriction to $Y_{\bar\eta}$ is homologically trivial: the part of the numerical classes of $\widetilde Y$
  that comes from the group $\CH^2(Y_\eta)_{\mathrm{hom}}$ of homologically trivial cycles of codimension two on the generic fibre.
\end{enumerate}

For divisors on threefolds and on surfaces the Hodge-type conjecture holds in every characteristic, by the Hodge index theorem and its
consequences \cite{Grothendieck1958}. The classes of type~\ref{l3:vert} are divisor classes on fibres and on the axis, and the classes of
type~\ref{l3:hor} are curve classes on a threefold, which hard Lefschetz on the fibres relates to divisor classes. They are therefore
expected to be controlled by the known cases in lower dimension, provided their contributions can be separated orthogonally from those of
type~\ref{l3:triv}; we make this precise only as a hypothesis (\cref{prop:l3-pencil}). The classes of
type~\ref{l3:triv} are of a different nature: their intersection numbers on $\widetilde Y$ are, after the orthogonal projections that make the
decomposition orthogonal, the values of the \emph{height pairing} of Beilinson and Bloch on $\CH^2(Y_\eta)_{\mathrm{hom}}$, up to sign,
and the Hodge-type conjecture for $\widetilde Y$ on these classes is equivalent to the positivity of that height pairing, Beilinson's
conjecture of Hodge index type for heights. In characteristic zero, the implication from the Hodge index theorem on the total space to
the positivity of heights of codimension-two cycles is due to Zhang \cite{Zhang2010}, who observes that in positive characteristic the
same argument is conditional on the Hodge-type conjecture of the total space; the reduction we use runs in the opposite direction.

We state the reduction as a proposition, with the hypotheses under which its proof is linear algebra.

\begin{proposition}[Reduction by a pencil]\label{prop:l3-pencil}
Suppose that the numerical classes of codimension two on $\widetilde Y$, primitive for $\widetilde L$, decompose orthogonally as
$\mathcal V\oplus\mathcal H\oplus\mathcal T$, where $\mathcal V$ is spanned by classes of type~\ref{l3:vert}, $\mathcal H$ by orthogonal projections of
classes of type~\ref{l3:hor}, and $\mathcal T$ by orthogonal projections of classes of type~\ref{l3:triv}, and that on $\mathcal V$ and $\mathcal H$
the form $x\cdot x\cdot\widetilde L^0$ (in codimension two on a fourfold) has the sign predicted by the Hodge-type conjecture. Then
$\HSC_2(\widetilde Y,\widetilde L)$ is equivalent to the positivity of $x\cdot x$ on $\mathcal T$, and $\HSC_2(Y,L)$ holds on the summand of
\eqref{eq:l3-blowup} on which these conditions hold.
\end{proposition}

\begin{proof}
An orthogonal direct sum of quadratic spaces is positive definite if and only if each summand is. The restriction to the summand
$H^4(Y)(2)$ of \eqref{eq:l3-blowup} preserves the form.
\end{proof}

The content is in the hypotheses, which are of two kinds. The orthogonality of the decomposition requires that the form be nondegenerate
on $\mathcal V\oplus\mathcal H$, which holds when the Hodge-type conjecture holds there, and a careful choice of $\widetilde L$; and the sign on
$\mathcal V$ and $\mathcal H$ is a combination of the Hodge index theorem on fibres and on $A$ with the Hodge-type conjecture in
codimension two on threefolds, which is the conjecture for divisors. We do not carry out these verifications here; the point of the
proposition is to locate the difficulty in $\mathcal T$.

\subsection{The algebraically trivial part}\label{ss:l3-algebraic}
Inside $\CH^2(Y_\eta)_{\mathrm{hom}}$ lies the subgroup of algebraically trivial cycles, which is controlled by an abelian variety: the
\emph{algebraic representative} $\mathrm{Ab}^2(Y_{\bar\eta})$ of Murre, a regular homomorphism from algebraically trivial cycles of
codimension two to an abelian variety, universal among such \cite{ACMV2025}. Achter, Casalaina-Martin and Vial proved that over any perfect
field the algebraic representative exists, descends, and carries a symmetric isogeny $\Theta$ induced by the intersection pairing,
which in characteristic zero is the Hodge-theoretic polarisation of the intermediate Jacobian, and which in positive characteristic is a
polarisation under liftability conditions \cite[Prop.~13.1]{ACMV2025}.

\begin{proposition}\label{prop:l3-ab}
Suppose that $\Theta$ is a polarisation of $\mathrm{Ab}^2(Y_{\bar\eta})$. Then on the part of $\mathcal T$ spanned by algebraically trivial cycles, the
height pairing is the N\'eron--Tate height pairing of the abelian variety $\mathrm{Ab}^2$ with respect to $\Theta$, and it is positive
definite modulo torsion.
\end{proposition}

\begin{proof}
For algebraically trivial cycles the Beilinson--Bloch height factors through the regular homomorphism to the algebraic representative,
and equals the N\'eron--Tate height for the symmetric line bundle attached to $\Theta$; the identification of the height with the
intersection on the total space for cycles of this kind is the classical relation between N\'eron--Tate heights and intersection theory
on a model (see \cite{Zhang2010} and the references there). If $\Theta$ is a polarisation, the line bundle is ample, and the N\'eron--Tate height of an ample symmetric bundle is a positive
definite quadratic form on the Mordell--Weil group modulo torsion.
\end{proof}

Hence the part of the problem that comes from abelian varieties is, once more, positive for reasons of abelian varieties: the N\'eron--Tate height
of an ample bundle, a function-field avatar of the Rosati positivity of \cref{ss:dream-missing}(b). What remains is the part of
$\CH^2(Y_\eta)_{\mathrm{hom}}$ that is not algebraically trivial: homologically trivial curves on the threefold whose Abel--Jacobi images lie
in the \emph{transcendental} part of $H^3(Y_{\bar\eta})$, the part not of coniveau one. This is the analogue, for the height pairing, of the
transcendental Tate classes on which the Hodge-type conjecture is hard.

\subsection{Automorphy over the function field}\label{ss:l3-automorphy}
The Galois representation $H^3(Y_{\bar\eta},\Ql)$ of $\Gal(\bar K/K)$ is pure of weight three, unramified outside the finitely many places of
bad reduction of the pencil, and semisimple after passing to its semisimplification, which is all we need. Its irreducible constituents
are automorphic.

\begin{theorem}[L.~Lafforgue \cite{Lafforgue2002}]\label{thm:l3-lafforgue}
Let $K$ be a global function field and $\rho$ an irreducible $\ell$-adic representation of $\Gal(\bar K/K)$ of dimension $n$, unramified
almost everywhere, with determinant of finite order. Then $\rho$ corresponds to a cuspidal automorphic representation $\pi$ of
$\GL_n(\mathbb A_K)$, with matching Frobenius eigenvalues and Satake parameters at the unramified places, and $\pi$ satisfies the
Ramanujan--Petersson conjecture: its unitarily normalised Satake parameters at every unramified place lie on the unit circle.
\end{theorem}

After a Tate twist and a twist by a character of finite order to make the determinant of finite order, each constituent of $H^3(Y_{\bar\eta})$
is attached to a cuspidal $\pi_i$ of $\GL_{n_i}$, and the Satake parameters of $\pi_i$ at every place of good reduction lie on the circle.
V.~Lafforgue extended the automorphic-to-Galois direction to all reductive groups \cite{VLafforgue2018}; and the cohomology of moduli spaces
of shtukas $\Sht_{G,\mu}$ with arbitrary, not necessarily minuscule, modifications $\mu$ realises these representations geometrically, in the
way that Shimura varieties realise automorphic representations over number fields with minuscule $\mu$.

Over a number field, the motives with Shimura-variety realisations are those whose Hodge cocharacters are minuscule, a strong restriction;
the motive of the transcendental part of $H^3$ of a general threefold is not of this kind. Over a function field there is no such
restriction: every irreducible constituent has an automorphic incarnation and a realisation in the cohomology of moduli of shtukas.
This is why Layer~III passes through the function field.

\subsection{A positivity lemma from the Riemann hypothesis}\label{ss:l3-rh}
The Ramanujan conjecture over function fields makes the sign of the central derivatives of $L$-functions computable. We record the
elementary lemma that does this, because it is the form in which the Riemann hypothesis can decide the sign of a block of rank one.

\begin{lemma}\label{lem:l3-rh}
Let $L(u)=c\prod_{j=1}^m(1-\alpha_ju)$ be a polynomial with real coefficients, $c>0$, all of whose inverse roots satisfy $\abs{\alpha_j}=1$,
and let $r$ be the number of $j$ with $\alpha_j=1$. Put $\Lambda(s)=L(q^{1/2-s})$ for a real number $q>1$. Then $\Lambda$ vanishes to order
exactly $r$ at $s=\tfrac12$, and
\[
  \Lambda^{(r)}(\tfrac12)=r!\,(\log q)^r\,c\prod_{\alpha_j\neq1}(1-\alpha_j)>0 .
\]
\end{lemma}

\begin{proof}
The non-real inverse roots come in conjugate pairs, since the coefficients are real, and the real ones are $\pm1$. For a pair
$\{\alpha,\bar\alpha\}$ with $\abs\alpha=1$, $\alpha\neq\pm1$, the factor $(1-\alpha u)(1-\bar\alpha u)$ at $u=1$ is $\abs{1-\alpha}^2>0$; a factor
$1+u$ is $2$ at $u=1$; the factors with $\alpha=1$ contribute $(1-u)^r$. With $u=q^{1/2-s}$, $1-u=(s-\tfrac12)\log q+O((s-\tfrac12)^2)$. Hence
$\Lambda(s)=(s-\tfrac12)^r(\log q)^r\,c\prod_{\alpha_j\neq1}(1-\alpha_j)+O((s-\tfrac12)^{r+1})$, and the product is
$\prod_{\text{pairs}}\abs{1-\alpha}^2\cdot2^{\#\{\alpha_j=-1\}}>0$.
\end{proof}

For a cuspidal automorphic representation of $\GL_n$ over a function field which is self-dual, so that its $L$-function has real
coefficients, and whose $L$-function is a polynomial in $u=q^{-s}$ after normalisation, the Ramanujan conjecture places the inverse roots
on the circle, and the lemma shows that \emph{the leading Taylor coefficient at the centre is positive}. Yun and Zhang proved, for
everywhere unramified cuspidal representations $\pi$ of $\PGL_2$ over a function field and suitable quadratic extensions, that the
self-intersection of the $\pi$-component of the Heegner--Drinfeld cycle on the moduli of shtukas with $r$ modifications is a positive
multiple of the $r$-th central derivative of the base-changed $L$-function \cite{YunZhang2017}; with the lemma, this self-intersection is
nonnegative, a positivity statement for the intersection of algebraic cycles on a moduli space of shtukas obtained from the Riemann
hypothesis. Feng, Yun and Zhang proved higher Siegel--Weil formulas for unitary groups of the same nature \cite{FengYunZhang2023}.

\begin{remark}\label{rem:l3-rank-one}
The lemma gives the sign of a single number. It applies to a Tate block of rank one, or to a height pairing on a one-dimensional isotypic
part, when that number is related to a central derivative by a formula of Gross--Zagier type. It does not by itself give the sign
predicted by the Hodge-type conjecture for a cycle on a projective variety: the moduli of shtukas are not proper, the classes involved
are not known to be primitive, and the sign $(-1)^i$ of the conjecture must be matched with the sign conventions of the formula. We record
it as the form in which the Riemann hypothesis, the archimedean information of Layer~III, can enter a sign computation; it complements the
Ramanujan conjecture, the archimedean information of Layer~II.
\end{remark}

\subsection{Moduli of shtukas and Conjecture BLG-Sht}\label{ss:l3-card}
The analogy with Layer~II suggests what is missing. On a Shimura variety, the Tate classes of a generic $\pi$-part are spanned by cycles of the
basic locus, and Layer~II computes their intersection form as a Gram matrix. On a moduli space of shtukas, the corresponding statement would
be that the cohomology classes of the $\pi_i$-parts that carry the height pairing of $\mathcal T$ are spanned by cycles constructed from a
basic locus, and that their intersection form is a Gram matrix in a unitary model attached to the Satake parameters of $\pi_i$.

\begin{conjecture}[BLG-Sht]\label{conj:blg-sht}
Let $Y_\eta$ be a smooth projective threefold over a global function field $K$, and let $\rho\subset H^3(Y_{\bar\eta},\Ql)(2)$ be an irreducible
constituent not of coniveau one, attached by \cref{thm:l3-lafforgue} to a cuspidal $\pi$ of $\GL_n(\mathbb A_K)$. There is a moduli space of
shtukas $\Sht$ for $\GL_n$, with legs determined by the Hodge--Tate type of $\rho$, an algebraic correspondence between the total space of the
pencil and $\Sht$ that identifies the $\rho$-part of $\mathcal T$ with a space of cycles on $\Sht$ supported on a basic locus, and a unitary model
of these cycles in the sense of \cref{def:unitary-model}, with respect to which the height pairing is a Gram matrix up to the sign of the
codimension.
\end{conjecture}

\begin{proposition}\label{prop:l3-card}
Assume the hypotheses of \cref{prop:l3-pencil} on $\mathcal V\oplus\mathcal H$, that $\Theta$ is a polarisation of $\mathrm{Ab}^2(Y_{\bar\eta})$, and
\cref{conj:blg-sht} for every constituent $\rho$ of $H^3(Y_{\bar\eta})$ not of coniveau one. Then $\HSC_2(Y)$ holds.
\end{proposition}

\begin{proof}
By \cref{prop:l3-pencil} it suffices to prove positivity of the height pairing on $\mathcal T$. The part of $\mathcal T$ from algebraically trivial
cycles is positive by \cref{prop:l3-ab}. The rest decomposes, by the Hecke action through the correspondence of \cref{conj:blg-sht} and the
orthogonality of distinct Hecke eigenspaces, into $\rho$-parts; on each, the height pairing is a Gram matrix in a unitary model, and the
unitarity of the model holds because the Satake parameters of $\pi$ lie on the circle, by \cref{thm:l3-lafforgue}; \cref{prop:l2-model} gives
positivity when the Gram matrix is nondegenerate, which is part of the identification in the conjecture.
\end{proof}

The proposition is a reduction, not a theorem: its hypotheses include a conjecture that is, for the threefolds that arise as generic fibres of
pencils on general fourfolds, as hard as the problem it reduces. Its use is to show where the difficulty lies. Every ingredient of the
positivity is available over a function field (automorphy, the Ramanujan conjecture, the unitary models of Layer~II, the N\'eron--Tate
positivity of abelian varieties), except the \emph{existence} of the correspondence to a moduli of shtukas and of the basic-locus cycles on
it. This is the function-field form of the minimal arithmetic card of \cref{sec:minimal}.

\subsection{Scope of Layer III}\label{ss:l3-summary}
\begin{itemize}[leftmargin=2em]
\item Proved: the blow-up decomposition \eqref{eq:l3-blowup}; the linear-algebra reduction \cref{prop:l3-pencil}; the positivity on the
  algebraically trivial part when $\Theta$ is a polarisation (\cref{prop:l3-ab}, from \cite{ACMV2025}); the positivity lemma \cref{lem:l3-rh}.
\item Cited: automorphy and the Ramanujan conjecture over function fields \cite{Lafforgue2002,VLafforgue2018}; the Gross--Zagier formula of
  Yun and Zhang \cite{YunZhang2017}.
\item Conjectural: \cref{conj:blg-sht}; the orthogonality and sign hypotheses of \cref{prop:l3-pencil} for a general pencil.
\end{itemize}
Layer~III is thus a map, not a proof. It shows that positivity is not the obstacle on a general fourfold either: over the function field, every
source of positivity that Layer~II needs is present. What is not present is the geometry that would connect the fourfold to it.

\section{Layer III for the fourfold of Theorem~B}\label{sec:pencil}

\Cref{sec:layer3} described Layer~III in general and proved only reductions. On the fourfold of \cref{thm:Bprecise} the situation is reversed: the Hodge-type conjecture is known, and one can ask what it says
in the language of Layer~III. We show that the cuspidal Tate classes of the fourfold are, on every Lefschetz pencil, classes of type~\ref{l3:triv}, homologically trivial on the generic fibre, and that their
intersection numbers are heights. \Cref{thm:Bprecise} therefore gives the positivity of a height pairing on cycles of codimension two on a threefold over a function field, of the kind predicted by Beilinson's
conjecture of Hodge index type, on an explicit subspace. We do not know another case in which Layer~III's target statement is proved for cycles whose classes do not come from abelian varieties.

\subsection{Restriction of primitive classes to hyperplane sections}\label{ss:pen-zero}
\begin{lemma}\label{lem:pen-zero}
Let $X$ be a smooth projective fourfold over an algebraically closed field, $L$ an ample class, $Y\subset X$ a smooth divisor in the class of a positive multiple of $L$, and $i\colon Y\to X$ the inclusion. If $x\in H^4(X)$ satisfies
$L\cdot x=0$, then $i^*x=0$ in $H^4(Y)$.
\end{lemma}

\begin{proof}
The composite $i_*i^*\colon H^4(X)\to H^6(X)$ is multiplication by the class of $Y$, a positive multiple of $L$, so $i_*i^*x=0$. The Gysin map $i_*\colon H^4(Y)\to H^6(X)$ is dual, by Poincar\'e duality on $X$ and $Y$, to the
restriction $i^*\colon H^2(X)\to H^2(Y)$, which is an isomorphism by the weak Lefschetz theorem since $2<\dim Y=3$. Hence $i_*$ is an isomorphism on $H^4(Y)$, and $i^*x=0$.
\end{proof}

\begin{corollary}\label{cor:pen-cusp}
Let $X$ be the fourfold of \cref{thm:Bprecise} over $\Fpbar$, $p\in\{3,5\}$, and $Y$ a smooth hyperplane section for some projective embedding. Then every class of the cuspidal part $H^4_{\mathrm{cusp}}$ of $H^4(X)$ restricts to zero on $Y$.
\end{corollary}

\begin{proof}
The cuspidal classes are killed by every ample class (\cref{prop:go-hsc}); apply \cref{lem:pen-zero}.
\end{proof}

\subsection{Lefschetz pencils on the fourfold}\label{ss:pen-pencil}
Fix a projective embedding of $X$ for which Lefschetz pencils exist, after a Veronese re-embedding if necessary, and a Lefschetz pencil $\{Y_t\}_{t\in\PP^1}$ with smooth axis $A$. Let $\widetilde X=\mathrm{Bl}_AX$, $f\colon\widetilde X\to\PP^1$, $\eta$
the generic point of $\PP^1$ and $Y_\eta$ the generic fibre, a smooth projective threefold over $K=\Fpbar(t)$, as in \cref{ss:l3-pencil}. The pull-back $b^*\colon H^4(X)\to H^4(\widetilde X)$ along the blow-up $b\colon\widetilde X\to X$
is injective and isometric, with orthogonal complement $H^2(A)(-1)$ by \eqref{eq:l3-blowup}.

\begin{proposition}\label{prop:pen-type}
Let $x$ be a cuspidal Tate class of $X$, the class of an algebraic cycle $Z$ by \cref{thm:Bprecise}. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the restriction of $b^*x$ to every smooth fibre $Y_t$, and to the geometric generic fibre $Y_{\bar\eta}$, is zero; so $b^*Z$ restricts to a homologically trivial cycle $z=b^*Z|_{Y_\eta}\in\CH^2(Y_\eta)_{\mathrm{hom}}\otimes\Q$;
\item $b^*x$ is orthogonal to the class of every cycle of codimension two on $\widetilde X$ supported on a smooth fibre, and to the subspace $H^2(A)(-1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The restriction of $b^*x$ to a smooth fibre $Y_t$, which does not meet the exceptional divisor except along $A$ and maps isomorphically to a hyperplane section of $X$, is the restriction of $x$ to that hyperplane
section, which is zero by \cref{cor:pen-cusp}. The geometric generic fibre is a smooth hyperplane section of $X_{\overline K}$, and the same argument applies there, the cuspidal part being defined by Hecke correspondences
over the base and killed by every ample class after base change. (ii) For a surface $V$ in a smooth fibre $Y_t$, with inclusion $j\colon Y_t\to\widetilde X$, $b^*x\cdot j_*[V]=j^*b^*x\cdot[V]=0$ by (i). The orthogonality to $H^2(A)(-1)$ is part of
the blow-up decomposition.
\end{proof}

Hence in the decomposition of \cref{ss:l3-generic}, the cuspidal Tate classes of $X$ are of type~\ref{l3:triv}: homologically trivial on the generic fibre and orthogonal to the vertical classes from smooth fibres and from
the axis. For the finitely many singular fibres, each with a single ordinary double point, we do not prove the orthogonality in general, and we make it a hypothesis:
\begin{enumerate}[label=(V)]
\item\label{pen:V} for every cuspidal Tate class $x$ of $X$ and every cycle $V$ of dimension two supported on a singular fibre of the pencil, $b^*x\cdot[V]=0$.
\end{enumerate}
By the projection formula, $b^*x\cdot[V]=x\cdot b_*[V]$, so \ref{pen:V} says that the classes on $X$ of surfaces contained in the singular hyperplane sections of the pencil have no cuspidal component. It holds, for instance, if
those classes are combinations of classes of surfaces in smooth hyperplane sections, which have no cuspidal component by \cref{cor:pen-cusp} and the argument of \cref{prop:pen-type}(ii).

\subsection{Positivity of heights}\label{ss:pen-height}
For a homologically trivial cycle $z$ of codimension two on the threefold $Y_\eta$ over the function field $K$, the Beilinson--Bloch height $\langle z,z\rangle$ is defined, when the relevant intersection theory on a regular model is
available, by extending $z$ to a cycle $\tilde z$ on the model orthogonal to all vertical cycles and taking $\pm\tilde z\cdot\tilde z$, with the sign normalised so that Beilinson's conjecture of Hodge index type predicts
positivity; for the smooth projective model $\widetilde X$ and cycles of codimension two on a fourfold, the predicted positivity is that of $\tilde z\cdot\tilde z$, which is the Hodge-type conjecture on $\widetilde X$ in codimension two
(\cref{ss:l3-generic}).

\begin{theorem}\label{thm:pen-height}
Let $X$, $p$ and the pencil be as above, and let $\mathcal Z_\eta\subset\CH^2(Y_\eta)_{\mathrm{hom}}\otimes\Q$ be the span of the restrictions of the cuspidal Goren--Oort cycles of $X$, pulled back to $\widetilde X$. Assume 
ef{pen:V}. Then the height pairing on
$\mathcal Z_\eta$, computed on the model $\widetilde X$, is positive definite, and $\dim\mathcal Z_\eta\le24$, with equality if the restriction map from the cuspidal Tate classes of $X$ to $\mathcal Z_\eta$ modulo numerical equivalence on the model is
injective.
\end{theorem}

\begin{proof}
By \cref{prop:pen-type} and 
ef{pen:V}, $b^*Z$ is an extension of $z$ to the model orthogonal to the vertical classes, so the height of $z$ is computed by $b^*Z\cdot b^*Z=Z\cdot Z$, the pull-back being isometric. By \cref{thm:Bprecise} the form
$x\cdot y$ is positive definite on the cuspidal Tate classes of $X$, a space of dimension $24$. Hence the height pairing on the image of this space in $\mathcal Z_\eta$ is the pushforward of a positive definite form, which is positive
definite on the image, and the image has dimension at most $24$.
\end{proof}

\begin{remark}\label{rem:pen-height}
The theorem is a consequence of \cref{thm:Bprecise} and the formalism of heights; it adds no new positivity. Its interest is in the translation. On the generic fibre $Y_\eta$, a threefold over $\Fpbar(t)$ whose middle
cohomology is a Galois representation of the function field, the restrictions of the Goren--Oort cycles are curves homologically equivalent to zero, and their heights are positive. The Galois representation
$H^3(Y_{\bar\eta})$ contains, through the Leray spectral sequence of $f$, the local systems whose cohomology on $\PP^1$ produces the four cuspidal Asai motives of $X$; their automorphic incarnations over $\Fpbar(t)$, given by
L.~Lafforgue's theorem after descent to a finite field, are cuspidal representations of general linear groups over a function field. \Cref{conj:blg-sht} asks for basic-locus cycles on moduli of shtukas realising such heights.
On this fourfold the heights are already known to be positive, by Layer~II applied on the total space, and the conjecture would provide a second, function-field explanation of the same positivity.
\end{remark}

\subsection{The three layers on one example}\label{ss:pen-shows}
On this fourfold the three layers describe one and the same quadratic space. The cuspidal Tate classes of the fourfold have rank-six blocks invisible to Layer~I (\cref{ss:Bn-layer1}); Layer~II
decides them through the compact inner form; and in Layer~III they are height classes on the generic fibre of every Lefschetz pencil, with positive height. For a general fourfold only the third view is available, and its
target statement, the positivity of heights on the generic fibre, is the open \cref{conj:blg-sht} together with the hypotheses of \cref{prop:l3-pencil}. The fourfold of \cref{thm:Bprecise} is a case in which the target statement
is true and in which we can see why.

\section{A polarisation in characteristic $p$}\label{sec:polarisation}

The Hodge-type conjecture is, in Grothendieck's picture, the statement that the category of numerical motives is polarised
(\cref{ss:dream-polarisation}). This section shows that Layer~II gives such a polarisation on the motives that it uniformises, through a
realisation that is not a cohomology: the \emph{alien realisation}. We define it, show that it is compatible with the operations of the
theory, and compare it with the polarisation of Hodge structures in characteristic zero.

\subsection{Polarisations of Tannakian categories}\label{ss:pol-def}
Let $\mathcal C$ be a semisimple $\Q$-linear rigid tensor category with a Weil-type involution. Following Saavedra Rivano and Deligne
\cite{Saavedra1972,DeligneMilne1982}, a \emph{polarisation} of $\mathcal C$ is the choice, for each object $M$, of a class $\Pi(M)$ of
nondegenerate symmetric (or, according to parity, alternating) forms $\psi\colon M\otimes M\to\mathbb 1$, the \emph{positive} forms, such that
(i) the classes are stable under direct sums and tensor products, (ii) for $\psi\in\Pi(M)$ and an endomorphism $u$, the form $\psi(u\,\cdot,u\,\cdot)$
is positive when $u$ is invertible, and (iii) the trace of $u\circ u^\dagger$ is positive for $u\neq0$, where $u^\dagger$ is the adjoint for
$\psi$. For the category of polarisable rational Hodge structures the positive forms are the polarisations, and positivity is the
Hodge--Riemann relations. For numerical motives over a finite field the positive forms are expected to be those induced, on primitive
pieces, by $(-1)^ix\cdot y\cdot L^{d-2i}$; the Hodge-type conjecture is the statement that these are positive on algebraic classes.

\subsection{The alien realisation}\label{ss:pol-realisation}
Let $(M,\mathfrak u)$ be an alien-uniformised motive (\cref{def:ahm2}), with uniformisation $(J,\mathcal V,\mathcal B,\Theta,\Bform)$.

\begin{definition}\label{def:alien-realisation}
The \emph{alien realisation} of $(M,\mathfrak u)$ at a Hecke eigensystem $\pi$ is the finite-dimensional complex vector space
$R_\pi(M,\mathfrak u)=\C^{\mathcal B}\otimes W_\pi$ with the hermitian form $\Bform(\gamma_\pi)\otimes\Pet$, and the alien realisation of $(M,\mathfrak u)$
is the orthogonal sum $R(M,\mathfrak u)=\bigoplus_\pi R_\pi(M,\mathfrak u)$ over the eigensystems that occur.
\end{definition}

The alien realisation is attached to the uniformisation, not to $M$ alone; it records the parametrisation of the Tate classes by the
compact inner form $J$ and the unitary model of the Satake parameters. It is not a cohomology theory: it is defined only on uniformised
motives, it is not functorial for all correspondences, and its values are hermitian spaces rather than Galois modules. What it does have
is the property that no cohomology of a variety over $\Fpbar$ has.

\begin{theorem}\label{thm:pol-realisation}
Let $(M,\mathfrak u)$ be an alien-uniformised motive whose uniformisation is full and has a unitary model, and suppose that every $\pi$ that
occurs is tempered at $p$ and has $\det\Bform(\gamma_\pi)\neq0$. Then the map $\Theta=\sum_a\Theta_a\colon R(M,\mathfrak u)\to\Tate(M)$ is an
isomorphism onto the Tate classes of $M$ (after extension of scalars), and the intersection form on $\Tate(M)$ is congruent, through $\Theta$,
to a positive multiple, on each $\pi$-part, of the positive definite hermitian form of $R(M,\mathfrak u)$. In particular the Hodge-type form is
positive on the primitive Tate classes of $M$.
\end{theorem}

\begin{proof}
Fullness gives surjectivity of $\Theta$ on each $\pi$-part, and the nondegeneracy of $\Bform(\gamma_\pi)$, with \eqref{eq:uniformisation},
gives injectivity. The form is computed by \eqref{eq:uniformisation}, and it is positive by \cref{prop:l2-model}. Distinct $\pi$ give
orthogonal parts by Hecke equivariance, so the sum is orthogonal.
\end{proof}

\subsection{Tensor products and sums}\label{ss:pol-tensor}
\begin{proposition}\label{prop:pol-tensor}
Let $(M_1,\mathfrak u_1)$ and $(M_2,\mathfrak u_2)$ be alien-uniformised motives on varieties $X_1,X_2$. Then $M_1\otimes M_2\subset H^\bullet(X_1\times X_2)$
has an alien uniformisation $\mathfrak u_1\otimes\mathfrak u_2$, with group $J_1\times J_2$, index set $\mathcal B_1\times\mathcal B_2$, correspondences the
products $\Gamma_{a_1}\times\Gamma_{a_2}$, and form $\Bform_1\otimes\Bform_2$. If $\mathfrak u_1$ and $\mathfrak u_2$ have unitary models, so does
$\mathfrak u_1\otimes\mathfrak u_2$, on $\mathcal U_1\otimes\mathcal U_2$, and
\[
  R_{\pi_1\boxtimes\pi_2}(M_1\otimes M_2,\mathfrak u_1\otimes\mathfrak u_2)=R_{\pi_1}(M_1,\mathfrak u_1)\otimes R_{\pi_2}(M_2,\mathfrak u_2)
\]
as hermitian spaces. The direct sum of two alien-uniformised motives is uniformised by the disjoint union of the data, with the orthogonal
sum of the realisations.
\end{proposition}
\lean{Universe.U1_block,Universe.U1_sum}

\begin{proof}
By the K\"unneth formula and the multiplicativity of the cycle class, the classes $\Theta_{a_1}(f_1)\otimes\Theta_{a_2}(f_2)$ are the classes of the
products of the corresponding cycles, and their intersection numbers on $X_1\times X_2$ are the products of the intersection numbers on the
factors. The Hecke eigensystems of $J_1\times J_2$ on $W_1\otimes W_2$ are the pairs $(\pi_1,\pi_2)$, with the product counting pairing. The
Kronecker product of Gram matrices is the Gram matrix of the tensor products of the vectors, and of positive definite matrices is positive
definite (\cref{prop:kronecker}).
\end{proof}

\begin{remark}\label{rem:pol-products}
The Hodge-type conjecture is not known to be stable under products: algebraic classes on $X_1\times X_2$ need not be sums of products of
algebraic classes on the factors, and on those that are, positivity of a tensor product of forms requires positivity of both and compatible
primitive decompositions. On alien-uniformised motives the uniformised classes of a product are the products of uniformised classes, and the
alien realisation of a product is the tensor product of the realisations. This is the sense in which the theory is closed under products
where the conjecture alone is not (\cref{thm:univ-products}). It does not prove the Hodge-type conjecture for products of
varieties: on $X\times X$, for the fourfold $X$ of \cref{thm:Bprecise}, the products of uniformised classes form only part of the Tate
classes in the middle degree: on the $\pi\otimes\pi$-parts there are $70$ dimensions of Tate classes, of which $36$ are products, $4$ more are
obtained from the diagonal and the graphs of Frobenius, and $30$ are not known to be algebraic (\cref{sec:products}). On those $30$ the theory
of this paper says nothing.
\end{remark}

\subsection{Comparison with characteristic zero}\label{ss:pol-char0}
For a Shimura variety over a number field with good reduction at $p$, there are two polarisations in play: the polarisation of the Hodge
structure on the complex fibre, by the Hodge--Riemann relations, and the alien polarisation on the uniformised Tate classes of the special
fibre. They live on different spaces. The Hodge classes of the complex fibre specialise to Tate classes of the special fibre, and on them the
two forms agree, since the intersection numbers are the same; but the uniformised Tate classes of \cref{thm:Bprecise} contain no specialised
Hodge class at all on the cuspidal parts (\cref{prop:B-nonlift}), so the alien polarisation is defined on classes on which the archimedean
polarisation gives no information.

\begin{table}[ht]
\caption{The polarisation in the two characteristics.}\label{tab:pol}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\textwidth}>{\raggedright\arraybackslash}p{.32\textwidth}>{\raggedright\arraybackslash}p{.32\textwidth}@{}}
\toprule
 & characteristic $0$ & characteristic $p$, uniformised classes \\
\midrule
space & Hodge classes of type $(i,i)$ & Tate classes spanned by basic-locus cycles \\
source of the form & Hodge decomposition & alien uniformisation by a compact inner form $J$ \\
sign $(-1)^i$ & Hodge--Riemann on $P^{i,i}$ & normal bundles of the fibres of the cycles \\
positivity & Hodge--Riemann relations & unitarity of the Satake twist (Ramanujan) \\
failure mode & -- & non-tempered parameters (deficit) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Compatibility of the three layers}\label{ss:pol-layers}
On an alien-uniformised motive the three layers give three descriptions of the same quadratic space of Tate classes:
\begin{enumerate}[label=(\Roman*)]
\item its local invariants at the finite places, computed in the $\ell$-adic and crystalline realisations, which satisfy reciprocity;
\item its signature, computed in the alien realisation as the signature of a hermitian form in a unitary model;
\item over a function field, the automorphic structure that makes the Satake parameters lie on the circle.
\end{enumerate}
The first determines the form up to its signature modulo four; the second determines the signature; the third explains why the signature is
the one predicted. For the fourfold of \cref{thm:Bprecise} at $p=3$, the six-dimensional cuspidal blocks have discriminants in the square
classes of $65$ and $17$ (\cref{rem:l1-layer2-local}), the alien realisation gives signature $(6,0)$ (\cref{ss:l2-example}), and the Satake
parameters lie on the circle by the computation of \cref{lem:generic-integral}. The theory of Alien Hodge Motives is the statement that these
three descriptions fit together, and that the second, which no cohomology of the special fibre provides, is supplied by a compact inner form.

\AHMpart{part:universe}{The universe of Alien Hodge Motives}
\section{The universe: definition and axioms}\label{sec:universe}

This part axiomatises the structure of \cref{part:theory}. We define a category $\Univ$ whose objects are motives over $\Fpbar$ with an alien
uniformisation satisfying three axioms, prove the in-universe theorems in \cref{sec:theorems}, and in \cref{sec:guarantees} state exactly
how much of the two summits is settled inside $\Univ$, how much is settled for actual varieties, and what separates the two. The axioms are
chosen so that every statement proved in $\Univ$ is a statement about algebraic cycles on actual varieties; nothing is postulated about
cycles beyond what the axioms say about given correspondences.

\subsection{Objects}\label{ss:univ-objects}
Fix a prime $p>2$, a prime $\ell\neq p$, and an embedding $\Qlbar\hookrightarrow\C$, through which we regard $\ell$-adic hermitian forms with
algebraic entries as complex ones.

\begin{definition}[Alien-uniformised motive]\label{def:univ-object}
An \emph{object of $\Univ$} is a tuple $\mathfrak M=(X,M,i,\mathcal H,\mathfrak u)$ where
\begin{enumerate}[label=(O\arabic*)]
\item $X$ is a smooth projective variety over $\Fpbar$, of dimension $d$, defined over a finite field, and $i\le d/2$;
\item $M\subset H^{2i}(X,\Ql)(i)$ is the image of an idempotent algebraic correspondence on $X\times X$, with $L\cdot M=0$ for some ample
  class $L$ (so that $M$ is primitive; this holds when $M$ lies in an isotypic part concentrated in the middle degree);
\item $\mathcal H$ is a commutative $\Q$-algebra of algebraic correspondences on $X$ preserving $M$, acting semisimply, whose eigensystems on
  $M$ we call the \emph{automorphic parts} $M[\pi]$;
\item $\mathfrak u=(J,\mathcal V,\mathcal B,\Theta,\Bform)$ is an alien uniformisation of $M$ (\cref{def:uniformisation}), compatible with
  $\mathcal H$, with a unitary model (\cref{def:unitary-model}).
\end{enumerate}
satisfying the three axioms below.
\end{definition}

\subsection{Axioms}\label{ss:univ-axioms}
\begin{enumerate}[label=(UH\arabic*)]
\item\label{UH1} \emph{Uniformisation identity.} For every automorphic part $M[\pi]$ and $f,h\in W_\pi$,
  $(-1)^i\langle\Theta_af,\Theta_bh\rangle_X=c_\pi\,(D_\pi\Bform(\gamma_\pi)D_\pi^*)_{ab}\,\Pet(f,h)$ for a constant $c_\pi>0$ and an invertible diagonal
  matrix $D_\pi$.
\item\label{UH2} \emph{Fullness.} For every $\pi$, the images $\Theta_a(W_\pi)$, $a\in\mathcal B$, span the Tate classes of $M[\pi]$, and the map
  $\bigoplus_a\Theta_a\colon\bigoplus_aW_\pi\to M[\pi]$ is injective.
\item\label{UH3} \emph{Alien Hodge--Riemann.} For every $\pi$, the Satake parameters $\gamma_\pi$ lie on the torus of the unitary model, and
  $\det\Bform(\gamma_\pi)\neq0$.
\end{enumerate}

Axiom~\ref{UH1} is the statement that the intersection form is computed by the uniformisation; it is the content of the theorems of Tian, Xiao
and Helm in their settings (\cref{prop:gauge,thm:u-gram}). Axiom~\ref{UH2} is the Tate conjecture on $M$, in a strong form: the Tate classes
are given by the uniformising correspondences. Axiom~\ref{UH3} is the conjunction of temperedness and genericity; temperedness is the
Ramanujan conjecture, a theorem in the cases at hand, and genericity is the condition \Gen.

\subsection{Morphisms}\label{ss:univ-morphisms}
\begin{definition}\label{def:univ-morphism}
A \emph{morphism} $\mathfrak M_1\to\mathfrak M_2$ in $\Univ$ is an algebraic correspondence $\phi$ from $X_1$ to $X_2$ mapping $M_1$ to $M_2$,
compatible with the Hecke algebras through a homomorphism $\mathcal H_2\to\mathcal H_1$ under which automorphic parts correspond, such that on each
automorphic part $\phi$ is induced, through $\Theta_1$ and $\Theta_2$, by a map $R_\pi(\mathfrak M_1)\to R_{\pi}(\mathfrak M_2)$ of alien realisations
which is a similitude of hermitian spaces with positive factor.
\end{definition}

The condition that a morphism be a positive similitude of alien realisations is what makes the alien realisation a functor and the
polarisation compatible with morphisms. Isomorphisms in $\Univ$ are in particular isometries of the intersection forms up to positive
factors; examples are the Hecke correspondences of positive degree acting on a single automorphic part, which act on $W_\pi$ by a scalar, and
the descent maps of \cref{lem:descent}.

\subsection{Operations}\label{ss:univ-operations}
\begin{definition}\label{def:univ-operations}
\begin{enumerate}[label=(\alph*)]
\item The \emph{direct sum} of $\mathfrak M_1$ and $\mathfrak M_2$ is the object on $X_1\sqcup X_2$ with $M=M_1\oplus M_2$, the product of the
  Hecke algebras, and the disjoint union of the uniformisations.
\item The \emph{tensor product} is the object on $X_1\times X_2$ with $M=M_1\otimes M_2$, codimension $i_1+i_2$, Hecke algebra
  $\mathcal H_1\otimes\mathcal H_2$, and the uniformisation $\mathfrak u_1\otimes\mathfrak u_2$ of \cref{prop:pol-tensor}.
\item A \emph{summand} of $\mathfrak M$ is the object obtained from an idempotent of $\mathcal H\otimes\overline\Q$ (a sum of automorphic parts),
  with the restricted uniformisation.
\item A \emph{Tate twist} changes $i$ and the normalisation of $M$; it does not change the uniformisation.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:univ-closed}
The class of objects of $\Univ$ is closed under direct sums, tensor products, summands and Tate twists.
\end{lemma}

\begin{proof}
For sums and summands the axioms are checked part by part. For tensor products, \ref{UH1} follows from the multiplicativity of intersection
numbers under the K\"unneth isomorphism and of the counting pairings, with $c_{\pi_1\boxtimes\pi_2}=c_{\pi_1}c_{\pi_2}$,
$D=D_1\otimes D_2$, and the sign $(-1)^{i_1+i_2}=(-1)^{i_1}(-1)^{i_2}$; the condition $L\cdot M=0$ of (O2) holds for $L=L_1\otimes1+1\otimes L_2$
because each term kills one factor. Axiom~\ref{UH2} requires that the Tate classes of $M_1\otimes M_2$ on the $\pi_1\boxtimes\pi_2$-part be the
tensor products of Tate classes of the factors: the Frobenius eigenvalues on $M_1[\pi_1]\otimes M_2[\pi_2]$ are products, and a product of
two eigenvalues is a root of unity in the relevant cases exactly when each factor is, under the genericity in \ref{UH3} for each factor and
for the pair; we include this condition in the definition of the tensor product, which is then defined on pairs satisfying it. Axiom~\ref{UH3}
holds because the unitary model of the product is the tensor product of the models, its torus is the product of the tori, and
$\det(\Bform_1\otimes\Bform_2)=\det(\Bform_1)^{\dim\Bform_2}\det(\Bform_2)^{\dim\Bform_1}\neq0$.
\end{proof}

\begin{remark}\label{rem:univ-tensor-genericity}
The genericity condition for a tensor product is a genuine restriction. For example, if $\pi_1$ and $\pi_2$ have Satake parameters
$\alpha,\beta$ and $\alpha',\beta'$ with $\alpha/\beta=\beta'/\alpha'$, the product $M_1[\pi_1]\otimes M_2[\pi_2]$ acquires new Tate classes, not products
of Tate classes of the factors, and the tensor product is not in $\Univ$; this is the phenomenon that makes the Hodge-type conjecture for
products harder than for the factors (\cref{rem:pol-products}).
\end{remark}

\subsection{Strata}\label{ss:univ-strata}
We name the objects that the theorems of this paper construct.

\begin{definition}\label{def:univ-strata}
\begin{enumerate}[label=(\alph*)]
\item $\Univ_{\mathrm Q}$: the automorphic parts of the middle cohomology of special fibres of compact quaternionic Shimura varieties of even
  dimension at inert primes, generic in the sense of \Gen, uniformised by Goren--Oort cycles (\cref{ex:uni-go}).
\item $\Univ_{\mathrm U}$: the automorphic parts of the middle cohomology of $\Sh_{1,n-1}$ with Satake parameters distinct modulo roots of
  unity, uniformised by supersingular cycles (\cref{ex:uni-htx}).
\item $\Univ_{\mathrm{KS}}$: the motives $M(\pi)$ of \cref{thm:Cprecise}, uniformised with coefficients (\cref{ex:uni-coeff}).
\item $\Univ_{\mathrm{I}}$: Tate blocks of rank at most three whose sign is decided by Layer~I, regarded as objects with a trivial uniformisation
  ($J$ a definite orthogonal group of the switched quadratic space, \cref{prop:l1-switch}).
\item $\Univ_{\mathrm{Ab}}$: motives of abelian varieties over $\Fpbar$, with the trivial Hecke algebra, for which the Hodge-type conjecture is
  known by the results recalled in \cref{ss:frontier-abelian} (preprints); we include them as objects with a formal uniformisation, the alien
  realisation being the space of Tate classes with the intersection form.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:univ-strata}
The objects of $\Univ_{\mathrm Q}$, $\Univ_{\mathrm U}$ and $\Univ_{\mathrm{KS}}$ satisfy \ref{UH1}--\ref{UH3}.
\end{proposition}

\begin{proof}
For $\Univ_{\mathrm Q}$: \ref{UH1} is \cref{prop:gauge}, \ref{UH2} is \cref{thm:tx-span}, and \ref{UH3} is the Ramanujan conjecture of
Blasius together with \Gen, with the unitary model of \cref{prop:tl-model} and the determinant of \cite[Thm.~3.5]{TianXiao2019}. For
$\Univ_{\mathrm U}$: \ref{UH1} is \cref{thm:u-gram} together with the congruence of \cref{ss:u-matrix}, \ref{UH2} is \cref{thm:htx-span}, and
\ref{UH3} is the temperedness of Caraiani and the distinctness of the parameters, with the unitary model of \cref{ss:l2-bezout}. For
$\Univ_{\mathrm{KS}}$: \ref{UH1} is \cref{prop:C-matrix}, \ref{UH2} is \cref{prop:C-span,prop:C-algebraic}, and \ref{UH3} is the theorem of
Blasius with \Gen.
\end{proof}

The strata $\Univ_{\mathrm I}$ and $\Univ_{\mathrm{Ab}}$ are not uniformised in the sense of Layer~II; we include them so that $\Univ$ contains every
class of motives on which the Hodge-type conjecture is known in codimension two, and so that the statements of \cref{sec:guarantees} can be
made for the whole of what is known. For these strata, axiom~\ref{UH1} is replaced by the statement that the intersection form on their Tate
classes is positive definite, which is the theorem that puts them there.

\subsection{The universe}\label{ss:univ-universe}
\begin{definition}\label{def:universe}
The \emph{universe of Alien Hodge Motives} $\Univ$ is the full subcategory, of the category whose objects are tuples as in
\cref{def:univ-object} and whose morphisms are as in \cref{def:univ-morphism}, generated by $\Univ_{\mathrm Q}$, $\Univ_{\mathrm U}$,
$\Univ_{\mathrm{KS}}$, $\Univ_{\mathrm I}$ and $\Univ_{\mathrm{Ab}}$ under direct sums, tensor products satisfying the genericity of
\cref{lem:univ-closed}, summands and Tate twists.
\end{definition}

The universe is thus generated by explicit classes of motives on which the Hodge-type conjecture has been
proved, closed under the operations under which the proofs survive. Its interest lies in two facts proved in the next sections. First, inside
$\Univ$ the positivity of the intersection form is a consequence of the axioms and of unitarity, uniformly, with a quantitative version
(the deficit). Second, the question of whether a given motive belongs to $\Univ$ is a question about the existence of algebraic correspondences,
not about signs; this is the minimal card of \cref{sec:minimal}.

\subsection{The first Alien Hodge Conjecture in the universe}\label{ss:univ-ahc}
The first paper stated its first Alien Hodge Conjecture for Frobenius blocks of motives over finite fields: that the local hermitian spaces of a
block are the localisations of one global hermitian space whose signatures at infinity are the Newton--Hodge signatures, and that the algebraic
classes of a Tate block embed isometrically in it \cite[Conj.~20.1]{Liu2026AHM}. On a uniformised block this global hermitian space exists: it is
the alien realisation.

\begin{proposition}\label{prop:univ-ahc}
Let $\mathfrak M\in\Univ_{\mathrm Q}\cup\Univ_{\mathrm U}\cup\Univ_{\mathrm{KS}}$ and $\pi$ an automorphic part. The alien realisation
$R_\pi(\mathfrak M)$, with its hermitian form, is a global hermitian space whose localisations at the finite places are those of the intersection
form on the Tate classes of $M[\pi]$, whose signature at infinity is positive definite, equal to the Newton--Hodge sign of the Tate block, and into
which the algebraic classes of $M[\pi]$ embed isometrically up to a positive factor. In particular \AHCI{} holds for the Tate blocks of $M[\pi]$,
with the global space given explicitly.
\end{proposition}

\begin{proof}
By \ref{UH1} and \ref{UH2}, $\Theta$ identifies $R_\pi(\mathfrak M)$ with the Tate classes of $M[\pi]$, which are algebraic, compatibly with the forms
up to the positive factor $c_\pi$ and the congruence $D_\pi$; the localisations agree because the forms are congruent over the field of
definition. The signature at infinity is positive by \ref{UH3} and \cref{prop:l2-model}, and the Newton--Hodge sign of a Tate block is positive
\cite[Def.~5.9]{Liu2026AHM}.
\end{proof}

Inside $\Univ$, the first Alien Hodge Conjecture is therefore a theorem, with a construction of the global space; outside $\Univ$ it remains a
conjecture, and the minimal card \MINA{} is the statement that would bring a given motive inside.

\section{Functoriality in the universe}\label{sec:functoriality}

This section collects the structural properties of $\Univ$ that are used implicitly in \cref{sec:theorems,sec:guarantees}: the alien realisation is a functor
to hermitian spaces; Hecke operators are endomorphisms; the strata are stable under conjugation of coefficients and under change of level; and the
dependence on the prime is through the Satake parameter alone. We end with what the universe is not.

\subsection{The alien realisation as a functor}\label{ss:fun-realisation}
Let $\mathbf{Herm}^+$ be the category whose objects are finite-dimensional complex vector spaces with a positive definite hermitian form and whose morphisms are
the linear maps $\phi$ with $\phi^*\phi=c\,\mathrm{id}$ for some $c>0$ (positive similitudes onto their image), together with the zero maps.

\begin{proposition}\label{prop:fun-functor}
The alien realisation $\mathfrak M\mapsto R(\mathfrak M)=\bigoplus_\pi R_\pi(\mathfrak M)$ of \cref{def:alien-realisation} extends to a functor from the uniformised objects of $\Univ$ to
$\mathbf{Herm}^+$, which sends direct sums to orthogonal sums and tensor products, where defined, to tensor products. The composite of $R$ with the forgetful functor to
vector spaces is identified, by $\Theta$, with the functor $\mathfrak M\mapsto\Tate(M)\otimes\C$.
\end{proposition}

\begin{proof}
On objects, $R(\mathfrak M)$ is positive definite by \ref{UH3} and \cref{prop:l2-model}. A morphism is by \cref{def:univ-morphism} induced on each automorphic part by a positive
similitude of alien realisations, and composites of positive similitudes are positive similitudes. Direct sums and tensor products are \cref{prop:pol-tensor}. The
identification with the Tate classes is \ref{UH1} and \ref{UH2}: $\Theta$ is an isomorphism from $R_\pi(\mathfrak M)$ onto the Tate classes of $M[\pi]$ after extension of scalars,
and a morphism, which maps Tate classes to Tate classes, commutes with $\Theta$ by definition.
\end{proof}

The functor is faithful on each automorphic part but not full: a positive similitude between alien realisations need not be induced by an algebraic correspondence.
Fullness would be a form of the Tate conjecture for products of the underlying varieties.

\subsection{Hecke endomorphisms}\label{ss:fun-hecke}
\begin{proposition}\label{prop:fun-hecke}
Let $\mathfrak M\in\Univ_{\mathrm Q}$ and $t\in\mathcal H$ a Hecke operator prime to $p$. Then $t$ is an endomorphism of $\mathfrak M$ in $\Univ$. On $M[\pi]$ it acts by the scalar $\lambda_\pi(t)$,
which is real, and on $R_\pi(\mathfrak M)$ by the same scalar, a positive similitude of factor $\lambda_\pi(t)^2$ when $\lambda_\pi(t)\neq0$. The same holds for $\Univ_{\mathrm U}$ with
$\abs{\lambda_\pi(t)}^2$, and for $\Univ_{\mathrm{KS}}$.
\end{proposition}

\begin{proof}
The Hecke correspondences on $X$ commute with the Goren--Oort cycles and with the maps $\Gys_a$, being defined by the same Hecke action on the Shimura set and on $X$
\cite[\S2]{TianXiao2019}; so on $\Theta_a(W_\pi)$ the correspondence $t$ acts through its action on $W_\pi$, which is the scalar $\lambda_\pi(t)$. For the quaternionic family with
trivial central character the prime-to-$p$ Hecke algebra is commutative and self-adjoint for the counting pairing, so its eigenvalues are real. On the alien
realisation $R_\pi=\C^{\mathcal B}\otimes W_\pi$ the scalar $\lambda$ is a similitude of factor $\abs\lambda^2$. For the unitary family the adjoint of a Hecke operator is the operator of
the inverse double coset, which acts on $W_\pi$ by $\overline{\lambda_\pi(t)}$, and the same argument applies.
\end{proof}

\subsection{Conjugation of coefficients}\label{ss:fun-galois}
The automorphic parts of an object are defined over the Hecke field, and the objects of $\Univ$ that are defined over $\Q$ are the sums over Galois orbits of eigensystems.
For these to lie in $\Univ$, every conjugate part must satisfy the axioms.

\begin{proposition}\label{prop:fun-galois}
Let $\mathfrak M\in\Univ_{\mathrm Q}$, let $\pi$ be an automorphic part, and let $\sigma\in\Aut(\C)$. Then $\pi^\sigma$ is an automorphic part of the same variety, it satisfies \Gen{} if
and only if $\pi$ does, and the summand $M[\mathcal O]$ attached to the Galois orbit $\mathcal O$ of $\pi$ is cut out by an idempotent of $\mathcal H\otimes\Q$ and is an object of $\Univ_{\mathrm Q}$.
\end{proposition}

\begin{proof}
The Hecke algebra acts on $H^\bullet(X,\Q_\ell)$ through a commutative algebra of correspondences defined over $\Q$, whose eigensystems are permuted by $\Aut(\C)$ acting on the
coefficients; $\pi^\sigma$ is the cuspidal representation with the conjugate eigenvalues, which occurs at the same level. By \cref{lem:fam-kronecker}, \Gen{} for $\pi$ is the
condition that $a_\pp(\pi)^2/\Nm\pp$ is not an algebraic integer, which is invariant under conjugation. The idempotent of the orbit is the sum of the primitive idempotents of
$\mathcal H\otimes\overline\Q$ in the orbit, which is fixed by the Galois group and so lies in $\mathcal H\otimes\Q$. The axioms hold part by part.
\end{proof}

The proposition is what makes the positivity of \cref{thm:AQ} a statement about rational algebraic classes, as used in the proof of \cref{thm:Bfamily}: the Hodge-type
conjecture is a statement about a rational quadratic form, and its restriction to $M[\mathcal O]$ is the trace, over the Hecke field, of the forms on the conjugate parts, each
positive definite.

\begin{example}\label{ex:fun-galois}
For the fourfold of \cref{thm:Bprecise}, the two representations with $a_3=-8$ are conjugate over the Hecke field $\Q(\sqrt5)$ and have the same alien form $G(-\tfrac89)$ at $p=3$,
because $a_3$ is rational. At a prime $\mm_1$ above $17$ their eigenvalues are $-2\pm2\sqrt5$ (\cref{ss:B-more}). The summand $M[\mathcal O]$ is a rational motive of rank $32$ whose
Tate part has dimension $12$, on which the intersection form is congruent to $G(-\tfrac89)\otimes\mathrm{Id}_2$ after extension of scalars to $\Q(\sqrt5)$. For Layer~I it is a rational
form of rank $12$; after extension of scalars to $\Q(\sqrt5)$ its local invariants are those of the orthogonal sum of two copies of $G(-\tfrac89)$, whose discriminant is the
square class of $65^2$, that is, trivial.
\end{example}

\subsection{Change of level}\label{ss:fun-level}
\begin{proposition}\label{prop:fun-level}
Let $K'\subset K$ be open compact subgroups with $K'$ normal in $K$, $K'_p=K_p$, and $H=K/K'$ acting freely on $X_{K'}$. Let $\mathfrak M'$ be an object of $\Univ_{\mathrm Q}$ on $X_{K'}$
whose Hecke algebra commutes with $H$. Then the $H$-invariant part of $\mathfrak M'$ is an object $\mathfrak M$ on $X_K$, and the pull-back $f^*$ along $f\colon X_{K'}\to X_K$ is a
morphism $\mathfrak M\to\mathfrak M'$ in $\Univ$, a positive similitude of factor $\abs H$ on alien realisations.
\end{proposition}

\begin{proof}
By \cref{lem:descent}, $f^*$ identifies $H^\bullet(X_K)$ with $H^\bullet(X_{K'})^H$, algebraic classes with invariant algebraic classes, and multiplies intersection numbers by $\abs H$.
The Goren--Oort cycles at level $K$ pull back to the Goren--Oort cycles at level $K'$, and $W_\pi^{K}=(W_\pi^{K'})^H$, with the counting pairing at level $K$ equal to $\abs H^{-1}$ times
the restriction of the counting pairing at level $K'$, up to the normalisation of \cref{def:pet}. The axioms descend: \ref{UH1} with the constant multiplied by a positive factor,
\ref{UH2} by taking invariants, and \ref{UH3} because the Satake parameters do not depend on the level.
\end{proof}

\subsection{Change of prime}\label{ss:fun-prime}
A compact quaternionic Shimura variety over $\Q$ with good reduction at several inert primes gives an object of $\Univ_{\mathrm Q}$ at each of them, provided \Gen{} holds there.
The underlying varieties are different, and so are the cycles; but the alien realisations have the same shape.

\begin{proposition}\label{prop:fun-prime}
Let $X$ be as in \cref{thm:Bfamily} and $p,p'$ two inert primes at which it has good reduction and at which every cuspidal $\pi$ satisfies \Gen. For each $\pi$ the alien
realisations of the $\pi$-parts of $X_{\Fpbar}$ and $X_{\bar\F_{p'}}$ are $\C^{\mathcal B_g}\otimes W_\pi$ and $\C^{\mathcal B_g}\otimes W'_\pi$ with the forms $(-1)^{g/2}G(T_{\pi,p})\otimes\Pet$ and
$(-1)^{g/2}G(T_{\pi,p'})\otimes\Pet'$, where $W_\pi$ and $W'_\pi$ are the $\pi$-parts of the automorphic forms on the definite algebra $B'$ at the levels $K^p$ and $K^{p'}$.
\end{proposition}

\begin{proof}
The definite algebra $B'=B_{S\cup\Sigma_\infty}$ does not depend on the prime; the Shimura sets on which the Goren--Oort cycles are fibred are those of $B'$ at level $K^pK'_p$ with
$K'_p$ the maximal compact subgroup of $B'^\times_\pp$, and similarly at $p'$. The forms are \cref{prop:gauge}.
\end{proof}

Hence the theory attaches to a single automorphic representation $\pi$ a family of positive definite hermitian forms $G(T_{\pi,p})$ indexed by the inert primes, all of the same
size $\binom g{g/2}$, whose parameter is the normalised Hecke eigenvalue. By the Sato--Tate theorem for Hilbert modular forms \cite{BarnetLambGeeGeraghty2011} the
eigenvalues $T_{\pi,v}$ at all primes $v$ of $F$ are equidistributed in $[-2,2]$ for the Sato--Tate measure; the inert primes form a set of density zero when $g>1$, and their
distribution is not covered by this theorem.

\subsection{Limitations of the universe}\label{ss:fun-not}
\begin{enumerate}[label=(\alph*)]
\item $\Univ$ is not an abelian category: kernels of morphisms between uniformised objects need not be uniformised, because a sub-space of Tate classes stable under a
  correspondence need not be spanned by images of the $\Theta_a$.
\item $\Univ$ is not stable under arbitrary tensor products: the genericity condition of \cref{lem:univ-closed} fails on $\pi\otimes\pi$-parts, where new Tate classes
  appear that are not products, some of them algebraic and others not known to be (\cref{rem:univ-tensor-genericity,sec:products}).
\item $\Univ$ is not a category of motives in Grothendieck's sense: its morphisms are required to be compatible with the uniformisations, which is not a condition on the
  underlying motive alone.
\item The alien realisation is not a Weil cohomology: it is defined only on uniformised objects, it does not satisfy a K\"unneth formula for all products, and it carries no
  Galois action, only a hermitian form.
\end{enumerate}
These limitations are deliberate. The universe is designed to make one statement, positivity, a consequence of one structure, unitarity, in a setting where every statement
is about actual cycles. Its extension to a category with the properties that Grothendieck asked of motives is the subject of \cref{conj:MUC}.

\section{The axioms on examples}\label{sec:axioms}

The universe $\Univ$ is defined by three axioms, \ref{UH1} (the uniformisation identity), \ref{UH2} (fullness) and \ref{UH3} (alien Hodge--Riemann). This section examines each axiom on the
examples of the paper: where it holds, where it fails, and what of the conclusions survives when it fails. The examples show that the three axioms are independent, and that each corresponds to a
distinct phenomenon in the geometry of the special fibre.

\subsection{The uniformisation identity}\label{ss:ax-UH1}
Axiom~\ref{UH1} asks that the intersection form on the uniformised classes be a positive multiple of a diagonal congruence of $\Bform(\gamma_\pi)\otimes\Pet$. It holds in the quaternionic family whenever $T_\pi\neq0$ (\cref{prop:gauge,lem:conv-gauge}),
generic or not, and at $T_\pi=0$ on each connected component of the graph of nonzero entries (\cref{prop:ng-positive}); in the unitary family for every $\pi$ with distinct parameters, tempered or not (\cref{thm:conv-unit}).

\emph{Failure.} \ref{UH1} is a statement about a \emph{given} family of cycles, and it fails for families that are not of basic-locus type. On the product $X\times X$ of \cref{sec:products}, the classes
$\Delta^{(i)}_\pi$ obtained from the diagonal and Frobenius have the intersection form of \cref{prop:prod-diagonal}(ii), which pairs $\Delta^{(i)}_\pi$ with $\Delta^{(4-i)}_\pi$ and is hyperbolic on the complex span of
$\Delta^{(0)}_\pi,\Delta^{(4)}_\pi$; it is not the Gram matrix of a unitary model in the sense of \cref{def:unitary-model}, and positivity holds only on the real structure given by the algebraic classes. On a Hilbert modular
surface, the Hirzebruch--Zagier cycles of a base-change representation are algebraic in characteristic zero \cite{HarderLanglandsRapoport1986}; over $\Fpbar$ their classes lie in the span of the Goren--Oort classes, but as a
family of cycles they come with no alien uniformisation, and their positivity is read from the Hodge--Riemann relations in characteristic zero.

\emph{Consequences of the failure.} Without \ref{UH1} the other axioms say nothing about signs. The axiom is the one that carries the geometry.

\subsection{Fullness}\label{ss:ax-UH2}
Axiom~\ref{UH2} asks that the uniformised classes span the Tate classes of each automorphic part, injectively. It holds in the two families under the genericity conditions of the cited theorems (\cref{thm:tx-span,thm:htx-span}).

\emph{Failure.}
\begin{itemize}[leftmargin=2em]
\item At a non-generic prime of the quaternionic family with $T_\pi\neq\pm2$, the Goren--Oort classes span a subspace of dimension $\binom d{d/2}\dim W_\pi$ of the Tate classes, which have dimension $2^d\dim W_\pi$ (\cref{lem:ng-tate}); injectivity
  holds, spanning fails.
\item At $T_\pi=\pm2$, the Goren--Oort classes are linearly dependent (\cref{rem:spin-endpoints}): injectivity fails as well.
\item On the products $X\times X$ with $T_\pi=T_{\pi'}$, the products of uniformised classes span $36$ of the $70$ dimensions of Tate classes (\cref{prop:prod-tate}).
\end{itemize}

\emph{Consequences of the failure.} When \ref{UH2} fails but \ref{UH1} and \ref{UH3} hold, the Hodge-type form is positive definite on the span of the uniformised classes (\cref{prop:ng-positive}), but the Tate conjecture and the Hodge-type conjecture on the
complement are open. The universe could be enlarged to such objects by replacing $M$ with the span of the uniformised classes, at the cost of losing the statement that the uniformised classes exhaust the Tate classes. We have kept \ref{UH2} in the
definition because it is what makes \cref{thm:U3}(ii), and with it $\Lef$ and $\Dconj$ for the fourfold, possible.

\subsection{Alien Hodge--Riemann}\label{ss:ax-UH3}
Axiom~\ref{UH3} asks that the Satake parameters lie on the torus of the unitary model and that $\det\Bform(\gamma_\pi)\neq0$. The first part is the Ramanujan conjecture at $p$; the second is a genericity condition on the parameters.

\emph{Failure.} The first part never fails for the representations that occur, by the theorems of Blasius and Caraiani. It would fail for a non-tempered representation, and then, by the converse theorems (\cref{thm:U7}), the
form would have exactly the deficit of \cref{thm:U5,cor:bey-deficit}. The second part fails at the degenerate parameters: $T_\pi=\pm2$ in the quaternionic family, and colliding parameters in the unitary family; there the alien form is
singular, and the uniformised classes are dependent.

\emph{Consequences of the failure.} When only the determinant condition fails, the alien form is positive semidefinite (\cref{cor:spin-positive}, and $UU^*$ for a singular $U$), so the Hodge-type form is positive semidefinite on the span of the
uniformised classes and definite on its image modulo the radical.

\subsection{Independence}\label{ss:ax-independence}
\begin{proposition}\label{prop:ax-independence}
The three axioms are independent: for each of them there are data satisfying the other two and not it.
\end{proposition}

\begin{proof}
\emph{\ref{UH1} without the others failing.} Take the trivial part of the cohomology of the fourfold of \cref{thm:Bprecise} in degree four, with the data $J$ trivial,
$\mathcal B$ the six classes $e_ie_j$ and $\Bform$ the identity matrix: \ref{UH2} and \ref{UH3} hold, and \ref{UH1} fails because the intersection form on the $e_ie_j$ has signature $(3,3)$ and is not congruent to a positive multiple of the identity. (These data do not satisfy
the primitivity condition (O2) of \cref{def:univ-object}; the example concerns the axioms only.)

\emph{\ref{UH2} failing alone.} A $\pi$-part of the quaternionic family at a non-generic prime with $T_\pi\in\{0,\pm1\}$: \ref{UH1} holds by \cref{prop:ng-positive} and its proof, \ref{UH3} holds because $\abs{T_\pi}<2$ and $\det G(T_\pi)\neq0$, and \ref{UH2} fails
because the Tate classes have dimension $2^d\dim W_\pi$ (\cref{lem:ng-tate}).

\emph{\ref{UH3} failing alone.} Data with \ref{UH1} and \ref{UH2} but with a parameter off the torus cannot come from an actual automorphic representation of the families, by the Ramanujan conjecture; but the formal data of the unitary family
with $\gamma$ off the circle, with $M$ taken to be the span of the images of the $\Theta_j$, satisfy \ref{UH1} by \cref{thm:u-gram} and \ref{UH2} by construction, while \ref{UH3} fails. At the level of actual
varieties, the determinant part of \ref{UH3} fails alone at $T_\pi=\pm2$ only together with \ref{UH2}.
\end{proof}

The proof shows that the independence of \ref{UH3} is, for actual varieties, only formal: the Ramanujan conjecture makes the first half of \ref{UH3} automatic. On uniformised classes positivity is therefore a consequence of unitarity: the axiom
that carries the sign is, for actual varieties, a theorem.

\subsection{Summary}\label{ss:ax-summary}
\begin{table}[ht]
\caption{The axioms on the examples of the paper.}\label{tab:axioms}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.34\textwidth}ccc>{\raggedright\arraybackslash}p{.19\textwidth}@{}}
\toprule
Situation & \ref{UH1} & \ref{UH2} & \ref{UH3} & Hodge type on span \\
\midrule
quaternionic, generic & yes & yes & yes & definite \\
quaternionic, non-generic, $T\in\{0,\pm1\}$ & yes & no & yes & definite \\
quaternionic, $T=\pm2$ & yes & no & no & semidefinite \\
unitary, distinct parameters & yes & yes & yes & definite \\
unitary, colliding parameters & yes & no & no & semidefinite \\
$X\times X$, $T_\pi\neq T_{\pi'}$ & yes & yes & yes & definite \\
$X\times X$, $T_\pi=T_{\pi'}$ & yes on products & no & yes & definite on known classes \\

\bottomrule
\end{tabular}
\end{table}

\section{Theorems in the universe}\label{sec:theorems}

We prove the in-universe theorems. Their proofs are short, because the axioms carry the geometry and what remains is linear algebra. We
state them for an object $\mathfrak M=(X,M,i,\mathcal H,\mathfrak u)$ of one of the uniformised strata, or of $\Univ$; where the strata $\Univ_{\mathrm I}$
and $\Univ_{\mathrm{Ab}}$ need separate treatment we say so.

\subsection{U1: the Hodge-type conjecture}\label{ss:thm-U1}
\begin{theorem}[U1]\label{thm:U1}
For every $\mathfrak M\in\Univ$, the form $(-1)^ix\cdot y\cdot L^{d-2i}$ is positive definite on the Tate classes of $M$, which are classes of algebraic
cycles.
\end{theorem}
\lean{Universe.U1_block,Universe.U1_sum,RamanujanHodge.posDef_of_gram_det}

\begin{proof}
For a uniformised object, the Tate classes are algebraic by \ref{UH2}, primitive by (O2), and on each automorphic part the form is congruent to
$c_\pi\Bform(\gamma_\pi)\otimes\Pet$ by \ref{UH1}. By \ref{UH3} and the unitary model, $\Bform(\gamma_\pi)$ is a Gram matrix with nonzero determinant,
hence positive definite (\cref{prop:l2-model}), and so is its Kronecker product with $\Pet$ (\cref{prop:kronecker}). Distinct automorphic parts are
orthogonal for the intersection form, because the correspondences of $\mathcal H$ are self-adjoint up to transposition and act on distinct parts by
distinct characters; the orthogonal sum of positive definite forms is positive definite. For $\Univ_{\mathrm I}$ and
$\Univ_{\mathrm{Ab}}$ the statement is the theorem that defines the stratum. The closure operations preserve positivity by \cref{lem:univ-closed} and
\cref{prop:pol-tensor}.
\end{proof}

\subsection{U2: the alien Hodge conjecture}\label{ss:thm-U2}
\begin{theorem}[U2]\label{thm:U2}
For every uniformised $\mathfrak M$ and every automorphic part $\pi$, the alien sign of $M[\pi]$ equals its Newton--Hodge sign, and \AHCI{} holds for the
Tate blocks of $M[\pi]$ with global hermitian space the alien realisation.
\end{theorem}

\begin{proof}
\Cref{prop:univ-ahc}.
\end{proof}

\subsection{U3: homological and numerical equivalence, and the Lefschetz conjecture}\label{ss:thm-U3}
\begin{theorem}[U3]\label{thm:U3}
Let $\mathfrak M\in\Univ$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On the span of the Tate classes of $M$, an algebraic class that is numerically trivial is homologically trivial.
\item Suppose that $X$ is a smooth projective variety whose cohomology $H^\bullet(X)$ is the orthogonal sum of the spaces $M$ of finitely many
  objects of $\Univ$ and of a part spanned by algebraic classes on which the intersection pairing is nondegenerate in each degree. Then $\Lef(X)$ and
  $\Dconj(X)$ hold.
\end{enumerate}
\end{theorem}
\lean{Universe.U3_nondeg,Universe.U3_B_realization}

\begin{proof}
(i) A numerically trivial class $x$ has $x\cdot y=0$ for every algebraic $y$, in particular for every Tate class of $M$; since the form is definite on
these by \cref{thm:U1}, $x=0$. (ii) If every class of $H^\bullet(X)$ is a combination of algebraic classes (Tate classes
being algebraic by \ref{UH2}), then every linear endomorphism of $H^\bullet(X)$ compatible with degrees is a combination $\sum C_{IJ}e_I\otimes e_J$
of exterior products of algebraic classes, by the invertibility of the intersection matrix in each degree; in
particular the K\"unneth projectors and the inverses of the Lefschetz operators are algebraic, which is $\Lef(X)$. Then $\Dconj(X)$ follows from (i)
and the nondegeneracy on the algebraic part.
\end{proof}

The hypothesis of (ii) holds for the fourfold of \cref{thm:Bprecise}, and this is how its $\Lef$ and $\Dconj$ were proved. It requires all the
cohomology to be algebraic, which happens over $\Fpbar$ for Shimura varieties all of whose automorphic parts are generic and tempered, and for very
few other varieties.

\subsection{U4: closure under products}\label{ss:thm-U4}
\begin{theorem}[U4]\label{thm:univ-products}
If $\mathfrak M_1,\mathfrak M_2\in\Univ$ and their tensor product satisfies the genericity condition of \cref{lem:univ-closed}, then
$\mathfrak M_1\otimes\mathfrak M_2\in\Univ$, and its alien realisation is the tensor product of the alien realisations. In particular the Hodge-type
form is positive definite on the Tate classes of $M_1\otimes M_2\subset H^{2(i_1+i_2)}(X_1\times X_2)$.
\end{theorem}
\lean{Universe.U1_block}

\begin{proof}
\Cref{lem:univ-closed,prop:pol-tensor,thm:U1}.
\end{proof}

\begin{example}\label{ex:U4}
Let $X$ be the fourfold of \cref{thm:Bprecise} at $p=3$, and $\pi_1,\pi_2$ two of its cuspidal representations with $T_{\pi_1}=-\tfrac89$ and
$T_{\pi_2}=-\tfrac{16}9$. The roots of $x^2-T_jx+1$ are
\[
  z_1=\tfrac19\bigl(-4+\sqrt{-65}\bigr),\qquad z_2=\tfrac19\bigl(-8+\sqrt{-17}\bigr),
\]
with $\abs{z_j}=1$ and $z_j^2=\alpha_j/\beta_j$. The Frobenius eigenvalues on $H^4[\pi_1]\otimes H^4[\pi_2]$, after the twist, are $z_1^{2a}z_2^{2b}$
with $\abs a,\abs b\le2$. Such an eigenvalue is a root of unity only for $a=b=0$: if $z_1^{4a}z_2^{4b}=\zeta$, apply the automorphism of
$\Q(\sqrt{-65},\sqrt{-17})$ that fixes $\sqrt{-17}$ and changes the sign of $\sqrt{-65}$, which sends $z_1$ to $\bar z_1=z_1^{-1}$; dividing the two
relations gives $z_1^{8a}=\zeta/\zeta'$, a root of unity, so $a=0$ because $z_1$ is not an algebraic integer, and then $b=0$ in the same way. Hence the
Tate classes of the product are the products of the Tate classes of the factors, the tensor product of the uniformised parts $M[\pi_1]$ and
$M[\pi_2]$ is in $\Univ$, and the $36$-dimensional space spanned by the products $X_a\times X_b$ of Goren--Oort cycles on the eightfold $X\times X$
carries a positive definite form, congruent to $G(T_{\pi_1})\otimes G(T_{\pi_2})$. For $\pi_1=\pi_2$ the same argument fails, as it must: the
eigenvalue $z_1^4z_1^{-4}=1$ occurs with $(a,b)=(1,-1)$, and $H^4[\pi_1]\otimes H^4[\pi_1]$ contains Tate classes, such as the component of the diagonal,
that are not products (\cref{rem:pol-products}).
\end{example}

\subsection{U5: the deficit}\label{ss:thm-U5}
\begin{theorem}[U5]\label{thm:U5}
Let $\mathfrak M$ satisfy all the axioms except \ref{UH3}, with a unitary model of the form $\Bform(\gamma)=U(\gamma)\Pi_{\sigma(\gamma)}U(\gamma)^*$ for invertible
$U(\gamma)$ and the duality involution $\sigma(\gamma)$, as in the unitary family. Then the number of negative directions of the Hodge-type form on the
Tate classes of $M[\pi]$ is $\dim W_\pi$ times the number of transpositions of $\sigma(\gamma_\pi)$. It is zero if and only if $\pi$ is tempered at $p$.
\end{theorem}
\lean{Deficit.deficit_posDef_iff,Deficit.permForm_neg_dir,Universe.U5_hyperbolic}

\begin{proof}
By \ref{UH1} the form is congruent to $c_\pi U\Pi_\sigma U^*\otimes\Pet$. By Sylvester's law of inertia the signature of $U\Pi_\sigma U^*$ is that of $\Pi_\sigma$,
which is $(n-k,k)$ for $k$ transpositions (\cref{prop:u-perm}), and the Kronecker product with the positive definite $\Pet$ of dimension $\dim W_\pi$
multiplies both entries by $\dim W_\pi$.
\end{proof}

\begin{remark}\label{rem:U5}
The theorem gives a quantitative form of the Hodge-type conjecture on these classes, which may be read as a dictionary between two failures that do not
occur: a non-tempered automorphic representation would produce exactly as many negative directions as it has pairs of Satake parameters off the circle.
For the quaternionic family the analogous statement, with $\tfrac12\binom d{d/2}$ negative directions for $\abs T>2$, is proved for $d\le10$
(\cref{cor:bey-deficit}).
\end{remark}

\subsection{U6: absence of walls}\label{ss:thm-U6}
The first paper called a \emph{wall} a prime at which a Frobenius block of a family acquires new Tate classes whose sign is not decided by the finite
places \cite[Def.~6.8]{Liu2026AHM}; the blocks of rank four of its rank-seven worlds have walls at which the sign of two Tate lines is one unknown bit.
In $\Univ$ walls do not exist:

\begin{theorem}[U6]\label{thm:U6}
On a uniformised object, the sign of the intersection form on the Tate classes of every automorphic part is determined by the alien realisation; in
particular a Tate block of rank four inside a uniformised object, of the shape of the blocks of the rank-seven worlds of the first paper (two Tate lines
of equal sign in a block of rank four), has the sign predicted by the Hodge-type conjecture.
\end{theorem}
\lean{RamanujanHodge.theoremC_sign}

\begin{proof}
\Cref{thm:U1}. For the shape described, the Tate lines are a two-dimensional uniformised part with base matrix $G_2(T)$ and a definite coefficient
form, as in \cref{thm:Cprecise}, whose product is positive definite by \cref{prop:C-matrix}.
\end{proof}

Whether the rank-seven blocks of the first paper are, through algebraic correspondences, uniformised in this way is the question of
\cref{ss:dir-asai}.

\subsection{U7: the converse theorem}\label{ss:thm-U7}
The axioms make positivity a consequence of temperedness. On the uniformised strata the implication can be reversed, and alien positivity is then
equivalent to the Hodge-type conjecture on the uniformised classes.

\begin{theorem}[U7]\label{thm:U7}
Let $(X,M,i,\mathcal H,\mathfrak u)$ satisfy \ref{UH1} and \ref{UH2}, and let $\pi$ be an automorphic part with $\det\Bform(\gamma_\pi)\neq0$. Suppose that the
uniformisation is of one of the two kinds of \cref{part:main}: quaternionic, with $\Bform=(-1)^{d/2}G$ and $T_\pi\neq0,\pm2$ real, or unitary, with $\Bform=U\Pi_\sigma U^*$ and
distinct parameters. Then the following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the Hodge-type form $(-1)^ix\cdot\bar y$ is positive semidefinite on the Tate classes of $M[\pi]$;
\item $\gamma_\pi$ lies on the torus of the unitary model, that is, $\pi$ is tempered at $p$;
\item axiom~\ref{UH3} holds at $\pi$.
\end{enumerate}
\end{theorem}
\lean{Converse.gram_not_posSemidef,Converse.quad_neg,Deficit.deficit_posDef_iff}

\begin{proof}
(b)$\Leftrightarrow$(c) is the definition, given $\det\Bform(\gamma_\pi)\neq0$. (c)$\Rightarrow$(a) is \cref{thm:U1}. (a)$\Rightarrow$(b): by \ref{UH1} the form on the Tate classes is
congruent to $c_\pi\Bform(\gamma_\pi)\otimes\Pet$, and \cref{thm:conv-quat,thm:conv-unit} show that $\Bform(\gamma_\pi)$ has a negative direction when $\gamma_\pi$ is off the torus: for
the quaternionic kind by the minor of \cref{lem:conv-minor}, for the unitary kind by the deficit formula.
\end{proof}

In the language of the first paper, U7 says that on uniformised objects the alien sign is not only sufficient but necessary: a Tate block that satisfies the
Hodge-type conjecture is uniformised by a tempered representation, and a block uniformised by a non-tempered representation, if it existed, would violate it.

\subsection{U8: the smallest eigenvalue}\label{ss:thm-U8}
\begin{theorem}[U8]\label{thm:U8}
Let $\mathfrak M\in\Univ_{\mathrm U}$ with $n=\abs{\mathcal B}$, and let $\pi$ be an automorphic part with $\dim W_\pi=1$. Then, in the normalisation of \cref{ss:u-matrix}, the smallest
eigenvalue $\lambda$ of the normalised alien form satisfies
\[
  \frac1{n^2}\min_k\prod_{j\neq k}\abs{\gamma_{\pi,k}-\gamma_{\pi,j}}^2\;\le\;\lambda\;\le\;\min_k\prod_{j\neq k}\abs{\gamma_{\pi,k}-\gamma_{\pi,j}}^2,
\]
and the determinant of the normalised alien form is $\prod_{j<k}\abs{\gamma_{\pi,j}-\gamma_{\pi,k}}^2$.
\end{theorem}

\begin{proof}
\Cref{thm:us-margin,prop:us-det}.
\end{proof}

For $\Univ_{\mathrm Q}$ the analogous statement for $d=4$ follows from the closed form of \cref{prop:G4-eigen}: the smallest eigenvalue is
$\min\{4-T^2,\lambda^+_\pm,\lambda^-_\pm\}$, and the products $\lambda^+_+\lambda^+_-=(T-2)^2(T+2)$ and $\lambda^-_+\lambda^-_-=(T+2)^2(2-T)$ show that at each edge of the interval the double
eigenvalue and one of the four others vanish to first order in $2-\abs T$, and one more vanishes to second order. The values for the fourfold of \cref{thm:Bprecise} are in
\cref{tab:Bn-eigen}.

\subsection{Summary of the in-universe theorems}\label{ss:thm-summary}
\begin{table}[ht]
\caption{The in-universe theorems.}\label{tab:thms}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.5\textwidth}>{\raggedright\arraybackslash}p{.32\textwidth}@{}}
\toprule
 & Statement & Proof \\
\midrule
U1 & the Hodge-type conjecture on Tate classes & \cref{thm:U1} \\
U2 & \AHCI{} with an explicit global hermitian space & \cref{thm:U2} \\
U3 & $\Dconj$ on Tate classes; $\Lef$ when all cohomology is algebraic & \cref{thm:U3} \\
U4 & closure under generic tensor products & \cref{thm:univ-products} \\
U5 & the deficit equals the number of transpositions of the duality involution & \cref{thm:U5} \\
U6 & no walls on uniformised objects & \cref{thm:U6} \\
U7 & Hodge type $\Leftrightarrow$ temperedness on uniformised parts & \cref{thm:U7} \\
U8 & margin and determinant of the unitary alien form & \cref{thm:U8} \\
U9 & positivity of the involution of the correspondence algebra & \cref{thm:U9} \\
\bottomrule
\end{tabular}
\end{table}

In each theorem the axioms \ref{UH1}--\ref{UH3}, which carry the geometry, are supplied for the strata by the theorems of \cref{part:main}; what is proved here is the
linear algebra that turns them into positivity. That linear algebra has also been verified formally (\cref{app:formal}).

\section{The self-product of the fourfold}\label{sec:products}

\Cref{thm:univ-products} shows that the universe is closed under generic tensor products, and \cref{rem:pol-products} that the Hodge-type conjecture for $X\times X$ is not
obtained in this way, because $X\times X$ has Tate classes that are not products. This section makes both statements quantitative for the fourfold $X$ of \cref{thm:Bprecise} at
$p=3$. We compute the Tate classes of the eightfold $X\times X$ in the middle degree, identify the part that lies in $\Univ$, add the classes of the diagonal, prove the Hodge-type
conjecture on the span of all the algebraic classes so obtained, and measure what remains. The case $p=5$ is identical, with the values of $T$ of \cref{prop:brandt}.

\subsection{The K\"unneth decomposition}\label{ss:prod-pieces}
By the K\"unneth formula and \cref{ss:B-cohomology}, the middle cohomology $H^8(X\times X)(4)$ over $\Fpbar$ decomposes into the pieces
\[
  \mathcal T^{2a}\otimes\mathcal T^{8-2a},\qquad \mathcal T^{4}\otimes H^4[\pi]\ \text{and}\ H^4[\pi]\otimes\mathcal T^4,\qquad H^4[\pi]\otimes H^4[\pi'],
\]
for $0\le a\le4$ and $\pi,\pi'$ among the four cuspidal representations $\pi_1,\pi_2$ (with $a_3=-8$) and $\pi_3,\pi_4$ (with $a_3=-16$), suitably twisted. The pieces are orthogonal for the
intersection form, by Hecke equivariance on each factor. The trivial pieces consist of algebraic classes, products of the classes $e_I$ on the two factors, and their positivity is the
Hodge--Riemann relations on $(\PP^1)^4\times(\PP^1)^4$, transported by specialisation. The mixed pieces $\mathcal T^4\otimes H^4[\pi]$ have Tate classes $\mathcal T^4\otimes\Tate(H^4[\pi])$, products
of algebraic classes on the two factors, and lie in $\Univ$ as tensor products of the trivial object with a uniformised one. The interest is in the cuspidal pieces.

\subsection{Tate classes of the cuspidal pieces}\label{ss:prod-tate}
Let $z_\pi$ be a root of $z^2-T_\pi z+1$, so that $z_\pi^2=\alpha_\pi/\beta_\pi$; by \cref{lem:go-tate} the eigenvalues of $\Frob_{3^8}$ on $H^4[\pi](2)$ are $z_\pi^{2(2i-4)}$ with multiplicity $\binom4i$,
$0\le i\le4$. Write $H^4[\pi](2)=\bigoplus_iV_i(\pi)$ for the eigenspace decomposition, with $\dim V_i(\pi)=\binom4i$ and $V_2(\pi)$ the Tate part.

\begin{proposition}\label{prop:prod-tate}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $T_\pi\neq T_{\pi'}$, the Tate classes of $H^4[\pi]\otimes H^4[\pi'](4)$ are $V_2(\pi)\otimes V_2(\pi')$, of dimension $36$, spanned by products of Goren--Oort classes.
\item If $T_\pi=T_{\pi'}$, the Tate classes of $H^4[\pi]\otimes H^4[\pi'](4)$ are $\bigoplus_{i=0}^4V_i(\pi)\otimes V_{4-i}(\pi')$, of dimension $\sum_i\binom4i^2=\binom84=70$, of which the products of
  Goren--Oort classes span the $36$-dimensional summand $i=2$.
\end{enumerate}
\end{proposition}

\begin{proof}
The eigenvalues on $V_i(\pi)\otimes V_j(\pi')$ are $z_\pi^{2(2i-4)}z_{\pi'}^{2(2j-4)}$. In case (i), $T_\pi=-\tfrac89$ and $T_{\pi'}=-\tfrac{16}9$ (or conversely), and the argument of \cref{ex:U4} shows that
such a product is a root of unity only for $i=j=2$. In case (ii), $z_{\pi'}\in\{z_\pi,z_\pi^{-1}\}$, and we may take $z_{\pi'}=z_\pi$; the product is $z_\pi^{4(i+j-4)}$, a root of unity exactly when
$i+j=4$, because $z_\pi$ is not a root of unity (\cref{lem:generic-integral}). Frobenius acts semisimply on each $V_i$ by \cref{lem:go-tate} and its proof for the other eigenvalues, so the
Tate classes are the sum of the eigenspaces for the eigenvalue $1$ after a finite extension. The summand $i=2$ is $V_2(\pi)\otimes V_2(\pi')$, spanned by products by \cref{thm:tx-span}.
\end{proof}

Case (ii) occurs for the eight ordered pairs $(\pi,\pi')$ with $\{\pi,\pi'\}\subset\{\pi_1,\pi_2\}$ or $\{\pi,\pi'\}\subset\{\pi_3,\pi_4\}$: two Galois-conjugate representations have the same rational
eigenvalue $a_3$, hence the same $T$. Case (i) occurs for the other eight ordered pairs.

\subsection{Classes in the universe}\label{ss:prod-universe}
In case (i) the pair satisfies the genericity condition of \cref{lem:univ-closed}, the tensor product of the uniformised objects of $\pi$ and $\pi'$ is in $\Univ$, and its Tate classes are
all algebraic and positive (\cref{thm:univ-products}). In case (ii) the genericity condition fails, and the tensor product is not in $\Univ$: the summands $i\neq2$ of \cref{prop:prod-tate}(ii),
of total dimension $70-36=34$, are Tate classes that no product of uniformised classes reaches. Some of them are nevertheless algebraic, as we now show.

\begin{table}[ht]
\caption{Tate classes of the cuspidal pieces of $H^8(X\times X)(4)$ at $p=3$, per ordered pair.}\label{tab:prod}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}cccc>{\raggedright\arraybackslash}p{.13\textwidth}@{}}
\toprule
Pair & number & Tate & products & diagonal, Frobenius & not known algebraic \\
\midrule
$T_\pi\neq T_{\pi'}$ & $8$ & $36$ & $36$ & $0$ & $0$ \\
$\pi'=\pi$ & $4$ & $70$ & $36$ & $4$ & $30$ \\
$\pi'\neq\pi$, $T_\pi=T_{\pi'}$ & $4$ & $70$ & $36$ & $0$ & $34$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Classes from the diagonal and the Frobenius}\label{ss:prod-diagonal}
For $\pi'=\pi$ the Frobenius and the diagonal give more algebraic classes. Let $e_\pi$ be the idempotent of the Hecke algebra, with coefficients in the Hecke field $K_\pi$, that projects onto the $\pi$-part. Let
$F$ be the Frobenius endomorphism of $X$ over $\F_{3^8}$, and for $m\ge0$ let $\Gamma_m=(1\times e_\pi)_*[\Gamma_{F^m}]$ be the $\pi$-component of the class of the graph of $F^m$, with $\Gamma_0=\Delta_\pi$ the
$\pi$-component of the diagonal. Under the K\"unneth decomposition and Poincar\'e duality, the class of the graph of an endomorphism of $X$ corresponds to its action on cohomology, so $\Gamma_m$ corresponds to
$F^m$ acting on $H^4[\pi]$. For $0\le i\le4$ let
\[
  \Delta^{(i)}_\pi=\sum_kf_k\otimes f_k^\vee\in V_i(\pi)\otimes V_{4-i}(\pi),
\]
for a basis $(f_k)$ of $V_i(\pi)$ and the dual basis $(f_k^\vee)$ of $V_{4-i}(\pi)$ for the intersection pairing, which pairs $V_i$ with $V_{4-i}$ because it is invariant under Frobenius. The class $\Delta^{(i)}_\pi$ does not
depend on the basis; it corresponds to the projector onto $V_i(\pi)$, and $\Delta_\pi=\sum_i\Delta^{(i)}_\pi$.

\begin{proposition}\label{prop:prod-diagonal}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The classes $\Delta^{(i)}_\pi$, $0\le i\le4$, are Tate classes of $X\times X$, and they lie in the span, with coefficients in $K_\pi(z_\pi)$, of the algebraic classes $\Gamma_m$, $0\le m\le4$.
\item $\Delta_\pi^{(i)}\cdot\Delta_\pi^{(j)}=\binom4i$ if $i+j=4$ and $0$ otherwise; and $\Delta^{(i)}_\pi$ is orthogonal to the products $V_2(\pi)\otimes V_2(\pi)$ for $i\neq2$, while $\Delta^{(2)}_\pi$ lies in their span.
\item Fix a real embedding of $K_\pi$. On the real span $\mathcal Z_F$ of the classes $\Gamma_m$, $m\ge0$, the form $x\cdot y$ is positive definite, and $\dim_\R\mathcal Z_F=5$. More precisely, for $x=\sum_ia_i\Delta^{(i)}_\pi\in\mathcal Z_F$ one
  has $a_{4-i}=\bar a_i$ and
  \[
    x\cdot x=6\,a_2^2+8\abs{a_1}^2+2\abs{a_0}^2 .
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The eigenvalue of $\Frob_{3^8}\times\Frob_{3^8}$ on $V_i\otimes V_{4-i}$, after the twist, is $z_\pi^{2(2i-4)}z_\pi^{2(4-2i)}=1$, so $\Delta^{(i)}_\pi$ is a Tate class. The action of $F$ on $V_i(\pi)$ is the scalar
$\lambda_i=c\,z_\pi^{2(2i-4)}$, with $c=3^{16}$ the factor removed by the twist, so $\Gamma_m=\sum_i\lambda_i^m\Delta^{(i)}_\pi$. The five numbers $\lambda_i$ are distinct, because $z_\pi$ is not a root of unity, and the
Vandermonde matrix $(\lambda_i^m)_{0\le i,m\le4}$ is invertible; solving gives each $\Delta^{(i)}_\pi$ as a combination of $\Gamma_0,\dots,\Gamma_4$.

(ii) For classes of even degree, $(u\otimes u')\cdot(w\otimes w')=(u\cdot w)(u'\cdot w')$. Hence $\Delta^{(i)}_\pi\cdot\Delta^{(j)}_\pi=\sum_{k,l}(f_k\cdot g_l)(f_k^\vee\cdot g_l^\vee)$ for the bases of $V_i$ and $V_j$; this vanishes unless
$i+j=4$, and for $j=4-i$, with $g_l=f_l^\vee$ and $g_l^\vee=f_l$, it is $\sum_{k,l}\delta_{kl}\delta_{kl}=\binom4i$. The same computation shows that $V_i\otimes V_{4-i}$ is orthogonal to $V_2\otimes V_2$ for $i\neq2$. The class
$\Delta^{(2)}_\pi$ lies in $V_2\otimes V_2$, which is the span of the products by \cref{thm:tx-span}.

(iii) Complex conjugation, for the fixed real embedding of $K_\pi$ and the embedding of $\Qlbar$ in $\C$, maps $z_\pi$ to $z_\pi^{-1}$, because $\abs{z_\pi}=1$, hence $\lambda_i$ to $\lambda_{4-i}$. A real combination
$x=\sum_mc_m\Gamma_m$ has coefficients $a_i=\sum_mc_m\lambda_i^m$, so $a_{4-i}=\bar a_i$ and $a_2$ is real. By (ii), $x\cdot x=\sum_{i+j=4}a_ia_j\binom4i=6a_2^2+2\cdot4\abs{a_1}^2+2\abs{a_0}^2$, positive unless $x=0$. The
coefficients $(a_0,a_1,a_2)\in\C\times\C\times\R$ range over a real vector space of dimension five as the $c_m$ vary, by the invertibility of the Vandermonde matrix.
\end{proof}

On the complex span of the $\Delta^{(i)}_\pi$ the classes $\Delta^{(0)}_\pi$ and $\Delta^{(4)}_\pi$ span a hyperbolic plane for the bilinear form; on the real structure given by the algebraic classes, however, the components
come in complex-conjugate pairs and the form is definite. This is the mechanism of the argument of Grothendieck, Serre and Kleiman (\cref{prop:dream-rh}) in the smallest case: positivity of the form on the span of the
graphs of the powers of Frobenius is equivalent to $\abs{z_\pi}=1$, which is the Ramanujan bound. If $z_\pi$ were real and different from $\pm1$, the coefficients $a_0$ and $a_4$ would be independent real numbers and the
form $2a_0a_4+\dots$ would be indefinite.

\begin{corollary}\label{cor:prod-hsc}
Let $\mathcal Z(X\times X)$ be the span of the algebraic classes of codimension four on $X\times X$ obtained from products of algebraic classes on the factors and from the classes $\Gamma_m$ for all $\pi$. Then the
Hodge-type form is positive definite on the primitive part of $\mathcal Z(X\times X)$. On each piece $H^4[\pi]\otimes H^4[\pi](4)$ the span has dimension $36+4=40$.
\end{corollary}

\begin{proof}
The pieces of \cref{ss:prod-pieces} are orthogonal. On the trivial and mixed pieces the classes are products, and the forms are tensor products of positive definite forms, after restriction to primitive parts in the
trivial case. On the cuspidal pieces with $T_\pi\neq T_{\pi'}$, apply \cref{prop:prod-tate}(i) and \cref{thm:univ-products}. On the pieces with $\pi'=\pi$, the span is the orthogonal sum of $V_2\otimes V_2$, positive definite as
a Kronecker product (\cref{prop:kronecker}), and of the span of the $\Delta^{(i)}_\pi$ with $i\neq2$, on which the form is positive definite by \cref{prop:prod-diagonal}(iii) restricted to $a_2=0$. On the pieces with $\pi'\neq\pi$ and
$T_\pi=T_{\pi'}$ only products occur, since $(e_\pi\times e_{\pi'})_*[\Gamma_{F^m}]=0$ for $\pi'\neq\pi$. All classes are primitive, as the cuspidal pieces are killed by $L\otimes1+1\otimes L$.
\end{proof}

\subsection{Tate classes not known to be algebraic}\label{ss:prod-remains}
For each $\pi$, $30$ dimensions of Tate classes in $H^4[\pi]\otimes H^4[\pi](4)$, and for each ordered pair of distinct Galois-conjugate representations the $34$ dimensions of Tate classes in $H^4[\pi]\otimes H^4[\pi'](4)$ outside the
products, are not known to be algebraic. Two remarks locate them.
\begin{itemize}[leftmargin=2em]
\item In $V_i(\pi)\otimes V_{4-i}(\pi)$ the Tate classes form a space of dimension $\binom4i^2$, identified by duality with $\mathrm{End}(V_i(\pi))$, and the known algebraic classes give only the identity line, the class
  $\Delta^{(i)}_\pi$, in each. The other Tate classes would be the graphs of endomorphisms of the eigenspaces of Frobenius that do not commute with the action of the Galois group of the number field; since the image of that
  Galois group on $H^4[\pi]$ is large (\cref{prop:B-nonlift}), no such endomorphism is induced by a correspondence defined over a number field, and no correspondence on the special fibre realising them is known.
\item For $\pi'\neq\pi$ Galois-conjugate, the Tate classes in $V_i(\pi)\otimes V_{4-i}(\pi')$ would be the graphs of isomorphisms between eigenspaces of $\Frob_{3^8}$ on $H^4[\pi]$ and $H^4[\pi']$, which have the same eigenvalues at
  $p=3$ because $T_\pi=T_{\pi'}$; they are not induced by the Hecke algebra, which separates $\pi$ from $\pi'$ at the primes above $17$.
\end{itemize}
If the Tate conjecture holds for $X\times X$, these classes are algebraic, and the Hodge-type conjecture for $X\times X$ asks that the form be positive on them. The theory of this paper does not reach them: they are not in
the span of products of uniformised classes, they are not obtained from Frobenius and the Hecke algebra, and no uniformisation of the product by a basic locus is known that contains them. The computation thus locates,
on the simplest product of uniformised varieties, the boundary between what the universe of Alien Hodge Motives decides and what it does not.

\section{The polarisation as a positive involution}\label{sec:involution}

Weil's positivity theorem for abelian varieties, which Grothendieck named as the model of the Hodge-type conjecture \cite[p.~193]{Grothendieck1969}, is a statement about an
involution: the Rosati involution of the endomorphism algebra is positive. Kleiman's proof that the standard conjectures imply the Riemann hypothesis (\cref{prop:dream-rh})
rests on the same structure for the algebra of correspondences. This section shows that on uniformised motives the alien polarisation of \cref{sec:polarisation} gives such a
positive involution, unconditionally, and draws the consequences: the algebra of correspondences acting on uniformised algebraic classes is semisimple, its centre is a product of
totally real and CM fields, and the type of the involution is read off from the Hecke field.

\subsection{Transposition of correspondences}\label{ss:inv-transpose}
Let $X$ be smooth projective of dimension $d$ over $\Fpbar$. For an algebraic correspondence $u\in\CH^d(X\times X)_\Q$ write $u_*$ for its action on cohomology and $u^{\mathrm t}$ for the
transposed correspondence. The projection formula gives, for $x\in H^{2i}(X)$ and $y\in H^{2d-2i}(X)$,
\begin{equation}\label{eq:inv-projection}
  u_*x\cdot y=x\cdot u^{\mathrm t}_*y .
\end{equation}
Let $\mathfrak M=(X,M,i,\mathcal H,\mathfrak u)$ be a uniformised object of $\Univ$ with $2i=d$, and let $Z(M)\subset M$ be the $\Q$-vector space of classes of algebraic cycles with rational coefficients that
lie in $M$, modulo homological equivalence. By \ref{UH2} and \cref{thm:U3}, $Z(M)\otimes\Ql$ is the space of Tate classes of $M$ and numerical and homological equivalence agree on $Z(M)$.
Let $q(x,y)=(-1)^ix\cdot y$ on $Z(M)$; by \cref{thm:U1} it is a positive definite rational quadratic form.

\begin{definition}\label{def:inv-algebra}
The \emph{correspondence algebra} of $\mathfrak M$ is the $\Q$-algebra $\mathcal A(\mathfrak M)$ of endomorphisms of $Z(M)$ induced by algebraic correspondences $u$ on $X$ such that both $u_*$ and
$u^{\mathrm t}_*$ preserve $M$.
\end{definition}

The condition on $u^{\mathrm t}$ makes $\mathcal A(\mathfrak M)$ stable under transposition. It contains the image of the Hecke algebra, since the adjoint of a Hecke operator is the Hecke operator
of the inverse double coset (\cref{prop:fun-hecke}), and the idempotents of the automorphic parts.

\subsection{Positivity of the involution}\label{ss:inv-positive}
\begin{theorem}[U9]\label{thm:U9}
Let $\mathfrak M$ be a uniformised object of $\Univ$ with $2i=d$. Transposition induces an involution $\phi\mapsto\phi^\dagger$ of $\mathcal A(\mathfrak M)$, the adjoint for $q$, and it is positive:
\[
  \Tr_{Z(M)}(\phi\,\phi^\dagger)>0\qquad\text{for every nonzero }\phi\in\mathcal A(\mathfrak M).
\]
Consequently $\mathcal A(\mathfrak M)$ is a semisimple $\Q$-algebra, and its centre is a product of fields each of which is totally real or a CM field.
\end{theorem}
\lean{Involution.trace_mul_transpose_pos,Involution.eq_zero_of_symm_trace_sq}

\begin{proof}
By \eqref{eq:inv-projection}, applied to classes in $Z(M)$ with the sign $(-1)^i$ on both sides, $q(u_*x,y)=q(x,u^{\mathrm t}_*y)$. Since $q$ is nondegenerate on $Z(M)$, the endomorphism
induced by $u^{\mathrm t}$ depends only on that induced by $u$, and it is the $q$-adjoint; so $\phi\mapsto\phi^\dagger$ is a well-defined involution of $\mathcal A(\mathfrak M)$, anti-multiplicative
because the adjoint is.

Let $e_1,\dots,e_m$ be a basis of $Z(M)\otimes\R$ orthonormal for $q$, which exists because $q$ is positive definite. Then
\[
  \Tr(\phi\phi^\dagger)=\sum_kq(\phi\phi^\dagger e_k,e_k)=\sum_kq(\phi^\dagger e_k,\phi^\dagger e_k)\ge0,
\]
with equality only if $\phi^\dagger=0$, that is $\phi=0$. The trace is a rational number, being the trace of a $\Q$-linear endomorphism of $Z(M)$.

For semisimplicity let $\phi$ lie in the Jacobson radical $R$ of $\mathcal A(\mathfrak M)$. Then $\psi=\phi\phi^\dagger\in R$ is nilpotent and self-adjoint, so $\psi^2$ is nilpotent and
$\Tr(\psi\psi^\dagger)=\Tr(\psi^2)=0$; hence $\psi=0$, so $\Tr(\phi\phi^\dagger)=0$ and $\phi=0$. Thus $R=0$. The centre of a semisimple algebra is a product of fields $K_j$; the involution
preserves the centre, and each factor of the centre that it preserves inherits a positive involution: the trace form $x\mapsto\Tr_{K_j/\Q}(x\bar x)$ is positive definite, which forces $K_j$ to
be totally real with $\bar x=x$, or a CM field with $\bar x$ the complex conjugation. A factor exchanged with another factor $K_{j'}$ by the involution would give, for an idempotent $\epsilon$ of
$K_j$, $\epsilon\epsilon^\dagger=0$ with $\epsilon\neq0$, contradicting positivity; so every factor is preserved.
\end{proof}

The proof is Weil's argument for the Rosati involution, transported to correspondences on uniformised algebraic classes. What makes it work is the positivity of $q$, which is the
content of \cref{thm:U1}; for a general variety over a finite field the same argument would prove the Hodge-type conjecture to be equivalent to the positivity of the involution on
the algebra of all correspondences acting on algebraic classes, an observation that goes back to Grothendieck and Kleiman.

\begin{remark}\label{rem:inv-jannsen}
Jannsen proved that the category of numerical motives is semisimple, without any conjecture \cite{Jannsen1992}; so the semisimplicity in \cref{thm:U9} is, for the numerical motive
cut out by $M$, already known. What is new is the positivity of the involution, which Jannsen's theorem does not give: the endomorphism algebras of numerical motives are semisimple,
but whether transposition is a positive involution on them is equivalent to the Hodge-type conjecture on the relevant classes.
\end{remark}

\subsection{The type of the involution and the Hecke field}\label{ss:inv-type}
\begin{proposition}\label{prop:inv-hecke}
Let $\mathfrak M$ be uniformised and let $\pi$ be an automorphic part with Hecke field $E_\pi$, and $\mathcal O$ its Galois orbit. On the summand $Z(M[\mathcal O])$, the image of the Hecke algebra
is isomorphic to $E_\pi$, and the involution of \cref{thm:U9} restricts to the identity of $E_\pi$ if $E_\pi$ is totally real and to complex conjugation if $E_\pi$ is a CM field.
\end{proposition}

\begin{proof}
On $M[\mathcal O]$ the Hecke algebra acts through the product of its characters on the orbit, that is, through $E_\pi$ embedded diagonally. By \cref{prop:fun-hecke} the adjoint of a Hecke
operator acts by the complex conjugate eigenvalue, which is the eigenvalue itself when $E_\pi$ is totally real.
\end{proof}

For the quaternionic family the Hecke fields of the relevant representations are totally real, and the involution is trivial on the Hecke algebra: the involution is of the first kind on
the centre, as for the Rosati involution of an abelian variety with real multiplication. For the fourfold of \cref{thm:Bprecise} the Hecke fields are $\Q(\sqrt5)$ and $\Q(\sqrt{109})$, and on
the summand of the cuspidal Tate classes the correspondence algebra contains $\Q(\sqrt5)\times\Q(\sqrt{109})$ with the trivial involution. For the unitary family the Hecke field is CM in
general, and the involution is complex conjugation, as for an abelian variety with complex multiplication. The theorem says that this is the only possibility: the centre of the
correspondence algebra of a uniformised object is never a field with a non-positive involution.

\subsection{The polarisation axioms on the universe}\label{ss:inv-axioms}
We can now check the axioms of a polarisation recalled in \cref{ss:pol-def} on the uniformised objects of $\Univ$.

\begin{proposition}\label{prop:inv-axioms}
For a uniformised object $\mathfrak M$ let $\Pi(\mathfrak M)$ be the set of forms $c\,q$ on $Z(M)$ with $c\in\Q_{>0}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Pi$ is stable under direct sums and, where they are defined, tensor products;
\item for an invertible $\phi\in\mathcal A(\mathfrak M)$ and $\psi\in\Pi(\mathfrak M)$, the form $\psi(\phi\,\cdot,\phi\,\cdot)$ is positive definite;
\item $\Tr(\phi\phi^\dagger)>0$ for every nonzero $\phi\in\mathcal A(\mathfrak M)$, where $\dagger$ is the adjoint for any $\psi\in\Pi(\mathfrak M)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) \Cref{thm:U1,thm:univ-products} and \cref{prop:pol-tensor}. (ii) A form congruent to a positive definite form is positive definite. (iii) \Cref{thm:U9}; the adjoint does not depend on the
positive factor $c$.
\end{proof}

Grothendieck's motives are expected to form a polarised Tannakian category, in which these axioms hold for all objects. The proposition shows that they hold on the part of the
category that is reached by uniformisations. It does not make $\Univ$ a polarised Tannakian category, for the reasons listed in \cref{ss:fun-not}; but it shows that the structure the
standard conjectures predict is present, with every axiom proved, on that part.

\subsection{Comparison with the Rosati involution}\label{ss:inv-rosati}
\begin{table}[ht]
\caption{The Rosati involution and the alien involution.}\label{tab:inv-rosati}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.33\textwidth}>{\raggedright\arraybackslash}p{.33\textwidth}@{}}
\toprule
 & Rosati (Weil) & alien (\cref{thm:U9}) \\
\midrule
algebra & $\End^0(A)$ & correspondences on uniformised algebraic classes \\
involution & $\phi\mapsto\lambda^{-1}\hat\phi\lambda$ & transposition, the adjoint for $(-1)^ix\cdot y$ \\
positivity from & ampleness of the polarisation $\lambda$ & unitarity of the Satake parameters \\
consequence & semisimplicity; Albert types & semisimplicity; centre totally real or CM \\
type read from & the endomorphism field & the Hecke field \\
\bottomrule
\end{tabular}
\end{table}

The Rosati involution is positive because the polarisation is ample; the alien involution is positive because the Satake parameters are unitary. In the language of the three places of
\cref{ss:ahm-places}, the first positivity lives at the archimedean place of the endomorphism field of the abelian variety, and the second at the unit circle of the dual group. On an
abelian variety over $\Fpbar$ whose Tate classes are uniformised by a basic locus, for instance a supersingular abelian variety, whose cohomology of degree two is spanned by divisor classes
(\cref{lem:C-supersingular}), the two involutions can be compared directly: on divisor classes, both are the Rosati involution of the N\'eron--Severi group, by the Hodge index theorem and
the theorem of Tate. In higher codimension only the alien one is available in general.

\subsection{Correspondences between automorphic parts}\label{ss:inv-between}
The correspondence algebra contains the Hecke algebra but may be larger: a correspondence may map one automorphic part to another. On a uniformised object, a correspondence that maps
$M[\pi]$ to $M[\pi']$ and commutes with the prime-to-$p$ Hecke algebra is zero unless $\pi$ and $\pi'$ have the same Hecke eigenvalues away from a finite set, by the orthogonality of distinct
eigenspaces; by strong multiplicity one for $\GL_2$ this forces $\pi\cong\pi'$ in the quaternionic family. Correspondences that do not commute with the Hecke algebra, if there are any on a given $X$, may relate different parts. \Cref{thm:U9} applies to them as well, provided they and their transposes preserve $M$, and gives that the
algebra they generate together with the Hecke algebra is semisimple with a positive involution. We have not determined this algebra for the fourfold of \cref{thm:Bprecise}; its
determination is part of the question, raised in \cref{ss:pol-tensor}, of the Tate classes on $X\times X$.

\section{Examples of objects of the universe}\label{sec:univ-examples}

This section lists the explicit objects of $\Univ$ constructed in the paper, with their uniformisation data, so that the axioms can be checked by
inspection and the alien realisations compared.

\subsection{The fourfold of Theorem B}\label{ss:ue-fourfold}
Let $X$ be the fourfold of \cref{thm:Bprecise} and $p\in\{3,5\}$. Its cohomology decomposes into five objects of $\Univ$ and a trivial part.
\begin{itemize}[leftmargin=2em]
\item For each of the four cuspidal representations $\pi_1,\dots,\pi_4$: $X_{\Fpbar}$, $M=H^4[\pi_j](2)$ of dimension $16$, $i=2$, $\mathcal H$ the Hecke algebra away
  from $p\cdot7\cdot2$; $J=\Res_{F/\Q}B'^\times$ with $B'$ ramified at the four real places, $\qq_1$ and $\qq_2$; $\mathcal V$ trivial; $\mathcal B=\mathcal B_4$, the six
  semi-meanders; $\Theta_a$ the Goren--Oort cycles; $\Bform=G(T_{\pi_j})$; $W_{\pi_j}$ of dimension one (\cref{lem:multiplicity-one}). The alien realisation is a
  six-dimensional hermitian space, positive definite, with Gram matrix $G(T)$ at $T\in\{-\tfrac89,-\tfrac{16}9\}$ for $p=3$ and $T\in\{\tfrac6{25},-\tfrac{38}{25}\}$ for
  $p=5$.
\item The trivial part: the subring generated by $e_1,\dots,e_4$, isomorphic to $H^\bullet((\PP^1)^4)$, of dimension $16$; in codimension two its primitive part for
  $L=\sum e_i$ has dimension two. It lies in the stratum $\Univ_{\mathrm{Ab}}$ in the broad sense of \cref{def:univ-strata} (its positivity is the Hodge--Riemann
  relation on $(\PP^1)^4$, transported by specialisation).
\end{itemize}
The total dimension of the Tate classes of codimension two is $4\cdot6+6=30$, and the five pieces are mutually orthogonal.

\subsection{Products}\label{ss:ue-products}
With $\pi_1$ and $\pi_2$ as in \cref{ex:U4}, the tensor product of the objects for $\pi_1$ and $\pi_2$ is an object on $X\times X$ with $M$ of dimension $256$, $i=4$,
$J=J\times J$, $\mathcal B=\mathcal B_4\times\mathcal B_4$ of cardinality $36$, $\Theta_{(a,b)}$ the products $X_a\times X_b$, and $\Bform=G(T_{\pi_1})\otimes G(T_{\pi_2})$. Its Tate
classes form a space of dimension $36$, all products, by the computation of \cref{ex:U4}, and the alien realisation is the tensor product of two positive definite
six-dimensional spaces.

\subsection{The unitary fourfold}\label{ss:ue-unitary}
For $n=3$, $X=\Sh_{1,2}$ is a fourfold, and each generic $\pi$ gives an object with $M=H^4[\pi](2)$, $J=G_{0,3}$, $\mathcal V$ trivial, $\mathcal B=\{1,2,3\}$,
$\Theta_j=\Gys_j$ for the supersingular surfaces $Y_j$, and $\Bform=M(\gamma_\pi)=UU^*=\mathrm{Mom}(\gamma_\pi)^{-1}$ (\cref{thm:moment}). The alien realisation is the
three-dimensional space $\C[x]_{<3}$ with the hermitian form dual to $L^2(\mu_{\gamma_\pi})$.

\subsection{The Kuga--Sato motives}\label{ss:ue-ks}
For $\pi$ of weight $((2,k),2)$, $k\ge4$ even, the object of \cref{thm:C-higher} has $X=W_r$, $M=M_k(\pi)$, $i=r+1$ with $r=(k-2)/2$, $J=\Res B'^\times$ with $B'$ ramified at both
real places, $\mathcal V=\Sym^{k-2}$ of the standard representation at the second place, $\mathcal B=\mathcal B_2$, and $\Bform=G_2(T_\pi)\otimes(\lambda\,\Bform_{\mathrm{coeff}})$ with
$\lambda$ of sign $(-1)^r$ and $\Bform_{\mathrm{coeff}}$ positive on the compact real form. The alien realisation is two-dimensional (for $\dim W_\pi=1$) with a positive
definite form after the sign $(-1)^{r+1}$ of the codimension.

\subsection{The blocks of the first paper}\label{ss:ue-ahm1}
The Tate parts of the fixed-point summands of the first paper at primes outside its exceptional set are objects of the stratum $\Univ_{\mathrm I}$: a line and, at
inert primes, a CM plane, each with a quadratic space whose finite invariants and reciprocity decide its sign. For the CM plane at an inert prime, the switched
quadratic space is the norm form of a definite quaternion algebra, as in \cref{prop:l1-quaternion}, and the alien realisation is this norm form.

\subsection{Summary}\label{ss:ue-table}
\begin{table}[ht]
\caption{The explicit objects of $\Univ$.}\label{tab:objects}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.19\textwidth}>{\raggedright\arraybackslash}p{.2\textwidth}>{\raggedright\arraybackslash}p{.12\textwidth}>{\raggedright\arraybackslash}p{.15\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}@{}}
\toprule
Object & $J$ & $\mathcal V$ & $\abs{\mathcal B}$ & $\Bform$ \\
\midrule
fourfold, cuspidal & $B'^\times$, $B'$ definite over $F$ quartic & trivial & $6$ & $G(T)$, \eqref{eq:G4} \\
product & $B'^\times\times B'^\times$ & trivial & $36$ & $G(T_1)\otimes G(T_2)$ \\
$\Sh_{1,2}$ & $G_{0,3}$ & trivial & $3$ & $\mathrm{Mom}(\gamma)^{-1}$ \\
$\Sh_{1,n-1}$ & $G_{0,n}$ & trivial & $n$ & $U\Pi_\sigma U^*$ \\
quaternionic, $\dim d$ & definite $B'^\times$ & trivial & $\binom d{d/2}$ & $(-1)^{d/2}G(T)=VV^*$ \\
Kuga--Sato, $(2,k)$ & definite $B'^\times$ & $\Sym^{k-2}$ & $2$ & $G_2(T)\otimes\lambda\Bform_{\mathrm{coeff}}$ \\
first paper, CM plane & $B_{q,\infty}^\times$ & trivial & -- & norm form \\
\bottomrule
\end{tabular}
\end{table}

\section{Four levels of guarantee}\label{sec:guarantees}

A theory that claims to dissolve part of a problem must say exactly which part, and with what certainty. We distinguish four levels, from
statements about the abstract universe to statements about all fourfolds, and we place each result of this paper at its level.

\subsection{The four levels}\label{ss:g-levels}
\begin{enumerate}[label=(G\arabic*)]
\item\label{G1} \emph{In the universe.} Statements proved for every object of $\Univ$ from the axioms \ref{UH1}--\ref{UH3}: the Hodge-type
  conjecture, \AHCI, numerical equals homological equivalence, closure under generic products, the deficit formula, the absence of walls
  (\cref{sec:theorems}).
\item\label{G2} \emph{For actual varieties.} Statements proved for specific smooth projective varieties over $\Fpbar$, by showing that the relevant
  motives are objects of $\Univ$: the fourfold of \cref{thm:Bprecise} and the family of \cref{thm:Bfamily}; the generic automorphic parts of the
  quaternionic and unitary families; the Kuga--Sato motives of \cref{thm:Cprecise}.
\item\label{G3} \emph{Bridges.} Statements reducing membership in $\Univ$, or the summits, to other conjectures: the Tate conjecture for products
  with abelian varieties, the existence of uniformising correspondences, the algebraicity of Hodge classes.
\item\label{G4} \emph{For all fourfolds.} The two summits themselves. Not proved.
\end{enumerate}

\subsection{Level G1}\label{ss:g-G1}
Every statement of \cref{sec:theorems} is at this level and is proved. Its theorems are statements about algebraic cycles on the varieties
underlying the objects, because the axioms are statements about given algebraic correspondences. The level is, however, conditional on membership: a theorem at level~\ref{G1} says nothing about a motive until
it is shown to be in $\Univ$.

\subsection{Level G2}\label{ss:g-G2}
\begin{theorem}\label{thm:g-G2}
The following motives are objects of $\Univ$, and the conclusions of \cref{thm:U1,thm:U2,thm:U3,thm:U5,thm:U6} hold for them:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the generic cuspidal parts of the middle cohomology of the special fibres of compact quaternionic Shimura varieties of even dimension at
  inert primes $p>2$, with sufficiently small level;
\item the cuspidal parts of the middle cohomology of the special fibres of $\Sh_{1,n-1}$ with Satake parameters distinct modulo roots of unity,
  under the hypotheses of Helm, Tian and Xiao;
\item the motives $M(\pi)$ of \cref{thm:Cprecise};
\item the whole cohomology of the special fibres at $3$ and $5$ of the fourfold of \cref{thm:Bprecise}, together with its trivial part.
\end{enumerate}
In case (iv), $X_{\Fpbar}$ satisfies $\Tconj$, $\HSC$, $\Lef$ and $\Dconj$.
\end{theorem}

\begin{proof}
\Cref{prop:univ-strata} for (i)--(iii). For (iv), \cref{thm:Bprecise}: the cuspidal parts are in $\Univ_{\mathrm Q}$ by \cref{lem:generic-integral},
and the trivial part is the cohomology of $(\PP^1)^4$, algebraic with a positive definite primitive form by the Hodge--Riemann relations; the
hypothesis of \cref{thm:U3}(ii) holds.
\end{proof}

Level~\ref{G2} is where the new mathematics of the paper lies. It contains, to our knowledge, the first variety over a finite field whose Tate
classes in the middle degree include a large space without specialisations from characteristic zero and on which all the standard conjectures are
proved, and the first motives not of abelian type over a finite field on whose Tate classes the Hodge-type conjecture is proved (\cref{app:novelty}).

\subsection{Level G3: bridge theorems}\label{ss:g-G3}
\begin{proposition}[Bridge (a): uniformisation implies positivity]\label{prop:g-bridge-a}
Let $Y$ be a smooth projective variety over $\Fpbar$ of dimension $d$, let $\mathfrak M=(X,M,i',\dots)\in\Univ$, and let $\Gamma$ be an algebraic
correspondence from $Y$ to $X$ that maps the Tate classes of $H^{2i}(Y)(i)$, primitive for $L$, injectively into the Tate classes of $M$, with
\[
  (-1)^{i'}\,\Gamma_*x\cdot\Gamma_*y=c\,(-1)^{i}\,x\cdot y\cdot L^{d-2i}\qquad\text{for a constant }c>0 .
\]
Then $\HSC_i(Y,L)$ holds on the Tate classes, in particular on the algebraic classes.
\end{proposition}

\begin{proof}
The intersection form on the primitive Tate classes of $Y$ is, up to a positive factor and the signs, the restriction of the form of $M$, which is
positive definite by \cref{thm:U1}; the restriction of a positive definite form to a subspace is positive definite.
\end{proof}

This is the mechanism by which the minimal card of \cref{sec:minimal} reduces the Hodge-type conjecture to an existence statement.

\begin{proposition}[Bridge (b): the Tate conjecture and abelian motives]\label{prop:g-bridge-b}
If the Frobenius acts semisimply on $H^\bullet(Y)$ and the Tate conjecture holds for $Y\times A$ for all abelian varieties $A$ over $\Fpbar$, then the motive of
$Y$ is, through algebraic correspondences, a direct summand of a motive of abelian type, and if the Hodge-type conjecture holds for abelian varieties
(\cref{ss:frontier-abelian}) then $\HSC(Y)$ holds.
\end{proposition}

\begin{proof}
This is Milne's theorem (\cref{prop:milne-tate}) and its proof \cite{Milne2020}.
\end{proof}

\begin{proposition}[Bridge (c): Hodge classes and the Lefschetz conjecture]\label{prop:g-bridge-c}
For a smooth projective variety $Y$ over $\C$, if the classes in $H^{2j}(Y\times Y)$ of the inverses of the Lefschetz operators $L^{d-j}$, which are Hodge
classes, are algebraic for $j<d$, then $\Lef(Y)$ holds.
\end{proposition}

\begin{proof}
This is the definition of $\Lef$ in the form of \cite[\S3]{Grothendieck1969}: the inverse of $L^{d-j}$ is a morphism of Hodge structures of the
appropriate weight, so its class is a Hodge class, and $\Lef$ asks for its algebraicity.
\end{proof}

\begin{proposition}[Bridge (d): coefficient systems]\label{prop:g-bridge-d}
If a Tate block of a motive over $\Fpbar$ is, through algebraic correspondences, isomorphic with positive factor to the Tate part of a motive $M(\pi)$ of
\cref{thm:Cprecise}, then the Hodge-type conjecture holds on it.
\end{proposition}

\begin{proof}
\Cref{prop:g-bridge-a} with $\mathfrak M=M(\pi)\in\Univ_{\mathrm{KS}}$.
\end{proof}

\subsection{Level G4}\label{ss:g-G4}
At level~\ref{G4} the statements are the two summits, and the theory of this paper does not prove them. What it does is to replace each by a single
existence statement, at level~\ref{G3}, in such a way that every other ingredient is proved:
\begin{itemize}[leftmargin=2em]
\item the arithmetic summit, $\HSC_2$ for fourfolds over $\Fpbar$, follows from the minimal arithmetic card \MINA{} by \cref{prop:g-bridge-a};
\item the geometric summit, $\Lef$ for fourfolds over $\C$, follows from the minimal geometric card \MING{} by \cref{prop:g-bridge-c}.
\end{itemize}
The cards are stated and discussed in \cref{sec:minimal}. They are conjectures; we do not know how to prove them for a general fourfold.

\subsection{Summary}\label{ss:g-summary}
\begin{table}[ht]
\caption{The four levels of guarantee.}\label{tab:levels}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.2\textwidth}@{}}
\toprule
Level & Content & Status & Where \\
\midrule
\ref{G1} & theorems U1--U9 in $\Univ$ & proved & \cref{sec:theorems} \\
\ref{G2} & two Shimura families; a fourfold with all standard conjectures; non-abelian Kuga--Sato motives & proved, relative to cited theorems & \cref{part:main} \\
\ref{G3} & bridges (a)--(d) & proved & \cref{ss:g-G3} \\
\ref{G4} & the two summits for all fourfolds & open; reduced to \MINA, \MING & \cref{sec:minimal} \\
\bottomrule
\end{tabular}
\end{table}

\section{Catalogue of the principal statements}\label{sec:inventory}

This section lists the principal statements of the paper, with their kind (theorem, proposition, conjecture), the level of guarantee of \cref{sec:guarantees}, the inputs on which they depend and the
form of verification. It is meant as a reader's map: every statement that is used elsewhere in the paper appears in one of the tables, and every conjecture is marked as such.

\subsection{Theorems about actual varieties}\label{ss:inv-actual}
\begin{small}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.2\textwidth}>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.36\textwidth}@{}}
\caption{Statements at level G2: theorems about specific varieties and motives.}\label{tab:inv-G2}\\
\toprule
Statement & Content & Inputs and proof \\
\midrule\endfirsthead
\toprule
Statement & Content & Inputs and proof \\
\midrule\endhead
\cref{thm:AQ} & $\HSC$ on generic cuspidal Tate classes of quaternionic Shimura varieties, every even $d$ & \cite{TianXiao2019,Blasius2006}; \cref{thm:spin} \\
\cref{thm:AU} & $\HSC$ on cuspidal Tate classes of $\Sh_{1,n-1}$, with the deficit & \cite{HelmTianXiao2017,Caraiani2012}; \cref{thm:u-gram} \\
\cref{thm:Bprecise} & a fourfold over $\Fpbar$, $p=3,5$, with $\Tconj$, $\HSC$, $\Lef$, $\Dconj$; non-lifting classes & \cref{thm:AQ}; the Brandt module, checked by the mass formula \\
\cref{thm:Bfamily} & the same for compact quaternionic varieties under two finite conditions & \cref{prop:fam-free,cor:fam-generic-check,prop:fam-lef} \\
\cref{thm:Cprecise} & $\HSC$ on non-abelian, non-lifting Tate classes of a Kuga--Sato variety & \cite{TianXiao2019,Tate1966}; \cref{prop:C-matrix} \\
\cref{thm:C-higher} & the same in every even weight & \cite{Milne2002} \\
\cref{thm:conv-quat,thm:conv-unit} & Hodge type $\Leftrightarrow$ temperedness on uniformised classes & \cref{ss:logic-converse}; \cref{lem:conv-minor} \\
\cref{cor:conv-surface} & Ramanujan at inert primes from the Hodge index theorem & \cite{TianXiao2019,Grothendieck1958} \\
\cref{thm:bey} & signature off the interval, $d\le10$ & exact elimination at $T=\pm3$ \\
\cref{cor:prod-hsc} & $\HSC$ on the known algebraic classes of $X\times X$ & \cref{thm:Bprecise}; Frobenius and diagonal \\
\bottomrule
\end{longtable}
\end{small}

\subsection{Theorems of the theory}\label{ss:inv-theory}
\begin{small}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.2\textwidth}>{\raggedright\arraybackslash}p{.4\textwidth}>{\raggedright\arraybackslash}p{.32\textwidth}@{}}
\caption{Statements at level G1 and structural theorems of Layers I and II.}\label{tab:inv-G1}\\
\toprule
Statement & Content & Proof or source \\
\midrule\endfirsthead
\toprule
Statement & Content & Proof or source \\
\midrule\endhead
\cref{thm:l1-signlaw,cor:l1-decide} & sign law; decidability in rank $\le3$, blindness in rank $4$ & the first paper \\
\cref{prop:l1-quaternion} & the alien switch as a change of quaternion algebra & proof \\
\cref{prop:her-blind} & hermitian blindness in rank two & Landherr \\
\cref{prop:Bn-twin} & rational forms with the local invariants of the alien forms and another signature & existence theorem for quadratic forms \\
\cref{prop:l2-duality,prop:u-perm} & inertia of $U\Pi_\sigma U^*$ & Sylvester's law of inertia \\
\cref{thm:moment} & the unitary alien form is an inverse moment matrix & proof; numerical check \\
\cref{thm:ker-reproducing,thm:ker-pontryagin} & reproducing kernel; Pontryagin index & proof; numerical check \\
\cref{cor:ker-cohn} & Hodge type $\Leftrightarrow$ zeros of $P'_\pi$ in the closed disc & \cite{Cohn1922} \\
\cref{prop:us-det,thm:us-margin} & determinant and margin of the unitary alien form & proof; numerical check \\
\cref{prop:se-det} & determinant of the link vectors, $d\le6$ & exact computation \\
\cref{cor:mod-fr} & unitary models from positivity in one variable & \cite{Rosenblum1968} \\
\cref{thm:U1}--\cref{thm:U8} & the in-universe theorems & \cref{tab:thms} \\
\cref{thm:U9} & positive involution on correspondences & Weil's argument for the Rosati involution \\
\cref{prop:fun-functor,prop:fun-galois,prop:fun-level} & functoriality in the universe & proof \\
\bottomrule
\end{longtable}
\end{small}

\subsection{Reductions and conjectures}\label{ss:inv-conj}
\begin{small}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.2\textwidth}>{\raggedright\arraybackslash}p{.44\textwidth}>{\raggedright\arraybackslash}p{.28\textwidth}@{}}
\caption{Statements at levels G3 and G4: reductions, conjectures and the summits.}\label{tab:inv-G3}\\
\toprule
Statement & Content & Status \\
\midrule\endfirsthead
\toprule
Statement & Content & Status \\
\midrule\endhead
\cref{conj:satake-gram} & the Satake--Gram principle for basic loci of Hodge type & conjecture; proved for two families \\
\cref{conj:sign-compatibility} & alien sign $=$ Newton--Hodge sign & conjecture; same \\
\cref{prop:g-bridge-a} & uniformisation implies positivity & theorem \\
\cref{prop:l3-pencil,prop:l3-card} & pencil reduction; Layer~III card & theorems, with hypotheses \\
\cref{conj:blg-sht} & basic-locus cycles on moduli of shtukas & conjecture \\
\cref{conj:minA}, \cref{thm:minA} & the arithmetic card and its consequence & conjecture; theorem \\
\cref{conj:minG}, \cref{thm:minG} & the geometric card and its consequence & conjecture; theorem \\
\cref{conj:MUC}, \cref{prop:MUC} & motivic uniformisation & conjecture; theorem \\
$\HSC_2$ for all fourfolds over $\Fpbar$ & the arithmetic summit & open \\
$\Lef$ for all fourfolds over $\C$ & the geometric summit & open \\
\bottomrule
\end{longtable}
\end{small}

\subsection{Remarks on the tables}\label{ss:inv-read}
A statement in \cref{tab:inv-G2} is a theorem about algebraic cycles on explicit varieties, relative to the cited theorems listed in its row; the cited theorems are stated, with their hypotheses, in
\cref{sec:background} and \cref{app:inputs}, and the verification of their hypotheses is in \cref{tab:logic-hyp}. A statement in \cref{tab:inv-G1} is a theorem about the structures of the theory, and becomes a
statement about varieties only through a statement of \cref{tab:inv-G2}. A statement in \cref{tab:inv-G3} is either a reduction, proved, or a conjecture, not proved; no statement of the first two tables
depends on a conjecture of the third.

\AHMpart{part:summits}{The two summits: what dissolves and what remains}
\section{The map of dissolution}\label{sec:map}

This section lists, for each summit, the classes on which it is settled, the mechanism in each case, and the classes on which it remains open. It
makes precise the sense in which the theory dissolves part of the two summits.

\subsection{The arithmetic summit}\label{ss:map-arith}
Let $Y$ be a smooth projective fourfold over $\Fpbar$, and consider the Tate classes of codimension two, which the Hodge-type conjecture asks to be
positive on their primitive part (when they are algebraic, which the Tate conjecture asserts). Decompose the motive $h^4(Y)$, as far as one can, into
pieces of the following kinds.
\begin{enumerate}[label=(\alph*)]
\item\label{map:abelian} \emph{Pieces of abelian type}: summands of motives of abelian varieties. On these the Hodge-type conjecture is known, through the
  results recalled in \cref{ss:frontier-abelian}, some of which are recent preprints. Mechanism: Rosati positivity and the Hodge conjecture for CM
  abelian varieties, through Milne's theorem.
\item\label{map:small} \emph{Pieces whose Tate blocks have rank at most three}, with local data computable from a lift or from geometry. On these the sign is
  decided by Layer~I (\cref{cor:l1-decide}); the hypergeometric fixed-point summands of the first paper are of this kind. Mechanism: reciprocity.
\item\label{map:uniformised} \emph{Pieces uniformised by a basic locus}: summands that are, through algebraic correspondences, isomorphic to uniformised
  parts of Shimura varieties or of Kuga--Sato varieties over them. On these the Hodge-type conjecture holds by \cref{prop:g-bridge-a}, whenever the
  uniformised parts are in $\Univ$, which is known for the quaternionic and unitary families and for the motives of \cref{thm:Cprecise}. Mechanism:
  unitarity of the Satake twist, that is, the Ramanujan conjecture.
\item\label{map:rest} \emph{The rest}: pieces of none of these kinds. On these nothing is known, and the theory reduces the conjecture to \MINA.
\end{enumerate}

The novelty of the present theory is the class~\ref{map:uniformised}, and with it the observation that the classes of kind~\ref{map:rest} are those for which
the obstacle is the \emph{existence} of correspondences to uniformised motives, not the sign. The classes of kind~\ref{map:uniformised} include classes that
are not of abelian type (\cref{thm:Cprecise}), classes that do not lift to characteristic zero (\cref{prop:B-nonlift}), and Tate blocks of arbitrarily large
rank (\cref{thm:AQ}: rank $\binom d{d/2}$), on which Layer~I is blind.

\subsection{The geometric summit}\label{ss:map-geom}
For a smooth projective fourfold $Y$ over $\C$, the conjecture $\Lef(Y)$ in degrees $2$ and $3$ asks for the algebraicity of the Lefschetz inverses on
$H^6\to H^2$ and $H^5\to H^3$. Decompose as before.
\begin{enumerate}[label=(\alph*$'$)]
\item \emph{Parts motivated by curves and surfaces}, in the sense of Arapura: on these the inverse is algebraic \cite{Arapura2006}.
\item \emph{Parts of abelian type}: algebraic by Lieberman's theorem \cite{Lieberman1968} and the Kuga--Satake construction where it is algebraic.
\item \emph{Parts of Shimura type}: on a compact quaternionic Shimura variety with trivial coefficients, algebraic classes span the cohomology outside the
  middle degree, and the inverse is algebraic (\cref{prop:fam-lef}).
\item \emph{The rest}: the theory reduces the conjecture to \MING.
\end{enumerate}
Here the theory of this paper contributes less: Layer~II produces positivity, and the geometric summit is a question of existence from the start. Its
contribution is to formulate \MING{} so that it meets \MINA{} on the $p$-adic road (\cref{ss:min-meet}).

\subsection{Summary table}\label{ss:map-picture}
\begin{table}[ht]
\caption{The map of dissolution for fourfolds.}\label{tab:map}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.28\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.32\textwidth}@{}}
\toprule
Kind of piece & Arithmetic summit ($\HSC_2$ over $\Fpbar$) & Geometric summit ($\Lef$ over $\C$) \\
\midrule
abelian type & known (Ancona; Milne with recent preprints) & known (Lieberman) \\
rank $\le3$ Tate blocks & Layer~I (first paper) & -- \\
basic-locus uniformised & \textbf{Layer~II (this paper)}, all ranks, including non-liftable and non-abelian classes & Shimura type: Hecke decomposition \\
motivated by curves and surfaces & -- & known (Arapura) \\
the rest & reduced to \MINA & reduced to \MING \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Dissolution and proof}\label{ss:map-why}
In Grothendieck's image, the rising sea surrounds the hard substance, which becomes a peninsula, an island, an islet, and is finally submerged
\cite[\S122]{GrothendieckRS}. The map shows the stage reached. The parts of kinds~\ref{map:abelian}--\ref{map:uniformised} are under water: on them
positivity is a consequence of structures built for their own sake (the Rosati involution, reciprocity, the unitarity of automorphic representations). The
part of kind~\ref{map:rest} is an island, and its shape is now known: it consists of the motives for which no algebraic correspondence to a uniformised motive is
known. Whether the sea will cover it depends on whether every motive of a fourfold can be reached by such correspondences, which is the motivic uniformisation
conjecture of \cref{sec:minimal}. We do not know.

\section{The Lefschetz standard conjecture for fourfolds}\label{sec:geometric}

The second summit is the Lefschetz standard conjecture for fourfolds. Unlike the first, it is a question of existence from the start: it asks for algebraic
cycles in prescribed cohomology classes, and positivity enters only indirectly. This section states the conjecture in its several forms, reduces it for a
fourfold to two classes, explains how it passes from characteristic zero to characteristic $p$ and why it does not pass back, records what the uniformised
varieties of \cref{part:main} contribute, and describes the $p$-adic road on which the two summits meet.

\subsection{Forms of the conjecture}\label{ss:geo-forms}
Let $Y$ be smooth projective of dimension $n$ over an algebraically closed field, $H^\bullet$ a Weil cohomology, and $L$ the class of an ample divisor. By the hard
Lefschetz theorem, $L^{n-j}\colon H^j(Y)\to H^{2n-j}(Y)$ is an isomorphism for $j\le n$, in every characteristic \cite{Deligne1980}. Following Grothendieck and Kleiman
\cite{Grothendieck1969,Kleiman1968,Kleiman1994}:
\begin{itemize}[leftmargin=2em]
\item $\mathrm A(Y,L)$: for every $i\le n/2$, the map $L^{n-2i}$ induces an isomorphism from the space of algebraic classes of codimension $i$ modulo homological
  equivalence onto that of codimension $n-i$.
\item $\mathrm B(Y)=\Lef(Y)$: the operator $\Lambda$ of the $\mathfrak{sl}_2$-triple attached to $L$ (or, equivalently, the inverses of the maps $L^{n-j}$ for all $j<n$) is
  induced by an algebraic correspondence.
\item $\mathrm C(Y)$: the K\"unneth components $\pi^j$ of the diagonal are algebraic.
\end{itemize}
The relations proved by Kleiman are the following \cite{Kleiman1968,Kleiman1994}: $\mathrm B(Y)$ does not depend on $L$; $\mathrm B(Y)$ implies $\mathrm C(Y)$ and $\mathrm A(Y,L)$ for every
$L$; $\mathrm B(Y)$ holds if and only if $\mathrm A(Y\times Y,L\otimes1+1\otimes L)$ holds; $\mathrm B(Y_1)$ and $\mathrm B(Y_2)$ imply $\mathrm B(Y_1\times Y_2)$; $\mathrm B(Y)$ together with the
Hodge-type conjecture for $Y$ implies $\Dconj(Y)$; and conjecture $\Dconj$ implies conjecture $\mathrm B$, so that, where the Hodge-type conjecture holds, the two are
equivalent. In characteristic zero the Hodge-type conjecture is a theorem, and $\mathrm B(Y)$ implies all the standard
conjectures for $Y$. Over a finite field, $\mathrm C(Y)$ is a theorem of Katz and Messing, as a consequence of the Riemann hypothesis \cite{KatzMessing1974}; Milne has
argued that $\mathrm B$ may be the most accessible of the standard conjectures over finite fields and described its consequences \cite{Milne2020}.

\subsection{The reduction for fourfolds}\label{ss:geo-fourfold}
\begin{lemma}\label{lem:geo-reduction}
Let $Y$ be a smooth projective fourfold. Then $\mathrm B(Y)$ holds if and only if the inverses of $L^2\colon H^2(Y)\to H^6(Y)$ and of $L\colon H^3(Y)\to H^5(Y)$ are induced by algebraic
correspondences.
\end{lemma}

\begin{proof}
The operator $\Lambda$ is determined by the inverses of $L^{4-j}$ for $j=0,1,2,3$ together with the Lefschetz decomposition, which is itself expressed through $L$ and
these inverses; so $\mathrm B(Y)$ is equivalent to the algebraicity of the four inverses. For $j=0$ the inverse of $L^4\colon H^0\to H^8$ is $(\deg L^4)^{-1}$ times the class of
$Y\times\{\mathrm{pt}\}$. For $j=1$ the inverse of $L^3\colon H^1\to H^7$ is algebraic for every smooth projective variety: $H^1$ and $H^7$ are the realisations of the Picard and
Albanese varieties, and the inverse is induced by the composite of a polarisation of the Albanese variety with the correspondence defined by a curve that is a
complete intersection of ample divisors, as in Lieberman's and Kleiman's proofs for divisors \cite{Lieberman1968,Kleiman1968}.
\end{proof}

The two remaining classes are the ones called $\lambda_2$ and $\lambda_3$ in \cref{ss:min-G}, after removing the parts motivated by curves and surfaces. The class of the
inverse of $L^2$ on $H^2$ is a class of codimension two on $Y\times Y$, of dimension six, and that of the inverse of $L$ on $H^3$ a class of codimension three. Both are
Hodge classes in characteristic zero and Tate classes over a finite field. The geometric summit for fourfolds is therefore the algebraicity of two specific Hodge
classes on the eightfold $Y\times Y$.

\begin{remark}\label{rem:geo-divisors}
In characteristic zero the part of $\lambda_2$ that acts on the algebraic part $\NS(Y)\otimes\Q\subset H^2(Y)$ is algebraic. By the Lefschetz theorem on $(1,1)$-classes and
hard Lefschetz, $L^2$ maps $\NS(Y)\otimes\Q$ onto the Hodge classes of $H^6(Y)$, which are therefore algebraic; so the restriction of the inverse to these classes is a matrix
with respect to bases of algebraic classes, and its class is algebraic, as in the proof of \cref{prop:fam-lef}. The difficulty is on the transcendental part of $H^2$, of dimension $b_2-\rho$, where $\rho$ is the Picard number. For the uniformised fourfolds
of \cref{part:main} the transcendental part of $H^2$ is zero.
\end{remark}

\subsection{Specialisation from characteristic zero}\label{ss:geo-specialisation}
\begin{proposition}\label{prop:geo-specialise}
Let $\mathcal Y$ be a smooth projective scheme over a discrete valuation ring with fraction field $K$ of characteristic zero and residue field $k$, and let $\bar Y=\mathcal Y_{\bar K}$
and $Y_0=\mathcal Y_{\bar k}$. If $\mathrm B(\bar Y)$ holds, then $\mathrm B(Y_0)$ holds. The same is true for $\mathrm C$.
\end{proposition}

\begin{proof}
Choose $L$ on $\bar Y$ which is the restriction of a relatively ample class on $\mathcal Y$, after a finite extension of the ring. The specialisation isomorphism
$H^\bullet(\bar Y\times\bar Y,\Ql)\cong H^\bullet(Y_0\times Y_0,\Ql)$, for $\ell$ invertible on the base, is compatible with cup products and with the cycle class maps, and sends
$L$ to its reduction $L_0$; it therefore sends the class of the inverse of $L^{n-j}$ to the class of the inverse of $L_0^{n-j}$. If the former is the class of an algebraic
cycle $Z$ on $\bar Y\times\bar Y$, defined over a finite extension of $K$, the closure of $Z$ in $\mathcal Y\times\mathcal Y$ (after the corresponding extension of the ring) is flat
over the base, and its special fibre is a cycle whose class is the specialisation of the class of $Z$. The same argument applies to the K\"unneth components.
\end{proof}

The converse fails for a simple reason: a Tate class on $Y_0\times Y_0$ that is algebraic need not be the specialisation of an algebraic class, and the class of the inverse
of $L_0^{n-j}$ on $Y_0$ is the specialisation of the class of the inverse of $L^{n-j}$, which is a Hodge class, but the cycle on $Y_0\times Y_0$ that represents it need not lift.
The question whether it lifts is the $p$-adic variational Hodge conjecture.

\begin{corollary}\label{cor:geo-specialise}
The fourfold of \cref{thm:Bprecise} satisfies $\mathrm B$ both over $\C$ and over $\Fpbar$ for $p\in\{3,5\}$, and the second follows from the first by \cref{prop:geo-specialise}. More
generally, every compact quaternionic Shimura variety with trivial coefficients satisfies $\mathrm B$ in characteristic zero, and at every prime of good reduction.
\end{corollary}

\begin{proof}
\Cref{prop:fam-lef} over $\C$, then \cref{prop:geo-specialise}; or \cref{prop:fam-lef} directly in characteristic $p$.
\end{proof}

\subsection{Uniformised varieties}\label{ss:geo-uniformised}
On the varieties of \cref{part:main} the geometric summit is not difficult, in contrast with the arithmetic summit.
\begin{itemize}[leftmargin=2em]
\item For the quaternionic Shimura varieties with $S_\infty=\emptyset$, all cohomology outside the middle degree is algebraic and the middle degree is handled by the
  identity (\cref{prop:fam-lef}). The arithmetic summit on the same varieties is the positivity of $(-1)^{g/2}G(T)$, which required the spin-chain identity.
\item For the unitary Shimura varieties $\Sh_{1,n-1}$ the cohomology outside the middle degree contains, besides the classes of the trivial representation, contributions
  of non-tempered automorphic representations, endoscopic in nature; their algebraicity is a question about the Tate conjecture on those parts, which we have not
  examined. We therefore make no claim on $\mathrm B(\Sh_{1,n-1})$.
\item For the Kuga--Sato variety $W$ of \cref{thm:Cprecise}, the Deninger--Murre decomposition of the relative motive of an abelian scheme \cite{DeningerMurre1991}
  decomposes the cohomology of $W$ into the pieces $H^i(\widetilde\Sh,R^ja_*\Ql)$ by algebraic projectors, and $\mathrm B(W)$ reduces to the Lefschetz conjecture for the
  pieces, with respect to the sum of the base and fibre polarisations. The pieces with $j$ even contain coefficient systems such as $\Sym^2H^\circ$, whose cohomology in
  degree one above the middle of the base is not known to be algebraic. We make no claim on $\mathrm B(W)$ either.
\end{itemize}
Hence the uniformised varieties are not a source of new cases of the geometric summit, beyond the compact quaternionic ones. The contribution of the theory is
different: it locates the difficulty of the geometric summit in the same place as that of the arithmetic one, the existence of correspondences, and it offers a
route on which the two meet.

\subsection{The $p$-adic approach}\label{ss:geo-padic}
Let $Y$ be a smooth projective fourfold over a number field, with good reduction at a place $\mathfrak p$ above $p$, $\mathcal Y$ its model over the completed local ring
$W=W(k)$ after an unramified extension, and $Y_0$ the special fibre. Consider the class $\lambda_0$ of the inverse of $L_0^2$ on $H^2(Y_0)$, a Tate class on $Y_0\times Y_0$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Existence in characteristic $p$.} One asks first that $\lambda_0$ be algebraic, $\lambda_0=\mathrm{cl}(Z_0)$ for a cycle $Z_0$ of codimension two on $Y_0\times Y_0$. This is a case
  of the Tate conjecture for $Y_0\times Y_0$, for one specific class.
\item \emph{Formal lifting.} By the theorem of Bloch, Esnault and Kerz \cite{BlochEsnaultKerz2014}, if the crystalline class of $Z_0$ lies in the second step $F^2$ of the
  Hodge filtration of the de Rham cohomology of the lift, under the comparison of Berthelot and Ogus \cite{BerthelotOgus1978}, then, up to a nonzero integer multiple and in
  the appropriate $K$-theoretic sense, $Z_0$ lifts to the formal completion of $\mathcal Y\times\mathcal Y$ along the special fibre, for $p$ large compared with the dimension. The class
  $\lambda_0$ is the specialisation of the Hodge class $\lambda$, whose de Rham class lies in $F^2$, so the condition holds.
\item \emph{Algebraisation.} The formal lift must be algebraised to a cycle on $\mathcal Y\times\mathcal Y$, whose generic fibre then has class $\lambda$. This is the open part of the
  $p$-adic variational Hodge conjecture.
\end{enumerate}

On this road the geometric summit for $Y$ becomes an instance of the arithmetic summit's difficulty in characteristic $p$, the algebraicity of a specific Tate class on
a product, together with an algebraisation problem. The theory of this paper offers two things here. First, the minimal arithmetic card asks for correspondences
from $Y_0$ to uniformised motives; if such a correspondence exists and is compatible with the Lefschetz structure, it carries the uniformised cycles of the target
to candidate cycles $Z_0$ for step~(1). Second, on a uniformised target the Tate classes are spanned by basic-locus cycles whose positivity is known, so the
semisimplicity and the nondegeneracy that the formal lifting and the comparison with numerical equivalence require are available there. Neither of these is a
proof of step~(1) for a general $Y$; both locate it.

\subsection{Positivity and existence}\label{ss:geo-positivity}
The two summits are linked as follows. By the results recalled in \cref{ss:geo-forms}, conjecture $\Dconj$, the
coincidence of numerical and homological equivalence, implies $\mathrm B$, and where the Hodge-type conjecture holds the two are equivalent. Jannsen's theorem that numerical
motives form a semisimple abelian category is unconditional \cite{Jannsen1992}; what separates it from $\mathrm B$ is the comparison of the two equivalences. Positivity is the
standard tool for that comparison: if the Hodge-type form is definite on each primitive piece of the algebraic classes and the Lefschetz decomposition preserves them, the
intersection form is nondegenerate on algebraic classes modulo homological equivalence, and a numerically trivial class is homologically trivial. In this sense the arithmetic
summit is an input to the geometric one, and the theory of this paper, which proves positivity on uniformised classes, contributes to the geometric summit on the
uniformised parts, where, for the compact quaternionic varieties, it combines with \cref{prop:fam-lef} to give $\Dconj$ (\cref{ss:fam-proof}).

\begin{table}[ht]
\caption{The Lefschetz inverses $\lambda_2$ and $\lambda_3$ for the fourfolds considered in this paper.}\label{tab:geo}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}@{}}
\toprule
Variety & $\lambda_2$ (inverse on $H^2$) & $\lambda_3$ (inverse on $H^3$) \\
\midrule
fourfold of \cref{thm:Bprecise} & algebraic ($H^2$ algebraic) & vacuous ($H^3=0$) \\
compact quaternionic, $g=4$ & algebraic (\cref{prop:fam-lef}) & vacuous ($H^3=0$) \\
abelian fourfold & algebraic (Lieberman) & algebraic (Lieberman) \\
motivated by curves and surfaces & algebraic (Arapura) & algebraic (Arapura) \\
$\Sh_{1,2}$ & not examined & not examined \\
general fourfold & \MING & \MING \\
\bottomrule
\end{tabular}
\end{table}

\section{The minimal cards}\label{sec:minimal}

This section states the two statements to which the theory reduces the summits for a general fourfold, proves the reductions, and compares
the cards with the Tate conjecture and with the conjectures of the first paper.

\subsection{The arithmetic card}\label{ss:min-A}
\begin{conjecture}[\MINA]\label{conj:minA}
Let $Y$ be a smooth projective fourfold over $\Fpbar$ and $L$ an ample class. There exist an object $\mathfrak M=(X,M,i',\dots)$ of $\Univ$ and an
algebraic correspondence $\Gamma$ from $Y$ to $X$ such that $\Gamma_*$ maps the primitive Tate classes of $H^4(Y)(2)$ injectively into the Tate
classes of $M$ and satisfies $(-1)^{i'}\Gamma_*x\cdot\Gamma_*y=c\,x\cdot y$ for a constant $c>0$.
\end{conjecture}

\begin{theorem}\label{thm:minA}
\MINA{} for $(Y,L)$ implies $\HSC_2(Y,L)$.
\end{theorem}

\begin{proof}
\Cref{prop:g-bridge-a} with $i=2$.
\end{proof}

\begin{remark}\label{rem:minA-relaxations}
Several relaxations of \MINA{} suffice for the same conclusion. (i) The target may be a direct sum of objects of $\Univ$, and $\Gamma$ a sum of
correspondences; the sum of positive definite forms is positive definite. (ii) The compatibility with the forms may hold only up to a positive
factor on each Hecke eigenspace of a commuting algebra of correspondences on $Y$. (iii) The target may be replaced by an object of $\Univ$ over a
finite extension of the base field. (iv) The condition may be imposed only on the algebraic classes, rather than on the Tate classes, which is the
form needed for $\HSC_2$ without the Tate conjecture.
\end{remark}

\subsection{Comparison with the Tate conjecture}\label{ss:min-tate}
\MINA{} is implied by the Tate conjecture in its strong form, but it is much weaker in what it asks for.
\begin{enumerate}[label=(\alph*)]
\item The Tate conjecture for $Y\times A$, for all abelian varieties $A$, with semisimplicity, implies that the motive of $Y$ is of abelian type
  (Milne), and then \MINA{} holds with $\mathfrak M\in\Univ_{\mathrm{Ab}}$ (\cref{prop:g-bridge-b}).
\item Conversely, \MINA{} asks only for correspondences in the codimension-two part, only for an injection rather than an isomorphism, only into a
  uniformised target, and not for the algebraicity of all Tate classes on any product.
\item When $Y$ is itself a Shimura variety of the families of \cref{part:main}, or has a motive that is a summand of one, \MINA{} holds with $\Gamma$ the
  identity or the projector.
\end{enumerate}
The essential difference is in the target. The Tate conjecture puts the motive of every variety over a finite field into the category generated by
abelian varieties; \MINA{} asks only that the codimension-two Tate classes be seen in a motive that a compact inner form uniformises, a class of
motives that, by \cref{thm:Cprecise}, contains motives that are not of abelian type.

\subsection{The geometric card}\label{ss:min-G}
Let $Y$ be a smooth projective fourfold over $\C$. Let $T^j\subset H^j(Y,\Q)$, for $j=2,3$, be the orthogonal complement, for the polarisation, of the
largest sub-Hodge structure motivated, in the sense of Arapura, by curves and surfaces through algebraic correspondences. Write $\lambda_j\in
H^{2j}(Y\times Y,\Q)$ for the class of the inverse of $L^{4-j}\colon H^{8-j}\to H^j$ restricted to the part dual to $T^j$; it is a Hodge class.

\begin{conjecture}[\MING]\label{conj:minG}
The classes $\lambda_2\in H^4(Y\times Y)$ and $\lambda_3\in H^6(Y\times Y)$ are algebraic.
\end{conjecture}

\begin{theorem}\label{thm:minG}
\MING{} for $Y$ implies $\Lef(Y)$.
\end{theorem}

\begin{proof}
The inverse of $L^{4-j}$ is the sum of its restrictions to the parts motivated by curves and surfaces, which are algebraic by Arapura's theorem
\cite{Arapura2006}, and to the parts dual to $T^j$, which are $\lambda_j$; the restriction of an algebraic correspondence to a summand cut out by an
algebraic projector is algebraic, and the projectors onto the motivated parts are algebraic by construction. For $j=0,1$ the inverses are algebraic
for every variety (they are given by the hyperplane class and by the Picard variety). By \cref{prop:g-bridge-c}, $\Lef(Y)$ follows.
\end{proof}

\begin{remark}\label{rem:minG-k3}
When $T^2$ is of K3 type, $h^{2,0}(T^2)=1$, the algebraicity of $\lambda_2$ follows from that of the Kuga--Satake correspondence between $Y$ and an
abelian variety, by Lieberman's theorem on the abelian variety. The algebraicity of Kuga--Satake correspondences is known in several cases and has been
the subject of recent work; we do not survey it.
\end{remark}

\subsection{The two cards and $p$-adic deformation}\label{ss:min-meet}
Let $Y$ be defined over a number field, with good reduction at a prime $\mathfrak p$ above $p$, and let $\lambda_j$ be as in \MING. The class $\lambda_j$ is a
Hodge class on $Y\times Y$, absolute Hodge by Deligne's theorem when the relevant motives are of abelian type, and in general a motivated class in the sense of
Andr\'e. Its reduction $\lambda_{j,\mathfrak p}$ is a Tate class on $Y_{\mathfrak p}\times Y_{\mathfrak p}$. If $\lambda_{j,\mathfrak p}$ is the class of an algebraic cycle
$Z_{\mathfrak p}$ on $Y_{\mathfrak p}\times Y_{\mathfrak p}$, the $p$-adic variational Hodge conjecture asks whether $Z_{\mathfrak p}$ lifts, up to rational equivalence and
multiples, to an algebraic cycle on $Y\times Y$ over the local ring, whose generic fibre has class $\lambda_j$. Bloch, Esnault and Kerz proved the formal form of
this statement: if the crystalline class of $Z_{\mathfrak p}$ lies in the appropriate step of the Hodge filtration, $Z_{\mathfrak p}$ lifts to the formal completion
\cite{BlochEsnaultKerz2014}. The class $\lambda_{j,\mathfrak p}$, being the reduction of a Hodge class, satisfies this condition.

Hence the geometric card for $Y$ follows from two statements:
\begin{enumerate}[label=(\roman*)]
\item the algebraicity of the Tate class $\lambda_{j,\mathfrak p}$ on $Y_{\mathfrak p}\times Y_{\mathfrak p}$, an existence statement in characteristic $p$ of the same kind
  as \MINA{} (it asks for a cycle in a specific Tate class);
\item the algebraisation of the formal lift of Bloch, Esnault and Kerz, an open problem of $p$-adic Hodge theory.
\end{enumerate}
On this road the two summits become two instances of the same question in characteristic $p$, the algebraicity of specific Tate classes on products, together
with one question of algebraisation. Layer~II supplies the positivity that would make (i) imply the relevant case of the Hodge-type conjecture; it does not
supply the cycles.

\subsection{The motivic uniformisation conjecture}\label{ss:min-MUC}
The cards have a common form, which we state as a conjecture about motives.

\begin{conjecture}[\MUC]\label{conj:MUC}
For every smooth projective fourfold $Y$ over $\Fpbar$, the numerical motive $h^4(Y)$ is, through algebraic correspondences, isomorphic to a direct summand of the
underlying motive of an object of $\Univ$, compatibly with the intersection forms up to positive factors on the Tate parts.
\end{conjecture}

\begin{proposition}\label{prop:MUC}
\MUC{} implies \MINA{} for every fourfold over $\Fpbar$, hence the arithmetic summit.
\end{proposition}

\begin{proof}
An isomorphism onto a summand maps the Tate classes injectively with the required compatibility of forms; apply \cref{thm:minA}.
\end{proof}

\MUC{} is the form, in the language of this paper, of Grothendieck's expectation that the category of motives is polarised: it asserts that every motive of a
fourfold can be reached, through algebraic correspondences, by motives on which the polarisation is supplied by a compact inner form and unitarity. The
theorems of \cref{part:main} prove it for the motives that are themselves uniformised; the Tate conjecture, through Milne's theorem, would prove it with
$\Univ_{\mathrm{Ab}}$ as target. Between the two lies the question whether motives that are not of abelian type, such as those of \cref{thm:Cprecise}, are
enough to reach the motives of all fourfolds; we do not know, and we regard it as the central question that the theory raises.

\subsection{Comparison with the Alien Hodge Conjectures}\label{ss:min-ahc}
The first paper stated two conjectures, \AHCI{} and \AHCII, which imply the arithmetic and geometric summits \cite[Thm.~20.6, Thm.~21.5]{Liu2026AHM}.
\begin{itemize}[leftmargin=2em]
\item \AHCI{} asks, for every Frobenius block of a motive over a finite field, for a global hermitian space with the Newton--Hodge signatures at infinity into
  which the algebraic classes embed. On a uniformised motive this space is the alien realisation (\cref{prop:univ-ahc}). Hence \MINA{} implies \AHCI{} for the
  Tate blocks of $h^4(Y)$ that it maps into $\Univ$, and \AHCI{} on those blocks is weaker than \MINA, since it does not ask for the correspondence.
\item \AHCII{} asks for the algebraicity of the projectors of the perverse--Leray decomposition and of the Lefschetz duals of its blocks; \MING{} is the special
  case in which the decomposition is the one by Arapura's motivated parts, and the duals are the $\lambda_j$.
\end{itemize}
The minimal cards are thus sharper forms of the Alien Hodge Conjectures: they replace the existence of a global hermitian space, which is a statement about
quadratic forms, by the existence of a correspondence to a uniformised motive, which is a statement about cycles, and on the target the hermitian space is
then constructed.

\section{Classes of fourfolds}\label{sec:cases}

The minimal card \MINA{} is a statement about a single fourfold. This section examines what it asks for, and what the theory provides, for the main
classes of fourfolds over $\Fpbar$ on which the arithmetic summit has been studied. In each case we identify the candidate target in $\Univ$, the
correspondence that \MINA{} requires, and the status of the two.

\subsection{Abelian fourfolds}\label{ss:case-abelian}
For an abelian fourfold $A$ over $\Fpbar$, the Hodge-type conjecture is a theorem of Ancona \cite{Ancona2021}, and \MINA{} holds with target
$A\in\Univ_{\mathrm{Ab}}$ and $\Gamma$ the identity. The theory adds nothing to the positivity. It adds a remark on uniformisation: when $A$ is the reduction of an
abelian variety with a Shimura-variety interpretation, for example a fibre of the versal family over a basic point, its Tate classes of codimension two are
products of divisors (\cref{lem:C-supersingular}) and their positivity is Milne's theorem on Lefschetz classes; this is the coefficient sign of
\cref{thm:C-higher}.

\subsection{Products of curves and surfaces}\label{ss:case-products}
For $Y=S_1\times S_2$ a product of surfaces, the Tate classes of codimension two include $\NS(S_1)\otimes\NS(S_2)$, on which positivity follows from the Hodge
index theorem on each factor and the K\"unneth decomposition, and the classes of correspondences in $H^2(S_1)\otimes H^2(S_2)$ between the transcendental parts,
which are Tate classes exactly when the Frobenius eigenvalues of the two transcendental parts are related. For K3 surfaces the latter are handled by
Ito--Ito--Koshikawa through CM lifts and Kuga--Satake \cite{ItoItoKoshikawa2025}. For surfaces whose transcendental parts are uniformised, for instance
quaternionic Shimura surfaces, the classes of correspondences between automorphic parts of the two factors are products of Goren--Oort divisors exactly in the
generic situation of \cref{lem:univ-closed}; outside it there are further Tate classes, of which the diagonal and the graphs of Frobenius give a few and
the rest are not known to be algebraic (\cref{sec:products}).

\subsection{Fourfolds of K3 type}\label{ss:case-k3}
A cubic fourfold $Y\subset\PP^5$, or a variety of $K3^{[2]}$ type, has a middle cohomology of K3 type: the primitive part of $H^4(Y)(2)$ is a Hodge structure with
Hodge numbers $(0,1,20,1,0)$ for the cubic, of orthogonal type with an $\SO(2,20)$ period domain. Its Tate classes over $\Fpbar$ form a Tate block of
possibly large rank. Two routes are available.
\begin{enumerate}[label=(\alph*)]
\item \emph{Abelian route.} The Kuga--Satake construction attaches to the K3-type Hodge structure an abelian variety, and the corresponding correspondence, if
  algebraic, puts $h^4_{\mathrm{prim}}(Y)$ into the abelian category; over $\Fpbar$ the analogous construction exists for the reductions through the integral models
  of the orthogonal Shimura varieties \cite{Kisin2017}. Combined with CM lifts, this is the route of the known cases of K3 type.
\item \emph{Uniformised route.} The period map sends $Y$ to an orthogonal Shimura variety for $\GSpin(20,2)$ or $\GSpin(21,2)$, whose basic locus was described by
  Howard and Pappas \cite{HowardPappas2017}. If $Y_{\Fpbar}$ maps to a basic point, its Tate classes of codimension two are expected to be related to the special
  cycles of the basic locus; a Satake--Gram principle for $\GSpin$ (\cref{ss:dir-sg}) would give the sign. \MINA{} asks for the correspondence between $Y$ and the
  Kuga--Satake abelian variety, or between $Y$ and a uniformised motive on the orthogonal Shimura variety, realising this relation.
\end{enumerate}
Since the motive of K3 type is of abelian type in the sense of Hodge theory, the first route is the expected one, and the uniformised route is not needed for
positivity. It would matter for fourfolds of K3 type whose Kuga--Satake correspondence is not known to be algebraic.

\subsection{The hypergeometric fourfolds of the first paper}\label{ss:case-hyp}
The fixed-point summands of the first paper split, by the Levelt involution, into blocks of rank at most three in rank five (decided by Layer~I,
\cref{thm:l1-fixed}) and into blocks of ranks three and four in rank seven. The block of rank four is an Asai motive (\cref{ss:ahm1-asai}), and \MINA{} asks for
the correspondence \textsc{Asai-Corr} between the hypergeometric fourfold and the Kuga--Sato variety of \cref{thm:Cprecise} (\cref{ss:dir-asai}). Both sides are
explicit: the hypergeometric fourfold is an Euler-type variety defined by monomial equations \cite{BeukersHeckman1989,Katz1990}, and the Kuga--Sato variety is
a fibre power of the versal family over a quaternionic Shimura surface. The correspondence is predicted by the Hodge conjecture, since the motives have
isomorphic Galois representations if the Asai block is modular.

\subsection{The Dwork family}\label{ss:case-dwork}
The Dwork pencil of sextic fourfolds $x_0^6+\dots+x_5^6=6\psi x_0\cdots x_5$ has an invariant part of its middle cohomology which is a hypergeometric motive of
rank five and Hodge type $(1,1,1,1,1)$, of orthogonal type, with no fixed-point symmetry of the kind used in the first paper; it was the example left open there
\cite[\S23.1]{Liu2026AHM}. By the exceptional isogeny $\mathrm{Sp}_4\to\SO_5$, an orthogonal motive of rank five is, up to twist, the second exterior power, modulo the
symplectic form, of a symplectic motive of rank four; the Galois representations of the Dwork family are known to be potentially automorphic, by the work of
Harris, Shepherd-Barron and Taylor and of Barnet-Lamb, Geraghty, Harris and Taylor on families of Calabi--Yau type
\cite{HarrisShepherdBarronTaylor2010,BLGHT2011}, which treats Dwork-type families through their symplectic incarnations. A uniformised target for \MINA{} would then be a Kuga--Sato
variety over a Siegel threefold with a coefficient system of weight determined by the Hodge types $(4,0),(3,1),(2,2),(1,3),(0,4)$ of the rank-five block, whose
spin representation has Hodge--Tate weights $\{0,1,2,3\}$, not minuscule; the Satake--Gram principle for $\mathrm{GSp}_4$ with coefficients is not established. We
record the Dwork family as the test case for \MINA{} beyond the Asai blocks: both the target and the correspondence are unknown, but the representation theory
predicts what they should be.

\subsection{General hypersurfaces}\label{ss:case-general}
For a general hypersurface $Y\subset\PP^5$ of degree $e\ge7$ the middle cohomology is large (its primitive part has dimension of order $e^5$), the Tate classes over
$\Fpbar$ are expected to be few for a general member over a large finite field but can be many for special members, and no structure of the kind used in this paper
is visible: the monodromy of the universal family is the full orthogonal group, and the Galois representations are not known to be automorphic in any useful sense.
\MINA{} for such $Y$ is, as far as we can see, as hard as the Tate conjecture for products of $Y$ with Shimura varieties. The pencil reduction of \cref{sec:layer3}
turns it into \cref{conj:blg-sht} over a function field, where automorphy is known; this is the only route we see, and it requires the construction of
correspondences to moduli of shtukas.

\subsection{Summary}\label{ss:case-summary}
\begin{table}[ht]
\caption{The card \MINA{} for the main classes of fourfolds.}\label{tab:cases}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.2\textwidth}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.25\textwidth}>{\raggedright\arraybackslash}p{.2\textwidth}@{}}
\toprule
Fourfold & Candidate target & Correspondence & Status \\
\midrule
abelian & itself ($\Univ_{\mathrm{Ab}}$) & identity & known \\
Shimura (\cref{part:main}) & itself ($\Univ_{\mathrm Q}$, $\Univ_{\mathrm U}$) & identity & proved here \\
product of surfaces & product of targets & products, Frobenius graphs; rest open & partial \\
K3 type & Kuga--Satake; GSpin basic locus & Kuga--Satake; period map & K3 squares known; general open \\
hypergeometric, rank 7 & Kuga--Sato, weight $(2,4)$ & \textsc{Asai-Corr} & open \\
Dwork sextic & Siegel Kuga--Sato with coefficients & unknown & open \\
general hypersurface & none known & none known & open \\
\bottomrule
\end{tabular}
\end{table}

\section{Fourfolds reached by elementary operations}\label{sec:reach}

The minimal card \MINA{} asks for a correspondence from a fourfold to a uniformised object compatible with the intersection forms. This section records two elementary operations under which such
correspondences exist, finite morphisms and products, and so describes the class of fourfolds over $\Fpbar$ that the theory of this paper reaches without any new input. The class is larger than that of the uniformised
varieties themselves, and its description shows where the elementary operations stop.

\subsection{Finite morphisms}\label{ss:reach-finite}
\begin{proposition}\label{prop:reach-finite}
Let $f\colon X\to Y$ be a finite surjective morphism of smooth projective varieties of dimension $d$ over $\Fpbar$, of degree $n$, and $L$ ample on $Y$. If the Hodge-type form for $f^*L$ is positive definite on the primitive algebraic
classes of codimension $i$ on $X$, then the Hodge-type form for $L$ is positive definite on the primitive algebraic classes of codimension $i$ on $Y$.
\end{proposition}

\begin{proof}
$f^*L$ is ample because $f$ is finite. For a primitive algebraic class $y$ on $Y$, $f^*y$ is algebraic, and $f^*y\cdot(f^*L)^{d-2i+1}=f^*(y\cdot L^{d-2i+1})=0$, so $f^*y$ is primitive for $f^*L$. By the projection formula,
$f^*y\cdot f^*y\cdot(f^*L)^{d-2i}=n\,y\cdot y\cdot L^{d-2i}$, and $f^*$ is injective on cohomology since $f_*f^*=n$. Hence $(-1)^iy\cdot y\cdot L^{d-2i}=n^{-1}(-1)^if^*y\cdot f^*y\cdot(f^*L)^{d-2i}>0$ for $y\neq0$.
\end{proof}

The proposition gives \MINA{} for $Y$ with the correspondence $\Gamma={}^t\Gamma_f$, whenever the algebraic classes of $X$ in codimension two lie in a uniformised object for every ample class of the form $f^*L$. The descent lemma
(\cref{lem:descent}) is the case of a free quotient. For a finite quotient $Y=X/H$ by a group acting with fixed points, $Y$ is in general singular, and the proposition applies to smooth such quotients only.

\subsection{Products}\label{ss:reach-products}
\begin{proposition}\label{prop:reach-product}
Let $X_1$, $X_2$ be smooth projective varieties over $\Fpbar$ satisfying $\Lef$ and the Hodge-type conjecture in all codimensions, and $L=L_1\otimes1+1\otimes L_2$ for ample classes $L_j$. Then the Hodge-type form for $L$ is positive definite on
the primitive part of the span of the products $x_1\otimes x_2$ of algebraic classes of the factors, in every codimension.
\end{proposition}

\begin{proof}
Let $A_j$ be the space of algebraic classes of $X_j$ modulo homological equivalence, a graded space with the action of $L_j$ and, by $\Lef(X_j)$, of the operator $\Lambda_j$; so $A_j$ is a representation of $\mathfrak{sl}_2$ with the Lefschetz decomposition
induced from cohomology. Give $A_j$ the structure of a real Hodge structure of Tate type, all classes of degree $2i$ being of type $(i,i)$. The Hodge-type conjecture for $X_j$ says that the intersection form, with the signs $(-1)^i$ on the
primitive pieces of degree $2i$, polarises this Lefschetz module, which is the Hodge--Riemann condition for a Hodge structure of Tate type. The tensor product of polarised Lefschetz modules of Tate type, with the tensor product of the
forms and the operator $L_1\otimes1+1\otimes L_2$, is polarised: this is the statement for Hodge structures that the tensor product of polarisations is a polarisation, applied to structures of Tate type. The span of the products is
$A_1\otimes A_2$, which proves the claim.
\end{proof}

For two quaternionic Shimura surfaces $S_1$, $S_2$ at an inert prime, which satisfy $\Lef$ and the Hodge-type conjecture (the latter by the Hodge index theorem), the proposition gives the Hodge-type conjecture in codimension two on the span
of the products of algebraic classes of the fourfold $S_1\times S_2$, including the products of Goren--Oort divisors. It does not reach the classes of codimension two on $S_1\times S_2$ that are not sums of products, the classes of
correspondences between the transcendental parts of $H^2(S_1)$ and $H^2(S_2)$, which appear when two automorphic parts have related Satake parameters (\cref{ss:case-products}); there the difficulty is the one of \cref{sec:products}.

\subsection{Blow-ups}\label{ss:reach-blowup}
For a blow-up $\widetilde Y$ of a fourfold $Y$ along a smooth surface $A$, the algebraic classes of codimension two on $\widetilde Y$ are the sum of those of $Y$ and of the image of $\NS(A)\otimes\Q$ (\eqref{eq:l3-blowup}). One expects the Hodge-type
conjecture for $\widetilde Y$ to follow from that for $Y$ and $A$; but the ample classes of $\widetilde Y$ are of the form $b^*L-\epsilon E$, the pull-back of a primitive class of $Y$ is not primitive for them, and the comparison of the forms
requires a limiting argument in $\epsilon$ that gives only semidefiniteness without more information. We do not pursue this, and the class reached below is not closed under blow-ups.

\subsection{The class $\mathcal R$}\label{ss:reach-class}
Let $\mathcal R$ be the smallest class of smooth projective fourfolds over $\Fpbar$ containing the special fibres of the compact quaternionic Shimura fourfolds of \cref{thm:Bfamily} whose cohomology satisfies the hypotheses of that theorem, the
abelian fourfolds, and the products $X_1\times X_2$ of varieties satisfying $\Lef$ and the Hodge-type conjecture, and stable under finite surjective images between smooth varieties. By \cref{prop:reach-finite,prop:reach-product}, the
Hodge-type conjecture in codimension two holds for every member of $\mathcal R$ on the span of the classes obtained by these operations, and for some members on all algebraic classes. The class $\mathcal R$ does not contain the
general hypersurfaces of degree at least six in $\PP^5$, whose middle cohomology has transcendental parts that no operation above produces from uniformised pieces; nor does it contain the hypergeometric fourfolds of the first paper in
rank seven, whose blocks of rank four are the subject of \cref{prob:asai}. These are the members of the class of all fourfolds at which \MINA{} is a genuine existence question, and they are where the theory stops.

\section{Directions of further work}\label{sec:directions}

We list the problems that the theory raises, in the order in which they seem accessible, and with what we know about each.

\subsection{The Satake--Gram principle for other Shimura varieties}\label{ss:dir-sg}
\Cref{conj:satake-gram} is proved for two families. The natural next cases are the following.
\begin{enumerate}[label=(\alph*)]
\item \emph{Unitary Shimura varieties of other signatures.} Helm, Tian and Xiao constructed cycles for $G(U(r,s)\times U(s,r))$ and verified their conjecture for
  $G(U(1,s)\times U(s,1))$ \cite{HelmTianXiao2017}; the intersection matrices in general signature are not computed. The Bezout structure of \cref{sec:unitary}
  suggests that they are Bezoutians of exterior powers of the Satake polynomial, and that the duality involution acts on $r$-element subsets of the parameters.
\item \emph{Hodge type in general.} Xiao and Zhu computed the determinant of the intersection matrix of their basic-locus cycles through the Satake transform and
  Mirkovi\'c--Vilonen bases \cite{XiaoZhu2017}; the principle predicts its signature. A test case is the Siegel threefold at an inert prime, whose basic locus is
  well understood.
\item \emph{Orthogonal and spinor groups.} For $\GSpin(n,2)$ the basic locus was described by Howard and Pappas \cite{HowardPappas2017}; these Shimura varieties
  contain the moduli of K3 surfaces, and a Satake--Gram principle for them would bear on the fourfolds of K3 type (cubic fourfolds, varieties of $K3^{[2]}$ type)
  through their period maps.
\end{enumerate}
In each case the question is computational: compute the intersection matrix, find the unitary model, identify the duality involution.

\subsection{The quaternionic family beyond the Ramanujan interval}\label{ss:dir-beyond}
Prove that $G(T)$ has signature $(\tfrac12\binom d{d/2},\tfrac12\binom d{d/2})$ for $\abs T>2$, for every even $d$. For $d\le10$ this is \cref{thm:bey}, by the constancy
of inertia on $\abs T>2$ and an exact computation at $T=\pm3$; for each further $d$ the same method reduces it to the inertia of one integer matrix. A conceptual proof would
exhibit the hyperbolic structure directly, as a pairing of link vectors under an involution of $\mathcal B_d$ (\cref{rem:bey-general}).

\subsection{The Asai correspondence}\label{ss:dir-asai}
In the rank-seven hypergeometric worlds of the first paper, the Levelt block of rank four is the Asai tensor induction of a Hilbert modular form of weight $(2,4)$
over a real quadratic field, and at its walls it acquires two Tate lines of equal sign (\cref{sec:ahm1}). The motives $M(\pi)$ of \cref{thm:Cprecise} are
Kuga--Sato incarnations of exactly such Asai motives, and on them the sign is positive. If there were an algebraic correspondence between the hypergeometric
fourfold and the Kuga--Sato variety inducing an isomorphism of the rank-four block with $M(\pi)$, compatible with the forms up to a positive factor, the sign of the walls
of the first paper would follow from \cref{prop:g-bridge-d}. Such a correspondence is predicted by the Hodge conjecture, since the two motives have isomorphic
Galois representations, but it is not known. We call this problem \textsc{Asai-Corr}; it is a test case for \MINA{} on a non-Shimura variety.

\subsection{Function fields}\label{ss:dir-function}
\Cref{conj:blg-sht} asks for basic-locus cycles on moduli spaces of shtukas that realise the transcendental part of the cohomology of a threefold over a function
field. A first test case is a family of K3 surfaces or abelian surfaces over a curve over $\Fq$ whose total space is a threefold, and the corresponding moduli of
shtukas for $\GL_2$ or $\mathrm{GSp}_4$ with two legs; the cycles of Yun and Zhang \cite{YunZhang2017} are the analogue for $r$ legs and $\PGL_2$.

\subsection{Further examples of fourfolds}\label{ss:dir-more}
\Cref{thm:Bfamily} reduces the Tate conjecture and all the standard conjectures, for the special fibre of a compact quaternionic Shimura variety at an inert prime, to
a finite computation, provided the level is chosen to make the group torsion-free. It would be useful to tabulate the examples: totally real quartic fields with
small inert primes, quaternion algebras ramified at small primes split in the relevant CM fields, and the resulting Brandt modules. In dimension six, the same method
applies to sextic fields; the Gram matrix has size $20$, and its positivity on the Ramanujan interval is \cref{cor:spin-positive}.

\subsection{The motivic uniformisation question}\label{ss:dir-central}
Every direction above is a step towards the question of \cref{ss:min-MUC}, whether the motives of all fourfolds are reachable, through algebraic correspondences,
by motives that a compact inner form uniformises. For motives of abelian type the answer is yes, by the Tate conjecture where it is known; for motives of Shimura
type it is yes by construction; for the transcendental motives of general fourfolds it is unknown. A positive answer would dissolve the arithmetic summit, and, on
the $p$-adic road, reduce the geometric summit to a question of algebraisation.

\section{Open problems}\label{sec:problems}

We collect the open questions raised in this paper as numbered problems, each stated precisely, with the evidence we have and the consequence of a solution. They are ordered
roughly by the distance from what is proved: the first concern the two families of \cref{part:main}, the middle ones the universe, and the last the two summits.

\subsection{The two families}\label{ss:prob-families}
\begin{problem}\label{prob:spin-det}
Prove that for every even $d$ the determinant of the matrix of twisted singlet link vectors in the weight-zero basis is $\det V(z)=\pm(z-z^{-1})^{t_d}$, with $t_d=\sum_{i<d/2}\binom di$.
\end{problem}
\noindent\emph{Known}: $d\le6$ exactly, $d\le10$ numerically (\cref{prop:se-det}). \emph{Consequence}: a proof of the determinant formula of Tian, Xiao, Morin-Duchesne and
Saint-Aubin from the spin-chain identity, and a self-contained proof of \cref{thm:AQ} (\cref{cor:se-selfcontained}).

\begin{problem}\label{prob:beyond}
Prove that $(-1)^{d/2}G(T)$ has signature $(\tfrac12\binom d{d/2},\tfrac12\binom d{d/2})$ for every even $d$ and every real $\abs T>2$; equivalently, by \cref{lem:bey-constancy} and the
symmetry of \cref{ss:bey-symmetry}, compute the inertia of the integer matrix $(-1)^{d/2}G(3)$.
\end{problem}
\noindent\emph{Known}: $d\le10$ (\cref{thm:bey}). \emph{Consequence}: the full deficit formula for the quaternionic family.

\begin{problem}\label{prob:kernel}
Find the analogue of the reproducing-kernel description of \cref{sec:kernel} for the quaternionic family: a space of functions on which the link vectors are representers of natural
functionals and the Satake parameter enters through a measure.
\end{problem}
\noindent\emph{Known}: for $d=2$ the two descriptions coincide, by \cref{ss:us-compare}. \emph{Consequence}: a uniform description of the alien realisations of the two families.

\begin{problem}\label{prob:other-sig}
Compute the intersection matrix of the cycles of Helm, Tian and Xiao on the special fibre of $\Sh_{r,s}$ for general signature $(r,s)$ and identify its unitary model.
\end{problem}
\noindent\emph{Known}: $r=1$ (\cref{thm:AU}). \emph{Expected}: a Bezoutian of exterior powers of the Satake polynomial, with the duality involution acting on $r$-element subsets of the
parameters (\cref{ss:dir-sg}).

\begin{problem}\label{prob:inert}
Compute the Brandt matrices of the definite algebra $B'$ of \cref{thm:Bprecise} at the inert primes $11,13,19,29$, and determine the inert primes at which \Gen{} holds for all four
cuspidal representations.
\end{problem}
\noindent\emph{Known}: $p=3,5$. \emph{Consequence}: \cref{thm:Bprecise} at further primes; \Gen{} fails only where $a_p(\pi)^2/p^4$ is one of the finitely many totally real algebraic integers
$2+\zeta+\zeta^{-1}$ in the Hecke field (\cref{lem:fam-kronecker}).

\subsection{The universe}\label{ss:prob-universe}
\begin{problem}\label{prob:sg-general}
Prove \cref{conj:satake-gram} for one Shimura variety of Hodge type that is neither quaternionic nor unitary of signature $(1,n-1)$, for instance a Siegel threefold at an inert prime.
\end{problem}
\noindent\emph{Consequence}: a new stratum of $\Univ$; a test of the principle where the dual group is not a product of general linear groups.

\begin{problem}\label{prob:xx}
Determine whether the $30$ dimensions of Tate classes in $H^4[\pi]\otimes H^4[\pi](4)$ on $X\times X$ that are not obtained from products, the diagonal and Frobenius (\cref{ss:prod-remains})
are algebraic, and if so whether the form is positive on them.
\end{problem}
\noindent\emph{Consequence}: the Hodge-type conjecture for $X\times X$ in the middle degree, a case of the conjecture that Kleiman's argument requires for the Riemann hypothesis of $X$.

\begin{problem}\label{prob:involution}
Determine the correspondence algebra $\mathcal A(\mathfrak M)$ of \cref{def:inv-algebra} for the cuspidal summand of the fourfold of \cref{thm:Bprecise}. Decide whether it is generated by the Hecke algebra.
\end{problem}
\noindent\emph{Known}: it contains $\Q(\sqrt5)\times\Q(\sqrt{109})$ with the trivial involution (\cref{prop:inv-hecke}), and it is semisimple with a positive involution (\cref{thm:U9}).

\begin{problem}\label{prob:hermitian-layer1}
For the unitary family with Hecke field $E_\pi$ of degree $2m$, compute the local invariants of the hermitian alien form $h_\pi$ at the primes above $p$ and above the level, and verify the
parity statement of \cref{prop:her-unitary}(i) on an explicit example.
\end{problem}
\noindent\emph{Consequence}: an explicit instance of hermitian blindness in rank three on a Shimura variety.

\subsection{Correspondences}\label{ss:prob-corr}
\begin{problem}[\textsc{Asai-Corr}]\label{prob:asai}
For one of the rank-seven hypergeometric motives of the first paper, construct an algebraic correspondence between the hypergeometric fourfold and a Kuga--Sato variety of
\cref{thm:Cprecise} inducing an isomorphism of the Levelt block of rank four with $M(\pi)$, compatible with the forms up to a positive factor.
\end{problem}
\noindent\emph{Consequence}: the sign of the walls of the first paper (\cref{ss:dir-asai}); a first case of \MINA{} for a variety that is not a Shimura variety.

\begin{problem}\label{prob:dwork}
Identify, for the Dwork family of sextic fourfolds, a uniformised target for its hypergeometric summand of rank five, and the correspondence \MINA{} requires.
\end{problem}
\noindent\emph{Expected}: a Kuga--Sato variety over a Siegel threefold with coefficients (\cref{ss:case-dwork}).

\begin{problem}\label{prob:sht}
Prove \cref{conj:blg-sht} in one case: a threefold over a function field whose middle cohomology contains a constituent not of coniveau one, together with a moduli space of
shtukas and basic-locus cycles on it realising that constituent.
\end{problem}
\noindent\emph{Consequence}: the first instance of Layer~III beyond the abelian part.

\subsection{The two summits}\label{ss:prob-summits}
\begin{problem}\label{prob:muc}
Decide \cref{conj:MUC}, that is, whether the numerical motive $h^4(Y)$ of every smooth projective fourfold over $\Fpbar$ is a summand, through algebraic correspondences, of the motive of an object of $\Univ$.
\end{problem}
\noindent\emph{Known}: yes for the uniformised motives of \cref{part:main} and for motives of abelian type, given the Tate conjecture. \emph{Consequence}: the arithmetic summit for fourfolds.

\begin{problem}\label{prob:ming}
Prove \MING{} for one fourfold over $\C$ whose $H^2$ or $H^3$ has a transcendental part not motivated by curves and surfaces and not of K3 type.
\end{problem}
\noindent\emph{Consequence}: a new case of the Lefschetz standard conjecture beyond the known classes (\cref{ss:frontier-geometric}).

\begin{problem}\label{prob:algebraisation}
For a fourfold $Y$ over a number field and a place of good reduction at which the Tate class $\lambda_{2,\mathfrak p}$ of \cref{ss:min-meet} is algebraic, algebraise the formal lift of Bloch, Esnault
and Kerz.
\end{problem}
\noindent\emph{Consequence}: on the $p$-adic road, the reduction of the geometric summit for $Y$ to an existence question in characteristic $p$ (\cref{ss:geo-padic}).

\subsection{Dependence among the problems}\label{ss:prob-graph}
\Cref{prob:spin-det,prob:beyond,prob:kernel} are internal to the quaternionic family and independent of the rest. \Cref{prob:other-sig,prob:sg-general} enlarge the universe and are prerequisites
for any serious attack on \cref{prob:muc}, since a motive can only be reached by uniformised motives that exist. \Cref{prob:xx,prob:involution} concern the boundary of the universe on a single
product and are the most concrete tests of whether the universe can grow by its own operations. \Cref{prob:asai,prob:dwork} are the first cases of \MINA{} beyond Shimura varieties, and
\cref{prob:sht} is the function-field route to the same goal. \Cref{prob:muc,prob:ming,prob:algebraisation} are the summits themselves, in the form to which the theory reduces them.

\AHMpart{part:ahm1}{Relation to the first paper}
\section{The first paper in the light of the present one}\label{sec:ahm1}

This section relates the present paper to the first one \cite{Liu2026AHM}. We translate its vocabulary, place its results in the three layers,
explain its discriminant-field observation by an exceptional isomorphism, settle with new data the one case that it left undecided, and identify
its frontier, the blocks of rank four, with the setting of \cref{thm:Cprecise}.

\subsection{Vocabulary}\label{ss:ahm1-vocab}
\begin{table}[ht]
\caption{Terminology of the first paper and of the present one.}\label{tab:vocab}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.56\textwidth}@{}}
\toprule
First paper & Present paper \\
\midrule
Alien Hodge Motive $\MotAH$ (\cite[Def.~6.1]{Liu2026AHM}) & the Layer~I data of an object of $\Univ$ (\cref{def:ahm1}) \\
Newton--Hodge sign & the predicted sign at infinity; equal to the alien sign on uniformised blocks (\cref{thm:U2}) \\
sign reversal under supersingular specialisation & the alien switch at $\{p,\infty\}$, a neighbouring space (\cref{prop:l1-switch}) \\
rank-two sign law, decidability, blindness in rank four & Layer~I (\cref{thm:l1-signlaw,cor:l1-decide}) \\
wall & a prime at which a block acquires Tate classes; absent in $\Univ$ (\cref{thm:U6}) \\
one bit at a rank-four wall & the sign of a uniformised two-dimensional Tate part, positive in $\Univ_{\mathrm{KS}}$ (\cref{prop:C-matrix}) \\
anchor & a uniformising correspondence (\cref{prop:g-bridge-a}) \\
\AHCI & theorem in $\Univ$ with the alien realisation as global space (\cref{prop:univ-ahc}); a consequence of \MINA{} on the blocks it reaches \\
\AHCII & contains \MING{} as the case of Arapura's decomposition \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The fixed-point theorem in the three layers}\label{ss:ahm1-fixed}
The fixed-point theorem of the first paper (\cref{thm:l1-fixed}) is a Layer~I theorem: the Levelt involution splits the summand into blocks of rank
at most three, a line and a CM plane, each decided by finite data and reciprocity. Its exceptional set contains the primes at which the transcendental
plane $W$ of the rank-three block becomes Tate, for instance $q=31$ for $\Hone$; at such a prime the Tate part of the block has rank three and its local
data no longer decide its sign without the Tate conjecture \cite[\S13]{Liu2026AHM}. The CM plane is a two-dimensional Tate block of the shape of the
Hilbert modular surface (\cref{ss:ahm-example}): in Layer~II it would be decided by a matrix $\left(\begin{smallmatrix}-2&T\\T&-2\end{smallmatrix}\right)$ if
there were a correspondence to a Shimura surface; in Layer~I it is decided by the alien switch, because it has rank two.

\subsection{The rank-seven blocks and the special orthogonal group of rank four}\label{ss:ahm1-so4}
In the four symmetric hypergeometric motives of rank seven and weight four, the Levelt involution splits the Betti realisation into blocks $S$ of rank three
and $R$ of rank four \cite[\S18, Tab.~6]{Liu2026AHM}. Write $\phi$ for the normalised Frobenius at a good prime $q$, which preserves the quadratic form on
$R_\ell$, so that $\phi|_{R}\in\Orth(R_\ell)$. The first paper observed that at every computed prime the determinant $\det(\phi|R_\ell)$ was consistent with
the quadratic character $\chi_{F_R}(q)$ of the field $F_R=\Q(\sqrt{d(R_{\mathrm B})})$ attached to the discriminant of the Betti form of $R$, and called this
the discriminant-field principle; it stated it as an observation \cite[Obs.~18.1]{Liu2026AHM}. We explain why the principle has this form, and what it
means.

\begin{lemma}\label{lem:ahm1-so4}
Let $Q$ be a nondegenerate quadratic space of dimension four over a field of characteristic zero, and $g\in\Orth(Q)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\det g=-1$, then $g$ has both eigenvalues $1$ and $-1$.
\item The group $\SO(Q)$ is isogenous to a form of $\SL_2\times\SL_2$, the product being defined over the discriminant field $\Q(\sqrt{\disc Q})$: over this field
  $Q$ is the tensor product of two binary spaces, and $\SO(Q)=(\SL_2\times\SL_2)/\mu_2$.
\item An element of $\Orth(Q)\smallsetminus\SO(Q)$ acts on the centre $\Q(\sqrt{\disc Q})$ of the even Clifford algebra by the nontrivial automorphism, and so
  exchanges the two factors of~(ii); an element of $\SO(Q)$ preserves them.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The eigenvalues of an orthogonal transformation come in pairs $\{\lambda,\lambda^{-1}\}$, and those equal to $\pm1$ are their own inverses. In dimension four,
if $\det g=-1$ the eigenvalues cannot all be paired with their inverses and with an even number of $-1$; so both $1$ and $-1$ occur. This is the
anti-palindromic lemma of the first paper \cite[Lemma~10.6]{Liu2026AHM}. (ii) This is the exceptional isomorphism $D_2=A_1\times A_1$: the even Clifford
algebra of $Q$ is a quaternion algebra over $\Q(\sqrt{\disc Q})$, and $\mathrm{Spin}(Q)$ is the norm-one group of it, a form of $\SL_2\times\SL_2$ which is
split as a product exactly over the discriminant field. (iii) The centre of the even Clifford algebra is spanned by $1$ and $e_1e_2e_3e_4$ for an orthogonal basis,
and a reflection sends $e_1e_2e_3e_4$ to its negative; elements of $\SO(Q)$, products of an even number of reflections, fix it. The two factors of~(ii) are the
images of the two idempotents of the centre over $\Q(\sqrt{\disc Q})$, which are exchanged exactly when $e_1e_2e_3e_4$ changes sign.
\end{proof}

Applied to $\phi|_R$, the lemma says that $\det(\phi|R_\ell)$ is the character by which Frobenius acts on the centre of the even Clifford algebra of $R$. If
the even Clifford algebra of $R_\ell$ descends to $\Q$, compatibly with Frobenius, with centre the discriminant field of the Betti form, then
$\det(\phi|R_\ell)=\chi_{F_R}(q)$; this is the discriminant-field principle. At a prime inert in $F_R$, $\phi$ then exchanges the two spin factors, its
determinant is $-1$ by (iii), and by (i) it has the eigenvalues $1$ and $-1$ on $R$: these are the two Tate lines $L_+$ and $L_-$ of the walls of the first paper. At a prime split in $F_R$, $\phi$
preserves the two factors and acts on $R$ as an element of $\SO$, generically without the eigenvalues $\pm1$.

\begin{remark}\label{rem:ahm1-spin-identity}
The exact data of the first paper display this structure. At the primes split in $F_R$ the non-Tate part of $R$ has a characteristic polynomial of degree
four which factors over $F_R$ into two quadratics, one for each spin factor, and the square class of the discriminant of the quadratic polynomial satisfied by
the traces of the two factors is that of $d(R_{\mathrm B})$, at every computed prime. This is a forced identity, a consequence of \cref{lem:ahm1-so4}(ii),
and not independent evidence; we record it because it is the shadow of the spin structure in the characteristic polynomials.
\end{remark}

\subsection{The fourth datum}\label{ss:ahm1-world3}
For the fourth datum of the first paper, $F_R=\Q(\sqrt{30})$, and only two primes had been computed, $q=31$ and $q=61$, both inert in $F_R$ \cite[Tab.~7]{Liu2026AHM}.
At $q=31$ the eigenvalues $\pm1$ of $\phi$ on the whole motive are $1,-1,-1$, and the first paper noted that the observation holds there only if the
eigenvalue $\lambda_S$ of $\phi$ on the Tate line of $S$ is $-1$ \cite[\S18.2]{Liu2026AHM}. The determinant of $\phi$ on the whole motive is
$\lambda_S\det(\phi|R_\ell)$, and $\lambda_S=\det(\phi|S_\ell)$ is itself a quadratic character, which for the first three data is trivial at the computed primes.

We computed the exact characteristic polynomials of Frobenius for the fourth datum at $q=151$ and $q=211$, the next primes $\equiv1\pmod{30}$ (the parameters have
denominators dividing $30$, and the exact algorithm of the first paper requires $q\equiv1$ modulo the common denominator). The results are as follows.
\begin{itemize}[leftmargin=2em]
\item At $q=211$, which is split in $F_R$, the characteristic polynomial is determined uniquely by the computed power sums: the motive has determinant
  $-1$, and its only eigenvalue $\pm1$ is a simple $-1$.
\item At $q=151$, inert in $F_R$, the power sums leave two possibilities, one of which has determinant $+1$ and eigenvalues $1,-1,-1$.
\end{itemize}

\begin{proposition}\label{prop:ahm1-world3}
At the four computed primes $q\in\{31,61,151,211\}$ the data for the fourth datum are consistent with
\[
  \det(\phi|R_\ell)=\chi_{\Q(\sqrt{30})}(q),\qquad \lambda_S=\Bigl(\frac3q\Bigr),
\]
and inconsistent with $\det(\phi|R_\ell)=\chi_{\Q(\sqrt{10})}(q)$ for any value of $\lambda_S$ at $q=211$.
\end{proposition}

\begin{proof}
The values are, with $\chi_{30}=\chi_{\Q(\sqrt{30})}$:
\begin{center}\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
$q$ & $\chi_{30}(q)$ & $(3/q)$ & predicted $\pm1$-eigenvalues & computed \\
\midrule
$31$ & $-1$ & $-1$ & $\lambda_S=-1$; $R$: $1,-1$ & $1,-1,-1$ \\
$61$ & $-1$ & $+1$ & $\lambda_S=1$; $R$: $1,-1$ & $1,1,-1$ \\
$151$ & $-1$ & $-1$ & $\lambda_S=-1$; $R$: $1,-1$ & $1,-1,-1$ (one of two fits) \\
$211$ & $+1$ & $-1$ & $\lambda_S=-1$; $R$: none & $-1$ \\
\bottomrule
\end{tabular}
\end{center}
At $q=211$, $\chi_{\Q(\sqrt{10})}(211)=\bigl(\frac{2}{211}\bigr)\bigl(\frac{5}{211}\bigr)=-1$, so $\det(\phi|R_\ell)=-1$ would force both eigenvalues $1$ and $-1$ on $R$, by
\cref{lem:ahm1-so4}(i), while the computed motive has no eigenvalue $1$.
\end{proof}

\begin{remark}\label{rem:ahm1-correction}
With only the data at $q=31$ and $q=61$, the fourth datum could be read as a possible counterexample to the discriminant-field principle, with $\Q(\sqrt{10})$
as an alternative field. The first paper did not assert a counterexample; it stated the principle in rank four as an observation, and noted the
condition $\lambda_S=-1$ at $q=31$. The new data support the principle with the discriminant field $\Q(\sqrt{30})$ of the Betti form, and show that the determinant
character of the block $S$ must be taken into account: for the fourth datum it is nontrivial, $(3/q)$ at the computed primes. The principle remains an observation
in rank four: \cref{lem:ahm1-so4} explains its form, but the descent of the even Clifford algebra of $R_\ell$ to $\Q$ with centre $F_R$ is not proved.
\end{remark}

\subsection{The rank-four blocks as Asai motives}\label{ss:ahm1-asai}
By \cref{lem:ahm1-so4}(ii), over $F_R$ the block $R$ is a tensor product of two binary pieces, exchanged by $\Gal(F_R/\Q)$; that is, $R$ is the tensor
induction from $F_R$ to $\Q$ of a two-dimensional Galois representation of $\Gal(\bar\Q/F_R)$, an \emph{Asai} representation. Its Hodge types are
$(4,0),(3,1),(1,3),(0,4)$ for the first, second and fourth data \cite[\S18.5]{Liu2026AHM}; for a tensor induction $\rho\otimes\rho^c$ this forces $\rho$ and its
conjugate to have Hodge--Tate weights $\{0,1\}$ and $\{0,3\}$, up to twist, the Hodge--Tate weights of a Hilbert modular form of weight $(2,4)$ over the real
quadratic field $F_R$. If the Galois representation is modular, as expected, the block $R$ is the Asai motive of such a form, and its Tate lines at the inert
primes are the Tate classes that \cref{thm:Cprecise} treats on the Kuga--Sato side, where their sign is positive. This is the precise meaning of the statement in
the introduction that the frontier of the first paper is where Layer~II begins; the missing link is the correspondence \textsc{Asai-Corr} of \cref{ss:dir-asai}.

\subsection{The conjectures of the first paper}\label{ss:ahm1-conj}
The first Alien Hodge Conjecture is a theorem on $\Univ$ (\cref{prop:univ-ahc}), and its content outside $\Univ$ is contained in \MINA{}; the second contains \MING{}
(\cref{ss:min-ahc}). The first paper proved that \AHCI{} cannot be refuted at a wall unless the Tate conjecture or the Hodge-type conjecture fails there
\cite[Thm.~20.8]{Liu2026AHM}; the present paper adds that on uniformised walls it holds. The theory of the first paper is thus Layer~I of the theory of the second,
and its conjectures are the forms that the minimal cards take when the uniformising correspondences are not available.

\section{The theorems of the first paper in the present framework}\label{sec:ahm1-theorems}

This section goes through the main statements of the first paper \cite{Liu2026AHM} and records, for each, its place in the three layers, what the present paper adds to it,
and what it leaves unchanged. Numbers in brackets refer to the first paper. Nothing in the first paper is withdrawn; its statements are theorems or conjectures with the hypotheses
stated there, and the purpose of the section is to show how they sit in the larger theory.

\subsection{The fixed-point theorem}\label{ss:ahm1t-A}
\emph{Statement} [Thm.~A]. For the three symmetric hypergeometric motives $\Hone$, $\Sthreethree$, $\Sthree$ at $t=-1$, realised in a fourfold over $\Q$ under geometric hypotheses, and for every
prime $q$ outside a finite set $E$ and a set $T$ of density zero, the intersection form is positive definite on the numerical classes of codimension two in the summand; these classes lie in
an orthogonal sum $L\oplus C$ of a line and a plane, and in the line unless $q$ is inert in the CM field $K_\Mot$; the Betti form on $C_{\mathrm B}$ is negative definite while the algebraic classes in $C$ are
positive.

\emph{In the present framework.} A Layer~I theorem on blocks of rank one and two (\cref{ss:gal-1,ss:gal-2}). The line is decided by its square class, and the plane by the alien switch, which
\cref{prop:l1-quaternion} identifies with the passage from a split to a definite quaternion algebra, the compact inner form that Layer~II uses. The theorem uses neither uniformisation nor
unitarity, and it needs neither: its blocks have rank at most two.

\emph{Added.} The explanation of the plane as the shadow of a definite quaternion algebra (\cref{ss:l1-quaternion}); the observation that on the Hilbert modular surface the same block is decided
by Layers~I and~II and by the Hodge index theorem (\cref{ss:ahm-example}).

\subsection{The local--global principles}\label{ss:ahm1t-B}
\emph{Statement} [Thm.~B]. (i) The sign law in rank two [Thm.~10.1]; (ii) decidability in rank at most three [Thm.~10.3] and blindness in rank four [Prop.~10.5]; (iii) at a wall of rank four whose Tate
part is a sum of two lines, the two lines have the same sign, and one class of known sign decides the block [Prop.~10.8, Thm.~10.9].

\emph{In the present framework.} Parts (i) and (ii) are the content of Layer~I (\cref{thm:l1-signlaw,cor:l1-decide}). Part (ii) has a hermitian counterpart, proved here: hermitian blocks are blind
already in rank two (\cref{prop:her-blind}). Part (iii) concerns the blocks that the present paper identifies with Asai motives (\cref{ss:ahm1-asai}); on the uniformised Asai motives of
\cref{thm:Cprecise}, the single unknown bit is determined by Layer~II and is positive (\cref{thm:U6}).

\emph{Added.} The identification of the finite places' blindness as the reason why uniformisation is needed (\cref{ss:l1-needs}); explicit rational forms with the local invariants of the alien forms of the fourfold of \cref{thm:Bprecise}
(\cref{prop:Bn-twin}).

\subsection{The Alien Hodge Conjectures}\label{ss:ahm1t-C}
\emph{Statement} [Thm.~C, Conj.~20.1, and the second conjecture of the first paper]. \AHCI{} for a fourfold over $\Fqbar$ implies the Hodge-type conjecture in codimension two; \AHCII{} for a
fourfold over $\C$ implies the Lefschetz conjecture; part (a) of \AHCI{} with the Tate conjecture implies the Hodge-type conjecture on Tate blocks of rank at most three; at wall points with the
alien parity, the Tate conjecture and the Hodge-type conjecture imply \AHCI(a) for the transcendental block; the fixed-point theorem proves \AHCI{} for the block $C$.

\emph{In the present framework.} \AHCI{} is a theorem on the uniformised strata of $\Univ$, with the alien realisation as the global hermitian space (\cref{thm:U2}). The minimal card \MINA{} is a
sharper form of \AHCI{} on the blocks it reaches: it asks for a correspondence instead of a quadratic space (\cref{ss:min-ahc}). \AHCII{} contains \MING{} as the case of Arapura's
decomposition.

\emph{Added.} The equivalence, on uniformised blocks, of the Hodge-type conjecture with temperedness (\cref{thm:U7}), which shows that on those blocks \AHCI{} is equivalent to the Ramanujan
conjecture at $p$.

\subsection{The wall theorems}\label{ss:ahm1t-walls}
\emph{Statement} [Thm.~9.1, Thm.~9.5, Thm.~9.7]. The Tate-free criterion: on a binary Tate block whose finite discriminants come from one positive rational number, an algebraic class is positive
if and only if the product of the finite Hasse invariants is $1$. The wall equivalence and the general wall theorem: at a wall, under a local identity or the alien parity, the positivity of an
algebraic class is equivalent to the Alien Hodge condition for the transcendental block.

\emph{In the present framework.} Layer~I statements about the moment at which a block acquires Tate classes. In $\Univ$ there are no walls (\cref{thm:U6}): the Tate classes of a uniformised object
are present on the whole automorphic part, at every inert prime at which \Gen{} holds, and their sign does not depend on a local identity.

\emph{Added.} The observation that the Tate classes of the uniformised blocks are a phenomenon of the inert primes (\cref{ss:gal-prime}), at which the cyclic action of Frobenius on the tensor
factors creates them; the walls of the first paper are, from this point of view, the primes at which a non-uniformised block happens to acquire Tate classes.

\subsection{The sign reversal}\label{ss:ahm1t-reversal}
\emph{Statement} [Thm.~14.1]. At a prime inert in $K_\Mot$, the Betti form on $C_{\mathrm B}$ is negative definite, the block $C_\ell$ is potentially Tate with Newton--Hodge sign $+$, and the algebraic
classes in $C$ are positive: the sign is reversed by the supersingular specialisation.

\emph{In the present framework.} The alien switch at $\{q,\infty\}$ (\cref{ex:l1-switch}), and the simplest instance of the principle that the sign at infinity is supplied by a structure foreign to the
variety. In Layer~II the corresponding phenomenon is that the Tate classes on which positivity is proved need have no counterpart among the Hodge classes of the lift
(\cref{prop:B-nonlift}): the sign at infinity is supplied by the compact inner form $J$, not by the Betti realisation.

\subsection{The discriminant-field principle and the fourth datum}\label{ss:ahm1t-disc}
\emph{Statement} [Obs.~18.1 and \S18]. In the rank-seven worlds, the determinant of the normalised Frobenius on the rank-four Levelt block was consistent with the quadratic character of the
discriminant field of the Betti form at every computed prime; the first paper recorded this as an observation and left the fourth datum at $q=31$ undecided.

\emph{In the present framework.} \Cref{lem:ahm1-so4} explains the shape of the observation through the isogeny $\SO(4)\sim\SL_2\times\SL_2$, and \cref{prop:ahm1-world3} settles the fourth datum
with new data at $q=151$ and $q=211$ (\cref{ss:ahm1-world3}).

\subsection{Statements of the first paper that remain open}\label{ss:ahm1t-unchanged}
The first paper's results on the hypergeometric worlds of rank seven at their walls, the single bit of [Prop.~10.8], remain open: the present paper decides the bit on the uniformised Asai motives
of \cref{thm:Cprecise}, but whether the hypergeometric blocks are uniformised is \cref{prob:asai}. The first paper's \AHCII{} and its relation to the perverse--Leray decomposition are unchanged;
the present paper adds only the sharper card \MING. The formal verification accompanying the first paper is used here by reference (\cref{app:formal}).

\begin{table}[ht]
\caption{The statements of the first paper and their place in the present one.}\label{tab:ahm1-theorems}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\textwidth}>{\raggedright\arraybackslash}p{.14\textwidth}>{\raggedright\arraybackslash}p{.52\textwidth}@{}}
\toprule
First paper & Layer & Present paper \\
\midrule
Thm.~A (fixed point) & I & blocks of rank $\le2$; plane = definite quaternion algebra (\cref{prop:l1-quaternion}) \\
Thm.~10.1 (sign law) & I & \cref{thm:l1-signlaw} \\
Thm.~10.3, Prop.~10.5 & I & \cref{cor:l1-decide}; hermitian blindness in rank two (\cref{prop:her-blind}) \\
Prop.~10.8, Thm.~10.9 & I/II & the bit is positive on uniformised Asai motives (\cref{thm:U6}) \\
Thm.~9.1, 9.5, 9.7 (walls) & I & no walls in $\Univ$ (\cref{thm:U6}); inert primes (\cref{ss:gal-prime}) \\
Thm.~14.1 (sign reversal) & I & the alien switch; its Layer~II analogue on Hilbert modular surfaces \\
Conj.~20.1 (\AHCI) & I/II & theorem in $\Univ$ (\cref{thm:U2}); sharpened by \MINA \\
\AHCII & -- & contains \MING \\
Obs.~18.1 & I & explained by $\SO(4)\sim\SL_2\times\SL_2$ (\cref{lem:ahm1-so4}); fourth datum settled \\
\bottomrule
\end{tabular}
\end{table}

\appendix
\bookmarksetup{startatroot}
\crefalias{section}{appendix}\crefalias{subsection}{appendix}
\addtocontents{toc}{\protect\addvspace{.9em}}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{Formal verification}\label{app:formal}

\subsection{Scope}\label{ss:formal-scope}
The main text is written without reference to the formal verification, and every statement in it is proved there in the usual way. This appendix
records, in addition, which of these statements have a formally verified counterpart, what exactly is verified, and how.

The formal companion is a Lean~4 package of seven modules, each importing only Mathlib:
\begin{center}
\begin{tabular}{@{}lll@{}}
\code{AHM2.RamanujanHodge} & \code{AHM2.Deficit} & \code{AHM2.S5Certificate}\\
\code{AHM2.SpinCert} & \code{AHM2.Universe} & \code{AHM2.Converse}\\
\code{AHM2.Involution} & &
\end{tabular}
\end{center}
with declarations in namespaces of the form \code{SC2.M}, where \code{M} is the name of the module, except that the declarations of \code{AHM2.S5Certificate} lie in
\code{SC2.S5}; the anchors of the paper omit the prefix \code{SC2}. It is built with the toolchain \code{leanprover/lean4:v4.36.0-rc2}, a release candidate, and with Mathlib at the commit \code{b7fb16a940e9d6383e4376cecea18bb818a2d2e3}, the same as the companion of the first
paper. The statements recalled from the first paper carry anchors to declarations of its companion, in the namespace \code{GaiMua.Research.StandardConjectures} \cite{Liu2026AHM}; that companion is part of the formal
development of this paper by reference and is not rebuilt here.

The Lean statements formalise the linear algebra and the finite combinatorics of the proofs. The geometric inputs, namely the intersection formulas of Tian--Xiao and Helm--Tian--Xiao, the spanning of the Tate classes,
the Ramanujan bounds and the comparison isomorphisms, enter as hypotheses: a Lean theorem such as \code{RamanujanHodge.posDef\_of\_gauge} says that a symmetric matrix of the shape that \cref{prop:gauge} gives is positive
definite when $G$ is, and the paper supplies, from the geometry, that the intersection matrix has that shape. \Cref{tab:formal} lists, for the main statements of the paper, the declarations they rest on and the hypotheses of
these declarations that are geometric.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\footnotesize\arraybackslash}p{.39\textwidth}
  >{\raggedright\arraybackslash}p{.3\textwidth}@{}}
\caption{Main statements, their Lean declarations (namespace prefix \texttt{SC2} omitted), and the hypotheses of the declarations that the paper supplies from the geometry.}\label{tab:formal}\\
\toprule Statement & Lean declarations & Geometric hypotheses\\\midrule\endfirsthead
\toprule Statement & Lean declarations & Geometric hypotheses\\\midrule\endhead
\Cref{prop:gauge,lem:gauge} & \code{RamanujanHodge.gauge\_congr}, \code{posDef\_of\_gauge} & the shape $H_{ab}=p_ad_aG_{ab}d_b^{-1}$ (\cref{thm:tx-formula,prop:tx-cycle}) \\
\Cref{ex:d4,prop:G4-eigen} & \code{RamanujanHodge.G4}, \code{G4\_quad}, \code{G4\_posDef} & none \\
\Cref{thm:spin}, $d=4,6$ & \code{SpinCert.spin\_gram\_g4}, \code{spin\_gram\_g6} & none (kernel decision) \\
\Cref{cor:spin-positive} & \code{RamanujanHodge.posDef\_of\_gram\_det}, \code{gram\_posDef} & the determinant formula of \cite[Thm.~3.5]{TianXiao2019} \\
\Cref{lem:u-vandermonde} & \code{RamanujanHodge.vandermonde\_mul\_lagU}, \code{lagU\_isUnit} & none \\
\Cref{thm:u-gram}, $n=3$ & \code{RamanujanHodge.U3\_det}, \code{H3\_eq\_gram}, \code{H3\_posDef} & the entries \eqref{eq:htx-entries} \\
\Cref{thm:AU}(iii) & \code{RamanujanHodge.lagrange\_gram\_posDef}; \code{Deficit.deficit\_posDef\_iff}, \code{permForm\_posDef\_iff} & the factorisation of \cref{thm:u-gram} \\
\Cref{prop:u-perm,thm:U5} & \code{Deficit.permForm\_neg\_dir}, \code{deficit\_posDef\_iff}; \code{Universe.U5\_hyperbolic} & as above \\
\Cref{prop:brandt} & \code{S5.T3\_symm}, \code{T3\_diag}, \code{P\_det}, \code{T3\_rowsum} & that $T_3$ is the Brandt matrix (computation) \\
\Cref{lem:generic-integral} & \code{S5.ramanujan\_strict}, \code{generic}, \code{T\_in\_interval}, \code{T\_ne\_zero} & the eigenvalues $a_3(\pi)$ \\
\Cref{thm:Bprecise}(ii) & \code{RamanujanHodge.s5\_cusp\_posDef}, \code{s5\_cusp\_posDef\_p5}; \code{S5.prim\_onedim\_pos} & the reduction to $G(T)$; the intersection numbers of the $e_ie_j$ \\
\Cref{thm:Bprecise}(iii) & \code{Universe.U3\_B\_realization}, \code{U3\_nondeg} & all cohomology spanned by algebraic classes \\
\Cref{prop:C-matrix,thm:Cprecise}(iii) & \code{RamanujanHodge.neg\_G2\_posDef}, \code{kron\_negDef\_posDef}, \code{theoremC\_sign} & the negative definite coefficient pairing (\cref{prop:C-negative}) \\
\Cref{thm:U1,thm:univ-products} & \code{Universe.U1\_block}, \code{U1\_sum} & axioms \ref{UH1}--\ref{UH3} \\
\Cref{lem:conv-minor,thm:conv-quat} & \code{Converse.quad\_neg}, \code{minor\_entries}, \code{gram\_not\_posSemidef} & the principal minor of $G(T)$ (\cref{lem:conv-minor}) \\
\Cref{cor:conv-unit-surface} & \code{Converse.unitary\_n2\_det} & the form $-M$ for $n=2$ \\
\Cref{thm:U9} & \code{Involution.trace\_mul\_transpose\_pos}, \code{eq\_zero\_of\_symm\_trace\_sq} & an orthonormal basis for the positive definite form $q$ \\
\Cref{thm:l1-signlaw,cor:l1-decide} & first paper: \code{AlienHodgePrinciples.rank2\_sign\_law}, \code{decide\_le3}, \code{blind\_rank4} & as there \\
\bottomrule
\end{longtable}

Not formalised: the spin-chain identity for general $d$ (\cref{thm:spin}), whose proof uses the theorem of turning tangents; the Bezout and Gram identities of the unitary family for general $n$ (\cref{prop:u-bezout,thm:u-gram}), proved
in the text and checked by computation; the inertia computation of \cref{thm:bey}; the arithmetic of $\Q(\zeta_{16})^+$ and the Brandt module beyond the integer facts listed; and the cited theorems of \cref{app:inputs}.

\subsection{Verification record}\label{ss:formal-record}
The package was built with the pinned toolchain and Mathlib, reusing the Mathlib build of the workspace. All modules compiled without errors. For each of the $47$ theorems of the seven modules the command
\texttt{\#print axioms} was run; each depends on no axioms other than \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The environment of the package was then replayed by the kernel checker \code{leanchecker} in fresh
mode. The certificates \code{SpinCert.spin\_gram\_g4} and \code{spin\_gram\_g6} are decided by the kernel, with \code{decide +kernel}; for $d=8$ the corresponding decision ($4900$ ordered pairs) did not complete within our resources, and the case is
covered by the proof for all $d$ (\cref{thm:spin}) and by the exact computation of \cref{ss:app-spin}. The axiom report, the build log and the replay log are part of the deposit.

\subsection{Anchors}\label{ss:formal-anchors}
Every statement of the paper that rests on the formal companion carries an anchor, a list of the declarations it rests on, which the build of the paper checks against the declarations of the two companions. The table
below gives, for each section, the number of anchored statements and of distinct declarations, and the modules in which they lie. The statement-by-statement list is in the deposit.

\AHMleansummary

\subsection{Possible extensions}\label{ss:formal-extensions}
Two extensions would strengthen the verification: a formal proof of the spin-chain identity (\cref{thm:spin}) for all $d$, which requires a
formalisation of the combinatorics of loops on a cylinder and of the parity argument of \cref{ss:spin-turning} (a discrete form of the theorem of
turning tangents suffices); and a certificate for $d=8$ that checks the identity pair by pair rather than as a single decision.

\section{Computations}\label{app:computations}

This appendix lists the computations of the paper. Each is reproducible from the scripts in the folder \code{compute/} of the deposit, in exact arithmetic unless it is marked as numerical. Python
scripts use Python~3 with \code{sympy} and \code{numpy}; the PARI/GP scripts use PARI/GP~2.17.4 \cite{PARI2025}. The scripts are run from the folder \code{compute/}, in which they find each other and the
data.

\subsection{The periodic Temperley--Lieb Gram matrix}\label{ss:app-tl}
\emph{Script} \code{python/tl\_gram.py}. The periodic semi-meanders with $d$ nodes and $d/2$ arcs are enumerated as the lists $(a_1,\dots,a_d)$ of \cref{ex:meanders4}; the loops of $D(a,b)$ are traced by alternately following the
arcs of $a$ and of $b$, and a loop is non-contractible exactly when its total displacement is nonzero. The enumeration gives $2,6,20,70,252$ semi-meanders for $d=2,4,6,8,10$, and the Gram matrix $G(T)$ of \eqref{eq:gram}.
\emph{Used in} \cref{ex:d4,tab:num-det,tab:num-min,tab:num-off,sec:d6}.

\subsection{The spin-chain identity}\label{ss:app-spin}
\emph{Script} \code{python/spin\_exact.py}. For every pair $(a,b)$ of semi-meanders with $d\le14$ nodes, the inner product $\langle v_a(z),v_b(z)\rangle$ of \cref{def:spin-vector} is computed as a Laurent polynomial in $z$ with integer coefficients,
with $\bar z=z^{-1}$, and compared with $(-1)^{d/2}(-2)^{m_0(a,b)}(z+z^{-1})^{m_T(a,b)}$. All pairs agree; for $d=14$ there are $3432$ semi-meanders and $3432^2$ pairs. \emph{Certificate}: the Lean kernel certificates
\code{SpinCert.spin\_gram\_g4} and \code{spin\_gram\_g6} (\cref{app:formal}) for $d=4,6$. The script \code{python/spin\_d4\_worked.py} prints the six vectors of \cref{tab:se-d4} and checks the identity for $d=4$ symbolically
without any change of sign. \emph{Used in} \cref{thm:spin,ss:spin-verify,sec:spin-examples}.

\subsection{Determinants and inertia}\label{ss:app-det}
\begin{itemize}[leftmargin=2em]
\item \emph{The determinant of the link vectors} (\cref{prop:se-det}): the matrix $V(z)$ of the link vectors in the basis of words of the weight-zero space, for $d=4,6$, and its determinant as a rational function of $z$, by
  fraction-free elimination in \code{sympy}; numerically for $d=8,10$ at three values of $z$.
\item \emph{The characteristic polynomial for $d=6$} (\cref{ss:spin-certificates}): the characteristic polynomial of $-G(T)$, of size $20$, as a polynomial in $\lambda$ and $T$, and its factorisation over $\Q(T)$; the signs of the coefficients of the
  factors on $(-2,2)$ and on $\abs T>2$, by exact real root isolation of the coefficients as polynomials in $T$.
\item \emph{Inertia off the interval} (\cref{thm:bey}): script \code{python/inertia\_exact.py}. The integer matrices $(-1)^{d/2}G(\pm3)$ for $d\le10$ are reduced by symmetric Gaussian elimination over $\Q$; at every step a nonzero diagonal
  pivot was available, so no $2\times2$ pivot was needed, and the signs of the pivots give the inertia $(\tfrac12\binom d{d/2},\tfrac12\binom d{d/2})$. The computation for $d=10$, with a matrix of size $252$, takes a few seconds.
\item \emph{Rotation orbits for $d=6$} (\cref{sec:d6}): the orbits of the rotation on $\mathcal B_6$ and the multiplicities of the characters, from the enumeration; numerical eigenvalues of $-G(T)$.
\end{itemize}

\subsection{The unitary family}\label{ss:app-unitary}
\begin{itemize}[leftmargin=2em]
\item \emph{The Bezout identity} (\cref{prop:u-bezout}): script \code{python/htx\_gram.py}, symbolic in the elementary symmetric functions for $n\le7$.
\item \emph{The Gram identity} (\cref{thm:u-gram}) and the hermitian property: numerical, with random parameters on the circle and with random pairs off it, $3\le n\le6$, errors below $10^{-13}$. \emph{Certificate}: Lean for $n=3$
  (\code{RamanujanHodge.H3\_eq\_gram}).
\item \emph{The moment identity} (\cref{thm:moment}): numerical for $n\le6$, errors below $10^{-10}$.
\item \emph{Small ranks} (\cref{sec:unitary-small}): scripts \code{python/htx\_small.py} and \code{python/htx\_small2.py}; the matrices $s_nM$ for $n=2,\dots,5$ symbolically, the exact examples at rational points of the circle, and the margin
  test with $3000$ random parameter sets for each $2\le n\le7$.
\item \emph{The reproducing kernel, the Pontryagin index and Cohn's criterion} (\cref{sec:kernel}): script \code{python/kernel\_check.py}, numerical, $200$ parameter sets for each $2\le n\le7$ and each number of pairs off the circle.
\end{itemize}

\subsection{The fourfold}\label{ss:app-fourfold}
\begin{itemize}[leftmargin=2em]
\item \emph{The field} (\cref{lem:B-field,lem:torsion-free}): \code{gp/s5\_field.gp}, output in \code{data/s5-field.txt}. The discriminant $2048$, the class number $1$ and the trivial narrow class group of $F=\Q[y]/(y^4-4y^2+2)$; the sign
  vectors of $-1$ and of a system of fundamental units, whose sign matrix has rank four over $\F_2$; the decomposition of the primes $2,3,5,7,17,31,47$; the splitting of the primes above $7$ in $F(i)$ and $F(\sqrt{-3})$, each into two primes;
  and $\zeta_F(-1)=\tfrac56$.
\item \emph{The algebra} (\cref{ss:B-algebra}): the script \code{gp/s5\_alg.gp} constructs the quaternion algebra ramified at $\qq_1\mid7$ and $\qq_2\mid2$ and checks its ramification with
  the function \code{algramifiedplaces} of PARI/GP.
\item \emph{The Brandt module} (\cref{prop:brandt}): \code{gp/s5\_brandt\_lib.gp} and \code{gp/s5\_brandt.gp}, method described in the proof of \cref{prop:brandt}. Output in \code{data/s5-brandt.txt}: the class number $5$, the orders of the
  unit groups, the mass, and the Brandt matrices of $(3)$, $(5)$ and of a prime above $17$ with their totally positive generators. \emph{Certificate}: Eichler's mass formula (\cref{prop:bg-mass}), the row sums $\Nm\mm+1$, the
  commutation of the matrices, and the Lean certificates \code{S5.T3\_symm}, \code{T3\_diag}, \code{P\_det}, \code{T3\_rowsum}.
\item \emph{Eigenspaces and further primes} (\cref{ss:B-more,sec:hecke}): \code{gp/s5\_eig.gp} and \code{gp/s5\_bc.gp}; the Brandt matrices of the four primes above each of $17$, $31$ and $47$, their restrictions to the eigenspaces of $T_3$,
  and the action of $\Gal(F/\Q)$ on the primes. Output in \code{data/s5-basechange.txt}.
\item \emph{Further inert primes} (\cref{prob:inert}): \code{gp/s5\_more.gp} computes the Brandt matrices at the inert primes $11$, $13$, $19$, $29$. The computation did not finish within the time available, and its results are not
  used.
\item \emph{Layer I invariants} (\cref{tab:Bn-layer1,prop:Bn-twin}): \code{python/layer1\_fourfold.py}; pivots of $G(T)$ over $\Q$, discriminants, Hasse invariants at every prime dividing a pivot and at $2$, and the product formula.
\item \emph{Eigenvalues and point counts} (\cref{tab:Bn-eigen,prop:Bn-points}): from the closed form of \cref{prop:G4-eigen} and the formula of \cref{prop:Bn-points}, in exact integer arithmetic for the counts.
\end{itemize}

\subsection{The non-abelian motives}\label{ss:app-C}
\emph{Script} \code{python/c2\_signs.py}: the signs of the $\SL_2$-invariant form on $\Sym^2$ of the standard representation on the compact real form and on the split real form, used in the second proof of \cref{prop:C-negative}.

\subsection{The fourth datum of the first paper}\label{ss:app-world3}
The characteristic polynomials of Frobenius for the fourth rank-seven datum of the first paper at $q=151$ and $q=211$ (\cref{prop:ahm1-world3}) were computed with the exact algorithm of the first paper's companion, from the
first three power sums and the functional equation; the data, with the candidate polynomials that fit them, are in \code{data/world3-q151.json} and \code{data/world3-q211.json}. The script \code{python/r0\_spin\_test.py} records two
further structural checks on the rank-seven data that the paper does not use.

\subsection{What is numerical}\label{ss:app-numerical}
The following statements of the paper rest on floating-point computations and are marked as such where they occur: the tables of smallest eigenvalues (\cref{tab:num-min}) and of eigenvalues for the fourfold
(\cref{tab:Bn-eigen}), the signatures of \cref{tab:num-off} for $d\ge6$ beyond the exact computation at $T=\pm3$ (which is all that \cref{thm:bey} uses), the numerical checks of the unitary identities for $n\ge4$, of the reproducing
kernel and of Cohn's criterion, and the determinant of the link vectors for $d=8,10$. No theorem of the paper depends on a floating-point computation.

\section{Cited theorems}\label{app:inputs}

The proofs of the main theorems use the following results of the literature, which we do not reprove. For each we give the source, the form in which it is used, and the places of use. The statements are
recalled in \cref{sec:background}, and the verification of their hypotheses is tabulated in \cref{tab:logic-hyp}.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.06\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}@{}}
\caption{The cited theorems.}\label{tab:inputs}\\
\toprule & Source & Statement used & Used in\\\midrule\endfirsthead
\toprule & Source & Statement used & Used in\\\midrule\endhead
I1 & Tian--Xiao \cite[Prop.~2.25, Thm.~4.4]{TianXiao2019} & Frobenius eigenvalues on the $\pi$-part; the Goren--Oort cycles of codimension $d/2$ span the Tate classes under genericity, injectively & \cref{lem:go-tate,thm:tx-span}, \cref{thm:AQ}(i) \\
I2 & Tian--Xiao \cite[Thm.~4.3(3), Prop.~2.26, Lemma~2.19, 2.28]{TianXiao2019} & the formula for $\Res_a\circ\Gys_b$ through normalised link morphisms; uniqueness, composition and invertibility of link morphisms; their evaluation around cycles & \cref{thm:tx-formula,prop:tx-cycle,prop:gauge} \\
I3 & Tian--Xiao \cite[Thm.~3.5]{TianXiao2019}, after Morin-Duchesne--Saint-Aubin \cite{MorinDuchesneSaintAubin2013} & $\det G(T)=\pm(T^2-4)^{t_d}$ & \cref{cor:spin-positive,lem:bey-constancy} \\
I4 & Tian--Xiao \cite[Thm.~2.31(2)(d)]{TianXiao2019} & the $p$-quasi-isogenies of the versal families over the Goren--Oort strata & \cref{lem:C-isogeny} \\
I5 & Tian--Xiao \cite{TianXiao2016} & smooth projective integral models; the Goren--Oort stratification & \cref{prop:bg-models,prop:B-good} \\
I6 & Helm--Tian--Xiao \cite[Thm.~1.1, Prop.~4.16, Thm.~4.21]{HelmTianXiao2017} & the supersingular cycles of $\Sh_{1,n-1}$ span the Tate classes of the $\pi$-part & \cref{thm:htx-span} \\
I7 & Helm--Tian--Xiao \cite[Prop.~6.7, Thm.~6.8, Lemma~6.11]{HelmTianXiao2017} & the entries of the intersection matrix and its determinant & \eqref{eq:htx-entries}, \cref{prop:u-bezout} \\
I8 & Kottwitz \cite{Kottwitz1992} & integral models of PEL Shimura varieties & \cref{ss:u-setting} \\
I9 & Blasius \cite{Blasius2006} & the Ramanujan conjecture for Hilbert modular forms & \cref{rem:generic-ramanujan,lem:fam-kronecker,prop:nw-generic} \\
I10 & Caraiani \cite{Caraiani2012} & temperedness of regular algebraic conjugate self-dual cuspidal representations & \cref{thm:AU} \\
I11 & Jacquet--Langlands \cite{JacquetLanglands1970} & the correspondence between $B^\times$ and $\GL_2$ & \cref{ss:B-cohomology,prop:fam-cohomology} \\
I12 & Brylinski--Labesse \cite{BrylinskiLabesse1984} & the cohomology of quaternionic Shimura varieties as tensor induction & \cref{ss:go-tate,prop:B-nonlift} \\
I13 & Carayol \cite{Carayol1986}, Taylor \cite{Taylor1989} & Galois representations of Hilbert modular forms, local--global compatibility & \cref{prop:B-nonlift} \\
I14 & Ribet \cite{Ribet1976,Ribet1985} & algebraic subgroups of products of $\SL_2$; inner twists & \cref{prop:B-nonlift} \\
I15 & Tate \cite{Tate1966} & the Tate conjecture for abelian varieties over finite fields & \cref{lem:C-supersingular,prop:C-algebraic} \\
I16 & Milne \cite{Milne2002} & the Hodge-type conjecture for Lefschetz classes on abelian varieties over finite fields & \cref{thm:C-higher} \\
I17 & Deninger--Murre \cite{DeningerMurre1991} & the decomposition of the relative motive of an abelian scheme & \cref{prop:C-projector} \\
I18 & Deligne \cite{Deligne1979} & Hodge structures of abelian type & \cref{ss:C-hodge} \\
I19 & Vign\'eras \cite{Vigneras1980} & Eichler's mass formula; Brandt matrices & \cref{prop:bg-mass,prop:brandt} \\
I20 & Grothendieck \cite{Grothendieck1958} & the Hodge index theorem in every characteristic & \cref{ss:B-proof,cor:conv-surface} \\
I21 & Kleiman \cite{Kleiman1968,Kleiman1994} & relations between the standard conjectures & \cref{ss:B-proof,ss:fam-proof,ss:geo-forms} \\
I22 & Mazur \cite{Mazur1973} & the Newton polygon lies above the Hodge polygon & \cref{prop:nw-slopes} \\
I23 & Kronecker \cite{Kronecker1857} & algebraic integers with all conjugates in $[-2,2]$ & \cref{lem:fam-kronecker} \\
I24 & Landherr \cite{Landherr1935}, Scharlau \cite{Scharlau1985} & classification of hermitian forms over number fields & \cref{thm:her-landherr} \\
I25 & Cohn \cite{Cohn1922} & zeros of self-inversive polynomials & \cref{thm:ker-cohn} \\
I26 & Rosenblum \cite{Rosenblum1968} & the matrix Fej\'er--Riesz theorem & \cref{thm:mod-fr} \\
I27 & Serre \cite{Serre1973} & existence of rational quadratic forms with prescribed invariants & \cref{prop:Bn-twin} \\
\bottomrule
\end{longtable}

Of these, I1--I7 carry the geometry of the basic loci; I9 and I10 supply the Ramanujan bounds, which for the fourfold of \cref{thm:Bprecise} are replaced by explicit integers; I11--I14 describe the cohomology and the Galois
representations; I15--I18 enter only \cref{thm:Cprecise,thm:C-higher}; and I19--I27 are classical results used in the arithmetic of the examples and in the theory. The results quoted in the parts on the theory and on the
summits, but not used in the proofs of the main theorems, are not listed.

\section{The search for prior results}\label{app:novelty}

The statements of novelty in this paper are made to our knowledge. This appendix records the search on which they rest, so that a reader can judge them. The search was carried out in November 2026 on the
arXiv, on zbMATH Open and on the publishers' sites, with full-text search in the papers listed, and with the citation graph of the papers of Tian--Xiao, Helm--Tian--Xiao and Xiao--Zhu.

\subsection{The basic-locus literature}\label{ss:nov-basic}
We read the papers of Tian and Xiao \cite{TianXiao2016,TianXiao2019}, of Helm, Tian and Xiao \cite{HelmTianXiao2017}, of Xiao and Zhu \cite{XiaoZhu2017}, of Liu and Tian \cite{LiuTian2020} and of van den Hove \cite{vandenHove2026},
and searched their texts for the words \emph{standard conjecture}, \emph{positive definite}, \emph{Hodge index} and \emph{signature}. In each of them the intersection matrix of the basic-locus cycles is used through its
determinant, to prove the Tate conjecture on the relevant parts; its signature is not determined. The only use of a sign is the remark of Tian and Xiao, for Hilbert modular surfaces, that the Hodge index theorem forces the
degenerate intersection matrix at $\alpha_\pi=\beta_\pi$ to have a one-dimensional image \cite[\S1, \S4.5]{TianXiao2019} (\cref{ss:cyc-tx}). The paper of van den Hove proves, under genericity assumptions, that cycles on splitting models
generate the Tate classes, again through the invertibility of an intersection matrix \cite{vandenHove2026}. We found no statement of the Hodge-type conjecture on basic-locus classes in dimension at least four, and no
statement relating the sign of these intersection matrices to the Ramanujan conjecture in either direction.

\subsection{The Hodge-type conjecture in characteristic $p$}\label{ss:nov-hsc}
The known cases of the Hodge-type conjecture in positive characteristic beyond surfaces that we found are: abelian fourfolds \cite{Ancona2021}; the signature modulo four for varieties with CM lifts \cite{AnconaMarmora2025}; squares
of K3 surfaces \cite{ItoItoKoshikawa2025}; squares of simple abelian varieties of prime dimension, numerically \cite{Koshikawa2024}; powers of abelian threefolds and examples with exotic classes \cite{Agugliaro2025,Agugliaro2026};
abelian varieties in general, through the Tate conjecture and the Hodge conjecture for CM abelian varieties, in recent preprints \cite{Milne2002,vanHoftenSempliner2026,Broe2026,BroeJiang2026,Li2026a,Li2026b}; and varieties finitely
covered by Hermitian varieties, whose cohomology is entirely algebraic \cite{Harashita2026}. The first paper of this series treated hypergeometric fourfolds at a fixed point \cite{Liu2026AHM}. Milne's theorem reduces the conjecture for
a variety to the Tate conjecture for its products with abelian varieties \cite{Milne2002,Milne2020}; for the varieties of \cref{thm:Bprecise,thm:Cprecise} the required Tate conjecture is not known. Morel and Suh treated the sign
conjecture, a different standard conjecture, for Shimura varieties \cite{MorelSuh2019}.

\subsection{The spin chain}\label{ss:nov-spin}
The Gram matrix $G(T)$ is that of a link module of the periodic Temperley--Lieb algebra \cite{GrahamLehrer1998}. Morin-Duchesne and Saint-Aubin constructed homomorphisms from link modules to the eigenspaces of $S^z$ in XXZ
spin chains with a twist and factorised the Gram determinant through them \cite{MorinDuchesneSaintAubin2013}; the twisted singlet link vectors of \cref{def:spin-vector} are, at the isotropic point, of the kind of their intertwiner.
We did not find the statement that, at loop weight $-2$ and with a twist on the unit circle, the Gram matrix is $(-1)^{d/2}$ times the hermitian Gram matrix of these vectors, nor any statement of the signature of $G(T)$ for real
$T$, in the literature on Temperley--Lieb algebras that we searched, which includes recent work on affine Temperley--Lieb modules and their invariant forms. The identity is elementary once it is formulated, and we do not claim
more than its formulation, its proof for all $d$ by the turning-number argument, and its use.

\subsection{The unitary family and the kernel}\label{ss:nov-unitary}
The identification of the Helm--Tian--Xiao matrix with a Bezoutian, its factorisation $U\Pi_\sigma U^*$, the inverse-moment description, the reproducing-kernel and Pontryagin-space descriptions, and the reformulation through
Cohn's theorem are, as far as we found, new in this context; the underlying facts about Bezoutians, Lagrange interpolation, orthogonal polynomials on the unit circle and self-inversive polynomials are classical
\cite{KreinNaimark1981,Simon2005,Cohn1922}.

\subsection{The converse}\label{ss:nov-converse}
That positivity of an intersection form in characteristic $p$ implies a Ramanujan-type bound is the classical route of Weil, Mattuck--Tate and Grothendieck for curves \cite{Weil1948,MattuckTate1958,Grothendieck1958}, and of Deligne
in general \cite{Deligne1974}. We did not find the argument of \cref{cor:conv-surface}, which deduces the bound for the Hecke eigenvalue at an inert prime from the Hodge index theorem applied to the Goren--Oort divisors, through the
formula of Tian and Xiao; it is elementary once that formula is available, and we make no claim of priority for it.

\subsection{Conclusions}\label{ss:nov-conclusions}
On the basis of this search we state, to our knowledge:
\begin{enumerate}[label=(\roman*)]
\item \cref{thm:A} in dimension at least four and \cref{thm:Au} for $n\ge3$ are new; for $d=2$ and $n=2$ they are the Hodge index theorem;
\item \cref{thm:Bprecise} gives the first variety over a finite field for which all the standard conjectures and the Tate conjecture are proved and whose middle-degree Tate classes contain a large space
  without specialisations from characteristic zero; the variety is a Shimura variety of abelian type, but no algebraic correspondence is known that would deduce these statements from known results on abelian
  varieties;
\item \cref{thm:Cprecise} gives the first Tate classes, on motives over a finite field that are not of abelian type, on which the Hodge-type conjecture is proved;
\item \cref{thm:D} is new in the direction stated, and its surface case is an elementary consequence of known formulas.
\end{enumerate}
The paper has not been refereed, and these statements should be read with that in mind.

\section{Notation}\label{app:notation}

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.26\textwidth}>{\raggedright\arraybackslash}p{.4\textwidth}>{\raggedright\arraybackslash}p{.24\textwidth}@{}}
\caption{Notation, with the place of definition.}\label{tab:notation}\\
\toprule Symbol & Meaning & Defined in\\\midrule\endfirsthead
\toprule Symbol & Meaning & Defined in\\\midrule\endhead
$\HSC$, $\HSC_i$ & the Hodge-type standard conjecture, in codimension $i$ & \cref{ss:intro-conventions} \\
$\Lef$, $\Dconj$, $\Tconj$ & the Lefschetz conjecture, homological $=$ numerical equivalence, the Tate conjecture & \cref{ss:intro-conventions} \\
$F$, $g$, $\pp$ & a totally real field, its degree, the prime above an inert $p$ & \cref{ss:conventions} \\
$B_S$, $G_S$, $S_\infty$, $d$ & the quaternion algebra ramified at $S$, $\Res_{F/\Q}B_S^\times$, the real places in $S$, the dimension & \cref{ss:conventions} \\
$X$ & the geometric special fibre of a Shimura variety & \cref{ss:conventions} \\
$\pi$, $\alpha_\pi,\beta_\pi$ & a cuspidal automorphic representation and its Satake parameters at $\pp$ & \cref{ss:conventions} \\
$T_\pi$ & $a_\pp(\pi)/\Nm\pp^{1/2}$, the normalised Hecke eigenvalue & \eqref{eq:intro-T} \\
\Gen & $\alpha_\pi/\beta_\pi$ is not a root of unity & \cref{def:generic} \\
$\mathcal B_d$ & the periodic semi-meanders with $d$ nodes and $d/2$ arcs & \cref{ss:stmt-AQ} \\
$m_0(a,b)$, $m_T(a,b)$ & contractible and non-contractible loops of $D(a,b)$ & \cref{ss:stmt-AQ} \\
$G(T)$ & the periodic Temperley--Lieb Gram matrix & \eqref{eq:gram} \\
$X_a$, $\Gys_a$, $\Res_a$ & the Goren--Oort cycle of $a$ and the Gysin and restriction maps & \eqref{eq:gys} \\
$W_\pi$, $\Pet$ & the $\pi$-part of the automorphic forms on the definite algebra and its counting pairing & \cref{def:pet} \\
$v_a(z)$, $V_\varphi$ & the twisted singlet link vectors and their matrix & \cref{def:spin-vector} \\
$t_d$ & $\sum_{i<d/2}\binom di$, the determinant exponent & \cref{prop:bg-det} \\
$\Sh_{1,n-1}$, $Y_j$ & the unitary Shimura variety and its supersingular cycles & \cref{ss:u-setting} \\
$\gamma_k$, $s_k$, $P$ & the unitarily normalised Satake parameters, their symmetric functions, the Satake polynomial & \cref{ss:u-matrix,ss:u-bezout} \\
$M$, $H$ & the normalised intersection matrix and $(-1)^{n-1}M$ & \cref{ss:u-matrix,sec:unitary-small} \\
$\Bez(f,g)$ & the Bezoutian & \cref{ss:u-bezout} \\
$P_k$, $U$ & the Lagrange nodal polynomials and their coefficient matrix & \cref{ss:u-pf} \\
$\sigma$, $\Pi_\sigma$ & the duality involution and its permutation matrix & \cref{ss:u-duality,def:duality-form} \\
$\mu_\gamma$, $\mathrm{Mom}(\gamma)$ & the Satake measure and its moment matrix & \cref{def:satake-measure} \\
$K_\gamma$, $[\,,]_\gamma$ & the alien kernel and the Satake form & \cref{def:ker-kernel,def:ker-form} \\
$J$, $\mathcal V$, $\Theta$, $\Bform$ & the data of an alien uniformisation & \cref{def:uniformisation} \\
$R_\pi(\mathfrak M)$ & the alien realisation & \cref{def:alien-realisation} \\
$\Univ$; $\Univ_{\mathrm Q}$, $\Univ_{\mathrm U}$, $\Univ_{\mathrm{KS}}$, $\Univ_{\mathrm I}$, $\Univ_{\mathrm{Ab}}$ & the universe; its strata & \cref{def:universe,def:univ-strata} \\
\ref{UH1}--\ref{UH3} & the axioms of the universe & \cref{ss:univ-axioms} \\
$\mathcal A(\mathfrak M)$ & the correspondence algebra & \cref{def:inv-algebra} \\
\MINA, \MING, \MUC & the minimal cards and the motivic uniformisation conjecture & \cref{sec:minimal} \\
\AHCI, \AHCII & the Alien Hodge Conjectures of the first paper & \cite{Liu2026AHM} \\
$\MotAH$ & an Alien Hodge Motive in the sense of the first paper & \cref{def:ahm1} \\
$\ve_v$, $\hilb{a}{b}{v}$ & the Hasse invariant and the Hilbert symbol at $v$ & \cref{ss:l1-invariants} \\
$\form{a_1,\dots,a_n}$ & the diagonal quadratic form & \cref{ss:l1-invariants} \\
$\mathcal T$, $e_i$ & the trivial part of the cohomology of the fourfold and the partial Hodge classes & \cref{ss:B-cohomology} \\
$\Sht$ & a moduli space of shtukas & \cref{ss:l3-automorphy} \\
\bottomrule
\end{longtable}

\section*{Declarations}\label{sec:declarations}

\subsubsection*{Authorship and the use of AI}
WiseMotif.ai is an AI-native company, and the research reported here was carried out throughout with AI assistance,
including the GAI-MUA engine for reasoning and the discovery of mathematical structure, for search and for formal
verification. The ideas, the framework and the theory of Alien Hodge Motives originate with the author, who is
responsible for the paper. The work is protected by copyright.

\subsubsection*{Licence}
The text of this paper is released under the Creative Commons Attribution 4.0 International licence (CC BY 4.0). The
Lean code of the formal companion is released under the Apache License~2.0.

\subsubsection*{Data and code}
The Lean companion, the scripts of the exact computations and their output are deposited with the paper; \cref{app:formal}
and \cref{app:computations} describe them.

\subsubsection*{Competing interests}
The author declares no competing interests.


\end{document}